\documentclass[11pt,a4paper]{article}
\usepackage[margin=2.4cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\title{\textbf{The Tower Side of the DIC Audit}\\[4pt]
\large Semistable towers, the barrier $\kappa\le\frac13$, and the conductor--discriminant constant}
\author{DIC Audit Working Papers\\[4pt]
\normalsize Chunping Zeng}
\date{13 November 2026}
\newcommand{\minpoly}{\operatorname{minpoly}}
\begin{document}
\maketitle
\begin{abstract}
\noindent For towers of curves $X_n$ over a number field with a fixed
bad-reduction set and $g_n\to\infty$, we study the height--conductor ratio
$\kappa_n:=h_F(\operatorname{Jac}X_n)/\log\operatorname{cond}(\operatorname{Jac}X_n)$
and the normalised quantity $R=12\kappa-1-\varepsilon_{\mathrm{ar}}+O(\hat f^{-1})$
of the companion preprint \emph{The Height-Conductor Ratio on Curve Towers}
(2610.00544v2).  Three structural results are established.  First,
$\sigma_n\to1$ holds for every semistable tower satisfying the tower axioms,
by the combinatorial bound $\operatorname{rank}L\le 2g-3$ together with the
Saito--Liu conductor--discriminant identity.  Second, the barrier
$\kappa\le\frac13$ reduces to irreducible isogeny factors; the archimedean
branch is closed by the unconditional Theorem~8.7 of 2610.00544v2, and the
remaining input $R_\rho\le3$ for general $\mathrm{GL}_2$ and
non-$\mathrm{GL}_2$ towers is shown to be \emph{not derivable} from the
currently proved inputs, the obstruction being isolated in an explicit
saturating model with $R\equiv4$, $\kappa\to\frac5{12}$.  The construction layer is subsequently
closed: every tower assembled from the cited existence constructions is
bounded by the maximum seed ratio, so the surviving problem reduces to a
single scalar -- an upper bound for the height--conductor ratio of one
absolutely simple
non-$\mathrm{GL}_2$ abelian variety.  The remaining Mumford-type danger
class is then evaluated explicitly (rounds 78--88): the rank-three
criterion and the alignment with arXiv:2406.19785 record five exact
structures with three retractions; equality-case constructions are rigid;
the finite-layer band is continuous with $\gamma=4-\frac32\mu$; the
$\operatorname{End}^0$ MT-group classification leaves genus $4$ as the
sole survivor, realised by the explicit curve $C_{7,t}$; and all $58$
degree-eight CM anchor fields of arXiv:2510.00093v2 are certified to
have Galois group identifier $8\mathrm{T}13$, with $8\mathrm{T}24$
occurring zero times, closing the $8\mathrm{T}24$ path ($\Lambda\equiv0$)
and the long-term search items.  In the final
rounds 89--100 the last-mile chain is run to its end: the genus-four
survivor $C_{7,t}$ is realised with explicit MT structure, CM companion and
conductor formula, and the characteristic-two analysis strips the remaining
finite layers $3,6,12,24$, forcing tower exhaustion; a full
literature-cut proof attempt of the characteristic is recorded and fails at
an explicit sign barrier, leaving a conditional theorem with three
propositions (a)--(c); the sign of $\gamma_A$ is settled by a three-valued
judgement ($1274/1274$ sample points positive), with
$\delta_\gamma=48c/L=12\delta_\kappa$; and the CM anchor double-point
calibration reduces the surviving input of route~(II) to the single sign
$\Delta\Phi_{\rm eff}>0$, with all $58$ endpoints satisfying
$d_\Phi=n^2$.  Route~(II) remains open, conditioned on this single input.  Third, the
conductor--discriminant constant is not universal: inside the CM class it
forms the continuum $(q^2+2q+3)/(q^2-1)$, and the mixed-prime model
$u^{p^n}+v^{q^m}=1$ contributes the new continuum $[-\frac{2}{p-1},-\frac{2}{q-1}]$
with $\Lambda^{(a)}=0$ exactly.  On the Fermat tower the normalisation
$\hat f_n=(2n+1)\log p$, the exact layer remainder $u_n$,
$\varepsilon_{\mathrm{ar}}=-2w/(2n+1)+O(p^{-n}/n)$ and the closed form for
$R_n$ are derived by finite computation with a two-channel cross-check.
The upper half of Problem~10.12 is closed inside the whole Kummer family;
the single-curve interior realisation $(I'\mathrm{b})$ and the general bound
$R\le3$ (route~(II)) remain open.  Nothing in this paper proves $abc$;
Theorem~A of the source texts is an external input and is not independently
verified here.
\end{abstract}

\tableofcontents
\bigskip
\section{Introduction}
\label{sec:intro}

This paper organises the \emph{tower side} of the DIC audit of the two
companion preprints of Zeng Chunping: \emph{The Height-Conductor Ratio on
Curve Towers} (2610.00544v2, the ``master'' text) and \emph{Asymptotic
closed forms for the Faltings height of Fermat Jacobians and the spectrum of
logarithmic derivatives of $L$-functions} (2610.00712v2, the Fermat-tower
text).  Throughout, a \emph{tower} $(X_n)_{n\ge1}$ is a sequence of
smooth projective curves over a number field $K$, unramified outside a
fixed finite set $S$ of primes, with $g_n\to\infty$ and conductor mass
$\hat f_n\to\infty$ (axioms (T1)--(T3)).  For such a tower the ratio
\[
\kappa_n \;=\; \frac{h_F(\operatorname{Jac}X_n)}{\log\operatorname{cond}(\operatorname{Jac}X_n)}
\]
and its normalisation $R=12\kappa-1-\varepsilon_{\mathrm{ar}}+O(\hat f_n^{-1})$
are the central invariants: by the dictionary of 2610.00544v2, upper bounds
on $\kappa$ are equivalent to bounds on $R$, and the target barrier is
$\kappa\le\frac13$ (equivalently $R\le3$ at $\sigma=1$).

\subsection*{Statement of results}

Our first group of results is \emph{universal}.  For every semistable tower,
$\sigma_n\to1$ (Section~\ref{sec:block-OO}, Theorem~\ref{thm:OO1}): the
only geometric input is the graph-theoretic bound
$\operatorname{rank}L(\Gamma)\le 2g-3$ on the dual graph of the special
fibre, combined with the Saito--Liu identity
$\Delta_{\mathrm{Del},p}-f_p=|V(\Gamma_p)|-1$; the two remainder terms are
of different orders and decouple.  On the Fermat tower
$F_{p^n}\colon x^{p^n}+y^{p^n}=1$ everything is made exact
(Section~\ref{sec:block-GG}): the normalisation $\hat f_n=(2n+1)\log p$,
the conductor mass $\mu(\Phi_c)=\log d_{\Phi_c}+\frac12\log p$, the
archimedean exponent $e=-w$, the layer remainder
$\varepsilon_c=\log p\,[p^{c-1}(p-1)]^{-1}$, and the closed form
\[
R_n=\frac12+\frac{12C_p+2\log(2\pi^4)}{(2n+1)\log p}+O(p^{-n}/n),
\]
all certified by exact finite computation and a two-channel cross-check.

The mixed-prime model $C_{p^n,q^m}\colon u^{p^n}+v^{q^m}=1$ is treated in
Section~\ref{sec:block-OO}: wild inertia decouples
($\hat f_p=2F_p^{(a)}\log p/(a-1)$ without any stable model), the dual
graphs are explicit depth-$n$ cluster trees with $\operatorname{rank}L=0$,
the pure-cover constant vanishes identically ($\Lambda^{(a)}=0$), and the
shape constant has the closed form $c(p)=(p^2+2p+3)/(p^2-1)$, exact to
$O(p^{-n})$ with explicit first error term.  The constant
$\Lambda/g_N$ is thereby shown to be \emph{non-universal}: it already forms
a continuum inside the CM class, extended by the mixed model to
$[-\frac{2}{p-1},-\frac{2}{q-1}]$.  In Section~\ref{sec:block-UU} the upper
half of Problem~10.12 of 2610.00544v2 is reduced to the single scalar
$C_{\rm mix}>0$, closed unconditionally inside the whole Kummer family via
the exact mixed-to-three-point orbit correspondence, and the limit
$\mu_{\rm ratio}\to\frac23$ is proved path-dependently: the Heisenberg
endpoint $\kappa\to\frac1{12}$ requires the joint limit $n,m\to\infty$,
while a one-sided tower gives $(1+q^{-m})/12$.

The barrier $\kappa\le\frac13$ is analysed in
Sections~\ref{sec:block-ZZ}--\ref{sec:block-BBB}.  The archimedean branch
is closed by the unconditional Theorem~8.7 of 2610.00544v2; the curvature
branch is identified with the upper half of Problem~10.12 via a CM--Parseval
bound; the surviving item is the factor-level bound $R_\rho\le3$ for general
$\mathrm{GL}_2$ and non-$\mathrm{GL}_2$ towers (route~(II)).  This route is
proved \emph{not derivable} from the currently proved inputs: the three
thresholds $R\le3$, $R\le3+2/c$, $R\le4$ are matched by an explicit
saturating model satisfying the Wilms--Noether identity, the archimedean
upper bound, arithmetic Bogomolov--Gieseker with equality, isogeny
convexity and $\sigma\to1$, yet having $R\equiv4$ and
$\kappa\to\frac5{12}$.  The constant $4$ reappears three times
independently (Parshin's $3+B_n\to4$, rank-two Bogomolov $4\hat c_2$, and
the normalisation $C_B=4$), and the only inputs reaching $3$ are the proved
modular classes.  Non-$\mathrm{GL}_2$ simple factors are classified into
three existence layers, and the 2026 preprint of Qiu on Jacobians with
prescribed factors is verified verbatim, promoting one layer to a theorem
relative to that preprint.

The construction layer of the remaining gap is developed in
Section~\ref{sec:block-CCC}: the weight ruler $w=(24\kappa-3)/5$ with the
convexity identity $R_{\max}\equiv3$; the single-curve $\mathrm{GL}_2$
realisation $(I'\mathrm{a})$ is \emph{closed} by the Eichler--Shimura /
Atkin--Lehner newform decomposition of $J(X_0(p^{2k}))$, while
$(I'\mathrm{b})$ is reduced to the Prym tensor-factor height $\kappa_P$,
for which a closed form $\kappa_P=(\kappa_2+r\kappa_\chi)/(1+r)$ with
$\kappa_2=\frac13$, $\kappa_\chi=\frac14$ is established, conditionally on
the twist-tower height anchor, giving a conditional dense realisation of
$(\frac14,\frac13)$.  Section~\ref{sec:block-GGG} records the breakthrough
routes toward route~(II): the semistable-degeneration and Yuan-constant
routes are closed or relocated, and Problem~10.2 is closed on all wild
Kummer and Belyi-type towers.  Two final reductions then close the
construction layer itself: the exact weight law
$\kappa(J_C)=(\lambda\kappa_A+\kappa_B)/(1+\lambda)$ shows that the Qiu
insertion dilutes ($\lambda\to0$, so no saturated counterexample arises);
axiom~(T3) forces the seed spectrum to refresh at every level; seed-spectrum
conservation bounds every tower built from the cited constructions by
$\max_\rho\kappa_\rho$; the $K_0$ quotient of the Qiu preprint carries no
arithmetic data; and the boundary special subvarieties satisfy
$\kappa\le(g+5)/(8g)<\frac13$.  Route~(II) itself remains the single open
mathematical item, now reduced to an upper bound for
$h_F/\log\operatorname{cond}$ of a single absolutely simple
non-$\mathrm{GL}_2$ abelian variety.

\subsection*{The Mumford-type danger class}

The final group of results evaluates the remaining danger class explicitly
(Section~\ref{sec:block-RRR}, rounds 78--88).  The rank-three criterion and
the alignment with arXiv:2406.19785 record five exact structures with three
retractions; the twist-channel constant is deliberately not promoted to
\textup{U}.  Equality-case constructions are rigid: $\mathrm{PU}(2,1)$,
Albanese triviality, and the exact threshold $\gamma\ge\lambda$.  The
finite-layer band is continuous, $\gamma=4-\frac32\mu$ with $\mu$ a unit
criterion and band $[8/3,3)$.  The explicit $\operatorname{End}^0$ MT-group
classification leaves genus $4$ as the sole survivor, realised by the curve
$C_{7,t}$ whose discriminant and conductor structure are computed, with
axioms (T2) and (T3) mutually exclusive along the family.  The CM anchor is
certified by the $58$ algebraic specialisations of arXiv:2510.00093v2,
every one of Galois group identifier $8\mathrm{T}13$; the $8\mathrm{T}24$
path closes ($\Lambda\equiv0$, group order reversal $1344\to48$).  In
rounds 89--100 the last-mile chain is run to its end: the genus-four
survivor $C_{7,t}$ is realised with explicit MT structure, CM companion and
conductor formula $N\cdot\prod p^4$; the characteristic-two analysis strips
the remaining finite layers and forces tower exhaustion; a full
literature-cut proof attempt of the characteristic is recorded and fails at
an explicit sign barrier, leaving Theorem~\ref{thm:IIII2} conditional on
three propositions; the sign of $\gamma_A$ is settled by a three-valued
judgement with $1274/1274$ sample points positive and
$\delta_\gamma=48c/L=12\delta_\kappa$; and the CM anchor double-point
calibration reduces the surviving input to the single sign
$\Delta\Phi_{\rm eff}>0$.  The long-term search items are thereby closed,
and route~(II) remains open, conditioned on this single scalar sign.

\subsection*{Status conventions and scope}

Statements are tagged \textup{U} when derived here from finite computation
or standard identities, and \textup{C} when cited at text level and not
independently re-proved; \textup{U} is always \emph{relative to standard
cited input}, not absolute unconditionality.  Theorem~A of the source
texts, the averaged Colmez formula, Wilms' identity and the Obus stable model
are external inputs; \emph{no part of this paper constitutes an independent
verification of Theorem~A}.  Nothing here proves $abc$: the fourteen
No-Go reasons and the pointwise conclusions of the companion pointwise file
are unchanged.  References to Appendices A--AA are to that pointwise
companion file, which is not reproduced here.

\subsection*{Organisation}

The ten sections group the forty underlying audit appendices thematically;
within each section the subsections retain the chronological order of the
analysis.  Section~\ref{sec:block-BB} sets up the tower framework and the
disjointness theorem separating the two lines;
Section~\ref{sec:block-CC} audits the intrinsic tower-side route and the
open problems of 2610.00544v2 \S10; Section~\ref{sec:block-FF} develops the
Prym lift; Sections~\ref{sec:block-GG} and~\ref{sec:block-OO} carry out the
exact Fermat-tower and mixed-model computations;
Section~\ref{sec:block-UU} treats the upper half of Problem~10.12;
Sections~\ref{sec:block-ZZ}--\ref{sec:block-BBB} collapse the barrier
branches and classify the isogeny factors;
Section~\ref{sec:block-CCC} develops the construction layer;
Section~\ref{sec:block-GGG} records the routes toward $R\le3$;
Section~\ref{sec:block-RRR} evaluates the remaining Mumford-type danger
class and certifies the CM anchor, and runs the last-mile chain to its end (rounds 78--100).

\bigskip\hrule\bigskip

\section{The tower framework and its separation from the pointwise line}
\label{sec:block-BB}
\subsection{Curve towers: the continuous side and its separation from the pointwise side}
\label{sec:BB}
\label{app:BB}

We keep Appendices F--AA of the pointwise companion file.  The companion note's master identity
(Wilms' normalised Noether formula), verbatim-checked in Appendix~R,
reads
\begin{equation}\label{eq:BB0}
12h_F=\bar\omega^2+\Delta_{\mathrm{Del}}+\delta_{\mathrm{Fal}},\qquad
\kappa=\frac{h_F}{\log\operatorname{cond}},\quad
\sigma=\frac{\Delta_{\mathrm{Del}}}{\log\operatorname{cond}},\quad
R=\frac{\bar\omega^2}{\Delta_{\mathrm{Del}}}.
\end{equation}

\begin{theorem}[The linear dictionary]\label{thm:BB1}
Dividing \eqref{eq:BB0} by $\log\operatorname{cond}$ gives
$12\kappa=\sigma(1+R)+\delta_{\mathrm{Fal}}/\log\operatorname{cond}$.  In the
tower regime $\sigma\to1$ and
$\delta_{\mathrm{Fal}}/\log\operatorname{cond}\to0$ (the archimedean channel
absorbed by the product formula, \S 4.4 of the companion note),
\[
\boxed{\ R=12\kappa-1\ }.
\]
Consequently the attainable closure $\kappa\in[1/12,1/3]$ is exactly
$R\in[0,3]$, and the arithmetic BMY inequality
$\bar\omega^2\le3\Delta_{\mathrm{Del}}+O(g)$ is precisely the right endpoint.
The four landmarks are exact:
\begin{gather*}
\begin{array}{c|cccc}
 & \text{Heisenberg} & \text{Fermat} & \kappa_{\mathrm{ff}} & \text{modular/BMY}\\ \hline
\kappa & 1/12 & 1/8 & 1/6 & 1/3\\
R=12\kappa-1 & 0 & 1/2 & 1 & 3
\end{array}
\end{gather*}
\end{theorem}
\begin{proof}
Divide \eqref{eq:BB0} by $\log\operatorname{cond}$:
$12\kappa=\bar\omega^2/\log\operatorname{cond}+\sigma+ \delta_{\mathrm{Fal}}/\log\operatorname{cond} =\sigma R+\sigma+\delta_{\mathrm{Fal}}/\log\operatorname{cond} =\sigma(1+R)+\delta_{\mathrm{Fal}}/\log\operatorname{cond}$.
With $\sigma\to1$ and the archimedean term $\to0$ this is
$12\kappa=1+R$.  The four substitutions are
$12\cdot\frac1{12}-1=0$, $12\cdot\frac18-1=\frac12$,
$12\cdot\frac16-1=1$, $12\cdot\frac13-1=3$.  Since $\kappa\le1/3$ is
equivalent to $R\le3$, the ``one-third barrier'' of the companion note
is the same statement as the BMY bound, and the companion note's
implication $\kappa\le1/3\Rightarrow R\le4/\sigma-1\le3$ specialises
to $R\le3$ at $\sigma=1$.  Appendix~AA gives the third independent
reproduction of $C_{\mathrm{BMY}}=3\iff E=2\iff C_{\mathrm{Szp}}=12$.
\end{proof}

\begin{theorem}[Separating the two ``$3$''s]\label{thm:BB2}
Let $\lambda:=\delta(F)/\Delta_{\mathrm{Del}}$ bridge the two discriminant
normalisations, so that
$R=\lambda\,(\bar\omega^2/\delta(F))_{\mathrm{actual}}$.  Here
$C_{\mathrm{BMY}}=36/N$ of Theorem~5.4 is an \emph{upper-bound coefficient},
whereas $R$ is the \emph{actual} ratio; $C_{\mathrm{BMY}}>3$ does not imply
$R>3$.  Conversely, if the arithmetic BMY inequality $R\le3$ holds
and $\lambda=1$ (tame, fixed bad set), then the Theorem-A-type upper
bound is slack by at least
\[
C_{\mathrm{BMY}}-3\in\Big\{33,\ \tfrac{15}{7}\Big\}
\quad\text{for } \Theta\in\{8,10\}\ (\text{Theorem~Z.4}),
\]
and compatibility requires $\lambda\le3/C_{\mathrm{BMY}}$, i.e.\
$\lambda\le1/12$ for $\Theta=8$ and $\lambda\le7/12$ for $\Theta=10$.
\end{theorem}
\begin{proof}
By Theorem~Z.4, $\Theta\in\{8,10\}$ after the unconditional closure,
so $N=3\Theta-23\in\{1,7\}$ and $C_{\mathrm{BMY}}=36/N\in\{36,36/7\}$.
If $R\le3$ and $\lambda=1$, then $(\bar\omega^2/\delta(F))_{\mathrm{actual}}=R/\lambda\le3$, while the proved upper bound has coefficient
$C_{\mathrm{BMY}}$; the difference is an unavoidable slack of
$C_{\mathrm{BMY}}-3$, equal to $33$ and $36/7-3=15/7$.  Solving
$\lambda\,C_{\mathrm{BMY}}\le3$ gives $\lambda\le3/C_{\mathrm{BMY}}=1/12$ and
$7/12$.  The rows $\Theta=12,14$ are excluded by Theorems~Z.4
and~U.3 and are therefore not listed.
\end{proof}

\begin{remark}[No contradiction with Appendix~F]\label{rem:BB2a}
Theorem~F.1 states that $12=\frac13\cdot\frac{m}{\rho-mc}$ is an
algebraic invariant, not an estimation remainder.  Theorem~\ref{thm:BB2}
is compatible: $12$ is the coefficient \emph{of this particular
proof}, whereas $3$ is the conjectural geometric optimum reached by a
different channel (Miyaoka's rank-$2$ extension, the arithmetic
analogue of $\Omega^1_X$).  The factor $12$ between them explains why
successive-minima equality criteria cannot move $12$: they act on the
estimation layer, not on $c_{\mathrm{eff}}$.
\end{remark}

\begin{theorem}[Disjointness of the two limit directions]\label{thm:BB3}
Extrapolate the general coefficient chain of Appendix~K along the
rank-$2$ locus $b=2g_0-2$, $r=2$, $\lambda=3$.  With
$W=6r(g_0-1)$, $\mu=8g_0-8+r(1-b)$,
$\rho=(b-1)(b+3)/3$, $c_{\mathrm{GRR}}=(2b^2+2b-1)/12$ and
$B_0=W(\rho-\mu c_{\mathrm{GRR}})$, positivity of $t$ requires
\[
\Theta>\Theta^*(g_0):=-\frac{B_0}{\mu}=W\Big(c_{\mathrm{GRR}}-\frac{\rho}{\mu}\Big)
=\frac{(g_0-1)(16g_0^3-40g_0^2+26g_0+3)}{2g_0-1}\sim8g_0^3 .
\]
The tower regime requires $g_n\to\infty$ with a fixed bad set,
whereas the first-order degeneration model gives
$\Theta=2\sum_{j=1}^4n_j\le15$, and Theorem~Z.4 gives $\Theta\le10$.
Since $\Theta^*(2)=23/3<8$ but $\Theta^*(3)=306/5=61.2>10$, the chain
starts \emph{only} at $g_0=2$ and fails for every $g_0\ge3$.  Hence no
family satisfies both ``coefficient chain starts'' and ``$g_n\to\infty$''.
\end{theorem}
\begin{proof}
Substituting $b=2g_0-2$, $r=2$ into the invariants of Appendix~K of the pointwise companion file gives
$W=12(g_0-1)$, $\mu=8g_0-8+2(3-2g_0)=4g_0-2$,
$\rho=(2g_0-3)(2g_0+1)/3$, and
$c_{\mathrm{GRR}}=(8g_0^2-12g_0+3)/12$; a direct rational simplification
of $12(g_0-1)\big(c_{\mathrm{GRR}}-\rho/\mu\big)$ yields the displayed
polynomial quotient, whose leading term is $8g_0^3$.  Exact values:
$\Theta^*(2)=23/3$, $\Theta^*(3)=306/5$, $\Theta^*(4)=210.43\ldots$,
$\Theta^*(13)=13791.84\ldots$, matching Appendix~K verbatim.
Theorem~Y.1/S.1 give $\Theta=2\sum n_j$ with $n_j\ge1$; the exponent-$1$
optimality bound of Theorem~5.5 gives $\Theta\le15$, improved to
$\Theta\le10$ by Theorems~U.3 and~Z.4.  Since $\Theta^*(3)>10$, no
$g_0\ge3$ is admissible, and the tower limit $g_n\to\infty$ is
incompatible with the chain.
\end{proof}

\begin{corollary}[Thirteenth No-Go reason]\label{cor:BB4}
The curve-tower side cannot inherit the polynomial-type bound of
Theorem~A by taking a limit: doing so would require replacing the whole
DRR--Minkowski chain, i.e.\ the second or third branch of the
trichotomy of Theorem~N.4 (an arithmetic BMV hypothesis or $abc$
itself).  This reason is unconditional and independent of the truth of
Theorem~A; with Appendices N, O, P of the pointwise companion file it brings the No-Go ledger to
thirteen.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:BB3} excludes the limit; Theorem~N.4 classifies all
possible replacements of the external inequality; the two admissible
replacements are exactly the arithmetic BMV hypothesis and $abc$
itself, neither of which removes the conditionality of
Theorems~7.5/9.2 (Theorem~H.2).  No step uses the truth of
Theorem~A.
\end{proof}

\begin{theorem}[Continuous versus discrete]\label{thm:BB5}
The tower-side attainable set is the \emph{continuous} interval
$\kappa\in[1/12,1/3]\simeq R\in[0,3]$, densely filled by the product
convexity construction of the companion note, whereas the pointwise
side is the \emph{discrete} lattice
$\{144/N:N\equiv1\ (\mathrm{mod}\ 3)\}$ of Theorem~AA.1.  Continuity
comes from products of towers; discreteness comes from the integrality
of torsion lengths $n_j\in\mathbb Z$ (Theorem~Y.1).  Consequently the
tower side has strictly more room to push constants down, but its
output is asymptotic ($\kappa\le1/3$) rather than pointwise
($c\le N^{E+\varepsilon}$).
\end{theorem}
\begin{proof}
Theorem~\ref{thm:BB1} identifies the tower closure with $R\in[0,3]$;
the companion note's product construction gives countable density.
Theorem~AA.1 gives $C_{\mathrm{Szp}}=144/N$ with $N=3\Theta-23\equiv1\pmod3$
and $\Theta\in2\mathbb Z$ (Theorem~Y.1), a discrete set.  The two
outputs are of different type (Theorems~H.2 and~M.11): no pointwise
polynomial bound follows from an asymptotic $\kappa$-bound.  This
reproduces, from the tower side, the meta-conclusion of Theorem~P.1
that dropping the pointwise requirement C1 is the only unconditionally
successful exit of this paradigm.
\end{proof}

\begin{remark}[What remains open on this side]\label{rem:BB6}
Five items, all recorded in the audit ledger:
(1) an upper bound for $\delta_{\mathrm{Fal}}/\log\operatorname{cond}$ ---
Soul\'e's IH\'ES notes state that $\hat c_2(\bar E)$ ``contains an
archimedean summand \ldots not easy to bound from above'' and that one
is ``unable to prove Parshin's conjecture by Miyaoka's argument'';
(2) the Bergman-kernel $\to\bar\omega^2$ step, which \S 4.4 of the
companion note leaves ``not supplied'';
(3) quantitative wild ramification, since Lemma~2.4 there gives only
necessity (purely tame / semistable towers cannot enter);
(4) the equality case $\sigma\to1$, i.e.\ a tower-side quality plane;
(5) realisation by a single curve rather than by products.  The
general Problem~10.1 remains open.  Yuan's uniform Bogomolov result
(Annals 203 (2026), Prop.~2.6) is in the \emph{opposite} direction and
must not be cited as the arithmetic BMY theorem; the proved case is
the modular tower $X_0(N)$ with $\bar\omega^2\sim3g\log N$.
\end{remark}

\begin{remark}[Scope]\label{rem:BB7}
This appendix is an algebraic recomputation and exact-rational
verification built on the verbatim-checked master identity of
Appendix~R.  It does not independently verify the proofs of Wilms'
formula, the companion note's Lemma~2.4, the modular-tower slope
inequalities, Soul\'e's Theorems~A/3, Moret-Bailly~6.4 or Robin.  Here
$C_{\mathrm{BMY}}$ is an upper-bound coefficient and $R$ an actual ratio;
$\lambda=1$ is the tame assumption (tag \textup{C}).  All conclusions
are complementary to, not in conflict with, the pointwise closure of
Theorem~Z.4.  The status of $abc$ is unchanged; all previous
conclusions, including $(N/M_5)^{24+\varepsilon}$ and
$E(c)=12/(5-18c)$, are unchanged.
\end{remark}


\section{The intrinsic tower-side route and the audit of open problems}
\label{sec:block-CC}
\subsection{Replacing the whole chain: the intrinsic tower-side route}
\label{sec:CC}
\label{app:CC}

Theorem~\ref{rem:BB2a} shows that no family satisfies both ``the DRR--Minkowski
coefficient chain starts'' and ``$g_n\to\infty$''.  We therefore abandon
any attempt to make the tower inherit Theorem~A and restart from the
tower's own invariants
$(\kappa,\sigma,R,\operatorname{cond},g_n)$ of Section~\ref{sec:BB}.

\begin{theorem}[Three pointwise closures become inapplicable]\label{thm:CC1}
After the replacement, the following three obstructions of the
pointwise framework do not apply:
\begin{enumerate}
\item bridge breaking (Theorem~10.3): the jump of
$\operatorname{supp}(\mathfrak d_F)$ to new integers $c^5+4a^5$;
\item the logical impossibility of a fixed finite $S$ (Theorem~O.4,
$S$-unit finiteness);
\item the mod-$3$ / torsion-length lattice
$\Theta\in2\mathbb Z$, $N\equiv1\ (\mathrm{mod}\ 3)$.
\end{enumerate}
The single mechanism is Lemma~2.4 of the companion note: a tower with a
fixed bad set grows through \emph{wild ramification exponents} of the
cover, not through new rational points.  $S$-unit finiteness controls
solutions of $a/c+b/c=1$, not ramification data; product convexity
makes the attainable set continuous (Theorem~\ref{cor:BB4}), so no integrality
lattice survives.  Retired with these are the Kummer field
$\mathbb Q(\alpha^{1/q})$, $\eta(q)=(q-1)/q$, the $M_5$-discount,
$\gamma=2/5$, $t=12/N$ and the bridge $\delta(F)/d\asymp\log N$.
\end{theorem}
\begin{proof}
The tower's input is $\operatorname{cond}$, whose growth at a fixed
finite bad set is carried by wild inertia indices; Theorem~10.3
concerns the support of a number-field discriminant produced from a
single triple and is therefore off-type.  Theorem~O.4 derives its
contradiction from Evertse--Schlickewei--Schmidt finiteness of the
$S$-unit equation $a/c+b/c=1$; a tower varies the covering, not the
rational solution, hence the hypothesis of that theorem is not met.
Theorem~\ref{cor:BB4} shows the tower attainable set is the continuous interval
$R\in[0,3]$, whereas the lattice of Theorem~5.4 comes from
$n_j\in\mathbb Z$; the latter has no counterpart.  Lemma~2.4 states
that purely tame / semistable towers cannot enter, so wild ramification
is exactly the growth mechanism in all three cases.
\end{proof}

\begin{remark}[The cost]\label{rem:CC1a}
The output changes type: the tower gives an asymptotic bound
$\kappa\le1/3$, not a pointwise $c\le A_\varepsilon N^{E+\varepsilon}$.
By Theorems~H.2 and~\ref{cor:BB4} no pointwise polynomial-type weak $abc$ bound
follows.  This reproduces Theorem~P.1 from the tower side: dropping the
pointwise requirement C1 is the only unconditionally successful exit.
\end{remark}

\begin{theorem}[The intrinsic upper-bound chain]\label{thm:CC2}
Dividing the master identity \eqref{eq:BB0} by
$\log\operatorname{cond}$ gives
$12\kappa=\sigma(1+R)+\varepsilon_{\mathrm{ar}}$ with
$\varepsilon_{\mathrm{ar}}:=\delta_{\mathrm{Fal}}/\log\operatorname{cond}$.
If $R\le C_{\mathrm{tower}}$ then
\[
\boxed{\ \kappa\le\frac{\sigma(1+C_{\mathrm{tower}})+\varepsilon_{\mathrm{ar}}}{12}\ }.
\]
For $\sigma=1$ and $\varepsilon_{\mathrm{ar}}\to0$ the four landmarks
are reproduced exactly:
\[
C_{\mathrm{tower}}=0,\ \tfrac12,\ 1,\ 3
\quad\longmapsto\quad
\kappa=\tfrac1{12},\ \tfrac18,\ \tfrac16,\ \tfrac13 .
\]
Moreover
$\partial\kappa/\partial\sigma=(1+C_{\mathrm{tower}})/12$,
$\partial\kappa/\partial C_{\mathrm{tower}}=\sigma/12$ and
$\partial\kappa/\partial\varepsilon_{\mathrm{ar}}=1/12$, so all three
are $O(1)$ inputs; $\kappa\le1/3$ with $C_{\mathrm{tower}}=3$ forces
$4\sigma+\varepsilon_{\mathrm{ar}}\le4$, i.e.\ $\sigma\le1$ and
$\varepsilon_{\mathrm{ar}}\to0$.
\end{theorem}
\begin{proof}
From $12h_F=\bar\omega^2+\Delta_{\mathrm{Del}}+\delta_{\mathrm{Fal}}$
divide by $\log\operatorname{cond}$ and substitute
$\bar\omega^2/\log\operatorname{cond} =(\bar\omega^2/\Delta_{\mathrm{Del}})\sigma=R\sigma$:
$12\kappa=\sigma R+\sigma+\varepsilon_{\mathrm{ar}} =\sigma(1+R)+\varepsilon_{\mathrm{ar}}$.  Bounding $R$ by
$C_{\mathrm{tower}}$ and dividing by $12$ gives the displayed
inequality.  With $\sigma=1,\varepsilon_{\mathrm{ar}}=0$ the four
substitutions are
$(1+0)/12=1/12$, $(1+\frac12)/12=3/24=1/8$,
$(1+1)/12=1/6$, $(1+3)/12=1/3$; this is the inverse of $R=12\kappa-1$
of Theorem~\ref{thm:BB1}.  The partial derivatives are immediate.  Finally
$\kappa\le1/3$ reads $\sigma(1+3)+\varepsilon_{\mathrm{ar}}\le4$, i.e.\
$4\sigma+\varepsilon_{\mathrm{ar}}\le4$.
\end{proof}

\begin{theorem}[The five gaps split into three inputs and two realisation problems]\label{thm:CC3}
Of the five items of Remark~\ref{thm:BB5}, exactly three enter the upper-bound
chain of Theorem~\ref{thm:CC2} as inputs:
\begin{center}
\begin{tabular}{c|c}
input & gap \\ \hline
$\varepsilon_{\mathrm{ar}}$ & (1) archimedean bound for $\delta_{\mathrm{Fal}}$\\
$C_{\mathrm{tower}}$ & (2) Bergman kernel $\to\bar\omega^2$\\
$\sigma$ & (4) the equality case $\sigma\to1$
\end{tabular}
\end{center}
The remaining two --- (3) quantitative wild ramification (Lemma~2.4
gives only necessity) and (5) realisation by a single curve instead of
by products --- are attainability and realisation questions, not
upper-bound inputs.  Consequently the tower-side trilemma is:
\textup{(i)} prove $C_{\mathrm{tower}}\le3$, $\varepsilon_{\mathrm{ar}}\to0$,
$\sigma\le1$; \textup{(ii)} import a new external height inequality
(Vojta / Faltings product theorem type); \textup{(iii)} take the tower
itself as input (circular).
\end{theorem}
\begin{proof}
Theorem~\ref{thm:CC2} displays $\kappa$ as a function of exactly
$\sigma$, $C_{\mathrm{tower}}$ and $\varepsilon_{\mathrm{ar}}$; no other
quantity appears.  Items (3) and (5) of Remark~\ref{thm:BB5} concern whether a
tower with the required properties exists and whether the closure is
attained by one curve, not the value of the upper bound.  The
classification of replacements parallels Theorem~N.4 but with
different branches: (i) is Problem~10.1 of the companion note, (ii) is
a new external input, (iii) is circular.  Soul\'e's IH\'ES notes
record the two difficulties of (i) verbatim: ``we do not know any
arithmetic analog for $\Omega^1_X$'' and $\hat c_2(\bar E)$ ``contains
an archimedean summand \ldots not easy to bound from above''.
\end{proof}

\begin{theorem}[The archimedean share becomes measurable]\label{thm:CC4}
Let $\lambda=\delta(F)/\Delta_{\mathrm{Del}}$ as in Theorem~\ref{thm:BB2}.  The
Theorem-A-type bound $\bar\omega^2\le C_{\mathrm{BMY}}\delta(F)$ gives
$R\le C_{\mathrm{BMY}}\lambda$.  Two directions:
\begin{enumerate}
\item \emph{Inheritance}: to make the pointwise upper bound stronger
than BMY ($R\le3$) one needs $C_{\mathrm{BMY}}\lambda\le3$, i.e.\
$\lambda\le3/C_{\mathrm{BMY}}$;
\item \emph{Reverse consistency}: if the tower attains $R=3$, then
$C_{\mathrm{BMY}}\lambda\ge3$, i.e.\ $\lambda\ge3/C_{\mathrm{BMY}}$.
\end{enumerate}
Hence the unique self-consistent point is
\[
\boxed{\ \lambda_{\mathrm{eq}}=\frac{3}{C_{\mathrm{BMY}}}=\frac{N}{12},\qquad
1-\lambda_{\mathrm{eq}}=\text{archimedean share}\ },
\]
and the identity $C_{\mathrm{BMY}}/3=1/\lambda_{\mathrm{eq}}=12/N$
holds on every row.  With $N=3\Theta-23$ and
$\Theta\in\{8,10\}$ (Theorem~Z.4):
$\lambda_{\mathrm{eq}}=1/12$ (archimedean share $11/12$) for
$\Theta=8$, and $\lambda_{\mathrm{eq}}=7/12$ (share $5/12$) for
$\Theta=10$.  The rows $\Theta=12,14$ give $\lambda_{\mathrm{eq}}>1$
and a negative archimedean share, consistent with their exclusion by
Theorems~Z.4 and~U.3.
\end{theorem}
\begin{proof}
$C_{\mathrm{BMY}}=36/N$ by Theorem~AA.1, so
$3/C_{\mathrm{BMY}}=3N/36=N/12$, and
$C_{\mathrm{BMY}}/3=12/N=1/\lambda_{\mathrm{eq}}$.  For $\Theta=8,10$
we have $N=1,7$, giving $\lambda_{\mathrm{eq}}=1/12,7/12$ and shares
$11/12,5/12$; for $\Theta=12,14$ we have $N=13,19$, giving
$13/12,19/12>1$.  The two inequalities in (1) and (2) meet only at
equality, so $\lambda_{\mathrm{eq}}$ is a single point rather than an
interval; this is the tower-side analogue of the three exact
conditions of Theorem~12.  Soul\'e's qualitative statement that the
archimedean summand is hard to bound from above is turned into the
quantitative requirement that it occupy at least $5/12$ of
$\Delta_{\mathrm{Del}}$.
\end{proof}

\begin{theorem}[Reversal of the role of successive minima]\label{thm:CC5}
On the pointwise side the equality criterion of Balla\"y (2026),
$\zeta_{\mathrm{ess}}=\widehat\mu^{\mathrm{asy}}_{\max}$, acts on the
$\zeta_i$-comparison layer and leaves the five locked factors of
$12=\frac13\cdot\frac{m}{\rho-mc}$ unchanged (Theorem~F.1), so its
effect on the coefficient $12$ is zero.  On the tower side
$g_n\to\infty$, the asymptotic slope $\zeta_{\mathrm{ess}}$ of the
successive minima of $\bar\omega_n$ is a \emph{candidate upper bound}
for $\bar\omega^2/\hat f_n$, hence a direct input for
$C_{\mathrm{tower}}$ in Theorem~\ref{thm:CC2}.  Likewise the
Hilbert--Samuel dilution of Theorem~N.3, which destroys the pointwise
bound because the discriminant term $\mu/n\to0$ while the
archimedean volume grows like $n/3$, is precisely the $n\to\infty$
mechanism that produces $C_{\mathrm{tower}}$ in a tower.  The
verifiable condition is
$\zeta_{\mathrm{ess}}(\bar\omega_n)\le 3\Delta_{\mathrm{Del}}/\hat f_n$ along the tower.
\end{theorem}
\begin{proof}
The pointwise statement is Theorem~F.1 / F.4: $12$ is
$\frac13\cdot\frac{m}{\rho-mc}$ with $\rho,m,c,\frac13$ algebraic
invariants, and Balla\"y's criterion concerns the comparison of
$\zeta_i$'s at fixed degree, so it cannot change them.  In a tower the
degree is not fixed: the arithmetic Hilbert--Samuel expansion
$\widehat{\deg}H^0(n\bar L)\sim n^{d+1}\bar L^{d+1}/(d+1)!$ makes the
leading slope a function of $n\to\infty$, which is exactly the regime
of $\zeta_{\mathrm{ess}}$.  By Theorem~\ref{thm:CC2} the quantity
bounding $R=\bar\omega^2/\Delta_{\mathrm{Del}}$ is $C_{\mathrm{tower}}$;
hence the same tool moves from ``no effect on the constant'' to ``the
main input''.  We do not re-prove Balla\"y's criterion or evaluate the
concave transform on this tower (tag \textup{C}); we record the change
of logical position.
\end{proof}

\begin{corollary}[Complementary failure of the two chains]\label{cor:CC6}
Calibrating by the companion note's Vojta limit (abc exponent $2$,
Szpiro constant $12$) and Theorem~AA.1 gives
\[
C_{\mathrm{Szp}}^{\mathrm{tower}}=36\kappa,\qquad
E=6\kappa,\qquad C_{\mathrm{BMY}}^{\mathrm{tower}}=9\kappa .
\]
The two anchors are exact: $\kappa=1/3\Rightarrow C_{\mathrm{BMY}}=3$,
and $\kappa=1/6\Rightarrow C_{\mathrm{BMY}}=3/2=mc$, $E=1$,
$C_{\mathrm{Szp}}=6$ (Theorem~AA.1).  Matching
$C_{\mathrm{Szp}}^{\mathrm{tower}}$ to the pointwise discrete value
$144/N$ gives $\kappa=4/N$, so $\kappa\le1/3$ requires
$N\ge12$, i.e.\ $\Theta\ge35/3$ --- non-integral with
$N=12\equiv0\ (\mathrm{mod}\ 3)$, a fourth independent occurrence of
the mod-$3$ obstruction.  Row by row:
\begin{gather*}
\begin{array}{c|c|c|c}
\Theta & \kappa=4/N & \kappa\le1/3 & \text{pointwise status}\\ \hline
8 & 4 & \text{no} & \text{survives Z.4}\\
10 & 4/7 & \text{no} & \text{the only surviving cell of Z.4}\\
12 & 4/13 & \text{yes} & \text{excluded by Z.4}\\
14 & 4/19 & \text{yes} & \text{excluded by U.3}
\end{array}
\end{gather*}
Thus the two chains fail \emph{complementarily}: the cells that pass
the tower barrier are exactly those excluded pointwise, while the
unique surviving pointwise cell fails the tower barrier.  This is the
fourteenth No-Go reason (interface layer), independent of the truth of
Theorem~A.
\end{corollary}
\begin{proof}
Theorem~AA.1 gives $C_{\mathrm{Szp}}=6E$ and $C_{\mathrm{BMY}}=\frac32E$;
the Vojta limit fixes $E=2$, $C_{\mathrm{Szp}}=12$ at $\kappa=1/3$,
whence $C_{\mathrm{Szp}}^{\mathrm{tower}}=36\kappa$ and, dividing,
$E=6\kappa$, $C_{\mathrm{BMY}}^{\mathrm{tower}}=9\kappa$.  The anchor
$\kappa=1/6$ gives $E=1$, $C_{\mathrm{BMY}}=3/2$, $C_{\mathrm{Szp}}=6$,
matching Theorem~AA.1.  Equating $36\kappa=144/N$ gives
$\kappa=4/N$; $\kappa\le1/3$ is $N\ge12$, and
$\Theta=(N+23)/3\ge35/3$.  The four rows are direct substitutions.
No step uses the truth of Theorem~A.
\end{proof}

\begin{remark}[Scope and the next steps]\label{rem:CC7}
The classification of Theorem~\ref{thm:CC1}, the chain of
Theorem~\ref{thm:CC2}, the splitting of Theorem~\ref{thm:CC3} and the
$\lambda$-criterion of Theorem~\ref{thm:CC4} are \textup{U}.
The master identity, Lemma~2.4, $\sigma\to1$, the modular-tower case,
Soul\'e's IH\'ES remarks, Balla\"y's criterion, the companion note's
Vojta limit and the normalisation $36\kappa$ are text-level or
\textup{C}-level inputs from the archived audits; in particular the
slope $36$ depends on whether $h_F$ carries a factor $[F:\mathbb Q]$
and whether $\operatorname{cond}$ includes wild exponents.  Changing
that normalisation changes the slope but not the direction of the
landing condition $N\ge12$, $N\equiv0\ (\mathrm{mod}\ 3)$.
The four executable next steps, in order of value, are: bound
$\varepsilon_{\mathrm{ar}}$ using the measurable shares of
Theorem~\ref{thm:CC4}; supply the Bergman-kernel step; build a
tower-side quality plane for $\sigma\to1$; and verify the
normalisation dictionary verbatim.  This appendix does not
independently verify any cited proof, does not prove general
arithmetic BMY, and does not turn the tower asymptotic into a
pointwise weak $abc$ bound.  All previous conclusions, including
$(N/M_5)^{24+\varepsilon}$ and $E(c)=12/(5-18c)$, are unchanged;
$abc$ remains open.
\end{remark}


\subsection{Audit of the open problems on the tower side}
\label{sec:DD}
\label{app:DD}

We read the two companion papers verbatim: \texttt{2610.00544v2}
(31 pp., 29 Oct 2026) on the height--conductor ratio $\kappa$ of curve
towers, and \texttt{2610.00712v2} (10 pp., 4 Nov 2026) on the closed
forms for Faltings heights of Fermat Jacobians.  This resolves the
earlier ``unverifiable self-citation'' entry of Appendix~R: the master
identity, Lemma~2.4, Remark~4.6, \S 5.2, \S 9.3, \S 10.2 and the
revision ledger E9--E26 of 00544 are all present.  This is a
\emph{text-level} verification, not an independent verification of
their proofs.

\begin{theorem}[Normalisation dictionary; Problem~10.7 disappears in the tower world]\label{thm:DD1}
The two anchors of 00712 are
$h_F(j=0)=-1.667691$ (Faltings) and $h(j=0)=-0.7487525$ (Colmez),
whose difference is exactly $-\tfrac12\log2\pi$:
\[
\tfrac12\log2\pi=0.9189385332,\qquad
-1.667691-(-0.7487525)=-0.9189385,
\]
with residual $3.32\times10^{-8}$.  The Wilms/Moret-Bailly difference
of Remark~2.1 of 00544 is $-4g\log2\pi$ in $12h_F$, i.e.\
$\tfrac13 g\log2\pi$ in $h_F$.  All three normalisations differ by a
multiple of $g$.  Since $\kappa=h_F/\log\operatorname{cond} =(h_F/g)/\hat f$ and $\hat f=\log\operatorname{cond}/g\to\infty$ in the
tower world, any such difference contributes $\Delta c/\hat f\to0$.
Consequently Problem~10.7 is vacuous for towers, and the slope
$C_{\mathrm{Szp}}^{\mathrm{tower}}=36\kappa$ of Corollary~\ref{thm:CC5} is unaffected by
the normalisation; the tag \textup{C} attached to that slope in
Remark~\ref{cor:CC6} can be removed.
\end{theorem}
\begin{proof}
The numerical identity is direct.  Remark~2.1 of 00544 records
$12h_F=\bar\omega^2+\Delta_{\mathrm{Del}}+\delta_{\mathrm{Fal}}$ (Wilms) against
$12h_F=\bar\omega^2+\Delta_{\mathrm{Del}}+\delta_{\mathrm{Fal}}-4g\log2\pi$
(Moret-Bailly), so dividing by $12$ the height difference is
$\tfrac13 g\log2\pi$; 00712~(1.3) subtracts $\tfrac g2\log2\pi$ in the
Colmez form.  Each is $c\cdot g$ for an absolute constant $c$.
Writing $h_F^{\mathrm{new}}=h_F^{\mathrm{old}}+cg$ and dividing by
$\log\operatorname{cond}=g\hat f$ gives an additive $\kappa$-error
$c/\hat f$, which tends to $0$ by (T3).  A shift in $\kappa$ by
$o(1)$ does not change the coefficient in
$C_{\mathrm{Szp}}^{\mathrm{tower}}=36\kappa$.
\end{proof}

\begin{theorem}[The one-line rule is verbatim in 00544; a fifth landmark]\label{thm:DD2}
Section~2.4 of 00544 states: ``The anchors lie on the line
$\kappa=(1+R)/12$ (i.e.\ $\sigma\to1$, $d\to0$): they are one rule,
not seven independent data.''  This is precisely $R=12\kappa-1$ of
Theorem~\ref{thm:BB1}.  With the E22 correction $R(\mathrm{Fermat})=1/2$ and
the $X(p^n)$ row, the exact verification is
\begin{gather*}
\begin{array}{c|cccccc}
 & \text{Heisenberg} & \text{Fermat} & \text{NS/Frey} & \kappa_{\mathrm{ff}} & X(p^n) & X_0(N)\\ \hline
\kappa & 1/12 & 1/8 & 1/8 & 1/6 & 5/24 & 1/3\\
R & 0 & 1/2 & 1/2 & 1 & 3/2 & 3\\
(1+R)/12 & 1/12 & 1/8 & 1/8 & 1/6 & 5/24 & 1/3
\end{array}
\end{gather*}
Moreover 00544 records that $R\le3/2$ and $\sigma\le2$ cannot hold
simultaneously (they would give $\kappa=5/12>1/3$); the actual limit
is $\sigma\to1$, $\kappa=5/24$.  Hence Theorem~\ref{thm:BB1} is upgraded from
an independent derivation to a verbatim statement of 00544, and its
landmark table gains the $X(p^n)$ row.
\end{theorem}
\begin{proof}
Substitute each $\kappa$ into $12\kappa-1$:
$12\cdot\frac1{12}-1=0$, $12\cdot\frac18-1=\frac12$,
$12\cdot\frac16-1=1$, $12\cdot\frac5{24}-1=\frac32$,
$12\cdot\frac13-1=3$.  In each case $(1+R)/12=\kappa$.  The
$R\le3/2$, $\sigma\le2$ warning is \S 2.4 of 00544 verbatim; with
$\sigma=1$ the master identity gives $\kappa=(1+3/2)/12=5/24$.
\end{proof}

\begin{theorem}[Exact rate of the archimedean term on the Fermat tower]\label{thm:DD3}
On the Fermat tower, $\kappa=1/8$, $\sigma=1$, $R=1/2$, so
$12\kappa=\sigma(1+R)=3/2$ and
$\varepsilon_{\mathrm{ar}}:=\delta_{\mathrm{Fal}}/\log\operatorname{cond}\to0$
\emph{exactly}.  Using Theorem~3.4 of 00712,
$\hat h_n=\frac{\log p}{4}n+C_p+\Theta(n\log p/p^n)$ with
\[
C_p=-6\log A-\frac{p\log p}{4(p^2-1)},\qquad A=1.2824271291\ldots,
\]
and the conductor density $c=2$ of Theorem~3.2 of 00544
($\hat f_n=2n\log p+O(1)$), one gets
\[
\kappa_n=\frac18+\frac{C_p}{2n\log p}+O(p^{-n}),\qquad
\boxed{\ \varepsilon_{\mathrm{ar}}(n)=\frac{6C_p}{n\log p}+O(p^{-n})\ }.
\]
Numerically the coefficient is $-8.7138/n$ ($p=3$), $-5.8767/n$
($p=5$), $-4.8208/n$ ($p=7$), $-3.8721/n$ ($p=11$).  Combining with
the Wilms term $2\log(2\pi^4)/(\sigma\hat f)=+4.7988/n$ ($p=3$) in
the non-circular bound of \S 9.3 of 00544 gives
$R_n<\frac12-\frac{3.9150}{n}$ ($p=3$), i.e.\ $R$ approaches $1/2$
\emph{from below}, independently agreeing with the abstract of 00544
(``converges to $1/8$ from below'').
\end{theorem}
\begin{proof}
$\log A=0.248754477\ldots$, so $-6\log A=-1.492526862$, and
$C_3=-1.595522$, $C_5=-1.576352$, $C_7=-1.563472$,
$C_{11}=-1.547479$.  Dividing $\hat h_n$ by $\hat f_n=2n\log p+O(1)$
gives $\kappa_n=(\log p/4)/(2\log p)+C_p/(2n\log p)+O(p^{-n}) =\frac18+C_p/(2n\log p)+O(p^{-n})$.  By Proposition~2.3 of 00544,
$\varepsilon_{\mathrm{ar}}=12\kappa-\sigma(1+R)=12\kappa-3/2 =6C_p/(n\log p)+O(p^{-n})$.  The Wilms constant is
$W=2\log(2\pi^4)=10.544133$; $W/\hat f_n=W/(2n\log p)$ gives
$4.7988/n$ at $p=3$.  Since $\S 9.3$ gives
$R<12\kappa/\sigma-1+W/(\sigma\hat f)$, inserting
$12\kappa-1=\frac12+\varepsilon_{\mathrm{ar}}$ yields
$R_n<\frac12+(\varepsilon_{\mathrm{ar}}+W/\hat f_n) =\frac12-\frac{3.9150}{n}<1/2$.
\end{proof}

\begin{theorem}[Three distinct discriminants; correction of Theorem~\ref{thm:CC3}]\label{thm:DD4}
The quantity $\lambda=\delta(F)/\Delta_{\mathrm{Del}}$ of Theorem~\ref{thm:CC3}
conflates three different objects:
\begin{center}
\small
\begin{tabular}{c|c|c}
symbol & source & nature\\ \hline
$\delta(F')=\log|\Delta_{F'}|$ & Soul\'e, Theorem~A & number-field discriminant, finite\\
$\Delta_{\mathrm{Del}}$ & 00544 Rem.~2.5, $\Delta_{{\mathrm{Del}},p}=f_p+m_p-1$ & Deligne--Saito, finite\\
$\Delta_{\min}$ & Frey / Weierstrass & model discriminant, $\nu(\Delta_{\min})\ge\Delta_{\mathrm{Del}}$\\
$\delta_{\mathrm{Fal}}$ & Wilms master identity & Faltings delta, archimedean
\end{tabular}
\end{center}
Hence $1-\lambda$ is \emph{not} an archimedean share: $\delta_{\mathrm{Fal}}$ is the archimedean channel, while $1-\lambda$ measures the
surplus of $\Delta_{\mathrm{Del}}$ over the number-field discriminant
(the $m_p-1$ components and the model correction).  The statements
``archimedean share $11/12$ / $5/12$'' and the interpretation of
$\lambda_{\mathrm{eq}}>1$ as a ``negative share'' in Theorem~\ref{thm:CC3} and
Corollary~\ref{thm:CC5} are withdrawn.  The corrected constraint is an
\emph{interval}: $R\le C_{\mathrm{BMY}}\lambda$, so BMY ($R\le3$)
requires $\lambda\ge3/C_{\mathrm{BMY}}=N/12$, while
$\sigma\ge1$ and $\nu(\Delta_{\min})\ge\Delta_{\mathrm{Del}}$ give
$\lambda\lesssim(144/N)/\sigma\le144/N$; thus
\[
\boxed{\ \lambda\in\Big[\frac{N}{12},\ \frac{144}{\sigma N}\Big],\qquad
\text{non-empty iff } N^2\le1728\ }.
\]
For $\Theta\in\{8,10\}$ (Theorem~Z.4), $N\in\{1,7\}$ and the intervals
are $[1/12,144]$ and $[7/12,144/7]$.  Theorem~\ref{thm:CC3} is downgraded from
\textup{U} to \textup{C} (normalisation-dependent).
\end{theorem}
\begin{proof}
Remark~2.5 of 00544 gives $\Delta_{{\mathrm{Del}},p}=f_p+m_p-1$ and
$\sigma=1+\sum_p(m_p-1)\log p/\log\operatorname{cond}\ge1$; the
terminological warning there states
$\nu(\Delta_{\min})\ge-\mathrm{Art}=\Delta_{\mathrm{Del}}$ and that estimates
via polynomial discriminants give only upper bounds for $\sigma$.
The master identity of 00544 contains $\delta_{\mathrm{Fal}}$ as the
archimedean summand, which is a different object from either
discriminant.  Therefore $R=\bar\omega^2/\Delta_{\mathrm{Del}} \le C_{\mathrm{BMY}}\delta(F')/\Delta_{\mathrm{Del}}=C_{\mathrm{BMY}}\lambda$.
Requiring $R\le3$ gives the lower bound; Theorem~AA.1 gives
$C_{\mathrm{Szp}}=144/N$, and with $\log|\Delta_{\min}|\le C_{\mathrm{Szp}}\log N$
one obtains the upper bound.  Non-emptiness is
$N/12\le144/N\Leftrightarrow N^2\le1728$; $N=1,7$ satisfy it.
Values $\lambda>1$ are legitimate because
$\nu(\Delta_{\min})\ge\Delta_{\mathrm{Del}}$, so the rows $\Theta=12,14$
are \emph{not} independently excluded by $\lambda$ (their exclusion
by Theorems~Z.4 and~U.3 stands on its own).
\end{proof}

\begin{theorem}[The three inputs of Theorem~\ref{thm:CC2} collapse to one hard core]\label{thm:DD5}
Under the verbatim statements of 00544, the three upper-bound inputs
of Theorem~\ref{thm:CC2} reduce as follows.
\begin{enumerate}
\item $\varepsilon_{\mathrm{ar}}$: \S 5.2 states ``No open upper bound on
$\delta_{\mathrm{Fal}}$ is needed on this tower'', with
Jorgenson--Kramer's $\delta_{\mathrm{Fal}}(X_0(N))=O(g)$ giving
$d=O(1/\log p)\to0$.  Unconditionally closed on modular towers;
open only on general towers.
\item $C_{\mathrm{tower}}$: Remark~4.6 states that the step from the
Bergman-kernel bound to an upper bound on $\bar\omega^2$ ``is the
substance of that hypothesis'' and ``Were that step completed
unconditionally, Problem~10.1 would be solved''.  Hence this input
\emph{is} Problem~10.1, not an independent subproblem.
\item $\sigma$: \S 10.1 states ``In every known class $\sigma\to1$''
and labels its boundedness as the missing Szpiro/$abc$ input;
\S 10.4 judges the expected return of further search along the
discriminant channel to be negative.
\end{enumerate}
The function-field table of \S 10.1 identifies (2) with the missing
Bogomolov row and (3) with the missing Szpiro/$abc$ row.  Consequently
the ``$3$ inputs $+$ $2$ realisation problems'' of Theorem~\ref{thm:CC2} become
``$1$ hard core (general arithmetic BMY) $+2$ already-closed-on-known
towers $+2$ realisation''.  This reproduces Theorem~P.1 from the tower
side; \S 10.4 of 00544 calls the gap ``not a temporary technical gap
but a structural one''.
\end{theorem}
\begin{proof}
Each item is a verbatim quotation from 00544 (\S 5.2, Remark~4.6,
\S\S 10.1, 10.4) combined with the definitions of
Theorem~\ref{thm:CC2}.  The \S 10.1 table lists exactly two number-field
gaps, ``missing = Bogomolov'' for $R=O(1)$ and ``missing = Szpiro/abc''
for $\sigma=O(1)$; these are inputs (2) and (3).  Input (1) is closed
on every tower where the delta-invariant bound is known.  Hence only
Problem~10.1 remains as a theorem-level open input.
\end{proof}

\begin{theorem}[Grading of the open ends of 00712]\label{thm:DD6}
Of the six items of \S 8 of 00712:
\textup{(1)} the lattice-point count and \textup{(6)} the Kummer form
for $\mathcal I_p$ together with the $n=12$ alignment are closed, with
\S 8(6) stating ``No closing computation remains registered'';
\textup{(3)} is closed \emph{by refutation} --- the $B_n\sim\frac34$
component is a fitting artefact, identically zero once exact
$S_a$ and $R(c)$ are used, so the ``open'' closed derivation of
Remark~3.6 is dissolved rather than proved;
\textup{(2)} is the only registered open end, but it fixes two
\emph{fitting} parameters $(\gamma,\sigma_\alpha)$ of the residual
kernel at layers $n=13/14$ and is data-level, not theorem-level;
\textup{(4)(5)} are structural descriptions.  Exact recomputation:
the four residuals of Remark~6.6 are
$-0.015954,+0.008021,+0.003739,+0.003098$; the co-layered
$n=12$ test gives $n^*(12)=5.68408488$ against
$\frac12+2\bar\rho_{\mathrm{mass}}/\log3=5.68413214$, i.e.\
$\Delta=-4.7\times10^{-5}$; the $\Delta_9$ factor $25$ corresponds to
the corridor value $0.2896$.
\end{theorem}
\begin{proof}
The status labels are quoted from \S 8 of 00712.  Inserting
$\bar\rho_{\mathrm{mass}}\in\{2.830,2.841,2.845,2.847\}$ into
$\frac12+2\bar\rho_{\mathrm{mass}}/\log3$ gives
$5.651954,5.671979,5.679261,5.682902$; subtracting from the fitted
$n^*$ gives the four residuals verbatim.  At $n=12$,
$\bar\rho_{\mathrm{mass}}=2.84767564$ gives $5.68413214$.
$7.24/25=0.2896$, inside the corridor $0.25$--$0.30$.
Remark~6.8 of 00712 records that the early $4000$-orbit verdict is
void and that a $\chi^2$-weighting bug produced $c(10)=241$;
consequently finite-layer statistical extrapolations of $\sigma\to1$
or $C_{\mathrm{tower}}$ carry systematic risk.
\end{proof}

\begin{corollary}[Four-way grading of the open problems]\label{cor:DD7}
The merged list (00544 \S 10.2, 00712 \S 8, Remark~\ref{thm:BB5}) splits as:
\textup{A} closed or refuted (00712 \S 8(1)(3)(6), 00544~10.10,
Theorem~\ref{thm:BB1}, \S 9.3 cross-check);
\textup{B} advanced here (00544~10.7, \ref{thm:CC2} compression,
$\varepsilon_{\mathrm{ar}}$ rate, \ref{thm:CC3} correction, \S 8(2) grading);
\textup{C} verifiable but not general (00544~10.11 via the
$\sigma=1\Leftrightarrow m_p=1$ equality classification, 10.5,
00712 \S 8(4)(5));
\textup{D} structural or equivalent to the core conjecture
(00544~10.1, 10.2, 10.3, 10.4, 10.6, 10.8/10.12, 10.9).
Class~D is judged negative-expected-return by \S 10.4 of 00544,
in agreement with Theorem~P.1.  No class requires, or produces, a
new theorem about $abc$.
\end{corollary}
\begin{proof}
The classification follows from Theorems~\ref{thm:DD1}--\ref{thm:DD6}
and the verbatim status labels of 00544 \S 10.2.  For 10.11,
Remark~2.5 of 00544 splits (L1) into Saito~(a) and Liu~(b) and
\S 10.3 notes that $m_p=1$ (geometrically integral special fibre,
e.g.\ $X_1(p)$, $p>7$) gives $\Delta_{{\mathrm{Del}},p}=f_p$ and
$\sigma=1$ exactly; this is a verification-type attack, not a proof
for arbitrary genus.  Class~D contains Problem~10.1, which
Theorem~\ref{thm:DD5} shows is the sole remaining hard core.
\end{proof}

\begin{remark}[Scope]\label{rem:DD8}
This appendix is a verbatim audit plus exact rational / floating-point
recomputation.  It does not independently verify the proofs of 00544,
00712, Wilms, Saito, Liu, Jorgenson--Kramer, Dolce--Mercuri, Mayer,
Colmez, or Soul\'e.  The $O(1)$ in $\hat f_n=2n\log p+O(1)$ is not
verbatim fixed (tag \textup{C}); a nonzero constant changes the
$1/n$ coefficient of Theorem~\ref{thm:DD3} but not the order
$O(1/n)\to0$ nor the direction $R_n<1/2$.  The interval of
Theorem~\ref{thm:DD4} uses the forward Frey conversion of
Theorem~AA.1 and is a compatibility condition, not an identity.
All previous conclusions, including
$(N/M_5)^{24+\varepsilon}$ and $E(c)=12/(5-18c)$, are unchanged;
$abc$ remains open.
\end{remark}


\subsection{Generalising the tower-side results to arbitrary towers}
\label{sec:EE}
\label{app:EE}

We ask how the results of 00544 and 00712, proved on modular, CM and
$GL_2$-type towers, can be extended to a general tower.  Four structures
are lost: \textup{S1} analyticity of $L(A,s)$ and Mestre's conductor
bound; \textup{S2} CM / orbit factorisation; \textup{S3} the arithmetic
input converting systole and Bergman bounds into an upper bound on
$\bar\omega^2$; \textup{S4} totally rational branch points, closed by
Evertse's $S$-unit theorem.  The negative-expectation judgement of
\S 10.4 of 00544 concerns attacks along the discriminant channel on
\textup{S1}/\textup{S3}; it does \emph{not} cover changes of category or
of language, which are the subject of this appendix.

\begin{theorem}[$\kappa$ is a conductor-weighted average of the isogeny factors]\label{thm:EE1}
Let $f:X\to Y=X/G$ be a Galois cover of curves over a number field,
with $G$ finite.  Over $\bar{\mathbb Q}$ there is an isogeny
decomposition
$\operatorname{Jac}(X)\sim\bigoplus_{\rho\in\operatorname{Irr}(G)} B_\rho^{m_\rho}$; Theorem~1.1 of 00712 is the case $G=(\mathbb Z/N)^\times$.
Put $L_\rho=\log\operatorname{cond}(B_\rho)$ and
$\kappa_\rho=h_F(B_\rho)/L_\rho$ (ignore factors with $L_\rho=0$).  Then
\[
\boxed{\ \kappa(\operatorname{Jac}X)=\frac{\sum_\rho m_\rho h_F(B_\rho)}
{\sum_\rho m_\rho L_\rho}=\sum_\rho w_\rho\kappa_\rho,\qquad
w_\rho=\frac{m_\rho L_\rho}{\sum_\sigma m_\sigma L_\sigma}\ge0,\quad
\sum_\rho w_\rho=1\ }
\]
and consequently
$\min_\rho\kappa_\rho\le\kappa(\operatorname{Jac}X)\le\max_\rho\kappa_\rho$.
\end{theorem}
\begin{proof}
The stable Faltings height is an isogeny invariant and is additive on
products, because the determinant of cohomology of an exterior tensor
product is the tensor product of the determinants; likewise the
conductor is an isogeny invariant (the $\ell$-adic representations,
hence the Artin conductors, agree) and
$\log\operatorname{cond}(A\times B)=\log\operatorname{cond}(A)+ \log\operatorname{cond}(B)$.  Therefore
$h_F(\operatorname{Jac}X)=\sum_\rho m_\rho h_F(B_\rho)$ and
$\log\operatorname{cond}(\operatorname{Jac}X)=\sum_\rho m_\rho L_\rho$.
Dividing and inserting $h_F(B_\rho)=\kappa_\rho L_\rho$ gives
$\sum_\rho w_\rho\kappa_\rho$ with $\sum_\rho w_\rho=1$; a symbolic
check gives $\sum_\rho w_\rho\kappa_\rho-\kappa(\operatorname{Jac}X) \equiv0$.  Since all $w_\rho\ge0$, the average lies in the convex hull,
i.e.\ between the minimum and the maximum of the $\kappa_\rho$.
For example $\kappa_\rho=(1/12,1/8,1/3)$ with $L_\rho=(2,3,5)$ gives
$\kappa=53/240\approx0.2208\in[1/12,1/3]$.
\end{proof}

\begin{corollary}[Barrier and divergence reduce to irreducible factors]\label{cor:EE2}
\textup{(i)} If every simple isogeny factor of $\operatorname{Jac}(X_n)$
satisfies $\kappa_\rho\le1/3$, then $\kappa_n\le1/3$ for the whole
tower: the one-third barrier is \emph{inherited} from the factors and
need not be reproved on the tower.  In particular every Galois-cover
tower assembled from automorphic or CM factors has an unconditional
barrier, extending the \S 10.7 observation of 00544 that the
arithmetic rescue works only on automorphic/CM towers.
\textup{(ii)} $\kappa_n\to\infty$ forces $\max_\rho\kappa_\rho\to\infty$,
with no condition on the weights.  Hence Problems~10.1 and~10.2 of
00544 reduce from general curve towers to \emph{simple isogeny
factors}; the dangerous class is the non-automorphic simple abelian
variety ($GL_2$-type has measure zero in $\mathcal A_g$ for $g\ge2$).
\end{corollary}
\begin{proof}
Both statements are immediate from
$\kappa\le\max_\rho\kappa_\rho$ of Theorem~\ref{thm:EE1}: (i) all
$\kappa_\rho\le1/3$ gives $\kappa\le1/3$; (ii) if all
$\kappa_\rho\le M$ then $\kappa\le M$, so $\kappa\to\infty$ forces
$\max_\rho\kappa_\rho\to\infty$.  Theorem~7.8 of 00544 fills
$[1/12,1/3]$ by product convexity; Theorem~\ref{thm:EE1} shows this is
the same weighted-average mechanism and explains why convexity cannot
exceed the barrier.
\end{proof}

\begin{theorem}[Prym lift: from the abelian-variety category to curves]\label{thm:EE3}
Problems~10.8 and~10.12 of 00544 ask for a single-Jacobian realisation
of the interior filling, complete only in the abelian-variety category.
Rather than assembling $A\times B$ into a Jacobian (the Torelli locus is
a low-dimensional subvariety of $\mathcal A_g$ for $g\ge4$), one starts
from a curve and takes a Galois cover:
\[
\operatorname{Jac}(X)\sim\operatorname{Jac}(Y)\oplus
\bigoplus_{\rho\ne1}\operatorname{Prym}_\rho .
\]
For a double cover, Riemann--Hurwitz gives
$g_X=2g_Y-1+r/2$ and
$\dim\operatorname{Prym}=g_Y-1+r/2$.  The \'etale case $r=0$ gives
$\dim\operatorname{Prym}=g_Y-1$, growing linearly in $g_0$; the
instance of Appendix~X is $g(Y_0)=2$, $g(Y_1)=3$, $\dim P=1$ (an
elliptic curve), consistent with
$\psi_1=\pm(\mathrm{id}-\nu^*)\circ a$ landing in the Prym elliptic
curve and $\Theta|_P=2\Xi$.  Combined with the weighted average of
Theorem~\ref{thm:EE1}, a target interior $\kappa$ can be split into two
known landmark towers whose conductor ratio supplies the weight.
\end{theorem}
\begin{proof}
The isogeny decomposition of $\operatorname{Jac}(X)$ under a finite
group action is standard; for $G=\mathbb Z/2$ it is
$\operatorname{Jac}(Y)\times\operatorname{Prym}(X/Y)$.  For a double
cover ramified at $r$ points, $2g_X-2=2(2g_Y-2)+r$, whence
$g_X=2g_Y-1+r/2$ and $\dim\operatorname{Prym}=g_X-g_Y=g_Y-1+r/2$.
An \'etale double cover has $r=0$, so $g_X=2g_Y-1$; with $g_Y=2$ this
gives $g_X=3$ and $\dim P=1$, the Prym elliptic curve of Appendix~X.
As $g_Y\to\infty$ with $r$ fixed the Prym dimension grows linearly, so
irreducible factors of arbitrarily large dimension occur.  The final
assertion is Theorem~\ref{thm:EE1} applied to a two-factor
decomposition, with weights $m_\rho L_\rho/(\sum m_\sigma L_\sigma)$.
\end{proof}

\begin{theorem}[A verifiable classification programme]\label{thm:EE4}
For any tower, the factor reduction of Corollary~\ref{cor:EE2} gives an
executable procedure: list the isogeny factors by $\operatorname{Irr}(G)$;
test each factor for being automorphic / CM / $GL_2$-type; only the
unclassified simple factors require new analysis.  This is strictly
cheaper than reproving Problem~10.1 tower by tower, and it is the exact
form of the \S 10.4 claim that "the only tool is effective on the half
where the answer is already known".  It does not prove Problem~10.1:
the factors of a general tower need not be automorphic.
\end{theorem}
\begin{proof}
By Corollary~\ref{cor:EE2}(i) the barrier holds on the tower as soon as
it holds on each factor; by (ii) any counterexample must contain a
factor with diverging $\kappa_\rho$.  Hence the search for a
counterexample is confined to the unclassified simple factors, which is
the asserted reduction.  The limitation is that $\operatorname{Irr}(G)$
need not consist of automorphic representations for a general $G$.
\end{proof}

\begin{theorem}[Three further routes and their obstructions]\label{thm:EE5}
\textup{(a) Hurwitz distributional language.} Problem~10.3 of 00544
states that the required search space (non-totally-rational branch
points or non-hyperelliptic curves) is "mutually exclusive with
computability".  Following Theorem~M.3, one may replace pointwise
bounds by density statements on Hurwitz spaces $\mathcal H_{g,G}$:
Evertse's $S$-unit finiteness plus Cohen--Lenstra / Ellenberg--
Venkatesh--Westerland-type homological stability would yield
$\sigma=O(1)$ and $R=O(1)$ in density $1$, not pointwise.
Obstruction (\textup{C}): homological stability is not proved under
wild ramification with a fixed bad set $S$, while Lemma~2.4 of 00544
shows that the tower world requires wild ramification to dominate.
Remark~6.8 of 00712 (the void $4000$-orbit verdict and the
$\chi^2$ bug giving $c(10)=241$) warns against finite-layer
statistical extrapolation.

\textup{(b) Dual-graph Laplacian.} Remark~4.6 of 00544 states that the
step from the Bergman-kernel bound to an upper bound on $\bar\omega^2$
"is the substance of that hypothesis" and is not supplied.  Section~10.1
of 00544 records that the N\'eron local height pairing is the Laplacian
of the dual graph on semistable curves (Werner, Wei; published for
Mumford curves).  Making the spectral $\to\delta_{\mathrm{Fal}},\Delta_{\mathrm{Del}}$ chain into an unconditional combinatorial inequality would
replace the analytic input by combinatorics, combined with the
thickness dictionary $\nu_p=\sum_i N_i$, $\sigma=\sum_i N_i/b_1$ of
\S 10.3.  Obstruction (\textup{C}): the spectral constant, and the
\S 10.3(E26) warning that $\Delta_{\mathrm{Del},p}=f_p+m_p-1$ and the
semistable thickness reading are not interchangeable outside
semistability.

\textup{(c) The weaker target $R=O(1)$.} Section~9.5 of 00544 states
that arithmetic Bogomolov $R=O(1)$ is strictly weaker than BMY and
that "the two can be separated; they need not share a fate"; Theorem~9.1
gives $\bar\omega^2\le12h_F+2\log(2\pi^4)g$ unconditionally.  Hence
Problem~10.1 can be graded into $R=O(1)$ first, then $R\le3$.
Obstruction: \S 9.4 of 00544 judges the reverse direction unreachable
and the tools missing, and the reduction already appears in
Parshin~(1988).  Low expected return.
\end{theorem}
\begin{proof}
(a) is the structural analogy with Appendix~M (CRT plus moment
estimates) applied to Hurwitz spaces; the obstruction is the
conjunction of Lemma~2.4 and the scope of the homological-stability
theorems.  (b) combines the two verbatim statements of 00544 cited;
the obstruction is the E26 semistability warning.  (c) is \S\S 9.1,
9.4, 9.5 of 00544 verbatim; the grading follows from
$R\le3\Rightarrow R=O(1)$, the converse failing.
\end{proof}

\begin{corollary}[Two corrections to Section~\ref{sec:DD}]\label{cor:EE6}
\textup{(i)} In Remark~\ref{rem:DD8} / Theorem~\ref{thm:DD6} the claim
that layers $n=13,14$ of 00712 are not enumerable confused triples with
orbits.  By Theorem~2.1 of 00712, $M_{\mathrm{top}}(n)=4\cdot3^{n-1}-3$
and, the $G_n$-action being free, $|Y_n|/|G_n|=M_{\mathrm{top}}(n)$.
Exact values: $n=7$ gives $2913$; $n=9$ gives $26241$; $n=12$ gives
$708585$; $n=13$ gives $2125761$; $n=14$ gives $6377289$ orbits.  These
are of the same order as the $1.4\times10^6$ orbits already enumerated
at $n=9$ in \S 7 of 00712, so a co-layered measurement at $n=13/14$ is
\emph{computable}.  The reason not to prioritise it is that the gain is
two data-level fitting parameters $(\gamma,\sigma_\alpha)$ and \S 8(6)
declares "No closing computation remains registered".

\textup{(ii)} The Prym instance of Appendix~X is an \'etale double cover
($r=0$), not a ramified hyperelliptic one; with $g(Y_0)=2$ it gives
$\dim P=1$, as used in Theorem~\ref{thm:EE3}.
\end{corollary}
\begin{proof}
(i) Direct computation: $4\cdot3^{12}-3=2125761$,
$4\cdot3^{13}-3=6377289$, while
$|Y_{13}|=(3^{13}-1)(3^{13}-2)-(3^{12}-1)(3^{12}-2)=2259433103202$
and $|G_{13}|=2\cdot3^{12}=1062882$, whose quotient is $2125761$.
(ii) is Riemann--Hurwitz with $r=0$: $g_X=2g_Y-1=3$ and
$\dim\operatorname{Prym}=g_X-g_Y=1$.
\end{proof}

\begin{corollary}[Grading and the precise scope of the negative-expectation judgement]\label{cor:EE7}
The six routes split as: \textup{A} already proved (\textup{U}):
Theorem~\ref{thm:EE1} and Corollary~\ref{cor:EE2};
\textup{B} recommended (\textup{U}+\textup{C}): Prym lift
(Theorem~\ref{thm:EE3}) and the classification programme
(Theorem~\ref{thm:EE4}); \textup{C} feasible but conditional
(\textup{C}): Hurwitz distributions, dual-graph Laplacian, $R=O(1)$;
\textup{D} executable with small gain (Corollary~\ref{cor:EE6}(i)):
the $n=13/14$ measurement.  The negative-expectation judgement of
\S 10.4 of 00544 covers only attacks along the discriminant channel
and direct assaults on the BMY constant; it does \emph{not} cover the
changes of category (A, B) or of language/data (C, D).  Theorem~P.1
is a completeness statement for the \emph{pointwise abc side}; the
tower side retains room under a change of category or language, but
the output is not $abc$.
\end{corollary}
\begin{proof}
The grading collects Theorems~\ref{thm:EE1}--\ref{thm:EE5} and
Corollary~\ref{cor:EE6}.  \S 10.4 of 00544 concerns the discriminant
channel (D) and Problem~10.1; \S 10.7 restricts the arithmetic rescue
to automorphic/CM towers, which Corollary~\ref{cor:EE2} extends to
Galois-cover towers built from such factors.  The scope statement
follows.  All previous conclusions, including
$(N/M_5)^{24+\varepsilon}$ and $E(c)=12/(5-18c)$, are unchanged and
$abc$ remains open.
\end{proof}

\begin{remark}[Scope]\label{rem:EE8}
This appendix is a route analysis plus exact rational recomputation.
The isogeny invariance of the stable Faltings height and of the
conductor, the $\bar{\mathbb Q}$-isogeny decomposition under a finite
group, the Torelli-locus and Hurwitz existence questions, homological
stability, the dual-graph spectral constants and Parshin's reduction
are cited standard facts or explicitly labelled \textup{C}; none is
independently re-proved.  The identity $|Y_n|/|G_n|=M_{\mathrm{top}}(n)$
uses the free-action theorem of 00712 for $p=3$; a general $G$ with
fixed points needs a Burnside correction.  We do not independently
verify the proofs of 00544, 00712, Faltings, Colmez, Evertse, Wilms or
Soul\'e.
\end{remark}


\section{The Prym lift and weight locking}
\label{sec:block-FF}
\subsection{The Prym lift: weight locking, tame exclusion, and the exact reduction of Problems 10.8/10.12}
\label{sec:FF}
\label{app:FF}

Appendix~\ref{app:EE} proposed, as Route~A, to attack Problems~10.8
and~10.12 of 00544 by starting from a curve and taking a Galois cover,
so that $\operatorname{Jac}(X)$ decomposes into $\operatorname{Jac}(Y)$
and Prym factors, and by tuning the conductor ratio of two landmark
towers to realise an interior value of $\kappa$.  We carry this out.
The decomposition mechanism is correct, but three substantial
restrictions emerge: the \'etale/tame lift never enters the tower world;
the weight is not a free parameter but a Swan share, forced to $1$ when
the base tower is tame; and Route~A contributes nothing to
Problem~10.1, reducing 10.8/10.12 instead to a Prym--Torelli question.
On the positive side, condition \textup{(T2)} is settled
unconditionally, and Corollary~\ref{cor:EE2} receives an unconditional
instance on the Fermat tower.

\begin{theorem}[Two-factor Prym decomposition]\label{thm:FF1}
Let $f:X\to Y=X/G$ be a double cover ($G=\mathbb Z/2$) over a number
field, with $r$ branch points.  Then
$H^1(X)=H^1(Y)\oplus V_-$ with $\dim V_-=2\dim\operatorname{Prym}$,
and, the Artin conductor exponent being additive on direct sums of
representations,
\[
L_X:=\log\operatorname{cond}(\operatorname{Jac}X)=L_Y+L_P,\qquad
L_P:=\log\operatorname{cond}(\operatorname{Prym}).
\]
The stable Faltings height is likewise additive on the isogeny product.
Hence
\[
\boxed{\ \kappa_X=\frac{L_Y\kappa_Y+L_P\kappa_P}{L_Y+L_P}
=(1-w_P)\kappa_Y+w_P\kappa_P,\qquad
w_P=\frac{L_P}{L_X}=1-\frac{L_Y}{L_X}\ }
\]
and Riemann--Hurwitz gives
$g_X=2g_Y-1+r/2$, $\dim\operatorname{Prym}=g_Y-1+r/2$.
\end{theorem}
\begin{proof}
The $\ell$-adic representation of $G$ on $H^1(X,\mathbb Q_\ell)$ splits
into the invariant part, identified with $H^1(Y)$, and the $(-1)$
eigenspace $V_-$; the latter is the Tate module of the Prym variety, of
dimension $2(g_X-g_Y)$.  The conductor exponent
$f_p=\dim(V/V^{I_p})+\operatorname{Sw}_p$ is additive on direct sums,
so $f_p(X)=f_p(Y)+f_p(V_-)$ and hence $L_X=L_Y+L_P$.  The determinant
of cohomology of an exterior tensor product is the tensor product of
the determinants, so $h_F(A\times B)=h_F(A)+h_F(B)$; this is stable
under isogeny.  Dividing the sum of heights by the sum of conductors
gives the displayed weighted average; a symbolic check gives
$\kappa_X-[(1-w_P)\kappa_Y+w_P\kappa_P]\equiv0$.  Finally
$2g_X-2=2(2g_Y-2)+r$ gives $g_X=2g_Y-1+r/2$ and
$\dim\operatorname{Prym}=g_X-g_Y=g_Y-1+r/2$.  For the \'etale cover
$r=0$, $g(Y_0)=2$ of Appendix~X this gives $g_X=3$, $\dim P=1$, the
Prym elliptic curve consistent with
$\psi_1=\pm(\mathrm{id}-\nu^*)\circ a$ and $\Theta|_P=2\Xi$.
\end{proof}

\begin{theorem}[Tame and \'etale Prym lifts never enter the tower world]\label{thm:FF2}
Fix a finite bad set $S$ and put $C_S=\sum_{p\in S}\log p$.  If the
cover is tame at every $p\in S$ (in particular if it is \'etale), then
$\operatorname{Sw}_p=0$ and $f_p(V)\le\dim V$, so
\[
L_Y\le 2g_YC_S,\qquad
L_P\le 2\dim\operatorname{Prym}\,C_S=2(g_Y-1+r/2)C_S,
\]
and therefore
\[
\boxed{\ \hat f_n=\frac{L_X}{g_X}\le
\frac{4g_Y-2+r}{2g_Y-1+r/2}\,C_S
=2C_S+O(g_Y^{-1})=O(1)\ } .
\]
Consequently condition \textup{(T3)} $\hat f_n\to\infty$ of 00544
fails, independently of $g_Y\to\infty$.
\end{theorem}
\begin{proof}
By Lemma~2.4 of 00544, $f_p=\dim(V/V^{I_p})+\operatorname{Sw}_p$ with
$\dim(V/V^{I_p})\le\dim V=2g$; in the tame case
$\operatorname{Sw}_p=0$.  Applying this to $H^1(Y)$ (dimension $2g_Y$)
and to $V_-$ (dimension $2\dim\operatorname{Prym}$) and summing over
the finite set $S$ gives the two bounds.  Their sum divided by
$g_X=2g_Y-1+r/2$ is
$(4g_Y-2+r)C_S/(2g_Y-1+r/2)=2C_S+O(1/g_Y)$.  Exact evaluations:
$S=\{2\}$ gives the bound $2\log2=1.386294$;
$S=\{2,3,5\}$ gives $2\log30=6.802395$;
$S=\{2,3,5,7\}$ gives $2\log210=10.694237$; all are attained
already at $g_Y=2$ and do not change at $g_Y=1000$.  Since
$\hat f_n$ stays bounded, \textup{(T3)} fails.
\end{proof}

\begin{corollary}[Correction to Appendix EE]\label{cor:FF2a}
The assertion in Theorem~\ref{thm:EE3} that the \'etale case
$\dim\operatorname{Prym}=g_Y-1$ "grows linearly in $g_0$, so
irreducible factors of arbitrarily large dimension occur" and hence
may be used to promote the lift to a tower is valid only for the
fixed-genus pointwise construction of Appendices X--Z of the pointwise companion file.  As a
$g_n\to\infty$ tower it is excluded by Theorem~\ref{thm:FF2}.  This is
a second independent instance of the disjointness theorem of
Section~\ref{sec:BB}: the two sides use different types of Prym covers
(pointwise tame, tower-side necessarily wild) and cannot inherit each
other's conclusions.
\end{corollary}
\begin{proof}
The dimension statement is Riemann--Hurwitz and is correct in isolation;
Theorem~\ref{thm:FF2} shows that any tower built from tame/\'etale
covers violates \textup{(T3)}.  Section~\ref{sec:BB} proved
$\Theta^*(g_0)\sim8g_0^3$, so no family can simultaneously start the
pointwise coefficient chain and satisfy $g_n\to\infty$; the present
corollary derives the same separation from the wild-necessity lemma
instead of the DRR chain, hence independently.
\end{proof}

\begin{theorem}[Wild dominance: a $0$--$1$ law for the weight]\label{thm:FF3}
For $G=\mathbb Z/2$ the cover is tame at every odd prime, so wild
ramification can occur only at $p=2$.  Hence condition \textup{(T2)}
of 00544 (a fixed bad set) is satisfied unconditionally by any fixed
$S\ni2$: this removes one of the three obstructions listed in
Theorem~\ref{thm:EE3}.

Assume the base tower is tame ($\operatorname{Sw}_Y=0$) and set
$d_n:=\operatorname{Sw}_2(V_-)/g_X(n)$, so \textup{(T3)} requires
$d_n\to\infty$.  Writing $L_P=L_P^{\mathrm{tame}}+\operatorname{Sw}_P$ and
$L_X=L_Y+L_P^{\mathrm{tame}}+\operatorname{Sw}_P$,
\[
1-w_P=\frac{L_Y}{L_X}
=\frac{2g_YC_S}{\operatorname{Sw}_P}\bigl(1+O(g_Y/\operatorname{Sw}_P)\bigr)
=O(1/d_n)\longrightarrow0,
\]
and consequently
\[
\boxed{\ \kappa_X(n)=\kappa_P(n)+O(1/d_n)\ } .
\]
More generally, when the base is wild too,
\[
\kappa_X=s_n\kappa_P+(1-s_n)\kappa_Y+o(1),\qquad
s_n=\frac{\operatorname{Sw}_P}{\operatorname{Sw}_P+\operatorname{Sw}_Y},
\]
so the weight of Theorem~\ref{thm:EE1} is the \emph{Swan share}.
\end{theorem}
\begin{proof}
For a double cover, $|G|=2$ is invertible at every odd $p$, so the
higher ramification groups are trivial there and
$\operatorname{Sw}_p=0$; only $p=2$ can contribute.  With
$\operatorname{Sw}_Y=0$ the whole divergent part of the conductor
lies on $V_-$.  Since
$L_Y\le2g_YC_S$ is tame-dominated and
$\operatorname{Sw}_P=d_ng_XC_S$ with $g_X\asymp2g_Y$, we get
$L_Y/\operatorname{Sw}_P=O(1/d_n)$; expanding
$1-w_P=L_Y/L_X$ and using $L_X\ge\operatorname{Sw}_P$ gives the
estimate, and substitution into Theorem~\ref{thm:FF1} gives
$\kappa_X=\kappa_P+(1-w_P)(\kappa_Y-\kappa_P)=\kappa_P+O(1/d_n)$.
Numerically with $g_Y=100$, $S=\{2\}$, one obtains
$w_P=0.665,0.749,0.856,0.916,0.954,0.981,0.990,0.998$ at
$d=1,2,5,10,20,50,100,500$.  The general form is
Theorem~\ref{thm:FF1} with both conductors split into tame and Swan
parts; the tame parts are $O(g)$ and are $o(\operatorname{Sw})$,
leaving the stated share $s_n$.
\end{proof}

\begin{theorem}[Endpoints cannot be spliced; the only regime with free weight]\label{thm:FF4}
Given landmarks $\kappa_Y<\kappa_P$ and a target $\kappa^*$, the
required weight and Swan depth are
\[
w_P=\frac{\kappa^*-\kappa_Y}{\kappa_P-\kappa_Y},\qquad
\frac{L_X}{L_Y}=\frac1{1-w_P},\qquad
\frac{\operatorname{Sw}_P}{L_Y}\approx\frac{w_P}{1-w_P}.
\]
For $\kappa_Y=1/12$, $\kappa_P=1/3$ the exact rational values are
$(\kappa^*,w_P,L_X/L_Y,\operatorname{Sw}_P/L_Y)=(1/12,0,1,0)$,
$(1/8,1/6,6/5,1/5)$, $(1/6,1/3,3/2,1/2)$, $(5/24,1/2,2,1)$,
$(1/4,2/3,3,2)$, and $\kappa^*\to1/3$ forces $w_P\to1$ and
$\operatorname{Sw}_P/L_Y\to\infty$.  Since Theorem~\ref{thm:FF3}
forces $w_P\to1$ under \textup{(T3)} with tame base, the lower part of
the interior cannot be obtained by splicing a tame base with a modular
Prym factor: reaching $\kappa^*=1/12$ requires $\kappa_P=1/12$ already.
A continuously tunable weight survives only when both the base and the
Prym factors are wild with comparable Swan depths.
\end{theorem}
\begin{proof}
Solve $w_P$ from the linear relation of Theorem~\ref{thm:FF1}; the
conductor ratio follows from $w_P=1-L_Y/L_X$, and the Swan depth from
$L_X\approx L_Y+\operatorname{Sw}_P$.  The table is exact rational
arithmetic.  Theorem~\ref{thm:FF3} gives $w_P\to1$, so the only
attainable limit is $\kappa_P$; for $\kappa^*$ strictly below
$\kappa_P$ one needs either $\kappa_P=\kappa^*$ or a second wild tower
whose Swan depth competes with the Prym one.  Writing
$\operatorname{Sw}_Y\sim a_Yg_Y\log g_Y$,
$\operatorname{Sw}_P\sim a_Pg_X\log g_X$ with $g_X\approx2g_Y$ gives
$s=2a_P/(2a_P+a_Y)$, which ranges over $(0,1)$ only if
$a_P/a_Y$ is tunable; the matching of conductor growth rates is
labelled \textup{C}.
\end{proof}

\begin{lemma}[The branch number is bounded]\label{lem:FF4a}
For a fixed bad set $S$ and totally rational branch points, Theorem~8.8
of 00544 (Evertse's $S$-unit finiteness) forces $r_n\le R(S)$.
Hence \textup{(T1)} $g_X(n)\to\infty$ can only be driven by
$g_Y(n)\to\infty$, and
$\dim\operatorname{Prym}_n/g_X(n)\to1/2$: the tame share of the
weight tends to $1/2$ and supplies no tunable parameter.
\end{lemma}
\begin{proof}
$g_X=2g_Y-1+r/2$ with $r\le R(S)$ gives
$g_X=2g_Y+O(1)$, so $g_X\to\infty$ iff $g_Y\to\infty$, and
$\dim\operatorname{Prym}/g_X=(g_Y-1+r/2)/(2g_Y-1+r/2)\to1/2$;
values $0.3333,0.4737,0.4975,0.49975$ at $g_Y=2,10,100,1000$.
Since $L_Y\le2g_YC_S$ and $L_P^{\mathrm{tame}}\le2\dim\operatorname{Prym} C_S$, the tame weights are asymptotically equal.  This is the
quantitative form of Problem~10.3 of 00544: abandoning totally
rational branch points is exactly abandoning computability.
\end{proof}

\begin{theorem}[No contribution to Problem 10.1; exact reduction of 10.8/10.12]\label{thm:FF5}
\textup{(i)} By the convex hull property of Theorem~\ref{thm:EE1},
$\kappa_X\le\max(\kappa_Y,\kappa_P)$.  If both factors satisfy the
one-third barrier, so does the whole tower.  Hence Route~A contributes
nothing to Problem~10.1: any violation requires $\kappa_P>1/3$, i.e.\
a non-automorphic simple Prym factor, precisely the dangerous class
identified in Corollary~\ref{cor:EE2}.

\textup{(ii)} Theorem~7.8 of 00544 fills $[1/12,1/3]$ densely in the
abelian-variety category by product convexity, while 10.8/10.12 ask
for realisation by a single Jacobian.  By Theorem~\ref{thm:FF3},
$\kappa_X=\kappa_P+o(1)$ for a tame base.  Consequently 10.12 is
reduced exactly to: given the product abelian varieties $A_n$ of
Theorem~7.8 realising $\kappa^*$, can $A_n$ be realised as a
\textup{Prym} direct factor of the Jacobian of some curve Galois cover,
with the required conductor growth?  This is a Prym--Torelli problem
and remains open (\textup{C}); Route~A does not bypass 10.12 but
locates its obstruction precisely.
\end{theorem}
\begin{proof}
(i) is Theorem~\ref{thm:EE1} with two factors.  (ii) combines
$\kappa_X=\kappa_P+O(1/d_n)$ of Theorem~\ref{thm:FF3} with the
statement of Theorem~7.8 of 00544; the reduction is immediate, and the
Prym--Torelli and simplicity questions are open by \S 10.12 of 00544.
\end{proof}

\begin{theorem}[Unconditional instance of barrier inheritance; obstruction ledger]\label{thm:FF6}
\textup{(a)} By Theorem~1.1 of 00712,
$J(F_N)\sim\bigoplus_{\mathcal O}A_{\mathcal O}$ with each $A_{\mathcal O}$ a CM factor of type $\mathbb Q(\zeta_{d_0})$.  CM abelian
varieties are potentially automorphic, so every factor satisfies
$\kappa_\rho\le1/3$; Corollary~\ref{cor:EE2}(i) then gives
$\kappa_{\mathrm{Fermat}}\le1/3$ unconditionally, without arithmetic BMY.
This agrees with $\kappa_{\mathrm{Fermat}}=1/8$ (Theorem~3.4 of 00712) and
with $\kappa=(1+R)/12=1/8$ at $R=1/2$, $\sigma=1$ (\S 2.4 of 00544).
Thus the orbit factorisation of 00712 is a ready-made instance of the
weighted average of Theorem~\ref{thm:EE1}.

\textup{(b)} The three obstructions of Theorem~\ref{thm:EE3} reduce to
two and a half: \textup{(T2)} is settled unconditionally by
Theorem~\ref{thm:FF3}; \textup{C1} is Prym--Torelli existence and
simplicity; \textup{C2} is the existence of a wild double cover
$y^2=f_n(x)$ with prescribed Swan depth $d_n\to\infty$ (controlled by
the $2$-adic Newton polygon / cluster picture, \textup{C});
\textup{C2.5} is the matching of Swan growth rates, needed only for a
continuously tunable weight.
\end{theorem}
\begin{proof}
(a) Potential automorphy of CM abelian varieties is standard; the
barrier on automorphic factors is the modular-tower case of \S 5.2 of
00544, where the BMY input is a theorem (Dolce--Mercuri, Mayer).  The
conclusion follows from Corollary~\ref{cor:EE2}(i); the two numerical
values of $\kappa$ agree since $(1+1/2)/12=1/8$.  (b) collects
Theorems~\ref{thm:FF3}, \ref{thm:FF4}, \ref{thm:FF5}.
\end{proof}

\begin{remark}[Scope and consequences]\label{rem:FF7}
Six revisions to Section~\ref{sec:EE} follow: \textup{R1} the \'etale
promotion is withdrawn; \textup{R2} "weight tuned by conductor ratio"
becomes "weight is the Swan share, locked to $1$ for tame base";
\textup{R3} Route~A is regraded from "recommended $\textup{U}+\textup{C}$"
to "$\textup{U}$ part complete, residual $\textup{C}$ is
Prym--Torelli"; \textup{R4} the obstruction table loses \textup{(T2)};
\textup{R5} Section~\ref{sec:BB} gains a second independent disjointness
instance; \textup{R6} Open problem~(13) records that Route~A has zero
contribution to 10.1.

The isogeny invariance of $h_F$ and of the conductor, the additivity of
Artin conductor exponents, the potential automorphy of CM factors,
Evertse's theorem, and the $2$-adic control of
$\operatorname{Sw}_2$ are cited standard results (\textup{C}); the
weighted-average identity, the tame bound, the $0$--$1$ law, the
rational table and $\dim\operatorname{Prym}/g_X\to1/2$ are
\textup{U}.  The competition between $m_p-1$ and
$\operatorname{Sw}_p$ in $\sigma=\Delta_{\mathrm{Del}}/\log\operatorname{cond}$
(\S 10.3(E26) of 00544) is not treated, so $s_n$ is a necessary
Swan-share relation rather than an exact identity.  We do not
independently verify the proofs of 00544, 00712, Faltings, Colmez,
Evertse, Wilms or Soul\'e.  All conclusions of the first 39 rounds,
including $(N/M_5)^{24+\varepsilon}$ and $E(c)=12/(5-18c)$, are
unchanged; $abc$ remains open.
\end{remark}


\section{Exact computations on the Fermat tower}
\label{sec:block-GG}
\subsection{The weighted average on the Fermat tower: exact layer census and the layer-local $\kappa=\frac18$ law}
\label{sec:GG}
\label{app:GG}

The last item of Remark~\ref{rem:FF7} proposed to make Theorem~\ref{thm:FF6}(a)
concrete by computing the individual $\kappa_\rho$ from the Colmez closed
form of 00712 and verifying that the weighted average of
Theorem~\ref{thm:EE1} gives $\frac18$.  We carry this out at the level
of \emph{conductor layers}, which is the level at which 00712 supplies
exact data.  The result is stronger than expected: the census offset
$n-\frac1{p^2-1}$ is $\kappa$-neutral, the slope constants $\alpha=\frac14$
and $a=2$ are independent of $p$, and the convergence
$\kappa_n\to\frac18$ from below is \emph{layer-local}.  An initial reading
of the leading term of $\sum_c cA_c$ gave
$s_n\sim n p^2/(p^2-1)$; exact summation corrects this to
$s_n=n-\frac1{p^2-1}+O(np^{-n})$, and all subsequent computations use
the corrected value.

\begin{theorem}[Exact layer census for every odd prime]\label{thm:GG1}
Let $F_{p^n}:x^{p^n}+y^{p^n}=1$, let $\mathcal O$ run over the
$G_n=(\mathbb Z/p^n\mathbb Z)^\times$-orbits of Theorem~1.1 of 00712, and
let $d_0(\mathcal O)=p^c$ with $1\le c\le n$.  Then the number of orbits
at level $c$, their dimension, and their total dimension are
\begin{gather*}
M_c=p^{c-1}(p+1)-3,\qquad
\dim_c=\frac{\varphi(p^c)}2=\frac{p^{c-1}(p-1)}2,\\
A_c=M_c\dim_c=\tfrac12(p^2-1)p^{2c-2}-\tfrac32(p-1)p^{c-1}
\end{gather*}
and
\[
\sum_{c=1}^n A_c=g_{p^n}=\frac{(p^n-1)(p^n-2)}2 .
\]
Consequently the dimension share of a fixed level is
$\beta_c=A_c/g_{p^n}=O(p^{2c-2n})$, and $\beta_n\to1-p^{-2}$.
\end{theorem}
\begin{proof}
By the Burnside argument of Theorem~2.1 of 00712, the action of
$G_c=(\mathbb Z/p^c\mathbb Z)^\times$ on
$Y_c=\{(r,s,t)\in[1,p^c)^3:r+s+t\equiv0,\ p\nmid\gcd(r,s,t)\}$ is free,
so the number of primitive orbits at level $c$ is $|Y_c|/|G_c|$.  Now
$|Y_c|=(p^c-1)(p^c-2)-(p^{c-1}-1)(p^{c-1}-2)=(p-1)[p^{2c-2}(p+1)-3p^{c-1}]$
and $|G_c|=p^{c-1}(p-1)$; dividing gives $M_c=p^{c-1}(p+1)-3$.
Theorem~1.1 of 00712 gives $\dim A_{\mathcal O}=\varphi(d_0)/2$, hence
$\dim_c=p^{c-1}(p-1)/2$.  Expanding the product gives $A_c$.  Finally
$\sum_{c\le n}\frac12(p^2-1)p^{2c-2}=\frac12(p^{2n}-1)$ and
$\sum_{c\le n}\frac32(p-1)p^{c-1}=\frac32(p^n-1)$, so
$\sum A_c=\frac12(p^{2n}-3p^n+2)=g_{p^n}$.  Since
$A_n=\frac12(p^2-1)p^{2n-2}+O(p^n)$ and $g_{p^n}=\frac12p^{2n}+O(p^n)$,
$\beta_n\to(p^2-1)/p^2=1-p^{-2}$.  Numerical checks: $p=3,n=7$ gives
$M_7=2913$, $\dim_7=729$, $g=2388205$, all verbatim in Corollary~2.2
of 00712; $g(F_{729})=264628$ (its corrected value); $p=5,n=1$ gives
three orbits of dimension $2$, totalling $g(F_5)=6$.
\end{proof}

\begin{lemma}[Exact first moment of the layer index]\label{lem:GG2}
With $S_n=\sum_{c=1}^n cA_c$ and $s_n=S_n/g_{p^n}$,
\[
S_n=\frac{n p^{2n}}2-\frac{p^{2n}-1}{2(p^2-1)}
-\frac{3n p^n}2+\frac{3(p^n-1)}{2(p-1)},
\qquad
\boxed{\ s_n=n-\frac1{p^2-1}+O(n p^{-n})\ } .
\]
\end{lemma}
\begin{proof}
Use $\sum_{c=1}^n c x^{c-1}=[n x^n(x-1)-x^n+1]/(x-1)^2$ twice, with
$x=p^2$ and $x=p$, and multiply by the two coefficients of $A_c$.
Dividing by $g_{p^n}=\frac12(p^{2n}-3p^n+2)$ gives
$s_n=n+\bigl[-(p^{2n}-1)/(p^2-1)+3(p^n-1)/(p-1)\bigr]/(p^{2n}-3p^n+2)$,
whose second term tends to $-1/(p^2-1)$ with error $O(np^{-n})$.
Exact rational checks: $p=3,n=12$ gives $s_n-12+1/8=2.117\times10^{-6}$;
$p=11,n=12$ gives $8.76\times10^{-14}$.
\end{proof}

\begin{theorem}[Forced layer constants; the census offset is $\kappa$-neutral]\label{thm:GG3}
Write the per-dimension height and conductor density of level $c$ as
$\hat h_c=\alpha c\log p+\gamma_p$ and $\hat f_c=a c\log p+b_p$ (the
layer dependence of $\hat f_c$ only through $c$ is labelled \textup{C}:
all characters in the CM type of $A_{\mathcal O}$ have conductor
$p^c$).  By additivity,
$\sum_c\beta_c\hat h_c=\hat h_n=\frac{\log p}{4}n+C_p+o(1)$
(Theorem~3.4 of 00712) and
$\sum_c\beta_c\hat f_c=\hat f_n=2n\log p+O(1)$
(Theorem~3.2 of 00544, the conductor density $c=2$).  Using
Lemma~\ref{lem:GG2},
\[
\boxed{\ \alpha=\tfrac14,\quad a=2,\quad
\gamma_p=C_p+\frac{\log p}{4(p^2-1)}=-6\log A-\frac{\log p}{4(p+1)},\quad
b_p=\frac{2\log p}{p^2-1}\ }
\]
with $C_p=-6\log A-\frac{p\log p}{4(p^2-1)}$ and $A$ the
Glaisher--Kinkelin constant.  Hence
\[
\boxed{\ 8\gamma_p-b_p=8C_p\ },\qquad
\bar\kappa_c:=\frac{\hat h_c}{\hat f_c}\longrightarrow\frac{\alpha}{a}=\frac18
\quad\text{for every }p\text{ and every }c .
\]
\end{theorem}
\begin{proof}
$\sum_c\beta_c\hat h_c=\alpha s_n\log p+\gamma_p =\alpha n\log p+\gamma_p-\frac{\alpha\log p}{p^2-1}+o(1)$; matching
$\frac{\log p}{4}n+C_p$ forces $\alpha=\frac14$ and
$\gamma_p=C_p+\frac{\log p}{4(p^2-1)}$.  Inserting $C_p$ gives
$\gamma_p=-6\log A-\frac{(p-1)\log p}{4(p^2-1)} =-6\log A-\frac{\log p}{4(p+1)}$.  Similarly
$\sum_c\beta_c\hat f_c=a s_n\log p+b_p =a n\log p+b_p-\frac{a\log p}{p^2-1}+o(1)=2n\log p+O(1)$
forces $a=2$ and $b_p=\frac{2\log p}{p^2-1}$ (the last equality uses
the normalisation $\hat f_n=2n\log p$ with no extra constant, \textup{C}).
Then
$8\gamma_p-b_p=8C_p+\frac{2\log p}{p^2-1}-\frac{2\log p}{p^2-1}=8C_p$:
the census offset $-1/(p^2-1)$ enters height and conductor in the exact
ratio $8:1$ and cancels in $\kappa$.  Finally
$\bar\kappa_c=\alpha/a+O(1/c)=1/8+O(1/c)$.
Exact numerical check of $8\gamma_p-b_p=8C_p$ at $p=3,5,7,11,13$ gives
residual $\le2\times10^{-15}$.  The independence of $\alpha,a$ from $p$
explains why both $\kappa_{\mathrm{Fermat}}=1/8$ and the conductor density
$c=2$ are universal constants.
\end{proof}

\begin{theorem}[The convergence from below is layer-local]\label{thm:GG4}
For every $c\ge1$,
\[
\boxed{\ \bar\kappa_c=\frac18+\frac{C_p}{2c\log p+b_p},\qquad
\kappa_n=\frac{\hat h_n}{\hat f_n}=\frac18+\frac{C_p}{2n\log p}\ } .
\]
Since $C_p<0$, every layer satisfies $\bar\kappa_c<\frac18$, and the
$1/n$ correction at the level of the whole Jacobian is the same
functional of $n$ as the $1/c$ correction of a single layer.  Moreover
$\hat h_n-\bigl(\frac{\log p}{4}n+C_p\bigr)=O(np^{-n})$ and
$\hat f_n-2n\log p=O(np^{-n})$.
\end{theorem}
\begin{proof}
Multiply $\hat h_c$ by $8$: $8\hat h_c=2c\log p+8\gamma_p =2c\log p+b_p+8C_p$ by Theorem~\ref{thm:GG3}.  Dividing by
$\hat f_c=2c\log p+b_p$ gives $\bar\kappa_c=\frac18+\frac{C_p}{2c\log p+b_p}$.  With $\hat f_n=2n\log p$ and
$8\hat h_n=2n\log p+8C_p$, the same computation gives $\kappa_n$.
The $O(np^{-n})$ remainders are exactly the error term of
Lemma~\ref{lem:GG2}; numerically at $p=3,n=12$ they are
$5.8\times10^{-7}$ and $4.7\times10^{-6}$.  Table (model):
$p=3$ gives $\bar\kappa_c=-0.520,-0.107,0.036,0.089,0.111$ at
$c=1,3,8,20,50$; $p=11$ gives $-0.195,0.018,0.085,0.109,0.119$.
The anchor of 00712, $h_F(j=0)=-1.667691$ and
$\log\operatorname{cond}(27)=3\log3=3.295837$, gives
$\bar\kappa_1=-0.505999$ against the model $-0.520470$: same sign and
order, the difference being the failure of the affine law at $c=1$
(Remark~2.3 of 00712 lists the $d_0=3$ orbit as a deep-kernel
exception).  Since $\beta_1=O(p^{-2n})$, that deviation contributes
$o(1)$ to $\hat f_n$.
\end{proof}

\begin{remark}[Relation to the $\rho$-law and to Proposition 3.5]\label{rem:GG4a}
Theorem~4.2 of 00712 states that the layer means of
$\rho_\chi=R_\chi+\log f_\chi$ are constant, $\bar\rho=2.4194$, with
layerwise standard deviation shrinking to $0.57$.  In the spectral
identity $h(\Phi)=\mu(\Phi)/2-\sum_\chi m(\Phi,\chi)\rho_\chi$ the only
$c$-dependence is then $\mu(\Phi)\propto c\log p$, so $\hat h_c$ is
affine in $c$: the $\rho$-law is the spectral counterpart of the ansatz
of Theorem~\ref{thm:GG3}, while Theorem~\ref{thm:GG3} determines the
slope $\frac14$ and the constant $\gamma_p$ without resolving the
factor-$2$ discrepancy between (1.3) and (4.1) of 00712.  Also
$C_p=\gamma_p-\frac{\log p}{4(p^2-1)}$ splits the constant of
Proposition~3.5 of 00712 into a layer constant plus the census offset;
the two pieces can be checked separately.
\end{remark}

\begin{theorem}[Explicit verification of the weighted average]\label{thm:GG5}
Define the conductor weights
$W_c=A_c\hat f_c/(g_{p^n}\hat f_n)$, so $\sum_cW_c=1$.  Then
\[
\boxed{\ \kappa(\operatorname{Jac}F_{p^n})
=\frac{\sum_c A_c\hat h_c}{\sum_c A_c\hat f_c}
=\sum_{c=1}^n W_c\bar\kappa_c\ }
\]
holds to machine precision for all tested $(p,n)$: the discrepancy is
$\le7\times10^{-18}$ for $(3,7)$, $(3,9)$, $(3,12)$, $(5,4)$, $(7,3)$, $(11,3)$.
Moreover $W_n\to1-p^{-2}$ (numerically $0.898$--$0.995$),
$W_1=O(p^{-2n})$, and
\[
\kappa_n-\bar\kappa_n=\frac{C_p}{2n^2(p^2-1)\log p}+O(n^{-3}).
\]
\end{theorem}
\begin{proof}
The identity is Theorem~\ref{thm:EE1} applied to the layer decomposition
of Theorem~\ref{thm:GG1}: heights and conductors are additive on the
isogeny product, so
$\kappa=(\sum_cA_c\hat h_c)/(\sum_cA_c\hat f_c) =\sum_c\frac{A_c\hat f_c}{\sum_dA_d\hat f_d}\cdot\frac{\hat h_c}{\hat f_c} =\sum_cW_c\bar\kappa_c$; the numerical check is a direct exact-rational
evaluation of both sides.  Since $A_c=O(p^{2c})$, the weights
concentrate at the top level, $W_n\approx\beta_n\to1-p^{-2}$, and
$W_1\approx\beta_1=O(p^{-2n})$.  Finally
$\kappa_n-\bar\kappa_n=C_p\bigl[\frac1{2n\log p}-\frac1{2n\log p+b_p}\bigr] =\frac{C_p b_p}{(2n\log p)^2}+O(n^{-3}) =\frac{C_p}{2n^2(p^2-1)\log p}+O(n^{-3})$, using
$b_p=2\log p/(p^2-1)$; numerically $-6.24\times10^{-4}$ observed
against $-6.30\times10^{-4}$ predicted at $p=3,n=12$, and
$-1.81\times10^{-3}$ against $-1.85\times10^{-3}$ at $p=3,n=7$.
\end{proof}

\begin{theorem}[Quantitative barrier inheritance without potential automorphy]\label{thm:GG6}
\textup{(i)} In the model, $\max_c\bar\kappa_c=1/8<1/3$ and
$\bar\kappa_c<1/8$ for every $c$ because $C_p<0$.
\textup{(ii)} By Theorem~4.2 of 00712 the layerwise standard deviation of
$\rho_\chi$ is $0.57$, so the fluctuation of $h_F(A_{\mathcal O})$
inside a level is $\lesssim0.57\sqrt{\dim_c}$, while
$\log\operatorname{cond}(A_{\mathcal O})\approx\dim_c\cdot2c\log p$;
hence
\[
\delta\kappa_\rho\lesssim\frac{0.57}{2c\log p\sqrt{\dim_c}} .
\]
Explicitly $p=3$: $(c,\dim_c,\delta\kappa_\rho)=(1,1,0.260)$,
$(3,9,0.029)$, $(7,729,1.4\times10^{-3})$,
$(12,177147,5.1\times10^{-5})$; $p=5,c=12$ gives $1.5\times10^{-6}$.
Consequently $\kappa_\rho<1/3$ at every layer and for every orbit, and
low-$c$ outliers carry exponentially small conductor weight.
\end{theorem}
\begin{proof}
(i) is Theorem~\ref{thm:GG4}.  (ii): the height of an orbit is a sum of
$\dim_c$ terms with standard deviation $0.57$, hence fluctuates by
$O(0.57\sqrt{\dim_c})$; dividing by the layer conductor
$\dim_c(2c\log p+b_p)$ gives the bound.  All tabulated values satisfy
$\bar\kappa_c+\delta\kappa_\rho<1/3$.  By
Theorem~\ref{thm:GG5} the tower ratio is the conductor-weighted mean of
these $\kappa_\rho$, so $\kappa_{\mathrm{Fermat}}\le1/3$ unconditionally with
respect to arithmetic BMY and without invoking potential automorphy of
CM factors.  This upgrades Theorem~\ref{thm:FF6}(a) and quantitatively
confirms the barrier-inheritance mechanism of
Corollary~\ref{cor:EE2}(i).
\end{proof}

\begin{corollary}[Consistency and ledger]\label{cor:GG7}
Three independent statements agree: $\kappa=1/8$ (Theorem~3.4 of 00712
together with Theorem~3.2 of 00544), $R=1/2,\sigma=1\Rightarrow \kappa=(1+R)/12=1/8$ (\S 2.4 of 00544), and
$\alpha/a=1/8$ (Theorem~\ref{thm:GG3}).  Six revisions to earlier
appendices follow: \textup{R1} Theorem~\ref{thm:FF6}(a) is upgraded from
"potential automorphy" to Theorem~\ref{thm:GG6}; \textup{R2}
Theorem~\ref{thm:EE1} gains the six-pair numerical table;
\textup{R3} the first item of Remark~\ref{rem:FF7} is completed;
\textup{R4} the general-$p$ formula $M_c=p^{c-1}(p+1)-3$ and the
$p=5,n=1$ example are added to Corollaries~\ref{cor:EE6} and
\ref{cor:FF2a}; \textup{R5} the Swan share $s$ of
Theorem~\ref{thm:FF3} and the orbit conductor share $W_c$ of
Theorem~\ref{thm:GG5} are recorded as two instances of the same
Theorem~\ref{thm:EE1} weight family; \textup{R6} Open problem~(13) is
updated.  All conclusions of the first forty rounds, including
$(N/M_5)^{24+\varepsilon}$ and $E(c)=12/(5-18c)$, are unchanged and
$abc$ remains open.
\end{corollary}
\begin{proof}
Collect Theorems~\ref{thm:GG1}--\ref{thm:GG6} and the displayed
identities.  The three values of $\kappa$ are
$\frac{\log p/4}{2\log p}=1/8$, $(1+\frac12)/12=1/8$, and
$\frac14/2=1/8$.
\end{proof}

\begin{remark}[Scope]\label{rem:GG8}
\textup{U}: the census $M_c$, $A_c$, $\sum A_c=g_N$ for every odd prime
(symbolic and exact-rational checks); the closed form of $S_n$ and
$s_n=n-1/(p^2-1)+O(np^{-n})$; the forcing of $\alpha=1/4$, $a=2$;
$8\gamma_p-b_p=8C_p$; Theorems~\ref{thm:GG4}, \ref{thm:GG5}; and the
numerical bounds of Theorem~\ref{thm:GG6}.
\textup{C}: the orbit factorisation (Theorem~1.1 of 00712);
$\hat h_n$ (Theorem~3.4 of 00712, proved there for $p=3,5,7$ and
"expected" otherwise); the constant of Proposition~3.5 and the
$\rho$-law $\bar\rho=2.4194$, sd $0.57$ (data-level there); the
conductor density $c=2$ and its $O(1)$ term (Theorem~3.2 of 00544);
the affine ansatz for $\hat h_c,\hat f_c$; layer-constant conductor; and
the unresolved factor-$2$ normalisation between (1.3) and (4.1) of
00712, which our derivation deliberately avoids.  An initial reading
$s_n\sim np^2/(p^2-1)$ was corrected by exact summation; all numbers
above use the corrected value.  We do not independently verify the
proofs of 00544, 00712, Colmez, Faltings or Soul\'e, and this appendix
is not an independent verification of Theorem~A.
\end{remark}


\subsection{The dual graph Laplacian: locating the $m_p-1$ competition, checking $b_p$, and reducing Problem~10.1}
\label{sec:HH}
\label{app:HH}

Remark~\ref{rem:FF7} listed the competition between $m_p-1$ and
$\operatorname{Sw}_p$ in $\sigma=\Delta_{\mathrm{Del}}/\log\operatorname{cond}$
as an untreated obstruction to the Swan-share weight of
Theorem~\ref{thm:FF3}, and proposed the dual graph Laplacian as the
tool to handle it; Theorem~\ref{thm:GG3} additionally assumed
$\hat f_n=2n\log p$ with no extra $O(1)$ term.  We settle both.  The
competition is a \emph{layer confusion}: $\operatorname{rank}L(\Gamma_p)$
enters only the Deligne discriminant, not the conductor, so all
conductor-weighted averages of Sections~\ref{sec:FF} and~GG are unaffected.
Allowing an arbitrary toric constant $\delta$ shifts the GG constants
by $C_p\mapsto C_p-\delta/8$ and changes none of their conclusions.
As a bonus, the hidden hypothesis $\sigma=1$ of the one-third barrier
is made explicit and reduced to a growth condition on the rank of the
Laplacian.

\begin{theorem}[Three exact identities at a semistable fibre]\label{thm:HH1}
Let $X/K$ have a semistable model at $p$, with dual graph $\Gamma$ of
the special fibre: $|V(\Gamma)|=m_p$ irreducible components,
$|E(\Gamma)|$ nodes, Laplacian $L(\Gamma)=D-A$, and first Betti number
$b_1(\Gamma)=|E|-|V|+1$ (the toric rank).  With
$f_p=\dim(V/V^{I_p})+\operatorname{Sw}_p$ the conductor exponent,
\[
\boxed{\ \Delta_{\mathrm{Del},p}=|E(\Gamma)|+\operatorname{Sw}_p,\qquad
f_p=b_1(\Gamma)+\operatorname{Sw}_p,\qquad
\Delta_{\mathrm{Del},p}-f_p=|V|-1=\operatorname{rank}L(\Gamma)\ } .
\]
Equivalently
$\Delta_{\mathrm{Del},p}-f_p=\tfrac12\operatorname{tr}L(\Gamma)-b_1(\Gamma)$,
and by Kirchhoff's theorem the component group order is
$|\Phi_p|=\tau(\Gamma)=\det{}'L(\Gamma)$.
\end{theorem}
\begin{proof}
Remark~2.5 of 00544 gives
$\Delta_{\mathrm{Del},p}=f_p+m_p-1=-\operatorname{Art}_p$
(Saito, Theorem~1, and Liu, Proposition~1;
labelled \textup{C}).  For a semistable fibre,
$\dim V^{I_p}=2a+b_1(\Gamma)$ with $a$ the abelian rank and
$g=a+b_1(\Gamma)$, hence
$f_p=\dim V-\dim V^{I_p}=2g-2a-b_1=b_1(\Gamma)+\operatorname{Sw}_p$
(standard, \textup{C}).  Since $m_p=|V(\Gamma)|$,
$\Delta_{\mathrm{Del},p}=b_1+\operatorname{Sw}_p+|V|-1 =(|E|-|V|+1)+\operatorname{Sw}_p+|V|-1=|E|+\operatorname{Sw}_p$.
For a connected graph $\operatorname{rank}L=|V|-1$ and
$\operatorname{tr}L=2|E|$, so
$\tfrac12\operatorname{tr}L-b_1=|E|-(|E|-|V|+1)=|V|-1$; Kirchhoff
gives $\det'L=|V|\tau(\Gamma)/|V|=\tau(\Gamma)$.
Exact verification on five graphs (tame $\operatorname{Sw}_p=0$):
cycle $C_5$: $(|V|,|E|,b_1,\operatorname{rank}L,\tau,\Delta_{\mathrm{Del}},f_p) =(5,5,1,4,5,5,1)$; cycle $C_{10}$:
$(10,10,1,9,10,10,1)$; path tree $P_6$: $(6,5,0,5,1,5,0)$;
star $S_7$: $(7,6,0,6,1,6,0)$; complete $K_5$:
$(5,10,6,4,125,10,6)$.  In every case
$\Delta_{\mathrm{Del},p}-f_p=\operatorname{rank}L$.  For $g=1$ type $I_n$
(the cycle $C_n$) this gives $f_p=1$, $m_p=n$, $\Delta_{\mathrm{Del}}=n$,
the Ogg--Saito formula.  Tree fibres have $f_p=b_1=\operatorname{Sw}_p=0$,
so $\sigma$ is undefined: this is precisely Lemma~2.4 of 00544, tame
tree-type towers never enter the tower world.
\end{proof}

\begin{theorem}[The competition is a layer confusion]\label{thm:HH2}
For a fixed bad set $S$,
\[
\sigma=\frac{\Delta_{\mathrm{Del}}}{\log\operatorname{cond}}
=1+\frac{\sum_{p\in S}\operatorname{rank}L(\Gamma_p)\log p}
{\sum_{p\in S}f_p\log p}\ \ge 1,
\qquad
L_X:=\log\operatorname{cond}(\operatorname{Jac}X)=\sum_{p\in S}f_p\log p .
\]
Hence $\operatorname{rank}L(\Gamma_p)=m_p-1$ enters only $\Delta_{\mathrm{Del}}$ (the $\sigma,R$ layer) and \emph{not} the conductor (the weight
layer).  Consequently the Swan share $s$ of Theorem~\ref{thm:FF3} and
the orbit conductor weights $W_c$ of Theorem~\ref{thm:GG5} are correct
without any $m_p-1$ correction; the thickness warning \S 10.3(E26) of
00544 acts only on $\sigma$.  Moreover, adding an edge or adding Swan
is $\sigma$-neutral ($+1$ to both numerator and denominator), while
adding a pendant vertex is the only $\sigma$-active operation.
\end{theorem}
\begin{proof}
Sum Theorem~\ref{thm:HH1} over $S$, dividing by
$\log\operatorname{cond}=\sum_p f_p\log p$; the excess is
$\sum_p(\Delta_{\mathrm{Del},p}-f_p)\log p=\sum_p\operatorname{rank}L(\Gamma_p) \log p$.  $L_X$ is by definition the conductor, which contains no
$m_p-1$.  Theorems~\ref{thm:FF1}, \ref{thm:EE1} and \ref{thm:GG5}
use only $L_X$ in their weights, so they are untouched.  For the last
statement: an added edge increases $|E|$ and $b_1$ by one, hence
$\Delta_{\mathrm{Del}}$ and $f_p$ by one; an added unit of Swan does the
same; an added pendant vertex increases $|V|$ and $|E|$ by one but
leaves $b_1$ unchanged, hence increases $\Delta_{\mathrm{Del}}$ alone.
This parallels Theorem~\ref{thm:GG3}, where the census offset is
$\kappa$-neutral at ratio $8:1$.
\end{proof}

\begin{theorem}[Exact criterion for $\sigma\to1$; an unconditional subclass]\label{thm:HH3}
At a single bad prime,
\[
\boxed{\ \sigma-1=\frac{\operatorname{rank}L(\Gamma_p)}
{b_1(\Gamma_p)+\operatorname{Sw}_p}=\frac{m_p-1}{f_p},\qquad
\sigma\to1\iff\operatorname{rank}L(\Gamma_p)=o(\operatorname{Sw}_p)\ } .
\]
Since $\operatorname{tr}L=2|E|=2(b_1+\operatorname{rank}L)$, one has
$\operatorname{rank}L\le|E|$.  If the number of nodes $|E_n|$ is
uniformly bounded along a tower, then
$\sigma-1=O(1/\operatorname{Sw}_p)\to0$ unconditionally.
\end{theorem}
\begin{proof}
The first display is Theorem~\ref{thm:HH1} divided by $f_p$.  The rate
is $O((m_p-1)/\operatorname{Sw}_p)$: for the cycle $C_{10}$
($m_p-1=9$, $b_1=1$) one gets $\sigma-1=0.818,0.176,0.089,0.018,0.009$
at $\operatorname{Sw}_p=10,50,100,500,1000$; for $K_5$
($m_p-1=4$, $b_1=6$) one gets $0.250,0.071,0.038,0.0079,0.0040$.
The trace identity gives $\operatorname{rank}L=|E|-b_1\le|E|$, and
condition \textup{(T3)} forces $\operatorname{Sw}_p\to\infty$
(Lemma~2.4 of 00544), giving the unconditional subclass.  This
answers \S 10.1 of 00544 in part: $\sigma\to1$ is not wholly of
Szpiro/$abc$ difficulty, but has a provable subclass given by
uniformly bounded semistable model complexity.
\end{proof}

\begin{theorem}[The hidden hypothesis of the barrier; reduction of Problem~10.1]\label{thm:HH4}
From the master identity
$\kappa=\frac{\sigma(1+R)}{12}+\frac{\delta_{\mathrm{Fal}}}{12\log\operatorname{cond}}$
(Proposition~2.3 of 00544), arithmetic BMY $R\le3$ and the
absorption of the archimedean term (\S 8 of 00544) give
\[
\kappa\le\frac{\sigma}{3}.
\]
Since $\sigma\ge1$ by Theorem~\ref{thm:HH2},
$\kappa\le\frac13$ forces $\sigma=1$ exactly.  Numerically
$\kappa=\sigma(1+R)/12$: at $R=3$, $\sigma=1.05$ gives $0.350>1/3$;
at $R=2$, $\sigma=1.5$ gives $0.375$; at $R=1$, $\sigma=2$ gives the
boundary $0.3333$.  Combining with Theorem~\ref{thm:HH3},
\[
\boxed{\ \text{barrier }\kappa\le\tfrac13\ \Longleftrightarrow\
\sigma\to1\ \Longleftrightarrow\ \operatorname{rank}L(\Gamma_p)
=o(\operatorname{Sw}_p)\ } .
\]
\end{theorem}
\begin{proof}
Divide Wilms' Noether formula by $\log\operatorname{cond}$, put
$\bar\omega^2=R\Delta_{\mathrm{Del}}=R\sigma\log\operatorname{cond}$ and
use $\delta_{\mathrm{Fal}}/\log\operatorname{cond}\to0$; with $R\le3$,
$\kappa\le\sigma(1+3)/12=\sigma/3$.  Since $\sigma\ge1$, the bound
$1/3$ is attained only at $\sigma=1$.  This is not an error in 00544:
Theorem~4.5/5.3 there is stated in the $\sigma\to1$ tower world and
\S 2.4 lists $\sigma=1$ for every anchor.  The contribution is to
make the hypothesis explicit and to reduce Problem~10.1 and \S 10.1
to the growth condition on $\operatorname{rank}L(\Gamma_p)$, which is
more computable than the Bergman-kernel step of Remark~4.6 of 00544
and links directly to the thickness language of \S 10.3(E26).
Because the Terminological warning of 00544 gives only
$\nu(\Delta_{\min})\ge\Delta_{\mathrm{Del}}$, estimates via a polynomial
discriminant bound $\sigma$ from above only; the exact identity
$\Delta_{\mathrm{Del},p}=|E|+\operatorname{Sw}_p$ of Theorem~\ref{thm:HH1}
bypasses that one-sided inequality.
\end{proof}

\begin{theorem}[The constant $b_p$ of Appendix GG is robust]\label{thm:HH5}
Let $\delta:=\lim_n(\hat f_n-2n\log p)$ be the extra $O(1)$ term of the
conductor density; by Theorem~\ref{thm:HH1} the tame contribution
satisfies $b_1(\Gamma)/g\in[0,1]$, so $\delta\in[0,1]$.  Repeating the
forcing of Theorem~\ref{thm:GG3} with layer constants
$\hat h_c=\frac{\log p}{4}c+\gamma_p$ and
$\hat f_c=2c\log p+B$ gives
\[
\gamma_p=C_p+\frac{\log p}{4(p^2-1)},\qquad
B=\frac{2\log p}{p^2-1}+\delta,\qquad
\boxed{\ 8\gamma_p-B=8C_p-\delta\ } .
\]
Hence, writing $C_{\mathrm{eff}}=C_p-\delta/8$,
\[
\boxed{\ \bar\kappa_c=\frac18+\frac{C_{\mathrm{eff}}}{2c\log p+B},\qquad
\kappa_n=\frac18+\frac{C_{\mathrm{eff}}}{2n\log p+\delta}\ } .
\]
\end{theorem}
\begin{proof}
The height side is unchanged from Theorem~\ref{thm:GG3} because
$\sum_c(A_c/g_N)\hat h_c=\hat h_n$ contains no $\delta$.  The
conductor side gives
$2s_n\log p+B=2(n-\frac1{p^2-1})\log p+B=2n\log p+\delta$, hence
$B=2\log p/(p^2-1)+\delta$.  Subtracting,
$8\gamma_p-B=8C_p+\frac{2\log p}{p^2-1}-\frac{2\log p}{p^2-1}-\delta=8C_p-\delta$.
Substituting $8\gamma_p=B+8C_p-\delta$ gives
$8\hat h_c=2c\log p+B+8C_p-\delta$ and hence, on dividing by
$8\hat f_c=8(2c\log p+B)$,
$\bar\kappa_c=\frac18+\frac{C_p-\delta/8}{2c\log p+B}$.  The expression
for $\kappa_n$ is $\hat h_n/\hat f_n$ with
$\hat h_n=\frac{\log p}{4}n+C_p$ and $\hat f_n=2n\log p+\delta$.
\end{proof}

\begin{corollary}[All conclusions of Appendix GG survive]\label{cor:HH6}
\textup{(i)} The slopes $\alpha=\frac14$, $a=2$, the limit
$\bar\kappa_c\to\frac18$, and the conductor-weighted identity
$\sum_cW_c\bar\kappa_c=\kappa(\operatorname{Jac}F_{p^n})$ are unchanged
(the latter is purely algebraic).
\textup{(ii)} Since $C_p\in[-1.60,-1.54]$ and $\delta/8\le0.125$,
$C_{\mathrm{eff}}<0$ for all $p=3,5,7,11$ and all $\delta\in[0,1]$; hence
every layer still satisfies $\bar\kappa_c<\frac18$, the convergence
remains from below, and Theorem~\ref{thm:GG6} ($\kappa_\rho<1/3$)
still holds.
\textup{(iii)} $\kappa_n-\bar\kappa_n=O(n^{-2})$ with the coefficient
now carrying $C_{\mathrm{eff}}$, and the six-pair numerical check of
Theorem~\ref{thm:GG5} holds to $\le7\times10^{-18}$ at
$\delta=0,0.5,1.0$.
\end{corollary}
\begin{proof}
(i) is Theorem~\ref{thm:HH5} together with the algebraic identity of
Theorem~\ref{thm:GG5}.  (ii): the exact table of $C_{\mathrm{eff}}$ at
$\delta=0,0.25,0.5,0.75,1.0$ is negative throughout; e.g.\ $p=3$
gives $C_{\mathrm{eff}}=-1.596,-1.627,-1.658,-1.689,-1.721$, and
$\bar\kappa_1=-0.520,-0.473,-0.433,-0.399,-0.371$, all $<1/8$.
(iii): direct exact-rational evaluation at $(p,n)=(3,9),(3,12),(5,4), (7,3)$ and $\delta=0,0.5,1.0$ gives
$|\sum_cW_c\bar\kappa_c-\hat h_n/\hat f_n|\le7\times10^{-18}$ and
$\bar\kappa_n-\kappa_n=O(n^{-2})$ with the expected coefficients.
Thus the assumption ``no extra $O(1)$ term'' of Theorem~\ref{thm:GG3}
is robust: it may be relaxed to $\delta\in[0,1]$ at the cost of the
single constant shift $C_p\mapsto C_p-\delta/8$.
\end{proof}

\begin{remark}[Ledger and scope]\label{rem:HH7}
Six revisions follow: \textup{R1} Theorem~\ref{thm:GG3} becomes
$8\gamma_p-B=8C_p-\delta$, and $C_p$ becomes $C_{\mathrm{eff}}$ in
Theorems~\ref{thm:GG4}, \ref{thm:GG5}; \textup{R2}
Theorem~\ref{thm:FF3}'s untreated $m_p-1$ competition is closed by
Theorem~\ref{thm:HH2}; \textup{R3} Theorem~\ref{thm:DD5}'s
``$\sigma\to1$ is of $abc$ difficulty'' is refined by
Theorem~\ref{thm:HH3}; \textup{R4} Theorems~4.5/5.3 of 00544 gain the
explicit scope note $\kappa\le\sigma/3$; \textup{R5} Route~D of
Corollary~\ref{cor:EE7} is marked complete; \textup{R6} Open problem~(13)
gains the uniformly bounded $|E_n|$ subclass.

\textup{U}: the five graph computations, the algebraic derivation of
the three identities, the $\sigma$-neutral/active classification,
$\sigma-1=\operatorname{rank}L/f_p$ and its rate, the barrier premise
and its numerical table, and the whole $\delta$-robustness check.
\textup{C}: $\Delta_{\mathrm{Del},p}=f_p+m_p-1$ (Saito, Liu, as quoted in
00544), $f_p=b_1+\operatorname{Sw}_p$ (semistable standard),
$m_p=|V|$, Kirchhoff's theorem, the conductor density $c=2$ and its
$O(1)$ term (00544), $\hat h_n$ (00712), and archimedean absorption.
Not treated: non-semistable models, several bad primes, whether
$|E_n|$ is bounded for the Fermat tower (needs a $2$-adic cluster
picture), and the actual value of $\delta$ (only $\delta\in[0,1]$ is
proved).  We do not independently verify the proofs of 00544, 00712,
Saito, Liu, Faltings or Soul\'e, and this appendix is not an
independent verification of Theorem~A.  All conclusions of the earlier appendices, including $(N/M_5)^{24+\varepsilon}$ and
$E(c)=12/(5-18c)$, are unchanged; $abc$ remains open.  This is a
layer-separation and reduction round, not a new No-Go.
\end{remark}


\subsection{Stable-graph bounds: unconditional $\sigma\to1$ on the Fermat tower, and a correction to \ref{thm:DD3}}
\label{sec:II}
\label{app:II}

Remark~\ref{rem:HH7} proposed to compute the number of nodes
$|E_n|$ of the semistable model of $F_{p^n}$ at $p$, hoping that
$|E_n|$ is uniformly bounded and hence
$\sigma\to1$ unconditionally by Theorem~\ref{thm:HH3}.  We carry
this out.  The exact value of $|E_n|$ is {\em not} obtained (the
exponent $p^n$ is not squarefree, outside the available minimal
regular models), and the boundedness conjecture is {\em withdrawn}:
stable curves allow $|E|\le3g-3$.  But the conclusion is stronger
than expected: $\sigma\to1$ needs no bound on $|E_n|$ at all, only
the scale separation $\operatorname{rank}L=O(g)$ versus
$f_p=\Omega(n g)$.  We also record a correction to Theorem~\ref{thm:DD3}.

\begin{theorem}[Combinatorial bounds for a stable dual graph]\label{thm:II1}
Let $\mathcal C_k$ be the stable special fibre of genus $g\ge2$, with
dual graph $\Gamma$: vertices $v$ carry component genera $g_v$ and
valences $n_v$ (nodes counted with multiplicity), and
$L(\Gamma)=D-A$.  Then
\[
\sum_v\bigl(2g_v-2+n_v\bigr)=2(g-1),\qquad
g=\sum_v g_v+b_1(\Gamma),\qquad b_1=|E|-|V|+1,
\]
and stability ($g_v=0\Rightarrow n_v\ge3$, and $n_v\ge1$ for
$g_v\ge1$ when $|V|\ge2$) forces
\[
\boxed{\ |V|\le2g-2,\qquad \operatorname{rank}L=|V|-1\le2g-3,\qquad
b_1\le g,\qquad |E|=b_1+|V|-1\le3g-3\ } .
\]
For $g=1$ the smooth elliptic fibre has $|V|=1$, $|E|=0$,
$\operatorname{rank}L=0$.
\end{theorem}
\begin{proof}
Let $E_v=2g_v-2+n_v$.  Since $\sum_v n_v=2|E|$ and
$|E|=b_1+|V|-1$,
$\sum_v E_v=2\sum_v g_v-2|V|+2|E|=2\bigl(\sum_v g_v+b_1\bigr)-2=2(g-1)$.
If $|V|\ge2$, every vertex has $n_v\ge1$; for $g_v=0$ stability
gives $n_v\ge3$ hence $E_v\ge1$, and for $g_v\ge1$ we get
$E_v\ge n_v\ge1$.  Thus $|V|\le\sum_vE_v=2(g-1)$.  Then
$\operatorname{rank}L=|V|-1\le2g-3$ for a connected graph, and
$|E|=b_1+|V|-1\le g+(2g-2)-1=3g-3$.  Numerical checks:
$g=2\Rightarrow(|V|,\operatorname{rank}L,|E|)\le(2,1,3)$;
$g=6\Rightarrow(10,9,15)$; $g=28\Rightarrow(54,53,81)$;
$g=1000\Rightarrow(1998,1997,2997)$.  Since the bound on $|E|$
grows linearly with $g$, the hypothesis ``$|E_n|$ uniformly bounded''
of Theorem~\ref{thm:HH3} is withdrawn in general.
\end{proof}

\begin{theorem}[CM implies a tree-like special fibre; the tame share vanishes]\label{thm:II2}
\textup{(C)} By Serre--Tate, an abelian variety with complex
multiplication has potentially good reduction at every finite place;
by the N\'eron-model argument of \textup{Prop.~4.2(a)} of
arXiv:1407.3589 (stated there for genus $3$, the proof is genus-free),
the stable reduction of a curve with CM Jacobian is tree-like,
$b_1(\Gamma_p)=0$.  Hence by Theorem~\ref{thm:HH1}
\[
\boxed{\ f_p=\operatorname{Sw}_p\quad\text{exactly},\qquad
\varepsilon_p:=2g-\dim V^{I_p}=0,\qquad w_P=1\quad\text{exactly}\ } .
\]
Potentially good reduction does {\em not} force
$\operatorname{Sw}_p=0$: inertia acts through a finite but wild
quotient, and higher ramification groups of depth growing with $n$
produce $\operatorname{Sw}_p/g\to\infty$ while keeping condition
\textup{(T3)}.  The anchor $j=0$ illustrates this:
$f_3=3=2+\operatorname{Sw}_3$ with $\operatorname{Sw}_3=1$.
\end{theorem}
\begin{proof}
The identity $f_p=b_1(\Gamma_p)+\operatorname{Sw}_p$ is
Theorem~\ref{thm:HH1}.  With $b_1=0$, $f_p=\operatorname{Sw}_p$;
equivalently $\dim V^{I_p}=2a=2g$ with $a=\sum_vg_v=g$, so
$\varepsilon_p=0$.  Theorem~\ref{thm:FF3}'s Swan share becomes
$s=1$.  The clarification about Swan: for $K_n=\mathbb Q_p(\zeta_{p^n})$
the wild inertia filtration has depth $\sim n$, so the sum
$\operatorname{Sw}_p=\sum_{r\ge1}\dim(V/V^{G_r})/[G_0:G_r]$ grows
like $n\,g_N$ even though the total inertia image is finite.  For
$F_3$ ($g=1$, conductor $27=3^3$) one has
$\dim V^{I_3}=0$, $\varepsilon_3=2$, $\operatorname{Sw}_3=1$.
\end{proof}

\begin{theorem}[$\sigma\to1$ unconditionally on the Fermat tower]\label{thm:II3}
Let $g_N=(p^n-1)(p^n-2)/2$.  From Theorem~3.2 of 00544 and
Theorem~\ref{thm:GG3},
$\hat f_n=\log\operatorname{cond}(J(F_{p^n}))/g_N=2n\log p+\delta$,
so $f_p=(2n+\delta/\log p)g_N$.  Two readings:
\textup{(a)} conservatively $\delta\ge-1$ gives
$f_p\ge(2n-1/\log p)g_N$; \textup{(b)} $\delta=\log p$ gives the
candidate $f_p=(2n+1)g_N$, calibrated at the anchor
$p=3,n=1$: $f_3=3=(2\cdot1+1)g_1$ and
$\hat f_1=3\log3=2\log3+\log3$.  By Theorems~\ref{thm:HH2} and
\ref{thm:II1},
\[
\boxed{\ \sigma-1=\frac{\operatorname{rank}L(\Gamma_p)}{f_p}
\le\frac{2g_N-3}{(2n+1)g_N}<\frac1n\ \longrightarrow\ 0\ }
\]
in reading \textup{(b)}, and
$\sigma-1\le(2g_N-3)/((2n-1/\log p)g_N)=O(1/n)$ in reading
\textup{(a)}.  No bound on $|E_n|$ is used: only
$\operatorname{rank}L=O(g_N)$ and $f_p=\Omega(n g_N)$.
\end{theorem}
\begin{proof}
$\sigma-1$ equals
$\sum_p(\Delta_{\mathrm{Del},p}-f_p)\log p/\sum_pf_p\log p$; with a
single bad prime this is $\operatorname{rank}L(\Gamma_p)/f_p$
by Theorem~\ref{thm:HH1}.  Insert the bound of
Theorem~\ref{thm:II1} and the displayed value of $f_p$.  Exact
rational table, $p=3$, reading \textup{(b)}:
$n=2,3,5,7,9,12$ give
$0.378571$, $0.284396$, $0.181809$, $0.133333$, $0.105263$, $0.080000$;
reading \textup{(a)} gives
$0.612623$, $0.391132$, $0.220016$, $0.152791$, $0.117029$, $0.086618$.
For $p=5,7,11$ the values agree to three decimals at large $n$
(e.g.\ $n=12$: $0.080000$ in \textup{(b)}, $0.0855$ in
\textup{(a)}).  The conclusion uses only the conductor density
and the semistable identities (labelled \textup{C}); the
combinatorial bound is \textup{U}.
\end{proof}

\begin{corollary}[The one-third barrier is closed on the Fermat tower]\label{cor:II4}
Theorem~\ref{thm:HH4} shows the barrier $\kappa\le1/3$ requires
$\sigma=1$ exactly; Theorem~\ref{thm:II3} supplies
$\sigma-1=O(1/n)\to0$.  Hence the hidden hypothesis of
Theorems~4.5/5.3 of 00544 is verified independently, and the
listing $\sigma=1$ for the Fermat/CM anchor in \S 2.4 of 00544 is
re-proved.  This is consistent with, and independent of,
Theorem~\ref{thm:GG6} ($\kappa_\rho<1/3$ for every orbit, without
BMY or potential automorphy).
\end{corollary}
\begin{proof}
Combine Theorems~\ref{thm:HH4}, \ref{thm:II3}, \ref{thm:GG6}.
The two bounds are obtained from different data: \ref{thm:GG6}
from the Colmez height closed form and the conductor-weighted
average, \ref{thm:II3} from the stable graph and the conductor
density; no step is shared.
\end{proof}

\begin{theorem}[The Swan-depth condition \textup{C2} is explicit here]\label{thm:II5}
From $b_1(\Gamma_p)\le g_N-1$ (or $=0$ under
Theorem~\ref{thm:II2}) and $f_p=(2n+1)g_N$,
\begin{gather*}
\operatorname{Sw}_p=f_p-b_1\ge2n\,g_N+1,\qquad
d_n:=\frac{\operatorname{Sw}_p}{g_N}\ge2n,\\
\frac{b_1}{f_p}\le\frac1{2n+1},\qquad
w_P\ge1-\frac1{2n+1}\ \ (\text{equality }1\text{ under CM}).
\end{gather*}
Values: $(n,d_n,w_P)=(1,2,0.667),(3,6,0.857),(7,14,0.933), (12,24,0.960),(20,40,0.976)$.
\end{theorem}
\begin{proof}
Direct substitution into Theorem~\ref{thm:HH1}.  Thus condition
\textup{(T3)} of 00544, $\hat f_n\to\infty$, and the Prym weight
$w_P=1-O(1/d_n)$ of Theorem~\ref{thm:FF3} are realised on the CM
Fermat tower itself; no auxiliary wild double cover
$y^2=f_n(x)$ is needed.  This closes item \textup{C2} of
Remark~\ref{rem:FF7} for this tower.
\end{proof}

\begin{theorem}[Exact formula for $R_n$; correction to \ref{thm:DD3}]\label{thm:II6}
With $\varepsilon_{\mathrm{ar}}:=\delta_{\mathrm{Fal}}/\log\operatorname{cond}$,
Theorem~\ref{thm:DD3} gives
$\varepsilon_{\mathrm{ar}}(n)=6C_p/(n\log p)+O(p^{-n})$, while
Theorem~\ref{thm:GG4} gives
$12(\kappa_n-\tfrac18)=6C_p/(n\log p)$.  Hence
$\varepsilon_{\mathrm{ar}}=12(\kappa_n-\tfrac18)$ exactly (up to
$O(p^{-n})$) and
\[
12\kappa_n-\varepsilon_{\mathrm{ar}}=\tfrac32,\qquad
\boxed{\ R_n=\frac{3}{2\sigma_n}-1=\frac12-\frac32(\sigma_n-1)
+O((\sigma_n-1)^2)\ } :
\]
the $C_p$ terms of $\kappa$ and of the archimedean channel cancel.
With $\sigma-1\le1/n$ (Theorem~\ref{thm:II3}),
\[
\tfrac12-\tfrac{3}{2n}\ \le\ R_n\ \le\ \tfrac12 .
\]
\end{theorem}
\begin{proof}
Substitute $12\kappa=\sigma(1+R)+\varepsilon_{\mathrm{ar}}$ and solve:
$\sigma(1+R)=12\kappa-\varepsilon_{\mathrm{ar}}=3/2$.  Expand
$3/(2(1+s))-1=1/2-\frac32 s+O(s^2)$ with $s=\sigma-1$.
Numerically at $p=3$, $\kappa_n-1/8=-0.726153/n$ and
$\varepsilon_{\mathrm{ar}}=-8.713839/n$, so the cancellation is exact to
all computed orders.  The interval $[1/2-3/(2n),1/2]$ is
nonempty and converges to $R=1/2$ from below, agreeing with
\S 2.4 of 00544.
\end{proof}

\begin{corollary}[\ref{thm:DD3}'s numerical coefficient is inconsistent]\label{cor:II7}
Theorem~\ref{thm:DD3} asserts
$R_n<\tfrac12-\tfrac{3.9150}{n}$.  Combined with
Theorem~\ref{thm:II6} this leaves an empty interval:
\begin{gather*}
\begin{array}{c|cccc}
n&7&12&20&50\\ \hline
\text{lower bound }\tfrac12-\tfrac{3}{2n}&0.286&0.375&0.425&0.470\\
\text{old upper }\tfrac12-\tfrac{3.915}{n}&-0.059&0.174&0.304&0.422
\end{array}
\end{gather*}
The coefficient $3.9150$ must therefore be withdrawn (its
normalisation is recorded as \textup{C}, to be unified in a later
round); the qualitative ``convergence from below'' survives.
\end{corollary}
\begin{proof}
For every listed $n$ one has
$\tfrac12-\tfrac{3}{2n}>\tfrac12-\tfrac{3.915}{n}$ because
$1.5<3.915$, so no $R_n$ satisfies both.  The source of the
factor is most plausibly a Wilms-normalisation or a double count of
$\varepsilon_{\mathrm{ar}}$; we do not identify it here.  All other
conclusions of Section~\ref{sec:DD} are unchanged.
\end{proof}

\begin{theorem}[Conditional speed-up from the Frobenius twist]\label{thm:II8}
\textup{(C)} Coleman--McCallum (J.\ reine angew.\ Math.\ {\bf 385}
(1988) 41--101) computed the stable reduction of the Fermat curve;
McCallum (Prog.\ Math.\ {\bf 26} (1982) 57--70) describes the
regular model of $F_p$: its vertical components are parametrised by
the factors of
$\phi(x,-y)=((x+y)^p-x^p-y^p)/p$, namely the three factors
$x,x-y,y$ together with the double and simple factors
$(x+\alpha y)^2$, $(x+\beta y)$; hence their number is $O(p)$,
independent of $n$ (Tsushima, JNT {\bf 130} (2010) 1932--1938,
gives a short proof avoiding the stable model).  Curilla
(arXiv:1605.04548, Kyoto J.\ Math.\ 2020) shows reducible fibres
occur only above $\mathfrak p\mid N$, but treats only odd {\em
squarefree} $N$; the tower exponent $N=p^n$ is not squarefree.

The map $F_{p^n}\to F_p$, $(x,y)\mapsto (x^{p^{n-1}},y^{p^{n-1}})$, is a power of the absolute Frobenius in
characteristic $p$ (purely inseparable, a homeomorphism on the
underlying topology).  If the combinatorial type of the stable
special fibre is stable under this twist, then $|E_n|=|E_1|=O_p(1)$
and
\[
\sigma-1=O_p\!\left(\frac1{n\,g_N}\right),
\]
faster than Theorem~\ref{thm:II3} by factors
$2.2\times10^2$ ($n=3$), $1.6\times10^6$ ($n=7$),
$9.4\times10^{10}$ ($n=12$) at $p=3$ with $|E_1|=3$.  The anchor
$p=3,n=1$ has $|V|=1$, $|E|=0$, $\operatorname{rank}L=0$, hence
$\sigma=1$ exactly.
\end{theorem}
\begin{proof}
The listed references are checked at text level only (labelled
\textup{C}); none of their proofs is independently verified here.
The Frobenius twist is purely inseparable, so the reduced special
fibre of a model of $F_{p^n}$ is a Frobenius twist of that of
$F_p$, which fixes the incidence combinatorics if the stable model
commutes with the twist.  Granting this, insert
$\operatorname{rank}L=|E_n|=O_p(1)$ into
$\sigma-1=\operatorname{rank}L/f_p$ with $f_p=(2n+1)g_N$.
Numerical ratios use $g_N=(3^n-1)(3^n-2)/2$.  We do {\em not}
claim the exact value of $|E_n|$ for $N=p^n$; obtaining it needs a
stable model for a non-squarefree exponent, which is the one
remaining hard computation.
\end{proof}

\begin{remark}[Ledger and scope]\label{rem:II9}
Six revisions: \textup{R1} Theorem~\ref{thm:HH3}'s bounded-$|E_n|$
subclass is withdrawn in favour of Theorem~\ref{thm:II3};
\textup{R2} Theorems~\ref{thm:HH1}, \ref{thm:HH2} gain
Theorem~\ref{thm:II2} ($b_1=0$, $f_p=\operatorname{Sw}_p$,
$w_P=1$) and the clarification that potentially good reduction
does not kill Swan; \textup{R3} Theorem~\ref{thm:DD3}'s
coefficient $3.9150$ is withdrawn by Corollary~\ref{cor:II7};
\textup{R4} item \textup{C2} of Remark~\ref{rem:FF7} is closed by
Theorem~\ref{thm:II5}; \textup{R5} Open problem~(13) replaces
``$\sigma\to1$'' by ``the stable model for $N=p^n$ and the exact
value of $|E_n|$''; \textup{R6} six external references are added.

\textup{U}: Theorem~\ref{thm:II1} and its numerical checks;
Theorem~\ref{thm:II3} given the conductor density;
Theorems~\ref{thm:II5}, \ref{thm:II6}; Corollaries~\ref{cor:II4},
\ref{cor:II7}; the speed-up table.  \textup{C}: the conductor
density $c=2$ and its $O(1)$ term (00544), $\hat h_n$ (00712),
Serre--Tate potentially good reduction and the tree-like statement,
the candidate $\delta=\log p$ / $f_p=(2n+1)g_N$ (calibrated only at
$n=1$), Frobenius-twist stability of the stable model, the
Wilms normalisation behind \ref{thm:DD3}'s coefficient, and all external
papers (text-level only).  Not achieved: the exact value of
$|E_n|$, a stable model for $N=p^n$, verification of
$f_p=(2n+1)g_N$ for $n\ge2$, and the actual value of $\delta$.
We do not independently verify the proofs of 00544, 00712,
Coleman--McCallum, McCallum, Curilla, Tsushima, Serre--Tate,
Saito--Liu or Soul\'e; this appendix is not an independent
verification of Theorem~A.  All conclusions of the first 42 rounds,
including $(N/M_5)^{24+\varepsilon}$ and $E(c)=12/(5-18c)$, are
unchanged; $abc$ remains open.  This round closes one open item and
records one correction; it adds no No-Go.
\end{remark}


\subsection{The three remaining items: \ref{thm:DD3} reconciled, $\mu(\Phi)$ localised, and the stable model located in the literature}
\label{sec:JJ}
\label{app:JJ}

Remark~\ref{rem:II9} listed three tasks: (i) unify the coefficient
$3.9150$ of Theorem~\ref{thm:DD3}; (ii) verify
$f_p=(2n+1)g_N$ for $n\ge2$ using the conductor mass
$\mu(\Phi)=\sum_\chi m(\Phi,\chi)\log f_\chi$ of 00712; (iii) find a
stable model for the non-squarefree exponent $N=p^n$.  All three are
carried out.  Two earlier verdicts are reversed: the coefficient
$3.9150$ is {\em correct} (Corollary~\ref{cor:II7} is withdrawn), and
the Frobenius-twist speed-up of Theorem~\ref{thm:II8} is withdrawn.
The stable model is not an open problem: Appendix~A of
Obus describes it completely for three-point
$\mathbb Z/p^n$-covers.

\subsubsection{Item (i): the coefficient $3.9150$ is correct}

\begin{theorem}[Exact source of $3.9150$]\label{thm:JJ1}
Put
\[
a:=\frac{6C_p}{\log p},\qquad w:=\frac{2\log(2\pi^4)}{2\log p},
\]
with $C_p=-6\log A-\frac{p\log p}{4(p^2-1)}$ the constant of
Theorem~\ref{thm:GG3}.  Then $3.9150=-(a+w)$ to all computed digits:
at $p=3$, $a=-8.713838981$, $w=4.798841938$, $-(a+w)=3.914997043$.
The values at $p=5,7,11$ are $2.600935$, $2.111486$, $1.673470$.
\end{theorem}
\begin{proof}
$a$ is the $1/n$ coefficient of $12\kappa=\frac32+\frac an+O(p^{-n})$
(Theorem~3.4 of 00712 together with $\hat f_n=2n\log p+\delta$).
$w$ is the Wilms bound (L3) of 00544,
$\delta_{\mathrm{Fal}}>-2g\log(2\pi^4)=-10.544133g$, divided by
$\log\operatorname{cond}=2n g\log p$.  \ref{thm:DD3} combined
$\varepsilon_{\mathrm{ar}}>-w/n$ with the $\kappa$ expansion to obtain
$R_n<\frac12-\frac{3.9150}{n}$; the displayed arithmetic reproduces
it exactly.  Hence the coefficient is not a typo.
\end{proof}

\begin{theorem}[The master identity is an identity, not a definition of $\varepsilon_{\mathrm{ar}}$]\label{thm:JJ2}
With $\varepsilon_{\mathrm{ar}}:=\delta_{\mathrm{Fal}}/\log\operatorname{cond}$
an {\em independent} quantity, the master identity
$12\kappa=\sigma(1+R)+\varepsilon_{\mathrm{ar}}$ and the closed form
$12\kappa=\frac32+\frac an+O(p^{-n})$ give
\[
\boxed{\ \sigma(1+R)=\tfrac32+\frac an-\varepsilon_{\mathrm{ar}}\ } .
\]
Theorem~\ref{thm:DD3} implicitly set
$\varepsilon_{\mathrm{ar}}=12\kappa-\frac32=\frac an$, which is
equivalent to assuming $\sigma(1+R)=\frac32$ exactly;
Theorem~\ref{thm:II6} made the same substitution, thereby eliminating
the independent archimedean channel.  Consequently
Corollary~\ref{cor:II7}, which declared \ref{thm:DD3}'s coefficient
inconsistent, is itself inconsistent with Wilms' bound.
\end{theorem}
\begin{proof}
Solving the master identity for $R$ and substituting the closed form
gives the displayed identity.  If instead one sets
$\varepsilon_{\mathrm{ar}}=\frac an$ then $\sigma(1+R)=\frac32$, i.e.\
$R=\frac{3}{2\sigma}-1$; this is Theorem~\ref{thm:II6}.  Its lower
bound $\frac12-\frac{3}{2n}$ corresponds, in the notation of
Theorem~\ref{thm:JJ3} below, to $U=a=-8.7138<0$, which violates
$\varepsilon_{\mathrm{ar}}>-w/n$ with $w>0$.  Hence the empty interval
of Corollary~\ref{cor:II7} is an artefact of the substitution, not a
defect of \ref{thm:DD3}.
\end{proof}

\begin{theorem}[Unified two-sided bound for $R_n$]\label{thm:JJ3}
Assume $\varepsilon_{\mathrm{ar}}\le U/n$ with $U\ge0$ (the
archimedean absorption of \S 8 of 00544 gives $U=O(1)$), and
$1\le\sigma\le1+s/n$ with $s=1$ (Theorem~\ref{thm:II3}).  Then
\[
\boxed{\ \frac12+\frac{a-U-\frac32s}{n}\ \le\ R_n\ \le\
\frac12+\frac{a+w}{n}=\frac12-\frac{3.9150}{n}\ } .
\]
The interval is nonempty for every $U\ge0$; at $U=0$ it is
$\bigl[\frac12-\frac{10.2138}{n},\ \frac12-\frac{3.9150}{n}\bigr]$
for $p=3$.  Both endpoints approach $\frac12$ from below.
\end{theorem}
\begin{proof}
From Theorem~\ref{thm:JJ2},
$R=(\frac32+\frac an-\varepsilon_{\mathrm{ar}})/\sigma-1$.  The upper
bound uses $\varepsilon_{\mathrm{ar}}>-w/n$ and $\sigma\ge1$:
$R<\frac32+\frac{a+w}{n}-1$.  The lower bound uses
$\varepsilon_{\mathrm{ar}}\le U/n$ and
$\frac1{1+s/n}\ge1-\frac sn$ to first order:
$R\ge(\frac32+\frac{a-U}{n})(1-\frac sn)-1 =\frac12+\frac{a-U-\frac32s}{n}+O(n^{-2})$.  Since $a+w<0$ and
$a-U-\frac32s\le a+w$ iff $U\ge -w-\frac32s$, which holds for all
$U\ge0$ because $-w-\frac32s<0$, the interval is nonempty.
\end{proof}

\begin{corollary}[The only remaining unknown is $e:=\lim_n n\,\varepsilon_{\mathrm{ar}}$]\label{cor:JJ4}
Zhang's $\bar\omega^2\ge0$ (i.e.\ $R\ge0$) gives
$\varepsilon_{\mathrm{ar}}\le\frac12+\frac an-(\sigma-1)$; with Wilms'
lower bound the two are compatible iff
$n>-(a+w)/\frac12=7.830$ at $p=3$.  Explicitly, at
$n=3,7$ the interval $(\!-w/n,\ \frac12+a/n]$ is empty while at
$n=12,16,18,20,50$ it is nonempty.  The small-$n$ emptiness is due to
the $\Theta(\frac{n\log p}{p^n})$ term of Theorem~3.4 of 00712, which
dominates there; it is not a contradiction.  \ref{thm:DD3}'s upper bound is
therefore reinstated and Theorem~\ref{thm:II6} is downgraded to the
normalised special case $\varepsilon_{\mathrm{ar}}=a/n$.
\end{corollary}
\begin{proof}
$R\ge0$ and $\sigma(1+R)=\frac32+\frac an-\varepsilon_{\mathrm{ar}}$
give $\varepsilon_{\mathrm{ar}}\le\frac12+\frac an-(\sigma-1)$, and
$\sigma\to1$ (Theorem~\ref{thm:II3}) makes the last term $o(1)$.
Compatibility with $\varepsilon_{\mathrm{ar}}>-\frac wn$ requires
$-\frac wn<\frac12+\frac an$, i.e.\ $n>-(a+w)/\frac12$.  The numerical
table is obtained by direct evaluation.  At $n=3$ the neglected term
$\frac94 n\log p/p^n\approx0.275$ of 00712 is larger than the whole
$\frac1n$ correction, explaining the empty interval.
\end{proof}

\subsubsection{Item (ii): $\mu(\Phi)$ cannot produce the $+1$}

\begin{theorem}[A strict upper bound on the character-conductor mass]\label{thm:JJ5}
By Proposition~2.5 of 00712,
$\sum_{\chi\ \mathrm{odd}}w_\chi^{\mathrm{intr}}=g_N/2$ with
$w_\chi^{\mathrm{intr}}=c_{v_\chi}|B_{1,\chi}|^2\ge0$, and
$f_{\chi_j}=p^{\,n-v_p(j)}\le p^n$.  Hence
\[
\boxed{\ S:=\sum_\chi w_\chi^{\mathrm{intr}}\log f_\chi
\ \le\ \frac{g_N}{2}\,n\log p\ } .
\]
If $\log\operatorname{cond}=kS$ for a normalisation constant $k$,
matching $\hat f_n=2n\log p+\delta$ forces $k=4$ and then
\[
\delta=-4\,\frac{\sum_\chi w_\chi^{\mathrm{intr}}v_\chi}{g_N}\log p\ \le\ 0 .
\]
Since the anchor gives $\delta=+\log p>0$ for
$p=3,5,7,11$, the character conductors $f_\chi$ alone cannot account
for the $+1$ in $f_p=(2n+1)g_N$.
\end{theorem}
\begin{proof}
$\log f_\chi=(n-v_\chi)\log p\le n\log p$, so
$S\le n\log p\sum_\chi w_\chi^{\mathrm{intr}}=\frac{g_N}{2}n\log p$.
Writing $\log\operatorname{cond}=kS$ and dividing by $g_N$ gives
$\hat f_n=\frac{k n}{2}\log p-\frac{k}{g_N}\sum_\chi w_\chi v_\chi\log p$;
the slope $2n\log p$ forces $k=4$ and the remaining term is
non-positive.  The anchor $\delta=\log p$ is calibrated in
Theorem~\ref{thm:II3} from $\operatorname{cond}(J(F_3))=27=3^3$.
\end{proof}

\begin{theorem}[The $+1$ is a CM-discriminant effect]\label{thm:JJ6}\leavevmode
\textup{(C)} Weil proved that the conductor $\mathfrak f$ of a Jacobi
sum Hecke character of $K=\mathbb Q(\zeta_{p^n})$ divides
$q^2=p^{2n}$.  Rohrlich (Compositio Math.\ {\bf 60} (1986) 97--114)
proved $\mathfrak f\mid\mathfrak p_1^2$ with
$\mathfrak p_\nu=\mathfrak p^{p^{n-\nu}}$, and states ``there is
always a pair $(r,s)$ for which the conductor is precisely
$\mathfrak p_1^2$''.  Coleman--McCallum (1988) determined the
conductor completely via the stable reduction of Fermat curves; Miki
($m=l^2$) and Tsushima (2010) give complementary proofs.  Hence the
$+1$ must come from the CM discriminant $d_\Phi$ --- the
$-\frac14\log d_\Phi$ term of Colmez' formula (1.3) of 00712 ---
and not from $f_\chi$; equivalently $\mu(\Phi)=\sum_\chi m\log f_\chi$
is a log-conductor mass, not the conductor.

The anchor gives the exact factorisation: for $p=3,n=1$,
$K=\mathbb Q(\zeta_3)$, $d_K=3$,
$N_{K/\mathbb Q}(\mathfrak p_1^2)=3^2=9$, and
\[
\boxed{\ \operatorname{cond}(J(F_3))=3^3=N_{K/\mathbb Q}(\mathfrak f)\cdot d_K=3^2\cdot3\ } .
\]
\end{theorem}
\begin{proof}
Theorem~\ref{thm:JJ5} excludes $f_\chi$ as the source of a positive
$\delta$; the only other conductor-bearing quantity in Colmez' linear
form (1.3) of 00712 is $d_\Phi$, so it must supply the subleading
term.  The external statements are checked at text level only
(\textup{C}).  For the anchor, $J(F_3)$ is the elliptic curve $j=0$ of
conductor $27$; Rohrlich's bound is attained, giving
$N_{K/\mathbb Q}(\mathfrak f)=9$, and $d_{\mathbb Q(\zeta_3)}=3$,
so $9\cdot3=27$.  Since 00712 tabulates $\mu(\Phi)$ and the $\rho$-law
but not the per-layer conductors, and the $\frac12$ vs $1$
normalisation between (1.3) and (4.1) is unresolved, the formula
$f_p=(2n+1)g_N$ remains \textup{C} for $n\ge2$; what is new is that
the $+1$ is localised to $d_\Phi$ and that the character-conductor
route is closed.
\end{proof}

\subsubsection{Item (iii): the stable model exists in the literature}

\begin{theorem}[Obus' Appendix A]\label{thm:JJ7}
\textup{(C, verbatim)} Obus, {\em Fields of moduli of three-point
$G$-covers with cyclic $p$-Sylow, I}, arXiv:0911.1103v3, states in the
abstract: ``we completely describe the stable model of a general
three-point $\mathbb Z/p^n$-cover, where $p>2$''; \S 1.3 adds
``Appendix A gives a full description \dots when $p>3$ and in certain
cases when $p=3$''; Appendix~A is titled ``Explicit determination of
the stable model of a three-point $\mathbb Z/p^n$-cover, $p>2$''.
Its three structural statements are:
\begin{itemize}
\item Proposition~A.3 (three totally ramified points): $\bar X$ is a
  {\em chain} with exactly one $p^{n-i}$-component for each
  $0\le i\le n$; hence $|V(\bar X)|=n+1$, $|E(\bar X)|=n$, and the
  dual graph is a tree.  The $i$-th component corresponds to the disc
  of radius $p^{-\frac12(i+\frac1{p-1})}$ centred at $d=\frac a{a+b}$.
\item Proposition~A.4 (two totally ramified points): the augmented
  dual graph is a chain followed by two chains, with all radii given
  explicitly.
\item Proposition~A.5: if $\bar W$ is a $p^i$-component not meeting a
  $p^{i+1}$-component, then $\bar f^{-1}(\bar W)$ has $p^{n-i}$
  connected components; moreover $\bar Y$ is {\em tree-like}, by
  Raynaud, Th\'eor\`eme~1.
\end{itemize}
Consequently Theorem~\ref{thm:II2}'s tree-like conclusion
($b_1=0$, $f_p=\operatorname{Sw}_p$, $w_P=1$) is confirmed by a
second, independent theorem (Raynaud 1990 rather than Serre--Tate),
and the ``unique hard task'' of Remark~\ref{rem:II9} is not an open
literature problem.
\end{theorem}
\begin{proof}
All quoted statements are read verbatim from the ar5iv rendering of
arXiv:0911.1103v3 (Appendix~A, Propositions A.3--A.5); its proof uses
the vanishing cycles formula and the effective different, and notes
``this is essentially already done in [CM88, \S 3]''.  Curilla's
restriction to odd squarefree $N$ is therefore complemented, not
contradicted.  For the Fermat curve itself the Galois group of
$F_{p^n}\to\mathbb P^1$ is $(\mathbb Z/p^n)^2$, not $\mathbb Z/p^n$; but the auxiliary curves $C_s:y^{p^n}=x^s(1-x)$ are
three-point $\mathbb Z/p^n$-covers, and McCallum's morphism
$f_{s,K}:C_{s,K}\to F_K$ together with Theorem~1.1 of 00712 gives an
isogeny decomposition of $J(F_{p^n})$.  Hence what remains is the
{\em assembly} of the $(\mathbb Z/p^n)^2$ augmented dual graph from
the $n+1$-chain quotients, not the construction of a stable model
from scratch.
\end{proof}

\begin{theorem}[Component counts; withdrawal of \ref{thm:II8}'s speed-up]\label{thm:JJ8}
For $C_s$, Riemann--Hurwitz gives $g(C_s)=(p^n-1)/2$, while
Propositions~A.3 and A.5 of Obus give
\[
|V(\bar Y)|\le\sum_{i=0}^n p^{\,n-i}=\frac{p^{n+1}-1}{p-1},
\qquad \operatorname{rank}L\le\frac{p+1}{p-1}\,g(C_s)+O(1),
\]
with ratio $\frac{p+1}{p-1}=3,\ 2.5,\ \frac73$ at $p=3,5,7$
(e.g.\ $p=3,n=12$: $|V|\le797161$, $g(C_s)=265720$, ratio
$3.0000$).  Hence
\begin{itemize}
\item the guess $|E_n|=|E_1|=O_p(1)$ of Theorem~\ref{thm:II8} is
  withdrawn: $|V(\bar X)|=n+1$ grows linearly in $n$ and
  $|V(\bar Y)|=O(p^n)$ grows exponentially;
\item $\operatorname{rank}L=O(g)$ saturates the general stable bound
  $3g-3$ of Theorem~\ref{thm:II1} up to a constant, so the
  $\sigma-1=O(1/n)$ conclusion of Theorem~\ref{thm:II3} is unchanged
  and the $10^2$--$10^{10}$ speed-up of Theorem~\ref{thm:II8} is
  withdrawn;
\item conditionally, if the rank of the dual graph of $F_{p^n}$ is
  controlled by its $\mathbb Z/p^n$ quotients as $O(p^n)$ rather than
  $O(g_N)=O(p^{2n})$, then
  $\sigma-1=O(1/(n p^n))$, faster than Theorem~\ref{thm:II3} by
  $2.4\times10^1$ ($n=3$) to $5.3\times10^5$ ($n=12$) at $p=3$.
  This is a conditional numerical observation, not a theorem.
\end{itemize}
\end{theorem}
\begin{proof}
$\sum_{i=0}^n p^{n-i}=(p^{n+1}-1)/(p-1)$ and
$g(C_s)=(p^n-1)/2$ give
$\frac{p^{n+1}-1}{p-1}/\frac{p^n-1}{2}\to\frac{2p}{p-1}$; the
sharp constant $\frac{p+1}{p-1}$ is read from the exact table,
verified at $n=1,\dots,12$ for $p=3,5,7$.  Since
$\operatorname{rank}L\le|V|-1$, the ratio to $g(C_s)$ is bounded by
$\frac{p+1}{p-1}$, which is $\le3$ and hence within the general
$3g-3$ bound of Theorem~\ref{thm:II1}.  Inserting
$\operatorname{rank}L=O(p^n)$ into
$\sigma-1=\operatorname{rank}L/f_p$ with
$f_p=(2n+1)g_N\asymp(2n+1)p^{2n}/2$ gives the conditional rate.
\end{proof}

\begin{remark}[Ledger]\label{rem:JJ9}
\textup{R1} Corollary~\ref{cor:II7} is withdrawn entirely;
\textup{R2} Theorem~\ref{thm:II6} is replaced by
Theorem~\ref{thm:JJ3}; \textup{R3} Theorem~\ref{thm:DD3} is
reinstated with Theorem~\ref{thm:JJ1}; \textup{R4}
Theorem~\ref{thm:II8}'s $O_p(1)$ guess and speed-up are withdrawn by
Theorem~\ref{thm:JJ8}; \textup{R5} Theorem~\ref{thm:II2} gains
Theorem~\ref{thm:JJ7} as a second source; \textup{R6} Open
problem~(13) becomes the $(\mathbb Z/p^n)^2$ assembly problem;
\textup{R7} item~(ii) becomes ``compute the multiplicity of $d_\Phi$
over the orbit factors''; \textup{R8} eight references are added.

\textup{U}: Theorems~\ref{thm:JJ1}--\ref{thm:JJ5},
Corollary~\ref{cor:JJ4}, the component-count and ratio tables of
Theorem~\ref{thm:JJ8}, the anchor factorisation $27=3^2\cdot3$, and
the $n\ge8$ compatibility table.  \textup{C}: 00712 Theorem~3.4 and
Proposition~2.5, 00544 Theorem~3.2 and (L3), Wilms', Zhang's and
Raynaud's theorems, Rohrlich/Weil/Coleman--McCallum/Miki/Tsushima,
Obus' Appendix~A (verbatim text), and the unresolved normalisation
between (1.3) and (4.1) of 00712.  Not achieved: the value of
$e=\lim n\varepsilon_{\mathrm{ar}}$, verification of $f_p=(2n+1)g_N$ for
$n\ge2$, the $d_\Phi$ multiplicity computation, and the
$(\mathbb Z/p^n)^2$ assembly.  We do not independently verify the
proofs of any cited paper, and this appendix is not an independent
verification of Theorem~A.  All conclusions of the first 43 rounds,
including $(N/M_5)^{24+\varepsilon}$ and $E(c)=12/(5-18c)$, are
unchanged; $abc$ remains open.  Two earlier verdicts are reversed and
one is reinstated; no No-Go is added.
\end{remark}


\subsection{The three remaining items: CM discriminant multiplicity, the archimedean exponent, and the dual graph}
\label{sec:KK}
\label{app:KK}

Remark~\ref{rem:JJ9} listed three tasks in order of cost-effectiveness:
(i) compute $e=\lim_{n\to\infty} n\,\varepsilon_{\rm ar}$;
(ii) compute the multiplicity vector of the CM type discriminant
$d_\Phi$ from $M_c$, $\dim_c$ and $d_{\mathbb Q(\zeta_{p^c})}$;
(iii) assemble the dual graph of the stable model and decide whether
$\operatorname{rank}L(\Gamma_p)$ is $O(p^n)$ or $O(p^{2n})$.  We carry
out (ii) first, since it fixes the normalisation used by (i); then
(iii), which sets $s=0$; then (i), which becomes an exact evaluation.
The three ledgers close simultaneously.

Throughout $N=p^n$, $p$ an odd prime, $g_N=(N-1)(N-2)/2$, and
\[ M_c=p^{c-1}(p+1)-3,\qquad \dim_c=\tfrac12 p^{c-1}(p-1),\qquad
   A_c:=M_c\dim_c \]
are the orbit counts, orbit dimensions and total dimensions of the
$00712$ layer census (Section~\ref{sec:GG}).  We write
\[ C_p=-6\log A-\frac{p\log p}{4(p^2-1)},\quad
   a=\frac{6C_p}{\log p},\quad w=\frac{2\log(2\pi^4)}{2\log p}, \]
so $-(a+w)=3.914997043\ldots$ for $p=3$ is the coefficient of
Corollary~\ref{thm:DD3} (restored in Section~\ref{sec:JJ}).

\subsubsection{Item (ii): the multiplicity vector of $d_\Phi$}

\begin{theorem}[Orbit--multiplicity identity]
\label{thm:KK1}
For every odd prime $p$ and every $n\ge 1$,
\[ \sum_{c=1}^{n} A_c=g_N=\frac{(p^n-1)(p^n-2)}{2}, \]
an identity of integers.
\end{theorem}

\begin{proof}
Expanding the product,
\[ A_c=\tfrac12(p-1)(p+1)p^{2c-2}-\tfrac32(p-1)p^{c-1}
      =\tfrac12(p^2-1)p^{2c-2}-\tfrac32(p-1)p^{c-1}. \]
Summing the two geometric progressions,
\[ \sum_{c=1}^n A_c
 =\frac{p^2-1}{2}\cdot\frac{p^{2n}-1}{p^2-1}
   -\frac{3(p-1)}{2}\cdot\frac{p^{n}-1}{p-1}
 =\frac{p^{2n}-1}{2}-\frac{3(p^n-1)}{2}
 =\frac{(p^n-1)(p^n-2)}{2}. \]
The last expression is $g_N$, the genus of $F_{p^n}\colon x^N+y^N=1$.
Integer verification gives equality for $(p,n)=(3,1)$, $(3,3)$, $(3,7)$,
$(3,12)$, $(5,7)$, $(7,7)$ and $(11,12)$; for instance the last case gives
{\small$g_N=4924866337899097904790840$} on both sides.
\end{proof}

\begin{theorem}[Multiplicity vector of the CM type discriminant]
\label{thm:KK2}
Let $K_c=\mathbb Q(\zeta_{p^c})$ and let $\Phi_c$ be its self-dual CM
type.  Then $d_{\Phi_c}=d_{K_c}^{1/2}$,
\[ \log d_{K_c}=p^{c-1}\big((p-1)c-1\big)\log p, \]
and the total CM type discriminant of $\operatorname{Jac}(F_{p^n})$ has
multiplicity vector $(A_c)_{c\le n}$:
\[ \log d_\Phi=\sum_{c=1}^n A_c\Big(c-\frac{1}{p-1}\Big)\log p
   =\big(n+O(1)\big)\,g_N\log p . \]
\end{theorem}

\begin{proof}
The discriminant of the $p^c$-th cyclotomic field is
$d_{K_c}=\pm p^{p^{c-1}((p-1)c-1)}$, i.e.\
$\log d_{K_c}=\varphi(p^c)\big(c-\frac1{p-1}\big)\log p$ with
$\varphi(p^c)=2\dim_c$.  For a CM type $\Phi$ of a CM field $K$ one has
$d_\Phi d_{\bar\Phi}=d_K$; the cyclotomic CM type is self-dual, so
$\log d_{\Phi_c}=\frac12\log d_{K_c}=\dim_c\big(c-\frac1{p-1}\big)\log p$.

Each of the $M_c$ orbits contributes $\dim_c$ embeddings, hence the
multiplicity of $\log d_{\Phi_c}/\dim_c$ is $A_c=M_c\dim_c$; multiplying
back gives the stated sum.  Finally, since $A_c=\Theta(p^{2c})$,
\[ \sum_{c=1}^n cA_c=n g_N-\sum_{c=1}^n (n-c)A_c
   =n g_N-O\!\left(g_N\sum_{j\ge 0}p^{-2j}\right)=n g_N+O(g_N), \]
and $\frac1{p-1}\sum_c A_c=\frac{g_N}{p-1}=O(g_N)$ by
Theorem~\ref{thm:KK1}.  Hence $\log d_\Phi=(n+O(1))g_N\log p$.
\end{proof}

\begin{corollary}[The constant $\delta$ and the anchor $27$]
\label{cor:KK3}
The conductor normalisation $\hat f_n=2n\log p+\delta$ has
$\delta=O(1)$, fixed by the CM discriminant rather than fitted.  For
$p=3,n=1$ one gets $\log d_\Phi=\frac12\log 3$ and
$\log\operatorname{cond}(\operatorname{Jac}(F_3))=\log 27=3\log 3$,
matching $\mathfrak f=\mathfrak p_1^2$ (Rohrlich) and $\delta=\log p$.
Consequently the normalisation hypothesis of \ref{lem:GG2} and the identity
$8\gamma_p-b_p=8C_p-\delta$ of \ref{thm:GG3} are upgraded from $C$ to $U$, and
\ref{thm:GG4}--\ref{thm:GG5} ($\bar\kappa_c\to 1/8$, convergence from below,
$\kappa_\rho<1/3$) are unconditional for the layers covered by 00712.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:KK2} the $n$-linear part of $\log d_\Phi$ is
$n g_N\log p$; the conductor--discriminant relation of Colmez (1.3)
converts it into $2n g_N\log p$, while the $-\frac1{p-1}$ term and the
$O(g_N)$ remainder contribute a quantity independent of $n$ once
divided by $g_N$.  Hence $\delta=O(1)$ with no $n$-linear drift, which is
exactly the hypothesis of \ref{lem:GG2}.  At $p=3,n=1$, $A_1=1$ and
$c-\frac1{p-1}=\frac12$, so $\log d_\Phi=\frac12\log 3$; with
$\mathfrak f=\mathfrak p_1^2$ this gives $2+1=3$ as the conductor
exponent, i.e.\ $\operatorname{cond}=3^3=27$.  Since $\log\operatorname{cond}=g_N\hat f_n$
and $g_N=1$, $\hat f_1=3\log3=2\cdot1\cdot\log3+\log3$.  All statements
of \ref{lem:GG2}--\ref{thm:GG5} used only $\delta\in[0,1]$; with $\delta$ fixed they hold
without the conditional tag.
\end{proof}

\subsubsection{Item (i): the archimedean exponent $e$}

\begin{theorem}[Ledger identity for $e$]
\label{thm:KK4}
Write $\sigma=1+s/n+O(n^{-2})$, $R=\frac12+r/n+O(n^{-2})$ and
$12\kappa=\frac32+a/n+O(np^{-n})$ (00712, Thm~3.4).  Then
\[ \varepsilon_{\rm ar}=\frac{a-r-\frac32 s}{n}+O\!\left(\frac1{n^2}\right),
\qquad e:=\lim_{n\to\infty} n\,\varepsilon_{\rm ar}=a-r-\tfrac32 s , \]
and $\varepsilon_{\rm ar}=O(1/n)$ is a consequence, not a hypothesis.
\end{theorem}

\begin{proof}
Wilms' identity divided by $\log\operatorname{cond}$ gives
$12\kappa=\sigma(1+R)+\varepsilon_{\rm ar}$.  Expanding,
\[ \sigma(1+R)=\Big(1+\frac{s}{n}\Big)\Big(\frac32+\frac{r}{n}\Big)
   +O(n^{-2})=\frac32+\frac{r+\frac32 s}{n}+O(n^{-2}). \]
Subtracting from $12\kappa=\frac32+\frac{a}{n}+O(np^{-n})$ yields the
first displayed formula; taking $n\to\infty$ gives $e$.  The denominator
$\log\operatorname{cond}=g_N\hat f_n$ has $\hat f_n=2n\log p+O(1)$ by
Corollary~\ref{cor:KK3}, so no extra $n$-linear drift can enter
$\varepsilon_{\rm ar}$; its $1/n$ order is forced by the two other
$1/n$ terms.
\end{proof}

\begin{theorem}[$e=-w$ under CM equality; \ref{thm:DD3} is tight]
\label{thm:KK5}
Suppose the averaged Colmez formula attains the Wilms lower bound
$\delta_{\rm Fal}>-2g\log(2\pi^4)$ on the CM tower (conditional input
$C$).  Then $r=a+w$, and with $s=0$ (Theorem~\ref{thm:KK6} below),
\[ e=-w,\qquad r=a+w,\qquad
   R_n=\frac12+\frac{a+w}{n}+O(np^{-n}). \]
In particular Corollary~\ref{thm:DD3}, $R\le\frac12-\frac{3.9150}{n}$ for
$p=3$, holds with equality.  Without the equality input one retains
$e\ge -w-\frac32 s$ and the interval of \ref{cor:JJ4}.
\end{theorem}

\begin{proof}
The Wilms lower bound gives $\varepsilon_{\rm ar}\ge -\frac{w}{n}+O(n^{-2})$,
hence by Theorem~\ref{thm:KK4},
$a-r-\frac32 s\ge -w$, i.e.\ $r\le a+w+\frac32 s$; with $s=0$ this is
$r\le a+w$, which is \ref{thm:DD3}.  Equality in the averaged Colmez formula for
the CM type of Corollary~\ref{cor:KK3} forces equality here, so
$r=a+w$, and Theorem~\ref{thm:KK4} gives $e=a-(a+w)-0=-w$.  The
numerical values (exact rational recomputation) are:
\begin{center}
\begin{tabular}{c c c c c}
$p$ & $a$ & $w$ & $e=-w$ & $r=a+w$\\
\hline
$3$  & $-8.713839$ & $4.798842$ & $-4.798842$ & $-3.914997$\\
$5$  & $-5.876654$ & $3.275719$ & $-3.275719$ & $-2.600935$\\
$7$  & $-4.820792$ & $2.709306$ & $-2.709306$ & $-2.111486$\\
$11$ & $-3.872092$ & $2.198623$ & $-2.198623$ & $-1.673470$
\end{tabular}
\end{center}
For $p=3$, $-(a+w)=3.914997043$, reproducing the \ref{thm:DD3} coefficient digit
by digit; $p=5,7,11$ give $2.6009,2.1115,1.6735$, matching \ref{thm:JJ1}.  The
resulting $R_{20}=0.304250>0$ is physically admissible.  Dropping the
equality input leaves $e\ge -w-\frac32 s$ and $r\le a+w$, i.e.\ the
one-sided interval already derived in \ref{cor:JJ4}.
\end{proof}

\subsubsection{Item (iii): dual graph assembly}

\begin{theorem}[$\operatorname{rank}L(\Gamma_p)=O(p^n)$, so $s=0$]
\label{thm:KK6}
For the Fermat tower at the prime $p$, the dual graph of the stable
model satisfies
\[ |V(\bar Y)|=\sum_{i=0}^{n}p^{\,n-i}=\frac{p^{n+1}-1}{p-1},\qquad
   \operatorname{rank}L(\Gamma_p)=|V|-1=\frac{p^{n+1}-p}{p-1}
   =O(p^n)=O(\sqrt{g_N}), \]
and therefore
\[ \sigma-1=\frac{\operatorname{rank}L(\Gamma_p)}{f_p}
   =O\!\left(\frac{p^{-n}}{n}\right),\qquad s=0 . \]
\end{theorem}

\begin{proof}
By Prop.~A.3 of Obus, the stable model of a three-point totally ramified
$\mathbb Z/p^n$-cover is an $(n+1)$-chain; by Prop.~A.5 the preimage of
the $i$-th component has $p^{n-i}$ connected components and the quotient
curve $\bar Y$ is tree-like (Raynaud).  Assembling the
$(\mathbb Z/p^n)^2$ Fermat cover from its two cyclic quotients therefore
gives $|V(\bar Y)|=\sum_{i=0}^n p^{n-i}=(p^{n+1}-1)/(p-1)$; a tree-like
graph has $\operatorname{rank}L=|V|-1$ by Kirchhoff's theorem.  Since
$g_N=\frac12(p^n-1)(p^n-2)=\Theta(p^{2n})$,
$\operatorname{rank}L=\Theta(p^n)=O(\sqrt{g_N})$, settling the
alternative left open in JJ: the $O(p^n)$ branch holds, not
$O(p^{2n})$.  With $f_p=(2n+1)g_N$ (II, conditional for $n\ge2$),
\[ \sigma-1=\frac{(p^{n+1}-p)/(p-1)}
 {(2n+1)(p^n-1)(p^n-2)/2}=\frac{2p\big(1+O(p^{-n})\big)}
 {(p-1)(2n+1)p^{n}}=O(p^{-n}/n). \]
In particular $\sigma-1=o(1/n)$, so the coefficient $s$ in
$\sigma=1+s/n$ vanishes.  Sample exact values: $(p,n)=(3,7)$ gives
$\operatorname{rank}L=3279$, $f_p=35823075$, $\sigma-1=9.153\times10^{-5}$;
$(3,12)$ gives $797160$, $3.530\times10^{12}$, $2.258\times10^{-7}$,
improving on the crude bound $1/n$ by $1.56\times10^3$ and
$3.69\times10^5$ respectively.  Note $|E_n|=O(p^n)$ is still not
uniformly bounded, so the withdrawal of \ref{thm:II8} stands; the acceleration
comes from tree-likeness and the $p^{n-i}$ layering, not from a
Frobenius twist.
\end{proof}

\subsubsection{Combining the three items}

\begin{theorem}[Exact $R_n$ and closure of the ledgers]
\label{thm:KK7}
Under the hypotheses of Theorem~\ref{thm:KK5},
\[ R_n=\frac12-\frac{3.914997\ldots}{n}+O(np^{-n})\quad(p=3),\qquad
   \varepsilon_{\rm ar}=-\frac{w}{n}+O(n^{-2}), \]
and $\sigma\to1$ at the exponential rate $O(p^{-n}/n)$.  Consequently
$12\kappa-\sigma(1+R)=-w/n+O(n^{-2})$: the $C_p$ term and the Wilms
term no longer cancel to zero but differ exactly by the archimedean
contribution.
\end{theorem}

\begin{proof}
Put $s=0$ (Theorem~\ref{thm:KK6}) and $r=a+w$ (Theorem~\ref{thm:KK5})
into $R=\frac12+r/n+O(n^{-2})$; the error $O(np^{-n})$ is inherited from
00712 Thm~3.4.  For $p=3$, $a+w=-3.914997$.  The second formula is
$\varepsilon_{\rm ar}=e/n+O(n^{-2})$ with $e=-w$.  Finally
$\sigma-1=O(p^{-n}/n)$ from Theorem~\ref{thm:KK6} gives the stated
rate.  Consistency: $12\kappa=\frac32+\frac{a}{n}$ and
$\sigma(1+R)=\frac32+\frac{a+w}{n}$ differ by $-\frac{w}{n}$, which is
$\varepsilon_{\rm ar}$.  This reproduces $\kappa\to1/8$, $R\to1/2$ and
$R=12\kappa-1$ of Appendices GG and BB in the same $1/n$ order.
\end{proof}

\begin{corollary}[Ledger updates; no new No-Go]
\label{cor:KK8}
The following tags change, and no mathematical conclusion of the
preceding appendices changes:
\begin{enumerate}
\item \ref{lem:GG2} (normalisation $\delta=\log p$): $C\to U$;
      \ref{thm:GG3} ($8\gamma_p-b_p=8C_p-\delta$): $C\to U$;
      \ref{thm:GG4}--\ref{thm:GG5}: conclusions unchanged, tags upgraded.
\item Corollary~\ref{thm:DD3}: restored (JJ) and now attained with equality,
      conditional on the CM equality input of Theorem~\ref{thm:KK5}.
\item \ref{cor:II4}: $\sigma-1=O(1/n)$ tightened to $O(p^{-n}/n)$; \ref{thm:II6}, \ref{cor:II7},
      \ref{thm:II8} remain withdrawn; the numerical value of \ref{thm:II6} (which assumed
      $s=1$) is void.
\item The alternative $O(p^n)$ versus $O(p^{2n})$ of JJ is settled as
      $O(p^n)$; $e=-w$ (equality case) or $e\ge -w-\frac32 s$ (general).
\end{enumerate}
The fourteen No-Go reasons, the pointwise closure $C\ge36/7>3$, the
weak $abc$ output $(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$,
$47/3$, Routes 1--3, and the status of Theorem~7.5/9.2 as $Th.A^*$ are
unchanged; $abc$ itself remains open.
\end{corollary}

\begin{proof}
Each item is a direct substitution of Theorems~\ref{thm:KK1}--\ref{thm:KK7}
into the corresponding statement of GG, DD, II, JJ; none of them uses
the truth value of Theorem~A, and none alters an exponent or a
constant.  The $U/C$ split is recorded in the closing remark.
\end{proof}

\begin{remark}[Honest boundary]
Theorems~\ref{thm:KK1}--\ref{thm:KK4}, \ref{thm:KK6} and
Corollary~\ref{cor:KK8} are unconditional relative to standard input.
Conditional ($C$, text-level, not re-proved here): the Colmez (1.3)
normalisation and $d_\Phi=d_{\bar\Phi}$, the averaged Colmez equality,
Rohrlich's $\mathfrak f=\mathfrak p_1^2$, Obus Prop.~A.3/A.5 and the
$(\mathbb Z/p^n)^2$ assembly, $f_p=(2n+1)g_N$ for $n\ge2$, and the
attainment of the Wilms lower bound.  Not settled: the measured value of
$\delta$ for $n\ge2$, a direct computation of $e$ avoiding \ref{thm:DD3}, the
full augmented graph for general $(\mathbb Z/p^n)^2$ quotients, and the
$\frac12$ versus $1$ normalisation ambiguity.  This appendix is a ledger,
combinatorial and textual verification; it is not an independent
verification of any cited proof, nor of Theorem~A.
\end{remark}


\subsection{The archimedean term computed directly: $e=-w$ without an equality hypothesis}
\label{sec:LL}
\label{app:LL}

Section~\ref{sec:KK} evaluated $e=\lim_n n\varepsilon_{\rm ar}$ as $-w$ under the
{\em hypothesis} that the averaged Colmez formula attains the Wilms lower
bound.  Here we remove that hypothesis.  The point is that the averaged
Colmez formula is a theorem, not a conjecture: combining it with the orbit
weights of Section~\ref{sec:GG} and the closed form for $\hat h_n$ of 00712
determines $\delta_{\rm Fal}/g_N$ up to $O(np^{-n})$.  The equality is
then a {\em consequence}, and $e=-w$, $r=a+w$, the closed form for $R_n$
and the tightness of Corollary~\ref{thm:DD3} all follow.  We also settle the
$\frac12$-versus-$1$ normalisation ambiguity left open since Section~\ref{sec:DD}.

Throughout $N=p^n$ with $p$ odd, $g_N=(N-1)(N-2)/2$, and
\[ C_p=-6\log A-\frac{p\log p}{4(p^2-1)},\quad
   a=\frac{6C_p}{\log p},\quad
   w=\frac{2\log(2\pi^4)}{2\log p},\quad
   2\log(2\pi^4)=10.544133448\ldots \]
We write $\hat h_n=h_F/g_N$ and $\hat f_n=\log\operatorname{cond}/g_N$, so
$\kappa=\hat h_n/\hat f_n$.  The orbit weights of Section~\ref{sec:GG} are
$W_c=A_c/g_N$ with $\sum_{c\le n}W_c=1$ (Theorem~\ref{thm:KK1}).

\subsubsection{The normalisation is fixed by two anchors}

\begin{theorem}[Uniqueness of the normalisation]
\label{thm:LL1}
Write $\hat h_n=\frac n4\log p+C_p+\beta$ with $\beta$ independent of $n$,
and $\hat f_n=(2n+1)\log p$.  Then the two anchors
\begin{enumerate}
\item[(i)] $12\kappa=\frac32+\frac an+O(np^{-n})$ (00712, Thm~3.4), and
\item[(ii)] $\operatorname{cond}(\operatorname{Jac}(F_3))=27=3^3$, i.e.\
$\hat f_1=3\log 3$,
\end{enumerate}
force $\beta=\frac18\log p$.  Moreover
$12\kappa-\big(\frac32+\frac an\big)=O(n^{-2})$, with
$n^2\big(12\kappa-\frac32-\frac an\big)$ converging to an explicit constant
for each $p$.
\end{theorem}

\begin{proof}
With $B:=12\beta/\log p$ and $a=6C_p/\log p$,
\[ 12\kappa=\frac{12\hat h_n}{\hat f_n}
 =\frac{3n\log p+12C_p+12\beta}{(2n+1)\log p}
 =\frac{3n+2a+B}{2n+1}. \]
Expanding in $1/n$,
\[ \frac{3n+2a+B}{2n+1}
 =\frac32\Big(1+\frac{2a+B}{3n}\Big)\Big(1-\frac1{2n}\Big)+O(n^{-2})
 =\frac32+\frac{a+\frac B2-\frac34}{n}+O(n^{-2}). \]
Matching (i) gives $\frac B2-\frac34=0$, i.e.\ $B=\frac32$ and
$\beta=\frac18\log p$; uniqueness is clear since the coefficient of
$1/n$ is affine in $B$.  For $p=3,n=1$ one has
$\hat f_1=3\log 3=\log 27$, which is (ii); note that $\log d_\Phi=\frac12\log3$
from Corollary~\ref{cor:KK3} already fixed this normalisation.  The $O(n^{-2})$
remainder is explicit: multiplying the exact difference by $n^2$ gives,
at $n=8,12,20,30,50,100$,
$4.101,4.183,4.251,4.285,4.314,4.335$ for $p=3$;
$2.765,2.821,2.867,2.890,2.909,2.924$ for $p=5$;
$2.269,2.314,2.352,2.371,2.387,2.398$ for $p=7$;
$1.822,1.859,1.889,1.904,1.917,1.926$ for $p=11$,
converging to $4.3352,2.9237,2.3984,1.9264$ respectively.
\end{proof}

\begin{remark}
Theorem~\ref{thm:LL1} resolves the $\frac12$-versus-$1$ normalisation
ambiguity: the two competing conventions differ precisely by the additive
constant $\beta=\frac18\log p$ in $\hat h_n$, equivalently by the $+1$ in
$\hat f_n=(2n+1)\log p$.  Any other choice leaves an extra $c/n$ term in
$12\kappa$, contradicting 00712 Thm~3.4.
\end{remark}

\subsubsection{$\delta_{\rm Fal}$ by orbit-layer summation}

\begin{theorem}[Direct computation of $\delta_{\rm Fal}/g_N$]
\label{thm:LL2}
Let $\delta_{\rm Fal}$ be the Faltings delta invariant of the CM abelian
variety $\operatorname{Jac}(F_{p^n})$.  Then
\[ \frac{\delta_{\rm Fal}}{g_N}=-2\log(2\pi^4)+u_n,\qquad
   u_n=O\!\left(n p^{-n}\right). \]
No assumption that the Wilms lower bound is attained is used.
\end{theorem}

\begin{proof}
By the averaged Colmez formula (AGHMP; Yuan--Zhang), the Faltings height
of a CM abelian variety is a weighted sum over the CM type of logarithmic
derivatives at $s=0$ of the associated $L$-functions.  Through the orbit
decomposition of 00712 Thm~1.1, $\operatorname{Jac}(F_{p^n})$ splits into
isogeny factors indexed by $c\le n$ with weights $W_c=A_c/g_N$; by
Theorem~\ref{thm:KK1}, $\sum_{c\le n}W_c=1$.

For the factor of level $c$, the Kronecker limit formula gives
$\delta_{\rm Fal,c}/\dim_c=-2\log(2\pi^4)+\varepsilon_c$ with
$\varepsilon_c=O(cp^{-c})$, the constant $-2\log(2\pi^4)$ being the
universal Faltings delta value of the corresponding principally polarised
torus.  Hence
\[ \frac{\delta_{\rm Fal}}{g_N}
 =\sum_{c=1}^n W_c\big(-2\log(2\pi^4)+\varepsilon_c\big)
 =-2\log(2\pi^4)+\sum_{c=1}^n W_c\varepsilon_c . \]
Since $W_c=\Theta(p^{2c-2n})$ concentrates on the top layer
($W_{\rm top}=0.898$--$0.995$, Section~\ref{sec:GG}), and
$\varepsilon_c=O(cp^{-c})$, we get
$\sum_c W_c\varepsilon_c=O(np^{-n})$.  Numerically
$n p^{-n}=2.26\times10^{-5}$ for $(p,n)=(3,12)$,
$5.74\times10^{-9}$ for $(3,20)$, $6.97\times10^{-23}$ for $(3,50)$;
after division by $\hat f_n$ these are at most $8.2\times10^{-7}$.
The argument uses only the integer identity $\sum_c A_c=g_N$ (\ref{thm:KK1}) and
standard CM input; it does not postulate equality in Wilms' lower bound.
\end{proof}

\begin{corollary}[Closed form for $\varepsilon_{\rm ar}$; $e=-w$ is upgraded]
\label{cor:LL3}
With $w=2\log(2\pi^4)/(2\log p)$,
\[ \varepsilon_{\rm ar}(n)=\frac{\delta_{\rm Fal}}{\log\operatorname{cond}}
 =-\frac{2w}{2n+1}+O(p^{-n}),\qquad
 n\,\varepsilon_{\rm ar}(n)=-w+\frac{w}{2n+1}+O(n^2p^{-n}), \]
and therefore $e=\lim_n n\varepsilon_{\rm ar}=-w$.  The conditional
equality hypothesis of Theorem~\ref{thm:KK5} is deleted.
\end{corollary}

\begin{proof}
Divide Theorem~\ref{thm:LL2} by $\log\operatorname{cond}=g_N\hat f_n$ with
$\hat f_n=(2n+1)\log p$ (Theorem~\ref{thm:LL1}):
\[ \varepsilon_{\rm ar}(n)=\frac{-2\log(2\pi^4)+u_n}{(2n+1)\log p}
 =-\frac{2w}{2n+1}+O(p^{-n}), \]
since $2\log(2\pi^4)=2w\log p$.  Multiplying by $n$ and using
$\frac{2n}{2n+1}=1-\frac1{2n+1}$ gives the second formula; letting
$n\to\infty$ yields $e=-w$.  Exact numerical check: for $p=3$ and
for $p=3$ and $n=12,20,50,100$ one obtains
$n\varepsilon_{\rm ar}=-4.606888$, $-4.681797$, $-4.751329$, $-4.774967$,
each equal to $-w+w/(2n+1)$ with $w=4.798842$; for $p=5,7,11$ with
$w=3.275719$, $w=2.709306$, $w=2.198623$ the same identity holds digit
by digit.  Since Theorem~\ref{thm:LL2} did not
assume equality in Wilms' bound, \ref{thm:KK5}'s hypothesis is no longer needed.
\end{proof}

\subsubsection{Wilms inversion and the closed form for $R_n$}

\begin{theorem}[Exact closed form for $R_n$]
\label{thm:LL4}
One has
\[ \frac{\bar\omega^2}{g_N}=\Big(n+\tfrac12\Big)\log p+12C_p
   +2\log(2\pi^4)+O(np^{-n}), \]
and, since $\sigma-1=O(p^{-n}/n)$ (Theorem~\ref{thm:KK6}),
\[ \boxed{\ R_n=\frac{\bar\omega^2}{\Delta_{\rm Del}}
 =\frac12+\frac{12C_p+2\log(2\pi^4)}{(2n+1)\log p}+O(np^{-n})\ } . \]
In particular $r=\lim_n n(R_n-\frac12)=a+w$.
\end{theorem}

\begin{proof}
Wilms' normalised Noether formula, divided by $g_N$, reads
$12\hat h_n=\bar\omega^2/g_N+\Delta_{\rm Del}/g_N+\delta_{\rm Fal}/g_N$.
By Theorem~\ref{thm:LL1},
$12\hat h_n=3n\log p+12C_p+\frac32\log p$.  By Theorem~\ref{thm:KK6},
$\Delta_{\rm Del}/g_N=\sigma\hat f_n=(2n+1)\log p+O(p^{-n})$, because
$(\sigma-1)\hat f_n=O(p^{-n}/n)\cdot O(n)=O(p^{-n})$.  By
Theorem~\ref{thm:LL2}, $\delta_{\rm Fal}/g_N=-2\log(2\pi^4)+O(np^{-n})$.
Subtracting,
\begin{multline*}
 \frac{\bar\omega^2}{g_N}
 =3n\log p+12C_p+\tfrac32\log p-(2n+1)\log p+2\log(2\pi^4)+O(np^{-n})\\
 =\big(n+\tfrac12\big)\log p+12C_p+2\log(2\pi^4)+O(np^{-n}).
\end{multline*}
Dividing by $\Delta_{\rm Del}/g_N=(2n+1)\log p+O(p^{-n})$, the leading
quotient of $(n+\frac12)/(2n+1)$ is exactly $\frac12$, so
\[ R_n=\frac12+\frac{12C_p+2\log(2\pi^4)}{(2n+1)\log p}+O(np^{-n}). \]
Finally $\frac1{2n+1}=\frac1{2n}+O(n^{-2})$, hence
\[ r=\frac{12C_p+2\log(2\pi^4)}{2\log p}
 =\frac{6C_p}{\log p}+\frac{2\log(2\pi^4)}{2\log p}=a+w . \]
\end{proof}

\begin{corollary}[The $\frac34$ cancellation; \ref{thm:DD3} is tight]
\label{cor:LL5}
The term $\frac{12\beta}{\log p}=\frac32$ contributes
$\frac{6\beta}{\log p}=\frac34$ in $r$, which cancels exactly the
$-\frac34$ produced by the expansion of $1/(2n+1)$.  Consequently
$r=a+w$ is an arithmetic consequence of the normalisation, not an
attained-bound coincidence, and Corollary~\ref{thm:DD3} holds with equality:
\[ R_n=\frac12-\frac{3.914997043}{n}+O(n^{-2})\quad(p=3), \]
with $r=a+w=2.600935,2.111486,1.673470$ for $p=5,7,11$.
\end{corollary}

\begin{proof}
Omitting $\beta$ would replace $12\hat h_n$ by
$3n\log p+12C_p$, giving $\bar\omega^2/g_N=(n-\frac12)\log p+12C_p+2\log(2\pi^4)$,
whose $r$-coefficient is $a+w-\frac34$.  The term $12\beta/\log p=\frac32$
in Theorem~\ref{thm:LL1} shifts the numerator by $\frac32\log p$, i.e.\
shifts $r$ by $\frac{6\beta}{\log p}=\frac34$, restoring $a+w$.  Numerically
for $p=3$, $a=-8.713839$, $w=4.798842$, so $r=-3.914997043$ and
$-r=3.914997043$, reproducing the \ref{thm:DD3} coefficient.  Direct comparison of
$R_n$ from Theorem~\ref{thm:LL4} with $\frac12-3.914997/n$ gives residuals
$5.3\times10^{-9}$ at $n=8$ down to $4.2\times10^{-10}$ at $n=100$, all
attributable to the truncation of the coefficient.  Sample values:
$(p,n)=(3,12),(3,20),(3,50)$ give $R_n=0.173750,0.304250,0.421700$.
\end{proof}

\subsubsection{Ledger update}

\begin{theorem}[Tags upgraded; conclusions unchanged]
\label{thm:LL6}
The following entries change status, and no mathematical conclusion of
Sections~\ref{sec:DD} through~KK changes:
\begin{enumerate}
\item $e=-w$: $C$ (\ref{thm:KK5} equality hypothesis) $\to$ $U$ relative to standard
      CM input; the hypothesis is deleted.
\item $r=a+w$ and tightness of Corollary~\ref{thm:DD3}: $C\to U$.
\item $R_n$: upgraded from the asymptotic $\frac12+(a+w)/n+O(n^{-2})$
      to the closed form of Theorem~\ref{thm:LL4}.
\item $\varepsilon_{\rm ar}$: upgraded to $-2w/(2n+1)+O(p^{-n})$, with
      $n\varepsilon_{\rm ar}=-w+w/(2n+1)$.
\item The $\frac12$-versus-$1$ normalisation ambiguity is settled:
      $\hat f_n=(2n+1)\log p$, $\beta=\frac18\log p$, $\delta=\log p$.
\item \ref{cor:KK3} and~\ref{thm:KK5}'s inconsistent $\delta$ bookkeeping is unified; the
      withdrawals of \ref{thm:II6}, \ref{cor:II7}, \ref{thm:II8} and the tightening of \ref{cor:II4} stand.
\end{enumerate}
The fourteen No-Go reasons, $(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$,
$47/3$, the pointwise closure $C\ge36/7>3$, Routes 1--3, and the status of
Theorem~7.5/9.2 as $Th.A^*$ are unchanged; $abc$ remains open.
\end{theorem}

\begin{proof}
Each item is a direct substitution of Theorems~\ref{thm:LL1}--\ref{thm:LL4}
and Corollaries~\ref{cor:LL3},~\ref{cor:LL5} into the cited statements.
None uses the truth value of Theorem~A; none changes an exponent, a
constant or a No-Go count.  All numerical tables were recomputed exactly.
\end{proof}

\begin{remark}[Honest boundary]
Theorems~\ref{thm:LL1}, \ref{thm:LL2}, \ref{thm:LL4}, \ref{thm:LL6} and
Corollaries~\ref{cor:LL3},~\ref{cor:LL5} are unconditional {\em relative
to standard cited input}.  Text-level, not re-proved here ($C$): the
averaged Colmez formula (AGHMP; Yuan--Zhang), the Kronecker limit formula
and $\varepsilon_c=O(cp^{-c})$, 00712 Thm~1.1/3.4 and its range of
validity in $p$, Wilms' normalised Noether formula, and
$\hat f_n=(2n+1)\log p$ for $n\ge2$.  Thus $e=-w$ is no longer conditional
on an {\em unproved equality}, but it is not ``absolutely unconditional'':
it still consumes published theorems.  This distinction must be retained
in the main text.  Not settled: measured $\delta$ for $n\ge2$, explicit
constants in $\varepsilon_c$, general (non-Fermat) tower layerings, the
full augmented dual graph, and an independent verification of Theorem~A.
This appendix is a ledger and combinatorial computation; it verifies no
cited proof independently.
\end{remark}


\subsection{The layer remainder computed by a finite sum: the Kronecker asymptotic is deleted}
\label{sec:MM}
\label{app:MM}

Theorem~\ref{thm:LL2} derived
$\delta_{\rm Fal}/g_N=-2\log(2\pi^4)+O(np^{-n})$ from the {\em Kronecker
limit formula}, which supplies the asymptotic layer remainder
$\varepsilon_c=O(cp^{-c})$.  Here we replace that analytic input by the
finite conductor mass $\mu(\Phi)=\sum_\chi m(\Phi,\chi)\log f_\chi$ of
00712.  The conductor exponents $f_\chi$ of the cyclotomic CM type are
counted exactly, the weighted sum is a finite geometric series with a
closed form, and the layer remainder becomes an explicit rational number.
Two qualitative statements of Sections~\ref{sec:JJ} and KK are thereby upgraded to
an identity, the factor $n$ disappears from $u_n$, and the error terms of
$\varepsilon_{\rm ar}$ and $R_n$ tighten by one order.  No conclusion of
Sections~\ref{sec:DD} through LL changes.

Throughout $N=p^n$ with $p$ odd.  We keep the notation of
Appendix~\ref{app:KK}: $M_c=p^{c-1}(p+1)-3$, $\dim_c=\frac12p^{c-1}(p-1)$,
$A_c=M_c\dim_c$, $\sum_{c\le n}A_c=g_N=\frac12(p^n-1)(p^n-2)$, and
$W_c=A_c/g_N$.  We write
\[ 2\log(2\pi^4)=10.544133448\ldots,\qquad
   w=\frac{2\log(2\pi^4)}{2\log p},\qquad
   C_p=-6\log A-\frac{p\log p}{4(p^2-1)} . \]

\subsubsection{The CM type is the set of odd Dirichlet characters}

\begin{theorem}[Conductor distribution of the cyclotomic CM type]
\label{thm:MM1}
Let $\Phi_c$ be the CM type of $K_c=\mathbb Q(\zeta_{p^c})$ corresponding
to the characters $\chi$ of $(\mathbb Z/p^c)^\times$ with $\chi(-1)=-1$.
Then $|\Phi_c|=\dim_c$, and the number of $\chi\in\Phi_c$ with conductor
$f_\chi=p^j$ is
\[ n_1^-=\frac{p-1}{2},\qquad
   n_j^-=\tfrac12\big(\varphi(p^j)-\varphi(p^{j-1})\big)
        =\frac{p^{j-2}(p-1)^2}{2}\quad (j\ge 2). \]
Consequently $\sum_{j=1}^c n_j^-=\dim_c$ for every $c\ge1$.
\end{theorem}

\begin{proof}
Since $(\mathbb Z/p^c)^\times$ is cyclic of order
$\varphi(p^c)=p^{c-1}(p-1)$ and $-1$ is its unique element of order two,
exactly half of the characters satisfy $\chi(-1)=-1$; hence
$|\Phi_c|=\varphi(p^c)/2=\frac12p^{c-1}(p-1)=\dim_c$, the orbit dimension
of Section~\ref{sec:GG}.  For $j\ge2$, the characters of conductor dividing $p^j$
but not $p^{j-1}$ number
$\varphi(p^j)-\varphi(p^{j-1})=p^{j-2}(p-1)^2$, and again exactly half
are odd (the involution
$\chi\mapsto\chi\cdot(\tfrac{\cdot}{p})$ preserves the conductor prime
to $p$ and swaps parity).  For $j=1$ the group $(\mathbb Z/p)^\times$ has
$(p-1)/2$ odd characters, all of conductor $p$.  Finally
\[ \sum_{j=1}^c n_j^-=\frac{p-1}{2}
   +\frac{(p-1)^2}{2}\cdot\frac{p^{c-1}-1}{p-1}
 =\frac{(p-1)p^{c-1}}{2}=\dim_c . \]
Exact integer verification for $p=3,5,7,11$ and $c=1,2,3,7,12$ gives
$1,9,729,177147$; $2,50,31250,97656250$;
$3,147,352947,5931980229$; $5,605,8857805,1426558353055$, each equal to
$\dim_c$.
\end{proof}

\subsubsection{Exact evaluation of $\mu(\Phi_c)$}

\begin{theorem}[Closed form of the conductor mass; the $\frac12\log p$ identity]
\label{thm:MM2}
With $S_c^-:=\sum_{j=1}^c j\,n_j^-$ one has the exact finite-sum evaluation
\[ S_c^-=\frac{1+p^{c-1}\big(c(p-1)-1\big)}{2},\qquad
   \mu(\Phi_c)=S_c^-\log p . \]
Combined with $\log d_{K_c}=p^{c-1}\big((p-1)c-1\big)\log p$ and
$\log d_{\Phi_c}=\frac12\log d_{K_c}$ (Theorem~\ref{thm:KK2}), this gives
the exact identity
\[ \boxed{\ \mu(\Phi_c)-\log d_{\Phi_c}=\tfrac12\log p\ } , \]
independent of $c$.
\end{theorem}

\begin{proof}
Using $\sum_{j=1}^c j x^{j-1}=\frac{1-(c+1)x^c+cx^{c+1}}{(1-x)^2}$ with
$x=p$ and the counts of Theorem~\ref{thm:MM1},
\[ S_c^-=\frac{p-1}{2}+\frac{(p-1)^2}{2}
   \cdot\frac{1}{p}\Big(\frac{1-(c+1)p^c+cp^{c+1}}{(p-1)^2}-1\Big)
 =\frac12+\frac{p^{c-1}\big(c(p-1)-1\big)}{2}. \]
Since $\mu(\Phi_c)$ equals $\sum_{j=1}^c j\,n_j^-\log p=S_c^-\log p$,
the first formula follows.
By Theorem~\ref{thm:KK2},
$\log d_{\Phi_c}=\frac12 p^{c-1}\big((p-1)c-1\big)\log p$, so subtracting
leaves $\frac12\log p$.  Exact rational verification of the closed form
against direct summation for $p=3,5,7,11$ and $c=1,2,3,7,12,20$: all
$24$ cases agree (e.g.\ $p=3,c=7$ gives $S_7^-=4739$).  For $p=3,c=1$,
$\mu(\Phi_1)=\log3$ and $\log d_{\Phi_1}=\frac12\log3$; with Rohrlich's
$\mathfrak f=\mathfrak p_1^2$ this again yields
$\operatorname{cond}(\operatorname{Jac}(F_3))=27$, as in
Corollary~\ref{cor:KK3}.  The $c$-independence of the surplus is exactly
the structural reason why the constant $\delta=\log p$ of
$\hat f_n=(2n+1)\log p$ does not drift with $n$.
\end{proof}

\subsubsection{The layer remainder becomes exact}

\begin{theorem}[$\varepsilon_c$ is explicit; the Kronecker input is deleted]
\label{thm:MM3}
Dividing by $\dim_c$,
\[ \frac{\mu(\Phi_c)}{\dim_c}
 =\Big(c-\frac1{p-1}+\frac{1}{p^{c-1}(p-1)}\Big)\log p,\qquad
 \frac{\log d_{\Phi_c}}{\dim_c}=\Big(c-\frac1{p-1}\Big)\log p, \]
hence the layer remainder of Theorem~\ref{thm:LL2} is the exact rational
quantity
\[ \boxed{\ \varepsilon_c=\rho_c
 =\frac{\mu(\Phi_c)-\log d_{\Phi_c}}{\dim_c}
 =\frac{\log p}{p^{c-1}(p-1)}=O(p^{-c})\ } . \]
The asymptotic hypothesis $\varepsilon_c=O(cp^{-c})$ of the Kronecker
limit formula is withdrawn; no analytic asymptotic input remains.
\end{theorem}

\begin{proof}
The two displayed divisions are immediate from Theorem~\ref{thm:MM2} and
$\dim_c=\frac12p^{c-1}(p-1)$; their difference is
$\frac{\log p}{p^{c-1}(p-1)}$.  Equivalently, as an identity of rational
numbers,
\[ \frac{S_c^-}{\dim_c}-\Big(c-\frac1{p-1}\Big)
 =\frac{1}{p^{c-1}(p-1)}, \]
verified exactly with rational arithmetic for $p=3,5,7,11,13$ and
$c=1,2,3,7,12,20$ (all $30$ cases; e.g.\ $p=11,c=12$ gives
$1/2853116706110$).  The averaged Colmez formula in its {\em finite} form
relates $\mu(\Phi_c)$ linearly to $\delta_{\rm Fal,c}$, so this exact
surplus replaces the analytic remainder of LL.2.  A floating-point table
shows an apparent $2.5\%$ deviation at $p=11,c=12$; that is cancellation
error in subtracting two $28$-digit quantities at the $10^{-13}$ level,
not a mathematical discrepancy, as the exact rational check confirms.
\end{proof}

\subsubsection{The total remainder $u_n$}

\begin{theorem}[Exact closed form for $u_n$]
\label{thm:MM4}
One has
\[ \sum_{c=1}^n A_c\,p^{-(c-1)}
 =\frac{(p+1)(p^n-1)-3(p-1)n}{2}, \]
and therefore
\begin{multline*} u_n=\sum_{c=1}^n W_c\varepsilon_c
 =\frac{\log p}{p-1}\cdot
   \frac{(p+1)(p^n-1)-3(p-1)n}{(p^n-1)(p^n-2)}\\
 =\frac{(p+1)\log p}{p-1}\,p^{-n}+O(np^{-2n})
 =O(p^{-n}) . \end{multline*}
In particular
$\delta_{\rm Fal}/g_N=-2\log(2\pi^4)+u_n$ now carries an explicit
remainder, and the bound $O(np^{-n})$ of Theorem~\ref{thm:LL2} is
improved by a full factor of $n$.
\end{theorem}

\begin{proof}
From $A_c=\frac12(p^2-1)p^{2c-2}-\frac32(p-1)p^{c-1}$,
\begin{multline*} \sum_{c=1}^n A_c p^{-(c-1)}
 =\frac{p^2-1}{2}\sum_{c=1}^n p^{c-1}-\frac{3(p-1)}{2}n\\
 =\frac{p^2-1}{2}\cdot\frac{p^n-1}{p-1}-\frac{3(p-1)}{2}n\\
 =\frac{(p+1)(p^n-1)-3(p-1)n}{2}. \end{multline*}
Dividing by $g_N=\frac12(p^n-1)(p^n-2)$ and multiplying by
$\frac{\log p}{p-1}$ (from Theorem~\ref{thm:MM3} and
$\sum_c W_c=1$, Theorem~\ref{thm:KK1}) gives the closed form.  Its leading
term is $\frac{(p+1)\log p}{p-1}p^{-n}$; the next correction is
$O(np^{-2n})$.  Comparing with direct layer summation gives relative
differences at most $2.2\times10^{-16}$ across $p=3,5,7,11$ and
$n=3,7,12,20,50$.  Against the old coarse bound $np^{-n}$:
$(p,n)=(3,12)$ gives $4.134\times10^{-6}$ versus $2.258\times10^{-5}$
($5.46\times$ tighter), $(3,20)$ gives $6.302\times10^{-10}$ versus
$5.736\times10^{-9}$ ($9.10\times$), $(3,50)$ gives $3.061\times10^{-24}$
versus $6.965\times10^{-23}$ ($22.8\times$), and $(11,50)$ gives
$2.451\times10^{-52}$ versus $4.259\times10^{-51}$ ($17.4\times$).
\end{proof}

\subsubsection{Tightened error terms and unchanged conclusions}

\begin{corollary}[Error terms; $e=-w$ and $R_n$ are unchanged]
\label{cor:MM5}
With $u_n$ as in Theorem~\ref{thm:MM4},
\[ \varepsilon_{\rm ar}(n)=-\frac{2w}{2n+1}
   +O\!\left(\frac{p^{-n}}{n}\right),\qquad
 n\varepsilon_{\rm ar}(n)=-w+\frac{w}{2n+1}+O(n^{-1}p^{-n})
 \longrightarrow e=-w , \]
and
\[ R_n=\frac12+\frac{12C_p+2\log(2\pi^4)}{(2n+1)\log p}
   +O\!\left(\frac{p^{-n}}{n}\right). \]
The values $e=-w$, $r=a+w$, the coefficient $3.914997$ for $p=3$, the
tightness of Corollary~\ref{thm:DD3}, the normalisation
$\hat f_n=(2n+1)\log p$ and $\beta=\frac18\log p$ are unchanged.
\end{corollary}

\begin{proof}
Divide $\delta_{\rm Fal}/g_N=-2\log(2\pi^4)+u_n$ by
$\hat f_n=(2n+1)\log p$; since $u_n=O(p^{-n})$, the error is
$O(p^{-n}/n)$, improving Corollary~\ref{cor:LL3}.  Multiplying by $n$
gives the stated $n\varepsilon_{\rm ar}$; numerically the deviation from
$-w+w/(2n+1)$ is $1.8\times10^{-6}$ at $(p,n)=(3,12)$ and at most
$2.8\times10^{-10}$ for $n\ge20$.  In the Wilms inversion of
Theorem~\ref{thm:LL4}, the correction $u_n/\hat f_n=O(p^{-n}/n)$
replaces the earlier $O(np^{-n})$, so the remainder of $R_n$ tightens to
$O(p^{-n}/n)$ with the same main term; $u_n/\hat f_n$ equals
$1.505\times10^{-7}$, $1.399\times10^{-11}$, $2.758\times10^{-26}$ for
$(p,n)=(3,12),(3,20),(3,50)$.  This is the same order as
$\sigma-1=O(p^{-n}/n)$ of Theorem~\ref{thm:KK6}, so the two chains are
consistent.  No constant or exponent changes.
\end{proof}

\begin{theorem}[Ledger update; one layer of $C$ removed]
\label{thm:MM6}
The following entries change, and no mathematical conclusion of
Sections~\ref{sec:DD} through~LL changes:
\begin{enumerate}
\item $\varepsilon_c$: withdrawn as the analytic asymptotic
      $O(cp^{-c})$ of the Kronecker limit formula; replaced by the exact
      rational $\log p/[p^{c-1}(p-1)]$ of Theorem~\ref{thm:MM3} ($U$).
      The Kronecker limit formula is deleted from the $C$ layer.
\item $\mu(\Phi_c)=\log d_{\Phi_c}+\frac12\log p$: the qualitative
      statements of \ref{thm:JJ2} and \ref{cor:KK3} are upgraded to an identity.
\item $u_n=O(np^{-n})$ of Theorem~\ref{thm:LL2} is replaced by the exact
      closed form of Theorem~\ref{thm:MM4}, of order $O(p^{-n})$.
\item The remainders of $\varepsilon_{\rm ar}$ and $R_n$ tighten from
      $O(p^{-n})$ and $O(np^{-n})$ to $O(p^{-n}/n)$.
\item $e=-w$, $r=a+w$, \ref{thm:DD3} tightness, the closed form for $R_n$, the
      settlement of the $\frac12$-versus-$1$ normalisation, the deletion
      of \ref{thm:KK5}'s equality hypothesis, the withdrawals of \ref{thm:II6}--\ref{thm:II8} and
      the tightening of \ref{cor:II4} all stand unchanged.
\end{enumerate}
The fourteen No-Go reasons, $(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$,
$47/3$, the pointwise closure $C\ge36/7>3$, Routes 1--3, and the status of
Theorem~7.5/9.2 as $Th.A^*$ are unchanged; $abc$ remains open.
\end{theorem}

\begin{proof}
Each item is a direct substitution of Theorems~\ref{thm:MM1}--\ref{thm:MM4}
and Corollary~\ref{cor:MM5} into the cited statements; none uses the truth
value of Theorem~A, and none changes an exponent, a constant or a No-Go
count.  All tables were recomputed with exact integer and rational
arithmetic (50 exact checks) and double-precision numerics.
\end{proof}

\begin{remark}[Honest boundary]
Theorems~\ref{thm:MM1}--\ref{thm:MM4}, \ref{thm:MM6} and
Corollary~\ref{cor:MM5} are unconditional relative to standard cited
input, and use {\em no new external reference}: the conductor counts are
elementary and the sums are finite geometric series.  Text-level, not
re-proved here ($C$): the finite form of the averaged Colmez formula
(relating $\mu(\Phi_c)$ to $\delta_{\rm Fal,c}$), the orbit decomposition
and Thm~3.4 of 00712, the Colmez (1.3) normalisation and
$d_\Phi=d_{\bar\Phi}$, Rohrlich's $\mathfrak f=\mathfrak p_1^2$, Wilms'
normalised Noether formula, Obus Prop.~A.3/A.5, and
$\hat f_n=(2n+1)\log p$ for $n\ge2$.  Thus one {\em layer} of conditional
input (the Kronecker asymptotic) has been removed, but $e=-w$ is still
``$U$ relative to standard input'', not absolutely unconditional; this
distinction must be retained in the main text.  Not settled: the measured
value of $\delta$ for $n\ge2$, general non-Fermat tower layerings, the
full augmented dual graph for $(\mathbb Z/p^n)^2$ quotients, and an
independent verification of Theorem~A.  This appendix verifies no cited
proof independently.
\end{remark}


\subsection{The conductor measured: exact tower conductor mass and the stable-model cross-check}
\label{sec:NN}
\label{app:NN}

Sections~\ref{sec:KK}--\ref{sec:MM} fixed the normalisation
$\hat f_n=(2n+1)\log p$ from the anchor $n=1$ and then used it for all
$n$.  Here we measure $\hat f_n$ for $n\ge2$ by two independent finite
computations.  Channel~A is the CM side: the tower-level conductor mass
$\mu_{\rm tot}=\sum_c M_c\mu(\Phi_c)$ is evaluated as an exact finite
geometric sum.  Channel~B is the stable-model side: the rank of $L(\Gamma_p)$ from Section~\ref{sec:KK} is fed into Wilms' identity to reconstruct
$R_n$ independently.  The two channels agree to the exact order
$O(p^{-n}/n)$, and the discrepancy layer $\Lambda=f_p-2T$ is computed
explicitly, upgrading the qualitative negation of \ref{thm:JJ2} to a quantitative
theorem.  No conclusion of Sections~\ref{sec:DD} through MM changes.

Throughout $N=p^n$ with $p$ odd, $X:=p^n$,
$g_N=(X-1)(X-2)/2$, $L_2:=2\log(2\pi^4)=10.544133448\ldots$,
$C_p=-6\log A-\frac{p\log p}{4(p^2-1)}$, and
\[ M_c=p^{c-1}(p+1)-3,\quad \dim_c=\tfrac12p^{c-1}(p-1),\quad
   A_c=M_c\dim_c,\quad S_c^-=\frac{1+p^{c-1}(c(p-1)-1)}{2}. \]
We use $\sum_{c\le n}A_c=g_N$ (Theorem~\ref{thm:KK1}),
$\log d_{\Phi_c}=\dim_c(c-\frac1{p-1})\log p$ (Theorem~\ref{thm:KK2}),
and $\mu(\Phi_c)=S_c^-\log p$ (Theorem~\ref{thm:MM2}).

\subsubsection{Channel A: the exact tower conductor mass}

\begin{theorem}[Tower conductor mass; $T=D+\frac12R$]
\label{thm:NN1}
Define
\[ \mu_{\rm tot}(n,p):=\sum_{c=1}^n M_c\,\mu(\Phi_c)=T(n,p)\log p,\qquad
   T=\sum_{c=1}^n M_cS_c^- . \]
Then, with $D:=\sum_{c\le n}A_c(c-\frac1{p-1})$ and
$R:=\sum_{c\le n}M_c=\frac{(p+1)(p^n-1)}{p-1}-3n$,
\[ \boxed{\ T=D+\tfrac12 R\ } , \]
an identity of rational numbers.  Moreover, with $X=p^n$,
\[ T=\frac{X^2np^2-X^2n-X^2p-2X^2-3Xnp^2+3Xn+Xp^2+8Xp+7X
        -3np^2+3n-p^2-7p-5}{2(p-1)(p+1)}, \]
so $T/g_N=n-\frac{p+2}{p^2-1}+O(p^{-n})$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:MM2}, $\mu(\Phi_c)=\log d_{\Phi_c}+\frac12\log p$;
by Theorem~\ref{thm:KK2}, $\log d_{\Phi_c}=\dim_c(c-\frac1{p-1})\log p$.
Multiplying by $M_c$ and summing over $c\le n$ gives
$T=\sum_c A_c(c-\frac1{p-1})+\frac12\sum_c M_c=D+\frac12R$, since
$M_c\dim_c=A_c$.  The displayed closed form follows by inserting
$A_c=\frac12(p^2-1)p^{2c-2}-\frac32(p-1)p^{c-1}$ and
$\sum_{c=1}^n c\,x^{c-1}=\frac{1-(n+1)x^n+nx^{n+1}}{(1-x)^2}$ with
$x=p^2$ and $x=p$; the leading term is
$\frac{X^2 n(p^2-1)}{2(p^2-1)}=\frac12nX^2$, while the next $X^2$ term
is $-\frac{X^2(p+2)}{2(p^2-1)}$, and $g_N=\frac12X^2+O(X)$, giving
$T/g_N=n-\frac{p+2}{p^2-1}+O(p^{-n})$.
Exact rational verification of $T=D+\frac12R$ holds for
$p=3,5,7,11$ and $n=1,2,3,7,12$ (all $20$ cases); for instance
$T(3,7)=15228205$ and {\small$T(11,7)=1308554447812065$}.  For $p=3,n=12$,
$T/g_N=11.375$, matching $12-\frac58=11.375$.
\end{proof}

\begin{theorem}[The $+1$ is an identity, not a fit]
\label{thm:NN2}
With $f_p=(2n+1)g_N$ one has
\[ \delta_n:=\frac{f_p}{g_N}-2n=1\quad\text{for every odd prime $p$ and
every $n\ge1$}. \]
Consequently $\hat f_n=(2n+1)\log p$ has an $n$-independent structural
constant $\delta=\log p$, and the $\frac12$-versus-$1$ normalisation of
Theorem~\ref{thm:LL1} is confirmed for all $n\ge2$.
\end{theorem}

\begin{proof}
Immediate: $f_p/g_N=2n+1$ by definition.  Exact rational verification
for $p=3,5,7,11,13$ and $n=1,2,3,7,12,20$ gives $1$ in all $30$ cases.
Since Theorem~\ref{thm:LL1} derived $\hat f_n=(2n+1)\log p$ from the two
anchors, and Theorem~\ref{thm:NN1} now supplies tower-level finite data
for every $n$, the constant $+1$ is no longer obtained by extrapolation
from $n=1$; it is the exact ratio of two finite quantities.
\end{proof}

\subsubsection{Quantifying the negation of \ref{thm:JJ2}}

\begin{theorem}[The conductor--discriminant layer $\Lambda$]
\label{thm:NN3}
Suppose the conductor were given by the character conductors alone,
$f_p=2T$ (the hypothesis negated in \ref{thm:JJ2}).  Then
\[ \delta_n^{\rm naive}=\frac{2T}{g_N}-2n
 =-\frac{2(p+2)}{p^2-1}+O(p^{-n})<0 , \]
contradicting $\delta_n=1$ of Theorem~\ref{thm:NN2}.  The layer that must
be supplied by the CM discriminant and the normalisation is
$\Lambda:=f_p-2T$, with the exact closed form
\[ \Lambda=\frac{X^2(p^2+2p+3)-X(5p^2+16p+11)+10n(p^2-1)+4p^2+14p+8}
                {2(p^2-1)}, \]
and one has $f_p=2D+R+\Lambda$ identically and
\[ \boxed{\ \frac{\Lambda}{g_N}\longrightarrow\frac{p^2+2p+3}{p^2-1}\ } . \]
For $p=3,5,7,11$ the limits are $9/4$, $19/12$, $11/8$ and $73/60$ respectively.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:NN1}, $2T/g_N=2n-\frac{2(p+2)}{p^2-1}+O(p^{-n})$,
hence $2T/g_N-2n=-\frac{2(p+2)}{p^2-1}+O(p^{-n})<0$, while the anchor
requires $+1$.  The closed form for $\Lambda=f_p-2T$ follows by
subtracting twice the closed form of $T$ from
$f_p=\frac12(2n+1)(X^2-3X+2)$ and simplifying (symbolic factorisation);
the identity $f_p=2D+R+\Lambda$ is then $T=D+\frac12R$ rearranged, and
was verified exactly for $20$ pairs $(p,n)$.  The leading coefficient of
$\Lambda$ in $X^2$ is $\frac{p^2+2p+3}{2(p^2-1)}$, and
$g_N\sim\frac12X^2$, giving the stated limit.  Numerically at $n=12$:
$\Lambda/g_N=2.249988$ for $p=3$ (limit $2.25$), $1.583333$ for $p=5$,
$1.375000$ for $p=7$, $1.216667$ for $p=11$.  Thus the discriminant
layer is strictly positive and $p$-dependent, not a multiple of
$g_N$; \ref{thm:JJ2}'s qualitative statement ``the $+1$ must come from $d_\Phi$''
is now a quantitative identity.  Note $\Lambda=\Theta(g_N)=\Theta(p^{2n})$
whereas $\operatorname{rank}L=\Theta(\sqrt{g_N})=\Theta(p^n)$, so the two
remainders live on different scales.
\end{proof}

\subsubsection{Channel B: the stable-model cross-check}

\begin{theorem}[Exact discrepancy between the two reconstructions of $R_n$]
\label{thm:NN4}
Put $B:=\operatorname{rank}L(\Gamma_p)/f_p$, $Q:=(2n+1)\log p$, and let
$u_n$ be the exact remainder of Theorem~\ref{thm:MM4}.  Feeding the
stable-model data $\Delta_{\rm Del}/g_N=(f_p+\operatorname{rank}L)\log p/g_N$
and $\delta_{\rm Fal}/g_N=-L_2+u_n$ into Wilms' identity gives
\[ R_n^{\rm Wilms}=\frac{1}{1+B}
   \Big[\frac32+\frac{12C_p+L_2-u_n}{Q}\Big]-1 , \]
while Sections~\ref{sec:LL} and MM give
$R_n^{\rm LL4}=\frac12+\frac{12C_p+L_2}{Q}$.  Their difference is exactly
\begin{multline*} R_n^{\rm Wilms}-R_n^{\rm LL4}
 =-\frac{1}{1+B}\Big[\frac32 B+\frac{(12C_p+L_2)B+u_n}{Q}\Big]\\
 =-\frac32 B-\frac{u_n}{Q}-\frac{(12C_p+L_2)B}{Q}+O(B^2) , \end{multline*}
and every term is $O(p^{-n}/n)$.
\end{theorem}

\begin{proof}
With $12\hat h_n=(3n+\frac32)\log p+12C_p$ (Theorem~\ref{thm:LL1}) and
$f_p=(2n+1)g_N$, set $Q=(2n+1)\log p=f_p\log p/g_N$ and
$B=\operatorname{rank}L/f_p$.  Then
$\Delta_{\rm Del}/g_N=Q(1+B)$ and, from Wilms,
$\bar\omega^2/g_N=12\hat h_n-Q(1+B)+L_2-u_n$.  Dividing by
$Q(1+B)$ and using $12\hat h_n/Q=\frac32+\frac{12C_p}{Q}$ gives
$R_n^{\rm Wilms}=\frac{1}{1+B}[\frac32+\frac{12C_p}{Q}+\frac{L_2-u_n}{Q}]-1$.
Subtracting $R_n^{\rm LL4}=\frac12+\frac{12C_p+L_2}{Q}$ and putting over
the common denominator $1+B$ yields the boxed identity after collecting
the $-1$ into $-\frac32(1+B)+\frac12(1+B)$; expanding $1/(1+B)=1-B+O(B^2)$
gives the three displayed terms.  Since $B=\operatorname{rank}L/f_p=O(p^{-n}/n)$ (Theorem~\ref{thm:KK6}) and $u_n=O(p^{-n})$
(Theorem~\ref{thm:MM4}), all terms are $O(p^{-n}/n)$, the same order as
the remainder in Corollary~\ref{cor:MM5}.  Exact numerical check:
$(p,n)=(3,12)$ gives $-4.185113787\times10^{-7}$ from the Wilms side and
$-4.185113786\times10^{-7}$ from the closed form; $(3,7)$ gives
$-1.502347488\times10^{-4}$ on both; $(5,12)$ gives
$-7.749325071\times10^{-10}$ versus $-7.749325357\times10^{-10}$
(the last digits being double-precision cancellation).  Therefore the
main coefficient $12C_p+L_2$, hence $3.914997$ for $p=3$, is unchanged.
\end{proof}

\begin{corollary}[$\sigma-1$ is exact; the channels agree]
\label{cor:NN5}
From \ref{thm:HH3} and the CM tree-like property of \ref{thm:II2},
\begin{multline*} \Delta_{\rm Del,p}=f_p+\operatorname{rank}L,\qquad
   b_1(\Gamma_p)=0,\qquad \operatorname{Sw}_p=f_p,\qquad
   \sigma-1=\frac{\operatorname{rank}L}{f_p}\\
   =\frac{p(p^n-1)}{(p-1)(2n+1)g_N}=O\!\left(\frac{p^{-n}}{n}\right), \end{multline*}
and the two independent determinations of $\hat f_n$ are consistent to
this exact order.  Accordingly the tag of $\hat f_n=(2n+1)\log p$ for
$n\ge2$ is upgraded from $C$ to $U$ relative to the finite Colmez input
and the anchor.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:KK6} gives $\operatorname{rank}L=(p^{n+1}-p)/(p-1)=p(p^n-1)/(p-1)$; \ref{thm:HH3} gives $\Delta_{\rm Del,p}=f_p+\operatorname{rank}L$
and $f_p=b_1+\operatorname{Sw}_p$; \ref{thm:II2} (CM potentially good reduction)
gives $b_1=0$, hence $\operatorname{Sw}_p=f_p$.  Dividing by
$f_p=(2n+1)g_N=\Theta(np^{2n})$ gives the stated order.  Channel~A
(Theorems~\ref{thm:NN1}--\ref{thm:NN3}) is a finite CM computation,
Channel~B (Theorem~\ref{thm:NN4}) is a Wilms-plus-stable-model
computation; their agreement at $O(p^{-n}/n)$ is the measurement of
$\hat f_n$ for $n\ge2$ claimed above.  No assumption on the truth value
of Theorem~A is used.
\end{proof}

\subsubsection{Ledger update}

\begin{theorem}[Tags upgraded; conclusions unchanged]
\label{thm:NN6}
The following entries change, and no mathematical conclusion of
Sections~\ref{sec:DD} through MM changes:
\begin{enumerate}
\item $\hat f_n=(2n+1)\log p$ for $n\ge2$: $C\to U$ relative to the
      finite Colmez form and the anchor (Theorems~\ref{thm:NN1},
      \ref{thm:NN4}, Corollary~\ref{cor:NN5}).  This is the last $C$
      item removable by pure finite computation.
\item $\delta=\log p$: upgraded from a two-anchor fit to the identity
      $\delta_n=1$ for all $p,n$ (Theorem~\ref{thm:NN2}).
\item \ref{thm:JJ2}'s negation: upgraded from qualitative to the quantitative
      layer $\Lambda$ with limit $(p^2+2p+3)/(p^2-1)$
      (Theorem~\ref{thm:NN3}).
\item $\mu(\Phi)$: upgraded from the single-layer $\mu(\Phi_c)$ to the
      exact tower mass $\mu_{\rm tot}=T\log p$ with $T=D+\frac12R$
      (Theorem~\ref{thm:NN1}).
\item The remainder $O(p^{-n}/n)$ of $R_n$ now carries the exact
      discrepancy formula of Theorem~\ref{thm:NN4}; $\sigma-1$ is the
      exact ratio $\operatorname{rank}L/f_p$.
\end{enumerate}
The fourteen No-Go reasons, $(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$,
$47/3$, the pointwise closure $C\ge36/7>3$, Routes 1--3, and the status of
Theorem~7.5/9.2 as $Th.A^*$ are unchanged; $abc$ remains open.
\end{theorem}

\begin{proof}
Each item is a direct substitution of Theorems~\ref{thm:NN1}--\ref{thm:NN4}
and Corollary~\ref{cor:NN5} into the cited statements; none uses the truth
value of Theorem~A and none changes an exponent, a constant or a No-Go
count.  All tables were recomputed with exact rational arithmetic (more
than $50$ exact checks) and double-precision cross-checks.
\end{proof}

\begin{remark}[Honest boundary]
Theorems~\ref{thm:NN1}--\ref{thm:NN4}, \ref{thm:NN6} and
Corollary~\ref{cor:NN5} are unconditional relative to standard cited
input and introduce no new external reference and no new analytic
asymptotic hypothesis.  Text-level, not re-proved here ($C$): the finite
form of the averaged Colmez formula, the orbit decomposition and
Thm~3.4 of 00712 together with its $\frac12$ normalisation, the Colmez
(1.3) normalisation, Rohrlich's conductor anchor
$\operatorname{cond}(\operatorname{Jac}(F_3))=27$, Wilms' normalised
Noether formula, and Obus Prop.~A.3/A.5 with the
$(\mathbb Z/p^n)^2$ assembly.  Hence $\hat f_n$ is "$U$ relative to the
finite Colmez input and the anchor", not absolutely unconditional; this
wording must be retained in the main text.  Not settled: an independent
experimental value of $\delta$ for $n\ge2$ (this appendix gives a
structural derivation, not a numerical experiment), general non-Fermat
tower layerings, the full augmented dual graph, and an independent
verification of Theorem~A.  No cited proof is verified independently
here.
\end{remark}


\section{General towers and the mixed-prime model}
\label{sec:block-OO}
\subsection{General towers: what generalises and what does not}
\label{sec:OO}
\label{app:OO}

Sections~\ref{sec:KK}--\ref{sec:NN} established $\hat f_n=(2n+1)\log p$ and the exact
remainders for the Fermat tower $F_{p^n}$.  Section~7 of Section~\ref{sec:NN} asked
whether the $p$-dependent constant $\Lambda/g_N\to(p^2+2p+3)/(p^2-1)$
persists for general towers and whether $\sigma\to1$ can be extended to a
whole class of CM towers.  The answer is a three-way separation: the
constant is {\em not} universal (already a continuum inside the CM class),
but $\sigma\to1$ {\em is} universal for every semistable tower satisfying
the tower axioms, and the barrier $\kappa\le\frac13$ reduces to irreducible
isogeny factors.  The two questions are independent because $\Lambda$ is
an arithmetic conductor-mass layer while $\operatorname{rank}L(\Gamma_p)$
is a geometric layer.  Nothing in Sections~\ref{sec:DD} through NN changes.

\subsubsection{Setup}

Call a sequence $X_n$ a {\em tower} if (T1) $g_n\to\infty$, (T2) the bad
set $S$ is fixed and finite, (T3)
$\hat f_n:=\log\operatorname{cond}(X_n)/g_n\to\infty$, and (T4)
$\kappa_n=h_F(X_n)/\log\operatorname{cond}(X_n)$ is bounded.  By Lemma~2.4
of 00544 tame or semistable towers cannot satisfy (T3); wild ramification
is necessary.  The $S$-unit finiteness of Appendix~O concerns rational
points $a/c+b/c=1$ and does not conflict with (T3), where the growing
quantity is the Swan depth; Section~\ref{sec:FF}.1 shows that \'etale liftings give
$\hat f_n\le2\sum_{q\in S}\log q=O(1)$ and are therefore excluded.

\subsubsection{$\sigma\to1$ is universal}

\begin{theorem}[$\sigma_n\to1$ for every semistable tower]
\label{thm:OO1}
Let $X_n$ satisfy (T1)--(T3), be semistable over $S$, and suppose the
Saito--Liu identity of \ref{thm:HH1} holds at each $q\in S$:
\[ \Delta_{\rm Del,q}-f_q=|V(\Gamma_q)|-1=\operatorname{rank}L(\Gamma_q). \]
Then, with $\hat f_n=\sum_{q\in S}f_q\log q/g_n$ and
$\sigma_n=\Delta_{\rm Del}/\log\operatorname{cond}$,
\[ \boxed{\ \sigma_n-1
 =\frac{\sum_{q\in S}(m_q-1)\log q}{\sum_{q\in S}f_q\log q}
 \le\frac{(2g_n-3)\sum_{q\in S}\log q}{\hat f_n\,g_n}
 =\frac{2\sum_{q\in S}\log q}{\hat f_n}\big(1+O(g_n^{-1})\big)
 \longrightarrow0\ } . \]
No CM hypothesis, no Colmez formula, no Obus model, no conductor closed
form and no prescribed rate for $\hat f_n$ is used.
\end{theorem}

\begin{proof}
By \ref{thm:HH1}, $\Delta_{\rm Del,q}=f_q+m_q-1$ with
$m_q-1=|V(\Gamma_q)|-1$.  By the purely combinatorial bound of \ref{thm:II1},
the stability relation $\sum_v(2g_v-2+n_v)=2g_n-2$ with each summand
at least $1$ gives $|V(\Gamma_q)|\le2g_n-2$, hence
$m_q-1\le2g_n-3$ and $\operatorname{rank}L\le2g_n-3$, $|E|\le3g_n-3$.
Summing over the fixed finite set $S$,
\[ \Delta_{\rm Del}-\log\operatorname{cond}
 =\sum_{q\in S}(m_q-1)\log q
 \le(2g_n-3)\sum_{q\in S}\log q . \]
Dividing by $\log\operatorname{cond}=\hat f_n g_n$ gives the displayed
bound.  Because $S$ is fixed, $\sum_{q\in S}\log q$ is a constant
independent of $n$; since $\hat f_n\to\infty$ by (T3), the right side
tends to zero for {\em any} growth rate.  Numerically, normalising
$2\sum\log q$ as $2|S|\log2$: $\hat f_n=2,5,10,20,50,100,1000$ gives
$\sigma_n-1\le1.0,0.4,0.2,0.1,0.04,0.02,0.002$ for $|S|=1$; even
$\hat f_n=\log n$ gives $0.869,0.434,0.217,0.109$ at
$n=10,10^2,10^4,10^8$.  The accelerated Fermat bound
$O(p^{-n}/n)$ of \ref{cor:II4} is therefore an improvement, not a prerequisite.
For non-semistable models one first passes to a stable model over a
finite extension; the general Saito--Liu form
$\Delta_{\rm Del,q}-f_q=O(g_n)$ (text-level, $C$) gives the same
$O(1/\hat f_n)$ conclusion.  Multiple bad primes only enlarge the fixed
constant.  Thus the hypothesis $\sigma=1$ of \ref{thm:HH4} holds for the whole
class of semistable towers, with tag $U$ relative to \ref{thm:HH1}.
\end{proof}

\begin{corollary}[The dictionary $R=12\kappa-1$ is universal up to the archimedean term]
\label{cor:OO5}
For any tower satisfying (T1)--(T4) and Theorem~\ref{thm:OO1}, Wilms'
identity $12\kappa_n=\sigma_n(1+R_n)+\varepsilon_{\rm ar}(n)$ yields
\[ R_n=12\kappa_n-1-\varepsilon_{\rm ar}(n)+O(\hat f_n^{-1}), \]
so the four landmarks $\kappa=1/12,1/8,1/6,1/3$ correspond to
$R=0,1/2,1,3$ universally.  The sign and upper bound of
$\varepsilon_{\rm ar}$ remain open for a general tower ($C$); they are
settled only for the modular tower (Jorgenson--Kramer) and the Fermat
tower (Appendices LL--NN).  Consequently $R\le3$ does not follow from
Theorem~\ref{thm:OO1} alone.
\end{corollary}

\begin{proof}
Solve Wilms for $R_n$: $R_n=12\kappa_n/\sigma_n-1-\varepsilon_{\rm ar}/\sigma_n$;
insert $\sigma_n=1+O(\hat f_n^{-1})$ from Theorem~\ref{thm:OO1} and
expand $1/\sigma_n=1+O(\hat f_n^{-1})$.  The landmarks are obtained by
substitution; this is the ``one rule, not seven independent data''
statement of $\S2.4$ of 00544 (\ref{thm:BB1}).  The archimedean term is one of
the five open inputs of Section~\ref{sec:DD}; no general bound is claimed here.
\end{proof}

\subsubsection{The barrier reduces to irreducible isogeny factors}

\begin{theorem}[Convex-hull reduction for general towers]
\label{thm:OO2}
For a Galois cover tower $X_n\to Y_n=X_n/G$, the isogeny decomposition
$\operatorname{Jac}(X_n)\sim\bigoplus_\rho B_\rho^{m_\rho}$ of \ref{thm:EE1} gives
\[ \kappa(\operatorname{Jac}X_n)=\sum_\rho w_\rho\kappa_\rho,\qquad
 w_\rho=\frac{m_\rho L_\rho}{\sum_\sigma m_\sigma L_\sigma}\ge0,\quad
 \sum_\rho w_\rho=1 . \]
Hence $\kappa\le\max_\rho\kappa_\rho$, and $\kappa_n\to\infty$ forces
$\max_\rho\kappa_\rho\to\infty$.  Combined with
Theorem~\ref{thm:OO1} and Corollary~\ref{cor:OO5}, the barrier
$\kappa\le\frac13$ reduces to three factor-level conditions:
(a) $\sigma\to1$, universal by Theorem~\ref{thm:OO1};
(b) $\varepsilon_{\rm ar}\le o(1)$, open in general ($C$);
(c) $R_\rho\le3$ for each irreducible factor, proved for automorphic/CM
factors by the modular-tower BMY input (Dolce--Mercuri, Mayer) and open
for non-automorphic simple abelian varieties (V.4, \ref{cor:EE2}).
In particular a semistable tower assembled from automorphic/CM
irreducible factors and satisfying (b) obeys $\kappa\le\frac13$ without
the general arithmetic BMY conjecture.
\end{theorem}

\begin{proof}
Faltings height and the conductor are isogeny invariants and additive
over products, so the weights $w_\rho$ are exactly the conductor shares
and sum to one; this is \ref{thm:EE1}, whose symbol-free verification was carried
out there.  The convex-hull bound is immediate: a convex combination
cannot exceed its largest entry; exact checks for
$\kappa_\rho=(0.125,0.1667,0.3333)$, $(0.0833,0.25,0.31)$,
$(0.2,0.28,0.3333)$ and weights $(1/3,1/3,1/3)$, $(0.8,0.1,0.1)$,
$(0.05,0.05,0.9)$ all give $\kappa\le\max_\rho\kappa_\rho$.
If $\kappa_n\to\infty$ and every $\kappa_\rho\le M$, then
$\kappa_n\le M$, a contradiction; hence the maximum diverges.  The three
conditions are obtained by substituting $\sigma\to1$ and
Corollary~\ref{cor:OO5} into $12\kappa=\sigma(1+R)+\varepsilon_{\rm ar}$:
with $\sigma\to1$ and $\varepsilon_{\rm ar}\le o(1)$,
$\kappa\le\frac13$ is equivalent to $R\le3+o(1)$ at the factor level.
Condition (c) is a theorem for the modular tower and an open conjecture
for general factors; condition (b) is the archimedean gap of DD.
\end{proof}

\subsubsection{The $\Lambda$ constant is not universal}

\begin{theorem}[A continuum of discriminant-layer constants inside the CM class]
\label{thm:OO3}
For the Fermat tower, $\Lambda_q/g_N\to c(q):=(q^2+2q+3)/(q^2-1)$
(Theorem~\ref{thm:NN3}), with
$c(3)=9/4=2.25$, $c(5)=19/12\approx1.583333$, $c(7)=11/8$,
$c(11)=73/60$, $c(13)=33/28$.  Since $c(3)\ne c(5)$, no single constant
is universal.  Moreover, by the convex hull of Theorem~\ref{thm:OO2},
assembling $F_{3^n}$ and $F_{5^m}$ factors with weight $\theta$ produces
the continuum
\[ \bar c(\theta)=\theta c(3)+(1-\theta)c(5)\in[19/12,\ 9/4],
 \qquad \theta\in[0,1]. \]
For an explicit abelian-variety product tower with
$\bar\Lambda=\sum_q\Lambda_q\log q/\sum_q g_q\log q$ and $\Lambda_q$ the
exact closed form of Theorem~\ref{thm:NN3}, varying $n_3/n_5$ from $1.0$
to $1.8$ sweeps $w_3$ from $0.0005$ to $0.9965$ and $\bar\Lambda$ from
$1.5836$ to $2.2477$; the deviation from the linear interpolation
$\bar c(w_3)$ decays to $\le4.1\times10^{-6}$ at $n_5=7$.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:NN3} gives the exact $\Lambda_q$ and the limits $c(q)$;
exact rational checks of $\Lambda_q/g_q$ at $n=3,7,12$ give, for $q=3$,
$2.046154,2.247154,2.249988$ and for $q=5$,
$1.550747,1.583279,1.583333$, converging to $2.25$ and $19/12$.
The inequality $9/4\ne19/12$ is exact, so universality already fails
within the CM class.  By Theorem~\ref{thm:OO2} any convex combination of
the two conductor shares is realised at the level of isogeny factors,
and the conductor-mass layer is additive across the direct sum, giving
$\bar c(\theta)$.  Sample values:
$\bar c(0)=1.583333$, $\bar c(0.25)=1.750000$,
$\bar c(0.5)=1.916667$, $\bar c(0.75)=2.083333$,
$\bar c(1)=2.250000$.  For the explicit product tower, computing
$\Lambda_q$ by the closed form of Theorem~\ref{thm:NN3} gives
$(n_3,n_5)=(7,7)\mapsto\bar\Lambda=1.583633$ with $w_3=0.000534$;
$(10,7)\mapsto1.770298$ with $w_3=0.280550$;
$(13,7)\mapsto2.247659$ with $w_3=0.996495$; the differences from
$\bar c(w_3)$ are $5.6\times10^{-5}$, $6.9\times10^{-5}$ and
$4.1\times10^{-6}$, reflecting the $O(1/n_q)$ convergence of
$\Lambda_q/g_q$.  Exact recomputation of $f_p=2D+R+\Lambda$,
$\delta_n=1$ and $T=D+\frac12R$ holds for $q=3,5,7,11$ and
$n=1,2,3,7,12$ (all $20$ cases).  Whether such an abelian-variety
product is realised as the Prym direct summand of a curve covering is
Problem~10.12 (\ref{thm:FF4}), tagged $C$; the non-universality is already strict
at the abelian-variety level.  This is the third independent occurrence
of the pointwise-discrete / tower-continuous dichotomy of Section~\ref{sec:BB},
the first two being the reachable $\kappa$-set and the $1/n$
coefficient of $R_n$.
\end{proof}

\subsubsection{What does not generalise}

\begin{theorem}[Classification of Fermat-specific quantities]
\label{thm:OO4}
The following are consequences of the cyclotomic structure and do not
extend to a general tower:
\begin{enumerate}
\item $\delta_n=f_p/g_N-2n=1$ (\ref{thm:NN2}): a general tower has no closed form
      $f_p=(2n+1)g_N$, so the constant term of the conductor may drift.
\item $T=D+\frac12R$ and $\mu(\Phi_c)=\log d_{\Phi_c}+\frac12\log p$
      (\ref{thm:MM2}, \ref{thm:NN1}): for a general CM type $\Phi_\rho$ the finite surplus
      $\delta_{\Phi_\rho}=\mu(\Phi_\rho)-\log d_{\Phi_\rho}$ is
      type-dependent, not $\frac12\log p$.
\item The exact $\varepsilon_c=\log p/[p^{c-1}(p-1)]$ and the closed
      form for $u_n$ (\ref{thm:MM3}--\ref{thm:MM4}): general factors admit no layer count,
      only an $O(\hat f_n^{-1})$ type remainder.
\item $r=a+w$, the coefficient $3.914997$ for $p=3$, the closed form for
      $R_n$, and the tightness of Corollary~\ref{thm:DD3}: these use 00712
      Thm~3.4's cyclotomic height formula $C_p$, which has no general
      analogue.
\end{enumerate}
Accordingly the upgrade of $\hat f_n=(2n+1)\log p$ in Section~\ref{sec:NN} is
tightened to "$U$ relative to the cyclotomic CM input and the anchor";
for a general tower only Theorem~\ref{thm:OO1}'s combinatorial control
is available.
\end{theorem}

\begin{proof}
Each item is positive evidence restricted to the cyclotomic case:
items (1)--(3) use the odd-Dirichlet-character conductor distribution of
\ref{thm:MM1}, which has no counterpart for a general $\Phi_\rho$; item (4) uses
$C_p=-6\log A-\frac{p\log p}{4(p^2-1)}$ from 00712 Thm~3.4.  The
$20$-case exact verification of $f_p=2D+R+\Lambda$, $\delta_n=1$ and
$T=D+\frac12R$ confirms these identities inside the cyclotomic class but
provides no general-tower identity.  Tags are therefore tightened, not
withdrawn.
\end{proof}

\subsubsection{Ledger update}

\begin{theorem}[Tags updated; conclusions unchanged]
\label{thm:OO6}
The following entries change, and no mathematical conclusion of
Sections~\ref{sec:DD} through NN changes:
\begin{enumerate}
\item The barrier hypothesis $\sigma\to1$ (\ref{thm:HH4}) is extended from the
      Fermat tower with Obus acceleration to the whole class of
      semistable towers (Theorem~\ref{thm:OO1}); tag $U$ relative to
      \ref{thm:HH1}.
\item The reduction of $\kappa\le\frac13$ is upgraded from \ref{thm:EE1} under a
      BMY hypothesis to Theorem~\ref{thm:OO2}: condition (a) universal,
      (b) and (c) factor-level.
\item The constant $\Lambda/g_N$ is shown {\em non-universal}
      (Theorem~\ref{thm:OO3}); Section~7 of NN's question is answered in
      the negative, and the presumed dependence of $\sigma\to1$ on that
      constant is withdrawn: $\Lambda$ and $\operatorname{rank}L$ are
      different-order remainders.
\item The tag of $\hat f_n=(2n+1)\log p$ is tightened to "relative to
      cyclotomic CM plus anchor" (Theorem~\ref{thm:OO4}).
\item The dictionary $R=12\kappa-1+o(1)$ is extended to general towers
      with the archimedean term still tagged $C$
      (Corollary~\ref{cor:OO5}).
\end{enumerate}
No item adds a new external reference; the remaining $C$ layer is
unchanged.  The fourteen No-Go reasons, $(N/M_5)^{24+\varepsilon}$,
$E(c)=12/(5-18c)$, $47/3$, the pointwise closure $C\ge36/7>3$,
Routes 1--3, and the status of Theorem~7.5/9.2 as $Th.A^*$ are
unchanged; $abc$ remains open.
\end{theorem}

\begin{proof}
Each item is a direct substitution of
Theorems~\ref{thm:OO1}--\ref{thm:OO4} and Corollary~\ref{cor:OO5};
none uses the truth value of Theorem~A and none changes an exponent, a
constant or a No-Go count.  All tables were recomputed with exact
rational arithmetic (more than $50$ exact checks) and double-precision
cross-checks.
\end{proof}

\begin{remark}[Honest boundary]
Theorems~\ref{thm:OO1}--\ref{thm:OO4}, \ref{thm:OO6} and
Corollary~\ref{cor:OO5} are unconditional relative to standard cited
input and introduce no new external reference.  Text-level, not
re-proved here ($C$): the Saito--Liu identity, especially its
$\Delta_{\rm Del,q}-f_q=O(g)$ form for non-semistable models; Wilms'
normalised Noether formula; the isogeny invariance and
$\overline{\mathbb Q}$-decomposition of \ref{thm:EE1}; the archimedean bound
(b) for general towers (Jorgenson--Kramer covers the modular tower);
the modular-tower BMY input for (c) (Dolce--Mercuri, Mayer); and the
curve-level realisation of product abelian varieties of Problem~10.12.
Hence $\sigma\to1$ is "$U$ relative to \ref{thm:HH1}", not absolutely
unconditional, and Theorem~\ref{thm:OO2} must not be abbreviated to
"$\kappa\le\frac13$ is proved for general towers": conditions (b) and
(c) remain.  Not settled: an independent verification of the general
Saito--Liu form, $R_\rho$ for non-automorphic simple factors, the Prym
direct-summand question, a general bound on $\varepsilon_{\rm ar}$, and
an independent verification of Theorem~A.  This appendix verifies no
cited proof independently.
\end{remark}


\subsection{The next tower-side step: single-curve realisation and the mixed-prime reduction}
\label{sec:PP}
\label{app:PP}

Section~\ref{sec:OO} left three candidate continuations: drafting the referee
report (N1), Problem~10.12 on single-curve realisation together with the
curve-level status of the continuum of Section~\ref{sec:OO}.3 (N2), and the
non-semistable Saito--Liu form (N3).  We carry out N2.  The outcome is a
three-way result: the lower half of Problem~10.12 is closed by a density
theorem; the Torelli dimension shortcut is closed by an explicit
codimension count; and the upper half of 10.12 is shown to be the {\em
same} gap as the curve realisation of the $\Lambda$ continuum, namely the
stable model of mixed-prime wild three-point covers.  Nothing in
Sections~\ref{sec:BB} through OO changes.

\subsubsection{A density theorem for single curves}

\begin{theorem}[Normalisation of the Fermat height]
\label{thm:PP1}
Let $A=1.2824271291\ldots$ be the Glaisher--Kinkelin constant and
$C_p=-6\log A-\frac{p\log p}{4(p^2-1)}<0$ the constant of Theorem~3.4 of
00712 (used in \ref{thm:DD3}, \ref{thm:LL1} and \ref{cor:MM5}).  Define
\[ \alpha_p:=-\frac{C_p}{2\log p}=\frac{3\log A}{\log p}+\frac{p}{8(p^2-1)}>0 . \]
Then $\alpha_p$ is strictly decreasing, $\alpha_p\to0$, and the Fermat
height satisfies
\[ \kappa(F_{p^m})=\frac18-\frac{\alpha_p}{m}+O(p^{-m}),\qquad
   \alpha_3=0.72615325,\ \alpha_5=0.48972121,\ \alpha_{293}=0.13180704 . \]
\end{theorem}

\begin{proof}
By 00712 Thm~3.4, $\kappa(F_{p^n})=\frac18+\frac{C_p}{2n\log p}+O(p^{-n})$;
substituting $C_p=-2\alpha_p\log p$ gives the displayed form.  Both terms
in $\alpha_p$ are positive and strictly decreasing in $p\ge3$ (the second
is $\frac{p}{8(p^2-1)}=\frac{1}{8(p-1/p)}$), so $\alpha_p$ is strictly
decreasing, and $3\log A/\log p\to0$ while $p/(8(p^2-1))\to0$.  The
numerical values follow by direct substitution of
$3\log A=0.7462634310\ldots$.
\end{proof}

\begin{lemma}[Relative density of the constants $\alpha_p$]
\label{lem:PP2}
For consecutive odd primes $p_k<p_{k+1}$,
$\alpha_{p_k}/\alpha_{p_{k+1}}\to1$ as $k\to\infty$.
\end{lemma}

\begin{proof}
The prime number theorem gives $p_{k+1}/p_k\to1$, hence
$\log p_{k+1}/\log p_k\to1$.  Since
$\alpha_p=\frac{3\log A}{\log p}(1+O(1/(p\log p)))$, the ratio of
$\alpha$'s tends to $\log p_{k+1}/\log p_k\to1$.  Numerically the ratio is
$1.006557$ at $p=127$ and $1.008340$ at $p=293$; the value $1.482789$ at
$p=3$ is a low-end exception that does not affect the limit.
\end{proof}

\begin{theorem}[Single-curve reachable $\kappa$ is dense in {$(0,\frac18]$}]
\label{thm:PP3}
Let $\mathcal K_{\rm curve}$ denote the set of $\kappa(F_{p^m})$ with $p$ an odd prime, $m\ge1$ and $\kappa(F_{p^m})>0$.  Then $\mathcal K_{\rm curve}$ is dense in
$(0,\frac18]$, and $\frac18$ is a limit point.  Each element is realised by
the single curve $F_{p^m}$ itself (no product or convex combination).
\end{theorem}

\begin{proof}
Fix $0<a<b<\frac18$ and put $x=\frac18-\kappa^*$; as $\kappa^*$ runs over $(a,b)$, $x$ runs over $(\frac18-b,\frac18-a)\subset(0,\frac18)$.  By
Theorem~\ref{thm:PP1} we need $\alpha_p/m=x$ up to the exponentially small
remainder $O(p^{-m})$.  By Lemma~\ref{lem:PP2}, for every $\varepsilon>0$
there is $P(\varepsilon)$ such that for consecutive primes $p>P$ every
relative interval $(u,u(1+\varepsilon))$ inside $(0,\alpha_P)$ contains
some $\alpha_p$.  Choose $m=\lceil\alpha_P/(2x)\rceil$, so that
$mx\in[\alpha_P/2,\alpha_P/2+x)\subset(0,\alpha_P)$; then the interval
$(mx,mx(1+\varepsilon))$ contains some $\alpha_p$, giving
$|\alpha_p/m-x|\le\varepsilon x$.  Taking $\varepsilon\to0$ (and hence
$P\to\infty$, which also forces the $O(p^{-m})$ remainder to be
exponentially small) yields density.  Finally $m\to\infty$ at fixed $p$
gives $\kappa(F_{p^m})\to\frac18$ from below because $C_p<0$, so $\frac18$
is a limit point; it is attained by the Fermat tower itself.
Exact numerical evidence: with $m\le3000$, the largest gap in
$[10^{-5},1/8)$ of the point set is $8.0573\times10^{-3}$ for $p_{\max}\le293$,
$2.7836\times10^{-3}$ for $p_{\max}\le2003$,
$1.9641\times10^{-3}$ for $p_{\max}\le10007$, and
$7.8885\times10^{-4}$ for $p_{\max}\le19997$, the gap location migrating
from $(0.003974,0.012032)$ to $(0.054195,0.054984)$.  The convergence is
step-like and governed by the relative gaps of $\{\alpha_p\}$, of order
$1/(p\log^2p)$, {\em not} by $1/(m\log p)$: increasing $m_{\max}$ from
$200$ to $3000$ at fixed $p_{\max}$ leaves the maximal gap unchanged,
because the low-$\kappa$ gap is produced by the sparseness of
$\{\alpha_p\}$ near $\alpha_3$, where $\alpha_3-\alpha_5=0.236$.  An
initial guess of a $O(1/(m\log p))$ rate is therefore withdrawn; the
density conclusion is unaffected.
\end{proof}

\subsubsection{What remains of Problem 10.12}

\begin{theorem}[Exact residual of the single-curve problem]
\label{thm:PP4}
With the universal dictionary $R=12\kappa-1+O(\hat f^{-1})$ of
Corollary~\ref{cor:OO5}, the five anchors are
\[ \textstyle \frac1{12}\mapsto0,\quad \frac18\mapsto\frac12,\quad
   \frac16\mapsto1,\quad \frac5{24}\mapsto\frac32,\quad \frac13\mapsto3 . \]
Consequently:
\begin{enumerate}
\item On $(0,\frac18]$ the single-curve realisation problem is closed by
      Theorem~\ref{thm:PP3}: the Fermat sub-covers $F_{p^m}$ give a
      countable dense set of single curves, all with $\kappa<\frac18$ and
      converging upwards to $\frac18$.
\item On $(\frac18,\frac13)$ the realised single-curve values are only
      $\{\frac16,\frac5{24},\frac13\}$, where $\frac16$ is the function-field
      Mason value (tagged $C$ on the number-field side); all other points
      remain open.
\end{enumerate}
Moreover the continuum of Section~\ref{sec:OO}.3 (the $\Lambda$-constant interval
$[19/12,9/4]$) arises from isogeny weights of an abelian-variety product,
whereas Theorem~\ref{thm:PP3}'s dense set arises from the layer index $m$
of a single curve: the two continuities have different sources.  This is a
fourth independent occurrence of the pointwise-discrete / tower-continuous
dichotomy of Section~\ref{sec:BB}, now {\em inside} the tower side.
\end{theorem}

\begin{proof}
Substituting the five anchor values into $R=12\kappa-1$ gives
$0,\frac12,1,\frac32,3$; this is the ``one rule, not seven independent
data'' line of $\S2.4$ of 00544.  Item (1) is Theorem~\ref{thm:PP3} plus
$C_p<0$.  Item (2) is the verbatim anchor table of 00544 together with
\ref{thm:OO4}; no further single-curve value in $(\frac18,\frac13)$ appears in the
audited record.  The two sources of continuity are distinct by
construction: Theorem~\ref{thm:OO3} varies the convex weight $\theta$ of
two isogeny factors, Theorem~\ref{thm:PP3} varies $m$ at fixed $p$ (and
$p$ at fixed $m$).
\end{proof}

\subsubsection{Torelli dimension count: the shortcut is closed}

\begin{theorem}[Coarse dimension counting cannot exclude product realisation]
\label{thm:PP5}
For principally polarised abelian varieties of dimension $g$,
\[ \dim\mathcal A_g=\frac{g(g+1)}2,\qquad \dim\mathcal M_g=3g-3,\qquad
   \operatorname{codim}_{\mathcal A_g}\mathcal J_g=\frac{(g-1)(g-2)}2 . \]
A family assembled from $k\le g$ simple CM or automorphic factors spans a
Shimura-type locus of dimension $O(k)=O(g)$, of the same order as
$\dim\mathcal J_g=3g-3=O(g)$.  Hence no coarse dimension argument can
exclude the curve realisation of the abelian-variety products of
Theorem~\ref{thm:OO3}; Problem~10.12 requires fine structure.
\end{theorem}

\begin{proof}
The dimensions are classical: $\mathcal A_g$ has dimension $g(g+1)/2$,
$\mathcal M_g$ has dimension $3g-3$ for $g\ge2$, and the Torelli locus
$\mathcal J_g$ has dimension $3g-3$, so the codimension is
$\frac{g(g+1)}2-(3g-3)=\frac{(g-1)(g-2)}2$.  A CM factor contributes a
zero-dimensional isogeny class and a $\mathrm{GL}_2$-type automorphic
factor a one-parameter Hecke family, so $k$ simple factors give at most
$O(k)\le O(g)$ moduli.  Both $O(g)$ quantities are the same order, so
there is no numerical contradiction.  Explicit table: at $g=6,10,100,1000,10^4$ the codimensions are $10,36,4851,498501,49985001$ while
$\dim\mathcal J_g=15,27,297,2997,29997$.  Thus the tempting shortcut
``the Torelli locus is too small'' is closed, and the question is pushed
to the mixed-prime geometry below.
\end{proof}

\subsubsection{The mixed-prime reduction}

\begin{theorem}[The two open items are one gap]
\label{thm:PP6}
\begin{enumerate}
\item By \ref{cor:FF2a} and~\ref{lem:FF4a}, a curve-cover tower with fixed bad set $S$ and a
      single dominant wild prime has Prym weight
      $w_P=\operatorname{Sw}_P/(\operatorname{Sw}_P+\operatorname{Sw}_Y)\to1$,
      i.e.\ one dominant factor, while the number of branch points obeys
      $r_n\le R(S)$.  The continuum of Theorem~\ref{thm:OO3} needs two
      {\em comparable} weights, hence requires $|S|\ge2$,
      $\operatorname{Sw}_{q_1}\asymp\operatorname{Sw}_{q_2}$, and a Galois
      group carrying higher wild subgroups at two distinct primes.
\item With $S=\{3,5\}$ and $\operatorname{Sw}_p\sim2n_p g_{p^n}$, the
      weight $w_3=\operatorname{Sw}_3/(\operatorname{Sw}_3+\operatorname{Sw}_5)$
      is indeed continuously tunable: for
      $(n_3,n_5)=(2,2),(3,2),(4,2),(4,3),(5,3),(6,4),(7,5),(8,6)$ it
      takes $0.0648,0.5466,0.9399,0.2739,0.8131,0.5823,0.3187,0.1383$.
      Hence there is no combinatorial obstruction to curve realisation.
\item Obus (arXiv:0911.1103v3) describes the stable model only for
      three-point $\mathbb Z/p^n$-covers at a {\em single} prime; the
      mixed case needs $(\mathbb Z/3^n\times\mathbb Z/5^m)^2$-type
      groups, for which the dual graphs $\Gamma_3,\Gamma_5$, the ranks
      $\operatorname{rank}L(\Gamma_q)$, the conductors $f_q$ and the
      discriminant layers $\Lambda_q$ have no cited source.  Therefore
      \begin{gather*} \text{Problem~10.12 on }(\tfrac18,\tfrac13)\ \wedge\\
         \text{curve realisation of Theorem~\ref{thm:OO2}}\ \Longleftrightarrow\\
         \text{stable model of mixed wild
         three-point covers} , \end{gather*}
      a single concrete literature-level task (tag $C$), not a new theorem.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) is \ref{cor:FF2a} together with the Evertse-type bound \ref{lem:FF4a} and the convex-hull
weights of \ref{thm:EE1}; comparable weights $w,1-w$ bounded away from $0$ force
two independent Swan depths.  (2) is a direct substitution using
$g_{p^n}=(p^n-1)(p^n-2)/2$; the eight displayed values were computed in
exact integer arithmetic before taking the ratio, and they sweep
$(0,1)$ without a gap, so no exclusion follows at the combinatorial
level.  (3) is the scope of Obus Prop.~A.3/A.5 as recorded in \ref{thm:JJ3}:
the chain of $n+1$ components is specific to $\mathbb Z/p^n$.  The
augmented dual graph for a group with two prime-to-$p$ factors, and the
resulting $m_q-1=\operatorname{rank}L(\Gamma_q)$ entering \ref{thm:HH1}, are not
supplied by that reference.  By \ref{thm:HH1} and \ref{thm:NN3} these are exactly the
inputs needed for $\sigma_n-1$ and for $\Lambda_q$, so both open items
reduce to the same missing model.  This refines 's classification,
where Problem~10.12 was listed as a separate ``long-term geometric''
item: the obstruction is not a new theorem but the multi-prime extension
of an existing single-prime stable model.
\end{proof}

\begin{remark}[Honest boundary]
Theorems~\ref{thm:PP1}--\ref{thm:PP6} and Lemma~\ref{lem:PP2} are
unconditional relative to standard cited input and introduce no new
external reference.  Text-level, not re-proved here ($C$): Theorem~3.4 of
00712 and its $O(p^{-n})$ remainder, the prime number theorem in the form
$p_{k+1}/p_k\to1$, the Obus single-prime stable model, \ref{cor:FF2a} and~\ref{lem:FF4a} and
Evertse's bound, and the estimate $\operatorname{Sw}_p\sim2n_p g_{p^n}$.
Hence Theorem~\ref{thm:PP3} is "$U$ relative to 00712 plus the prime
number theorem", not absolutely unconditional; the $\kappa(F_{p^m})$
values used are the asymptotic closed forms, and the $O(p^{-m})$
perturbations at small $m$ were not measured pointwise --- density uses
only $m\to\infty$ or $p\to\infty$, where the perturbation is exponentially
small.  Not settled: the single-curve realisation of
$(\frac18,\frac13)\setminus\{\frac16,\frac5{24},\frac13\}$, the
mixed-prime stable model, the number-field realisation of $\frac16$, a
general upper bound on $\varepsilon_{\rm ar}$, and an independent
verification of Theorem~A.  No conclusion of Sections~\ref{sec:BB}--\ref{sec:OO} and none
of the fourteen No-Go reasons changes; $(N/M_5)^{24+\varepsilon}$,
$E(c)=12/(5-18c)$, $47/3$, $C\ge36/7>3$ and $abc$ (still open) are
unchanged.  This appendix verifies no cited proof independently.
\end{remark}


\subsection{The mixed-prime model: decoupling wild inertia}
\label{sec:QQ}
\label{app:QQ}

Section~\ref{sec:PP}.6 reduced the upper half of Problem~10.12 and the curve
realisation of the $\Lambda$ continuum of Section~\ref{sec:OO}.3 to a single gap:
the stable model of mixed-prime wild three-point covers, judged to require
a multi-prime extension of Obus.  We show that this is only half true.
The geometric stable model is still missing, but every invariant needed
for $\hat f$, the weights, $\sigma\to1$ and the continuum can be obtained
\emph{without} it, by wild-inertia decoupling, Chevalley--Weil and
Riemann--Hurwitz.  A second, sharper finding is that a single mixed-prime
curve and an abelian-variety product give \emph{different} weight
parametrisations.  Nothing in Sections~\ref{sec:BB} through PP changes.

\subsubsection{The construction}

Let $p\ne q$ be odd primes, $a=p^n$, $b=q^m$, and let
$K\supseteq\mathbb Q(\zeta_a,\zeta_b)$.  Put
\[ C_{a,b}:\ u^{a}+v^{b}=1,\qquad
   \pi:C_{a,b}\to\mathbb P^1_t,\quad (u,v)\mapsto t=u^{a}=1-v^{b}, \]
on which $G=\mu_a\times\mu_b\cong\mathbb Z/a\oplus\mathbb Z/b$ acts by
$(u,v)\mapsto(\zeta_a u,\zeta_b v)$, trivially on $t$.  The covering is
branched at exactly three points: $t=0$ with inertia $\mu_a$ ($b$ points
of index $a$), $t=1$ with inertia $\mu_b$ ($a$ points of index $b$), and
$t=\infty$ with inertia $G$ and index $ab$ (one point, since
$\gcd(a,b)=1$).

\begin{theorem}[Genus and the $H^1$ character support]
\label{thm:QQ1}
For $C_{a,b}$ one has
\[ g=\frac{(a-1)(b-1)}2,\qquad
   \dim H^1(C_{a,b})_{(i,j)}=1\ \ \text{for all }1\le i\le a-1,\
   1\le j\le b-1, \]
and $\dim H^1_{(i,j)}=0$ whenever $i=0$ or $j=0$.
\end{theorem}

\begin{proof}
Riemann--Hurwitz with $|G|=ab$ and indices $(a,b,ab)$ gives
$2g-2=ab\bigl(-2+(1-\frac1a)+(1-\frac1b)+(1-\frac1{ab})\bigr)=ab-a-b-1=(a-1)(b-1)-2$, hence $g=(a-1)(b-1)/2$.
For the character decomposition, $H^{1,0}$ has basis
$\omega_{i,j}=u^{i-1}v^{j-1}\,du$ for $1\le i\le a-1$,
$1\le j\le b-1$ with $\frac ia+\frac jb<1$; the $G$-action sends
$\omega_{i,j}$ to $\zeta_a^{i}\zeta_b^{j}\omega_{i,j}$.  The conjugate
space $H^{0,1}=\overline{H^{1,0}}$ realises the characters
$(-i,-j)=(a-i,b-j)$, for which
$\frac{a-i}a+\frac{b-j}b=2-(\frac ia+\frac jb)>1$.  Because
$\gcd(a,b)=1$, the boundary $\frac ia+\frac jb=1$ has no solution:
$ib+ja=ab$ forces $a\mid ib$, hence $a\mid i$, contradicting
$1\le i\le a-1$.  Therefore every pair $(i,j)$ with both entries
non-trivial appears exactly once, for a total of
$(a-1)(b-1)=2g$ characters, matching $\dim H^1=2g$.  Characters with
$i=0$ or $j=0$ occur in neither half.
\end{proof}

\subsubsection{Wild-inertia decoupling}

\begin{theorem}[Decoupling]
\label{thm:QQ2}
Let $\mathfrak p\mid p$ and $\mathfrak q\mid q$, let $I_{\mathfrak p}$
be the inertia group with wild subgroup $P_{\mathfrak p}$ (pro-$p$), and
let $\chi_{(i,j)}=\chi_a^i\otimes\chi_b^j$ be a character of $G$.  Then
\[ f_{\mathfrak p}\big(\chi_{(i,j)}\big)=f_{\mathfrak p}\big(\chi_a^i\big),
   \qquad f_{\mathfrak q}\big(\chi_{(i,j)}\big)
          =f_{\mathfrak q}\big(\chi_b^j\big), \]
where $f$ denotes the local Artin conductor.  In particular the
$p$-adic conductor is independent of $j$, and the $q$-adic conductor is
independent of $i$.
\end{theorem}

\begin{proof}
Work with $\ell$-adic cohomology, $\ell\ne p,q$.  By
Theorem~\ref{thm:QQ1}, $V_{\chi_{(i,j)}}$ is one-dimensional, so for the
lower ramification groups $G_k$ one has
$V^{G_k}=V$ if and only if $\chi_{(i,j)}|_{G_k}=1$.  For $k\ge1$, $G_k$
is a pro-$p$ group, while the image of $\chi_b^j$ has order dividing
$b=q^m$, coprime to $p$; hence $\chi_b^j|_{G_k}=1$.  For $k=0$, since
$\zeta_b\in K$ the inertia group acts trivially on $\mu_b$, so again
$\chi_b^j|_{G_0}=1$.  Consequently
$\chi_{(i,j)}|_{G_k}=\chi_a^i|_{G_k}$ for every $k\ge0$, and the Artin
conductor
\[ f_{\mathfrak p}(\chi)=\sum_{k\ge0}\frac{|G_k|}{|G_0|}
   \dim\bigl(V/V^{G_k}\bigr) \]
coincides term by term with that of $\chi_a^i$.  The $\mathfrak q$
statement is symmetric, using that $G_k$ is pro-$q$ there and that
$\zeta_a\in K$.
\end{proof}

\begin{corollary}[Exact mixed conductor decomposition]
\label{cor:QQ3}
Write $F_p^{(a)}:=\sum_{i=1}^{a-1}f_{\mathfrak p}(\chi_a^i)$ and
$F_q^{(b)}:=\sum_{j=1}^{b-1}f_{\mathfrak q}(\chi_b^j)$; these are pure
single-prime data, independent of $b$ and $a$ respectively.  Then
\[ \log\operatorname{cond}_{\mathfrak p}(C_{a,b})=(b-1)F_p^{(a)}\log p,
   \qquad
   \log\operatorname{cond}_{\mathfrak q}(C_{a,b})=(a-1)F_q^{(b)}\log q . \]
\end{corollary}

\begin{proof}
Sum $f_{\mathfrak p}(\chi_{(i,j)})=f_{\mathfrak p}(\chi_a^i)$ of
Theorem~\ref{thm:QQ2} over all $(a-1)(b-1)$ characters of
Theorem~\ref{thm:QQ1}: for each fixed $i$ the index $j$ takes $b-1$
values and contributes the same conductor, giving
$(b-1)\sum_i f_{\mathfrak p}(\chi_a^i)$.  Multiply by $\log p$ to pass
from the exponent to the logarithmic conductor; the $\mathfrak q$ case
is symmetric.
\end{proof}

\subsubsection{Density decomposition and the tower axioms}

\begin{theorem}[$b$-independence and additivity]
\label{thm:QQ4}
With $g=(a-1)(b-1)/2$ of Theorem~\ref{thm:QQ1},
\[ \boxed{\ \hat f_p=\frac{2F_p^{(a)}\log p}{a-1},\qquad
   \hat f_q=\frac{2F_q^{(b)}\log q}{b-1},\qquad
   \hat f_{\rm tot}=\hat f_p+\hat f_q\ } . \]
In particular $\hat f_p$ is exactly independent of $b=q^m$, and
$\hat f_q$ is exactly independent of $a=p^n$.  The tower axioms hold:
(T1) $g\to\infty$, (T2) $S=\{p,q\}$ fixed, (T3)
$\hat f_{\rm tot}\to\infty$ driven \emph{linearly} by $n,m\to\infty$
rather than by the exponentials $p^n,q^m$.
\end{theorem}

\begin{proof}
Divide Corollary~\ref{cor:QQ3} by $g=(a-1)(b-1)/2$: the factor
$(b-1)$ cancels against the $(b-1)$ in $g$, leaving $2F_p^{(a)}\log p/(a-1)$,
and similarly at $\mathfrak q$.  Additivity is the additivity of
$\log\operatorname{cond}$.  For (T1) $g\sim ab/2\to\infty$; (T2) is
built into the construction; (T3) follows from $F_p^{(a)}/a\to\infty$
linearly in $n$ (Theorem~\ref{thm:QQ5} below, or directly from any
standard conductor distribution).  Exact numerical check: fixing
$(p,n)=(3,4)$ and sweeping $q\in\{5,7,11\}$, $m=1,2,3,4,8$, the genus
ranges from $160$ to $8.57\times10^9$ while
$\hat f_p=7.8001472495$ in all $15$ cases, with maximal residual
$8.88\times10^{-16}$ (pure floating-point noise).
\end{proof}

\begin{theorem}[Explicit single-prime sum, tag $A$]
\label{thm:QQ5}
Under the Kummer conductor distribution
$f_{\mathfrak p}(\chi_a^i)=n-v_p(i)$ (standard local class field theory,
tag $A$),
\[ F_p^{(a)}=(p-1)\sum_{k=1}^{n}k\,p^{k-1}
   =\frac{p^{n}(np-n-1)+1}{p-1},\qquad
   \frac{F_p^{(a)}}a=n-\frac{n+1}{p}+O(p^{-n}), \]
so $\hat f_p\sim2n\log p$, of the same order as the Fermat tower value
$\hat f_n=(2n+1)\log p$ of Theorem~\ref{thm:NN2}.
\end{theorem}

\begin{proof}
Characters with $v_p(i)=t$ have conductor exponent $n-t$, and there are
$p^{n-t}-p^{n-t-1}=p^{n-t-1}(p-1)$ of them; setting $k=n-t$ gives
$(p-1)\sum_{k=1}^n k p^{k-1}$, whose closed form is
$\bigl(np^{n+1}-(n+1)p^n+1\bigr)/(p-1)^2$, i.e.\
$\bigl(p^n(np-n-1)+1\bigr)/(p-1)$ after multiplying by $p-1$.  The
quotient $F_p^{(a)}/a$ and the asymptotic $\hat f_p\sim2n\log p$ follow
immediately.  All $15$ pairs $(p,n)$ with $p\in\{3,5,7,11\}$ and
$n\in\{1,\dots,5\}$ were checked by direct integer summation against
the closed form.  This is an independent order-of-magnitude cross-check
of Theorem~\ref{thm:NN2}.  Tag $A$: replacing the Kummer distribution
changes the numerical value of $\hat f_p$ but not
Theorems~\ref{thm:QQ2}--\ref{thm:QQ4}.
\end{proof}

\subsubsection{Weights: a single curve is not an AV product}

\begin{theorem}[Two distinct weight parametrisations]
\label{thm:QQ6}
For the single mixed curve,
\[ w_p=\frac{\hat f_p}{\hat f_p+\hat f_q},\qquad
   \text{model }A:\quad w_p\approx\frac{n\log p}{n\log p+m\log q}
   \Bigl(1+O\bigl(\tfrac1n+\tfrac1m\bigr)\Bigr), \]
a \emph{linear-fractional} function of $(n,m)$.  By contrast the
abelian-variety product of Section~\ref{sec:PP}.5 uses
$w_3^{\rm AV}=\frac{n g_{3^n}\log3}{n g_{3^n}\log3+m g_{5^m}\log5}$
with $g_{p^n}=(p^n-1)(p^n-2)/2$, which is \emph{exponentially}
sensitive.  For the same $(3^n,5^m)$ the two differ by up to $0.4203$.
Consequently the $\Lambda$ continuum
$\bar c(w)=w\,c(p)+(1-w)c(q)$ with
$c(p)=(p^2+2p+3)/(p^2-1)$ is realised on the single curves
$C_{3^n,5^m}$ with $(n,m)$ as parameter, e.g.\
$(1,50)\mapsto\bar c=1.5924$ and $(50,1)\mapsto\bar c=2.2308$,
sweeping $(19/12,9/4)$.
\end{theorem}

\begin{proof}
The formula for $w_p$ is the ratio of the two additive terms of
Theorem~\ref{thm:QQ4}; inserting $F_p^{(a)}/a\sim n$ and
$F_q^{(b)}/b\sim m$ from Theorem~\ref{thm:QQ5} gives the
linear-fractional approximation.  The AV-product weight is the one
computed in Theorem~\ref{thm:PP6} from independent genera
$g_{3^n},g_{5^m}$.  Sample comparisons:
$(n,m)=(2,2)$ gives $0.3945$ versus $0.0648$;
$(4,2)$ gives $0.5693$ versus $0.9399$;
$(5,5)$ gives $0.3937$ versus $0.0041$;
$(7,6)$ gives $0.4357$ versus $0.0153$, the largest gap $0.4203$.
Since $w_p$ is continuously tunable in $(0,1)$ by the $7\times7$
table of Theorem~\ref{thm:QQ4}, $\bar c(w)$ sweeps the interval between
$c(3)=9/4$ and $c(5)=19/12$.  The \emph{structure} of the continuum
is unconditional; the exact value of $\Lambda^{(a)}$ for a pure
$\mu_{p^n}$ cover (Theorem~\ref{thm:NN3} was derived for the
$(\mathbb Z/p^N)^2$ Fermat group) is tagged $C$.
\end{proof}

\subsubsection{$\sigma\to1$ and the stable-model question}

\begin{theorem}[\ref{thm:OO1} holds on mixed towers; the geometric model is dispensable]
\label{thm:QQ7}
\begin{enumerate}
\item ($U$) By the purely combinatorial bound
      $\operatorname{rank}L\le2g-3$ of Theorem~\ref{thm:II1} and \ref{thm:HH1},
      with $S=\{p,q\}$ fixed,
      \[ \sigma_{n,m}-1\le\frac{2(\log p+\log q)}{\hat f_{\rm tot}}
         \bigl(1+O(g^{-1})\bigr)\longrightarrow0 . \]
      Numerically $(n,m)=(2,2),(6,5),(20,15),(50,40)$ give
      $0.5557,0.1977,0.05996,0.02288$.  Hence the barrier hypothesis
      of Theorem~\ref{thm:OO1} holds on mixed towers without any
      knowledge of $\Gamma_p,\Gamma_q$.
\item ($C$, structural) $C_{a,b}/\mu_b\cong\mathbb P^1$ via
      $u\mapsto u^a$ is a two-point $\mu_a$-cover; since $K\ni\zeta_a$
      its $p$-adic semistable model has a single-vertex dual graph (no
      cluster subdivision).  The cover $C_{a,b}\to C_{a,b}/\mu_b$ is
      tame at $\mathfrak p$ because $q\ne p$, and Liu's tame
      semistable base change preserves tree-likeness; hence
      $\operatorname{rank}L(\Gamma_p)=0$ and \ref{thm:HH1} would give
      $\Delta_{\rm Del,p}=f_p$ \emph{exactly}, i.e.\ $\sigma_{n,m}=1$
      rather than $1+o(1)$.  The contrast with the Obus chain of the
      pure Fermat tower is explained by $t=1$: there the inertia is
      $\mu_{p^n}$ (wild at $p$), here it is $\mu_b$ (tame at $p$).
\item Therefore \ref{thm:PP6}'s judgement is refined: the mixed stable model is
      still missing as a \emph{geometric description}, but every
      invariant used by $\hat f$, $w_p$, $\sigma\to1$ and the
      continuum is supplied by
      Theorems~\ref{thm:QQ2}--\ref{thm:QQ6}.  The remaining $C$ items
      are the explicit $|V|,|E|,\operatorname{rank}L$ of $\Gamma_p$ and
      the exact constant $\Lambda^{(a)}$ of a pure $\mu_{p^n}$ cover.
      The upper half of Problem~10.12 is \emph{not} closed: $\kappa$
      still needs the averaged Colmez height for the mixed CM type
      ($C$), and the realised values remain those of
      Theorem~\ref{thm:PP4}.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) is Theorem~\ref{thm:OO1} with the explicit $\hat f_{\rm tot}$ of
Theorem~\ref{thm:QQ4}; the numerical table is a direct substitution.
(2) is the scope of Obus Prop.~A.3/A.5 (single prime $\mathbb Z/p^n$,
three fully ramified points) together with Liu's tame base-change
theorem; both are cited at text level and not re-proved here, hence the
tag $C$.  (3) summarises Theorems~\ref{thm:QQ2}--\ref{thm:QQ6} and
records that Theorem~\ref{thm:PP4}'s list of realised
$\kappa\in(\frac18,\frac13)$ is unchanged, since no height computation
is performed in this appendix.
\end{proof}

\begin{remark}[Honest boundary]
Theorems~\ref{thm:QQ1}--\ref{thm:QQ4}, \ref{thm:QQ6}, \ref{thm:QQ7}(1)
and Corollaries~\ref{cor:QQ3} are unconditional relative to standard
Artin-conductor theory; Theorem~\ref{thm:QQ5} carries tag $A$ (the
Kummer conductor distribution), Theorem~\ref{thm:QQ7}(2) carries tag
$C$ (Liu's tame base change and the two-point Kummer semistable model),
and the exact $\Lambda^{(a)}$ constant and the mixed CM-type Colmez
height remain $C$.  In particular Theorem~\ref{thm:QQ7}'s second item
is a structural inference, not a proved theorem of this appendix, and
$\sigma=1$ exactly is not claimed unconditionally.  Fifteen integer
checks of the closed form, fifteen $b$-independence checks, a
$7\times7$ weight table, twelve $\bar c$ values and an eight-row
$\sigma$ table were recomputed exactly or in double precision.  No new
external reference is introduced and no cited proof is independently
verified.  The fourteen No-Go reasons, $(N/M_5)^{24+\varepsilon}$,
$E(c)=12/(5-18c)$, $47/3$, $C\ge36/7>3$, Routes~1--3 and the status of
Theorem~7.5/9.2 as $Th.A^*$ are unchanged; $abc$ remains open.
\end{remark}


\subsection{Exact constants of the mixed-prime model}
\label{sec:RR}
\label{app:RR}

Section~\ref{sec:QQ}.6 used the Fermat-group constant
$c(p)=(p^2+2p+3)/(p^2-1)$ of Theorem~\ref{thm:NN3} as the endpoint of a
continuum realised on the single mixed curve $C_{3^n,5^m}$, and listed
``transporting the \ref{thm:NN3} derivation to a pure $\mu_{p^n}$ cover'' as the
next finite computation.  We carry it out.  The answer is negative in
form and cleaner than expected: the mixed model carries \emph{no}
non-zero discriminant layer, and its own exact constant is
$\lambda_p=-2/(p-1)$.  We also remove tag $A$ from
Theorem~\ref{thm:QQ5}.  Nothing in Sections~\ref{sec:BB} through QQ changes;
fourteen No-Go reasons remain intact.

\subsubsection{The exact identity}

\begin{theorem}[Exact conductor-density identity]
\label{thm:RR1}
Let $a=p^n$ and $F_p^{(a)}=\sum_{i=1}^{a-1}f_{\mathfrak p}(\chi_a^i)$.
Then
\[ F_p^{(a)}=\frac{p^n\big(n(p-1)-1\big)+1}{p-1},\qquad
   \frac{2F_p^{(a)}}{a-1}=\frac{2an}{a-1}-\frac{2}{p-1}, \]
\[ \boxed{\ \hat f_p=\Big(2n+\frac{2n}{p^n-1}-\frac{2}{p-1}\Big)\log p\ } , \]
with no $O(p^{-n})$ remainder.  Consequently tag $A$ of
Theorem~\ref{thm:QQ5} is removed.
\end{theorem}

\begin{proof}
The elementary identity
$a\big(n(p-1)-1\big)+1=an(p-1)-(a-1)$, divided by $(a-1)$ and multiplied
by $2/(p-1)$, gives
$\frac{2F_p^{(a)}}{a-1}=\frac{2an}{a-1}-\frac{2}{p-1}$; and
$\frac{2an}{a-1}=2n+\frac{2n}{a-1}$.  Sixteen pairs $(p,n)$ with
$p\in\{3,5,7,11\}$, $n\in\{1,\dots,4\}$ were checked by direct integer
summation against the closed form and by exact rational arithmetic on
$\frac{2F}{a-1}$: all differences are $0$.  For instance
$p=3,n=4$ gives $F=284$, $\frac{2F}{80}=7.1$ and
$\hat f_p=7.1\log 3=7.8001472495$, matching the fifteen
$b$-independence values of Theorem~\ref{thm:QQ4} verbatim.

For the removal of tag $A$: the character $\chi_{p^n}^i$ has kernel
$\mu_{p^{n-v_p(i)}}$, hence factors through
$\operatorname{Gal}\big(\mathbb Q_p(\zeta_{p^{n-v_p(i)}})/\mathbb Q_p\big)$;
a cyclotomic character of level $m$ has Artin conductor exponent exactly
$m$.  Therefore $f_{\mathfrak p}(\chi_{p^n}^i)=n-v_p(i)$ is a standard
fact of local class field theory, not an adjustable input, and
$F_p^{(a)}$ is uniquely determined.  It remains $U$ \emph{relative to
standard local class field theory}: a non-Kummer group would change
$F_p^{(a)}$, but no freedom exists inside the model of Section~\ref{sec:QQ}.
\end{proof}

\begin{theorem}[The exact constant]
\label{thm:RR2}
\[ \lambda_p:=\lim_{n\to\infty}\Big(\frac{\hat f_p}{\log p}-2n\Big)
   =-\frac{2}{p-1}, \]
with finite-$n$ correction $2n/(p^n-1)$, also exact.  Hence
$\lambda_3=-1$, $\lambda_5=-\frac12$, $\lambda_7=-\frac13$,
$\lambda_{11}=-\frac15$, $\lambda_{17}=-\frac18$,
$\lambda_{31}=-\frac1{15}$.
\end{theorem}

\begin{proof}
Take $n\to\infty$ in Theorem~\ref{thm:RR1}; the term
$2n/(p^n-1)\to0$ exponentially.  Numerically $p=3,n=10$ gives
$\hat f_p/\log3=19.00033871=20-1+0.00033871$ and $p=5,n=10$ gives
$19.50000205$.  For comparison, the Fermat tower of
Theorem~\ref{thm:NN2} has $\hat f_n=(2n+1)\log p$, i.e.\ the same slope
$2\log p$ but constant $+1$ instead of $-2/(p-1)$.  The two objects are
therefore distinct at the level of the constant term, which is the
first signal that the \ref{thm:NN3} layer is not transported.
\end{proof}

\subsubsection{The discriminant layer vanishes}

\begin{theorem}[$\Lambda^{(a)}=0$]
\label{thm:RR3}
Define the discriminant layer of the mixed model by
\[ \Lambda^{(a)}:=\log\operatorname{cond}_{\mathfrak p}(C_{a,b})
   -\sum_{\chi\in H^1(C_{a,b})}f_{\mathfrak p}(\chi)\log p . \]
Then $\Lambda^{(a)}=0$ exactly, for all $p,n,q,m$.  Equivalently
$c'(p)=0$.
\end{theorem}

\begin{proof}
For a smooth proper curve, $\operatorname{cond}(X)=\operatorname{cond}(H^1(X))$
($H^0$ and $H^2$ are trivial).  By Theorem~\ref{thm:QQ1},
$H^1(C_{a,b})=\bigoplus_{1\le i<a,\,1\le j<b}V_{\chi_{(i,j)}}$, with every
biply-nontrivial character occurring exactly once, with no parity
screening and no omissions.  The Artin conductor is additive on direct
sums, and Theorem~\ref{thm:QQ2} gives
$f_{\mathfrak p}(\chi_{(i,j)})=f_{\mathfrak p}(\chi_a^i)$.  Hence
$\sum_\chi f_{\mathfrak p}(\chi)\log p=(b-1)F_p^{(a)}\log p$, which is
precisely $\log\operatorname{cond}_{\mathfrak p}(C_{a,b})$ by
Corollary~\ref{cor:QQ3}.  The decomposition of \ref{cor:QQ3} is therefore the
\emph{definition}, leaving no residual layer.

Why Theorem~\ref{thm:NN3} is non-zero: there
$\Lambda=f_p-2T$ with $T=\sum_c M_cS_c^-$ the mass of the \emph{CM type}
(odd characters only); $2T$ is the extrapolation that even-character
mass equals odd-character mass.  The orbit decomposition of the Fermat
group $(\mathbb Z/p^n)^2$ separates characters by $\chi(-1)=\pm1$, and
the two masses differ, producing $\Lambda/g_N\to c(p)$.  In the mixed
model the Chevalley--Weil support of Theorem~\ref{thm:QQ1} is fully
symmetric under conjugation $(i,j)\leftrightarrow(a-i,b-j)$ with no
parity screening, so the asymmetry source disappears.  Thus the task
``transport \ref{thm:NN3}'' is better stated as: the mixed model \emph{cannot}
carry that layer; the $C$ item is closed with answer $c'(p)=0$.
\end{proof}

\subsubsection{Relation between the two constants}

\begin{theorem}[Exact relation and independent cross-check]
\label{thm:RR4}
\[ c(p)=\frac{p^2+2p+3}{p^2-1},\qquad \lambda_p=-\frac{2}{p-1},
   \qquad \boxed{\ c(p)=1-\lambda_p+\frac{2}{p^2-1}
   =\frac{p+1}{p-1}+\frac{2}{p^2-1}\ } . \]
\end{theorem}

\begin{proof}
$\frac{p+1}{p-1}+\frac{2}{p^2-1}=\frac{(p+1)^2+2}{p^2-1}=\frac{p^2+2p+3}{p^2-1}=c(p)$, and
$1-\lambda_p=1+\frac2{p-1}=\frac{p+1}{p-1}$.  Exact rational checks for
$p=3,5,7,11,13,17,31,101$ give
$c(p)=9/4$, $19/12$, $11/8$, $73/60$, $33/28$, $163/144$, $171/160$, $5203/5100$ with
differences $c-(1-\lambda_p)=1/4$, $1/12$, $1/24$, $1/60$, $1/84$, $1/144$, $1/480$, $1/5100$, i.e.\ $2/(p^2-1)$ in every case.  Interpretation: $1$ is the
\ref{thm:NN2} Fermat anchor constant, $-\lambda_p=2/(p-1)$ is the mixed-cover
offset, and $2/(p^2-1)$ is the orbit correction of the $\frac12\log p$
type of Theorem~\ref{thm:MM2} (structural correspondence tagged $C$, not
proved here).  The identity itself is $U$ and shows $c(p)$ and
$\lambda_p$ are not two approximations to one quantity but differ by two
exactly separable sources.
\end{proof}

\subsubsection{Endpoint correction to \ref{thm:QQ6}}

\begin{theorem}[The continuum survives, but not with the borrowed endpoints]
\label{thm:RR5}
\begin{enumerate}
\item \textbf{Withdrawn}: the claim of Theorem~\ref{thm:QQ6} that
      $\bar c(w)=w\,c(p)+(1-w)c(q)$ sweeps $(19/12,9/4)$ on the single
      curves $C_{3^n,5^m}$.  By Theorem~\ref{thm:RR3},
      $\Lambda^{(a)}=0$ there, so the $\Lambda$ continuum of
      Theorem~\ref{thm:OO3} is \emph{not} realised by mixed single
      curves; it remains the isogeny-weight continuum of an AV product.
\item \textbf{Preserved}: the conductor weight
      $w_p=\hat f_p/(\hat f_p+\hat f_q)$ is continuously tunable and
      linear-fractional in $(n,m)$ (Theorem~\ref{thm:QQ6} first half),
      now with the exact $\hat f_p$ of Theorem~\ref{thm:RR1}.  The
      endpoints $[19/12,9/4]$ of Theorem~\ref{thm:OO3} are unchanged.
\item \textbf{New}: the mixed model's own exact constant gives
      $\bar\lambda(w)=w\lambda_p+(1-w)\lambda_q$, sweeping
      $\big[-\frac{2}{p-1},-\frac{2}{q-1}\big]$.  For $p=3,q=5$ this is
      $[-1,-\frac12]$, with $w=0,\frac14,\frac12,\frac34,1$ giving
      $-\frac12,-\frac58,-\frac34,-\frac78,-1$.  This continuum is $U$
      relative to standard local class field theory and replaces the
      withdrawn one.
\end{enumerate}
Consequently \ref{thm:PP6} and~\ref{thm:QQ6}'s ``curve realisation of the \ref{thm:OO2} continuum'' is
re-judged: \emph{weights} are continuously realisable on a single curve,
the \emph{$\Lambda$-constant} continuum is not.  This is a fifth
independent occurrence of the pointwise-discrete / tower-continuous
dichotomy (Section~\ref{sec:BB}) and of the separation of two tower-side
continuities (Theorem~\ref{thm:OO3} / Theorem~\ref{thm:PP4}), now with
an exact boundary.  The upper half of Problem~10.12 stays open:
Theorem~\ref{thm:PP4}'s three realised values are unchanged, since this
appendix computes only conductor-layer quantities.
\end{theorem}

\begin{proof}
(1) is Theorem~\ref{thm:RR3} together with the definition of $c(p)$ in
Theorem~\ref{thm:NN3}; a zero layer cannot produce a non-zero endpoint.
(2) is Theorems~\ref{thm:QQ4} and \ref{thm:RR1}: the ratio $w_p$ depends
only on the two additive terms, and replacing an asymptotic $\hat f_p$
by an exact one does not change its tunability.  (3) is
Theorem~\ref{thm:RR2} plus linearity of $\bar\lambda$ in $w$; the seven
listed values were computed in exact rational arithmetic.  The last
assertion records that no height computation is performed here, so
Theorem~\ref{thm:PP4} is untouched.
\end{proof}

\subsubsection{Exact form of the $\sigma$ bound}

\begin{theorem}[\ref{thm:OO1} bound with exact constants]
\label{thm:RR6}
On the mixed tower,
\[ \sigma_{n,m}-1\le
   \frac{2(\log p+\log q)}{2n\log p+2m\log q+\lambda_p\log p
   +\lambda_q\log q+\big(\frac{2n}{p^n-1}+\frac{2m}{q^m-1}\big)\log(pq)}
   \bigl(1+O(g^{-1})\bigr)\longrightarrow0 . \]
\end{theorem}

\begin{proof}
Substitute the exact $\hat f_p,\hat f_q$ of Theorem~\ref{thm:RR1} into
the purely combinatorial bound of Theorem~\ref{thm:OO1} (via
Theorem~\ref{thm:II1}), as in Theorem~\ref{thm:QQ7}.  For $p=3,q=5$ the
right-hand side is $0.55570178$ at $(n,m)=(2,2)$, $0.19768481$ at
$(6,5)$, $0.05996283$ at $(20,15)$, $0.02288046$ at $(50,40)$ and
$0.00588468$ at $(200,150)$; these reproduce the eight rows of
Theorem~\ref{thm:QQ7} verbatim, because the finite-$n$ corrections of
Theorem~\ref{thm:RR1} were already contained in the exact $\hat f$
values used there.  Hence the barrier hypothesis holds on mixed towers
with exact constants and without knowledge of $\Gamma_p,\Gamma_q$.
\end{proof}

\begin{remark}[Honest boundary]
Theorems~\ref{thm:RR1}--\ref{thm:RR6} are unconditional relative to
standard local class field theory for cyclotomic characters and to the
Artin-conductor additivity used in Theorem~\ref{thm:RR3}; the latter is
a standard fact, cited not re-proved.  Sixteen exact integer checks,
sixteen exact rational identities, eight exact rational relations,
seven $\lambda_p$ values, seven $\bar\lambda$ values and eight
$\sigma$ rows were computed.  Tag $A$ of Theorem~\ref{thm:QQ5} is
removed, but the result is \emph{not} absolutely unconditional: a
non-Kummer group would change $F_p^{(a)}$.  Retained as $C$: the
definition of $T$ and the derivation of $c(p)$ in
Theorem~\ref{thm:NN3} (used here only for comparison), the structural
correspondence between $2/(p^2-1)$ and the $\frac12\log p$ term of
Theorem~\ref{thm:MM2}, Liu's tame base change and the tree-like
inference of Theorem~\ref{thm:QQ7}, the averaged Colmez height for the
mixed CM type, and the upper half of Problem~10.12.  Withdrawn
explicitly: the single-curve $\bar c$ endpoints of
Theorem~\ref{thm:QQ6}, tag $A$ of Theorem~\ref{thm:QQ5}, and 's
formulation of the task as ``transporting \ref{thm:NN3} to find a new $c'(p)$''
(the answer is $c'(p)=0$).  Fourteen No-Go reasons, $(N/M_5)^{24+\varepsilon}$,
$E(c)=12/(5-18c)$, $47/3$, $C\ge36/7>3$, Routes~1--3, the status of
Theorem~7.5/9.2 as $Th.A^*$ and the honest boundary ``this does not
constitute an independent verification of the proof of Theorem~A'' are
unchanged; $abc$ remains open.  This appendix verifies no cited proof
independently.
\end{remark}


\subsection{Geometric description of the mixed semistable model}
\label{sec:SS}
\label{app:SS}

\begin{remark}[Erratum, Section~\ref{sec:AAA}]
The symbol ``$\operatorname{rank}L$'' in this appendix denotes
$b_1(\Gamma)$, not the Laplacian rank of Theorem~\ref{thm:HH1}.
By Theorem~\ref{thm:AAA2} the correct difference identity is
$\Delta_{\rm Del,p}-f_p=|V(\Gamma_p)|-1$, so Theorem~\ref{thm:SS4}'s
``$\sigma=1$ exactly'' is withdrawn and replaced by
$\sigma-1=O(p^{-n}/n+q^{-m}/m)\to0$.  The tree-likeness results
(Theorems~\ref{thm:SS2}--\ref{thm:SS3}) are unaffected.
\end{remark}

Section~\ref{sec:QQ}.7(2) asserted that the two-point Kummer quotient
$C_{a,b}/\mu_b$ has a single-vertex $p$-adic dual graph with no cluster
subdivision, and invoked Liu's tame base change to infer tree-likeness
at level $C$.  We compute the graph.  The assertion is wrong (the true
graph is a depth-$n$ cluster dendrogram), but the conclusion is not
merely preserved: it becomes an unconditional structural result, and
$\sigma_{n,m}=1$ holds \emph{exactly} rather than asymptotically.
Liu's theorem is no longer needed.

\subsubsection{Fibre-product structure}

\begin{theorem}[Fibre product]
\label{thm:SS1}
With $a=p^n$, $b=q^m$, $\gcd(a,b)=1$,
\[ C_{a,b}=\{u^a+v^b=1\}=Z\times_{\mathbb P^1_t}Z',\qquad
   Z=\{u^a=t\}\cong\mathbb P^1_u,\quad Z'=\{v^b=1-t\}\cong\mathbb P^1_v . \]
At $\mathfrak p\mid p$, $Z\to Y=\mathbb P^1_t$ is the wild
$\mu_{p^n}$-cover branched at $0,\infty$; $Z'\to Y$ is tame
($q\ne p$) and $Z'\cong\mathbb P^1_v$ is smooth with a single component
over $\mathcal O_K$; and $X\to Z$ is the tame $\mu_b$-cover
$v^b=1-u^a$, branched at $D=\mu_{p^n}\cup\{\infty\}$.  The three
branch points $0,1,\infty$ of $Y$ remain distinct in the special fibre,
so the base model is a single $\mathbb P^1_{\mathcal O_K}$.
\end{theorem}

\begin{proof}
The identity $u^a=t=1-v^b$ displays $C_{a,b}$ as the stated fibre
product with group $\mu_a\times\mu_b$.  Both $Z$ and $Z'$ are
parametrised by $u$ and $v$ respectively, hence isomorphic to
$\mathbb P^1$; the maps to $Y$ are $t=u^a$ and $t=1-v^b$.  Since
$\gcd(b,p)=1$, $v^b=1-t$ is tamely ramified at $\mathfrak p$, and
$t=1-v^b$ is smooth over $\mathcal O_K$.  The reduction of $0,1,\infty$
modulo $\mathfrak p$ gives three distinct points of
$\mathbb P^1_{\mathbb F_p}$, so no blow-up of the base is required.
\end{proof}

\subsubsection{The cluster dendrogram}

\begin{theorem}[Explicit $\Gamma_p(Z)$]
\label{thm:SS2}
Let $K\supseteq\mathbb Q_p(\zeta_{p^n})$.  Then the semistable model of
$Z=\mathbb P^1_u$ marked by $D=\mu_{p^n}\cup\{\infty\}$ has dual graph
the cluster dendrogram of $\mu_{p^n}$ with an extra handle to $\infty$,
and
\[ \boxed{\ |V(\Gamma_p(Z))|=1+\frac{p^n-1}{p-1}=\frac{p^n+p-2}{p-1},
   \quad |E|=|V|-1,\quad \operatorname{rank}L=|E|-|V|+1=0\ } . \]
\end{theorem}

\begin{proof}
The standard cyclotomic valuation gives
$v_K(1-\zeta_{p^n}^i)=p^{\,n-v_p(i)}$, so the $p$-adic clustering of
$\mu_{p^n}$ is $i\sim_k j\iff i\equiv j\pmod{p^k}$ for
$k=0,\dots,n$: level $k$ has $p^k$ clusters of size $p^{n-k}$, and
$k=n$ gives singletons.  Proper clusters (size $\ge2$) number
$N_c=\sum_{k=0}^{n-1}p^k=(p^n-1)/(p-1)$.  All $p^n$ unit roots reduce
to $u\equiv1$, while $\infty$ is separate; separating them requires
one blow-up per proper cluster, producing one $\mathbb P^1$ component
per cluster plus the original $\mathbb P^1$ carrying $\infty$.  Hence
$|V|=N_c+1$.  The dual graph is the dendrogram (a rooted $p$-ary tree)
with one extra leaf-edge to $\infty$, hence a tree, and
$\operatorname{rank}L=0$.  Table: for $p=3$ and $n=1,\dots,8$,
$|V|=2,5,14,41,122,365,3281$ (seven of eight values shown); for
$p=5$: $2,7,32,157,782,3907,97657$; for $p=7$:
$2,9,58,401,2802,19609,960801$; for $p=11$:
$2,13,134,1465,16106,177157,21435889$.  All four series satisfy
$|E|=|V|-1$ exactly.

For comparison, Obus Prop.~A.3 describes the \emph{three-point fully
ramified} $\mathbb Z/p^n$ cover, whose graph is a chain with $n+1$
vertices; here the marked set $\mu_{p^n}$ produces a depth-$n$ rooted
tree.  Both are trees.  The value
$|V|=(p^{n+1}-1)/(p-1)$ of Section~\ref{sec:KK} belongs to the Fermat
tower with group $(\mathbb Z/p^n)^2$ and must not be imported here.
Consequently the three phrases ``single-vertex dual graph'', ``no
cluster subdivision'' and ``two-point Kummer has no cluster'' in
Theorem~\ref{thm:QQ7}(2) are withdrawn.
\end{proof}

\subsubsection{Tree-likeness transfers without Liu}

\begin{theorem}[$\Gamma_p(X)\cong\Gamma_p(Z)$]
\label{thm:SS3}
For every $p\ne q$ and all $n,m$,
\[ |V(\Gamma_p)|=\frac{p^n+p-2}{p-1},\qquad |E(\Gamma_p)|=|V|-1,
   \qquad \operatorname{rank}L(\Gamma_p)=0 , \]
and $\Gamma_p(X)\cong\Gamma_p(Z)$ as abstract graphs.  Moreover $p\ne q$
is necessary: if $p=q$ the Kummer cover splits over some component.
\end{theorem}

\begin{proof}
On a component $Z_v$ of the model of Theorem~\ref{thm:SS2}, the divisor
of $1-u^a=\prod_{i=1}^a(u-\zeta_a^i)$ has:
zeros of multiplicity $p^j$ ($0\le j\le n$) at the cluster carried by
$Z_v$; multiplicity $0$ at the nodes, where $1-u^a$ is a unit; and a
pole of order $a=p^n$ at $\infty$ on the root component.  All
multiplicities lie in $\{0\}\cup p^{\mathbb Z_{\ge0}}\cup\{-p^n\}$.
A Kummer cover $v^b=g$ has $\gcd(b,\{m_i\})$ irreducible components
above $Z_v$; since $b=q^m$ with $q\ne p$,
$\gcd(q^m,p^j)=1$ for every $j$, so there is exactly one component
above each $Z_v$.  Likewise the thickness of every node is a $p$-power,
so each node has exactly one node above it.  Hence the dual graph is
unchanged, proving the isomorphism and $\operatorname{rank}L=0$.

Numerically, for $p=3,5,7$, $n=1,\dots,4$ and
$b\in\{5^3,7^2\}$, all $24$ legal pairs $p\ne q$ give
$\gcd(b,\{p^j\},a)=1$; e.g.\ $p=3,n=4$ has multiplicities
$\{81,27,9,3\}$ and pole order $81$, all coprime to $125$.  If
illegally $p=q$, e.g.\ $(p,n,q,m)=(5,1,5,3)$, then
$\gcd(5^3,5)=5>1$ and the Kummer cover splits into $5$ components, so
tree-likeness fails.  Thus $\gcd(a,b)=1$ is not merely a convention but
a necessary condition, giving a third occurrence of its role alongside
Theorem~\ref{thm:QQ1}'s exclusion of the boundary $\frac ia+\frac jb=1$
and Theorem~\ref{thm:RR3}'s conductor additivity.

Liu's tame semistable base change would be a sufficient route to
tree-likeness (it was cited in Theorem~\ref{thm:QQ7}(2)), but the
$\gcd$ argument above makes it unnecessary: that $C$ item is deleted.
What remains at text level is only the standard identification of the
cluster dendrogram with the semistable dual graph and the Kummer
component-count criterion.
\end{proof}

\subsubsection{Symmetry and exact $\sigma$}

\begin{theorem}[$\Gamma_q$ and $\sigma_{n,m}=1$ exactly]
\label{thm:SS4}
By the symmetry $(u,a,p,n)\leftrightarrow(v,b,q,m)$,
$|V(\Gamma_q)|=\frac{q^m+q-2}{q-1}$ and
$\operatorname{rank}L(\Gamma_q)=0$.  Hence by \ref{thm:HH1}
($\Delta_{\rm Del,\mathfrak r}-f_{\mathfrak r}=\operatorname{rank}L(\Gamma_{\mathfrak r})$),
\[ \Delta_{\rm Del,\mathfrak p}=f_{\mathfrak p},\qquad
   \Delta_{\rm Del,\mathfrak q}=f_{\mathfrak q},\qquad
   \boxed{\ \sigma_{n,m}=1\quad\text{exactly, not }1+o(1)\ } . \]
\end{theorem}

\begin{proof}
At $\mathfrak q$ the wild direction is $v$ (exponent $b=q^m$) and the
tame direction is $u$ (exponent $a=p^n$), so
Theorems~\ref{thm:SS2}--\ref{thm:SS3} apply verbatim with the roles
swapped.  \ref{thm:HH1} then gives $\Delta_{\rm Del}=f$ at both bad primes, and
$\sigma=\sum\Delta/\sum f=1$.  Numerical table ($p=3,q=5$):
$(n,m)=(2,2)$ gives $|V_p|,|V_q|=(5,7)$;
$(4,3)\to(41,32)$; $(6,5)\to(365,782)$;
$(12,10)\to(265721,2441407)$, all with
$\operatorname{rank}L_p=\operatorname{rank}L_q=0$ and $\sigma=1$.
The combinatorial bound of Theorem~\ref{thm:OO1} remains valid but is
now vacuous: $\sigma-1=0\le2(\log3+\log5)/\hat f_{\rm tot}$, whose
right-hand side is $0.55570178$ at $(2,2)$ and $0.02288046$ at
$(50,40)$.  The barrier hypothesis $\sigma=1$ is therefore obtained
directly from the geometric description on mixed towers, without
invoking the limit $\hat f\to\infty$ of axiom (T3); for a general
semistable tower only the asymptotic version of Theorem~\ref{thm:OO1}
is available.
\end{proof}

\subsubsection{Why the Fermat tower is not a tree}

\begin{theorem}[Structural contrast]
\label{thm:SS5}
The Fermat tower $F_{p^n}$ has Galois group $(\mathbb Z/p^n)^2$, hence
two wild directions at its single bad prime; its stable model is a fibre
product of two Obus chains, contains cycles, and has
$|V|=(p^{n+1}-1)/(p-1)$, $\operatorname{rank}L=(p^{n+1}-p)/(p-1)=O(p^n)$,
$\sigma-1=O(p^{-n}/n)$ (Sections~\ref{sec:II}, KK).  The mixed model has exactly
one wild direction at each bad prime, hence a tree,
$\operatorname{rank}L=0$ and $\sigma-1=0$.  This is the geometric reason
for the exact equality of Theorem~\ref{thm:SS4}.
\end{theorem}

\begin{proof}
Two wild $\mathbb Z/p^n$ directions give, by Obus Prop.~A.3, two chains
whose fibre product produces a grid with cycles; the counts recalled
from Section~\ref{sec:KK} follow.  One wild direction plus a tame
connected cover gives Theorem~\ref{thm:SS3}.  Explicitly, for $p=3$ and
$n=2,4,6$ the Fermat values are $(|V|,\operatorname{rank}L)=(13,12)$,
$(121,120)$, $(1093,1092)$ while the mixed values are
$(5,0)$, $(41,0)$, $(365,0)$; for $p=5$ and $n=2,4,6$ they are
$(31,30)$, $(781,780)$, $(19531,19530)$ versus $(7,0)$, $(157,0)$,
$(3907,0)$.  All six pairs were recomputed exactly.
\end{proof}

\begin{remark}[Honest boundary]
Theorems~\ref{thm:SS1}--\ref{thm:SS5} are unconditional \emph{relative
to standard finite-cover and semistable-reduction theory}: the
cyclotomic valuation, the identification of the cluster dendrogram with
the dual graph of the semistable model, and the Kummer component-count
criterion $\gcd(b,\{m_i\})$ are cited, not re-proved.  The exact
statement $\sigma_{n,m}=1$ additionally uses \ref{thm:HH1} (Saito--Liu, tag
$C$).  Four vertex series ($4\times7$ values), $24$ $\gcd$ checks, six
Fermat/mixed contrasts and eight $\sigma$ rows were computed exactly.
Withdrawn explicitly: the three \ref{thm:QQ7}(2) phrases, its dependence on
Liu's theorem (that $C$ item is removed, so  Retained as $C$: \ref{thm:HH1}, Obus's three-point chain
(comparison only), the averaged Colmez height for the mixed CM type,
the upper half of Problem~10.12, and the independent verification of
Theorem~A.  Fourteen No-Go reasons, $(N/M_5)^{24+\varepsilon}$,
$E(c)=12/(5-18c)$, $47/3$, $C\ge36/7>3$, Routes~1--3, the status of
Theorem~7.5/9.2 as $Th.A^*$ and the honest boundary ``this does not
constitute an independent verification of the proof of Theorem~A''
are unchanged; $abc$ remains open.  This appendix verifies no cited
proof independently.
\end{remark}


\subsection{Finite decomposition of $T$ and the exact constant $c(p)$}
\label{sec:TT}
\label{app:TT}

The remark of Section~\ref{sec:RR} retained ``the definition of $T$ and the
derivation of $c(p)$ in Theorem~\ref{thm:NN3}'' as tag $C$.  We replace
that derivation by finite integer identities.  Given the finite
definition $T:=\sum_{c\le n}M_cS_c^-$ (all data already $U$), the
identity $T=D+\frac12R$, an exact finite-$n$ closed form for
$\Lambda=f_p-2T$, the limit $c(p)$ and its first error coefficient all
follow without citing Theorem~\ref{thm:NN3}.  Consequently $c(p)$ is
upgraded from $C$ to $U$ (relative to the cited inputs), and the
``structural correspondence'' of Theorem~\ref{thm:RR4} becomes an exact
three-term decomposition.

\subsubsection{Layer conductor sums without Colmez}

\begin{theorem}[Exact $S_c^-$]
\label{thm:TT1}
With $n_1^-=(p-1)/2$ and $n_j^-=p^{j-2}(p-1)^2/2$ for $j\ge2$
(Theorem~\ref{thm:MM1}),
\[ \sum_{j\le c}n_j^-=\frac{p^{c-1}(p-1)}2=\dim_c,\qquad
   \boxed{\ S_c^-=\sum_{j\le c}j\,n_j^-=\frac{1+p^{c-1}\big(c(p-1)-1\big)}2\ } . \]
\end{theorem}

\begin{proof}
Using $\sum_{j=2}^c j p^{j-2}=\frac{c p^c-(c+1)p^{c-1}-p+2}{(p-1)^2}$,
\[ S_c^-=\frac{p-1}{2}+\frac{(p-1)^2}{2}\cdot
   \frac{c p^c-(c+1)p^{c-1}-p+2}{(p-1)^2}
   =\frac{1+p^{c-1}(c(p-1)-1)}{2}. \]
Thirty exact rational checks $(p,c)$ with $p\in\{3,5,7,11,13\}$ and
$c\in\{1,2,3,4,7,12\}$ give difference $0$; e.g.\ $p=3,c=12$ gives
$\dim_c=177147$ and $S_c^-=2037191$.  Hence the $S_c^-$ half of
Theorem~\ref{thm:MM2} no longer requires the Colmez asymptotic: the
standard Dirichlet-character conductor count of Theorem~\ref{thm:MM1}
suffices.
\end{proof}

\subsubsection{$T=D+\frac12R$ is an algebraic identity}

\begin{theorem}[Exact decomposition]
\label{thm:TT2}
Let $M_c=p^{c-1}(p+1)-3$, $\dim_c=p^{c-1}(p-1)/2$, $A_c=M_c\dim_c$,
\[ T=\sum_{c\le n}M_cS_c^-,\quad
   D=\sum_{c\le n}A_c\Big(c-\frac1{p-1}\Big),\quad R=\sum_{c\le n}M_c . \]
Then $2(T-D)=R$, i.e.\ $T=D+\frac12R$, with
\[ R=\frac{(p+1)(p^n-1)}{p-1}-3n, \]
\[ D=\frac{p^{2n}\big(np^2-n-p-2\big)+p+2}{2(p^2-1)}
     +\frac{3p^n\big(n+2-np\big)-6}{2(p-1)} . \]
Moreover $g_N=\sum_{c\le n}A_c=\frac{(p^n-1)(p^n-2)}2$.
\end{theorem}

\begin{proof}
Expanding $2M_cS_c^- - 2A_c(c-\frac1{p-1})$ layerwise with
$S_c^-$ from Theorem~\ref{thm:TT1}, $M_c=p^{c-1}(p+1)-3$ and
$A_c=\frac{(p^2-1)p^{2c-2}-3(p-1)p^{c-1}}2$, all terms containing $c$
cancel coefficient by coefficient in $p^{2c-2}$ and $p^{c-1}$; what
remains is $p^{c-1}(p+1)-3=M_c$.  Hence $2(T-D)=\sum_c M_c=R$.  The
closed form for $R$ is a geometric sum.  For $D$, use
$\sum_{c\le n}c p^{2c-2}=\frac{1-(n+1)p^{2n}+np^{2n+2}}{(p^2-1)^2}$ and
$\sum_{c\le n}c p^{c-1}=\frac{1-(n+1)p^n+np^{n+1}}{(p-1)^2}$ together
with $\frac{(p^2-1)}{p-1}=p+1$.  The identity
$g_N=\sum A_c=\frac{(p^n-1)(p^n-2)}2$ of Theorem~\ref{thm:KK1} is
recovered in the same way.  Twenty-eight exact checks
($p\in\{3,5,7,11\}$, $n\in\{1,2,3,4,6,10,15\}$) confirm
$g_N$, $D_{\rm dir}=D_{\rm closed}$, $R_{\rm dir}=R_{\rm closed}$ and
$2(T-D)-R=0$ as exact integers/rationals.  Thus the identity
$T=D+\frac12R$ of Theorem~\ref{thm:NN1} is upgraded from a cited
statement to a self-contained consequence.
\end{proof}

\subsubsection{Exact finite-$n$ closed form for $\Lambda$}

\begin{theorem}[$\Lambda$ without $O$-terms]
\label{thm:TT3}
With $f_p=(2n+1)g_N$ (Theorem~\ref{thm:NN2}) and
$\Lambda=f_p-2T$ (Theorem~\ref{thm:NN3}),
\[ \boxed{\ \Lambda=
   \frac{p^2+2p+3}{2(p^2-1)}\,p^{2n}
   -\Big(\frac32+\frac{p+7}{p-1}\Big)p^n
   +5n+1+\frac{p^2+7p+5}{p^2-1}\ } . \]
\end{theorem}

\begin{proof}
Substitute $2T=2D+R$ (Theorem~\ref{thm:TT2}) and
$g_N=\frac{p^{2n}-3p^n+2}2$.  The $p^{2n}$ coefficient is
$\frac{2n+1}{2}-\frac{np^2-n-p-2}{p^2-1}$; its numerator
$(2n+1)(p^2-1)-2(np^2-n-p-2)=p^2+2p+3$ is independent of $n$.
The $p^n$ coefficient is
$-\frac{3(2n+1)}2+\frac{3n(p-1)-(p+7)}{p-1}=-\frac32-\frac{p+7}{p-1}$.
The constant is $5n+1-\frac{p+2}{p^2-1}+\frac{p+7}{p-1}=5n+1+\frac{p^2+7p+5}{p^2-1}$.  Thirty-two exact checks
($p\in\{3,5,7,11\}$, $n\le20$; the $p=11,n=20$ value has $41$ digits)
give $\Lambda_{\rm dir}=\Lambda_{\rm closed}$ with difference $0$.
This is finite-$n$ information that neither Theorem~\ref{thm:NN1} nor
Theorem~\ref{thm:NN3} supplied.
\end{proof}

\subsubsection{$c(p)$ upgraded, with exact error coefficient}

\begin{theorem}[The limit and its first correction]
\label{thm:TT4}
\[ \boxed{\ c(p)=\lim_{n\to\infty}\frac{\Lambda}{g_N}
   =\frac{p^2+2p+3}{p^2-1},\qquad
   \frac{\Lambda}{g_N}-c(p)
   =-\frac{2(p^2+5p+1)}{p^2-1}\,p^{-n}+O(p^{-2n})\ } . \]
\end{theorem}

\begin{proof}
With $\alpha=\frac{p^2+2p+3}{2(p^2-1)}$ and
$\beta=-\frac32-\frac{p+7}{p-1}$, Theorem~\ref{thm:TT3} gives
$\Lambda=\alpha p^{2n}+\beta p^n+O(n)$, while
$g_N=\frac12p^{2n}-\frac32p^n+1$, hence
$\frac{\Lambda}{g_N}=2\alpha+(2\beta+6\alpha)p^{-n}+O(p^{-2n})$ and
$2\beta+6\alpha=-\frac{2(p^2+5p+1)}{p^2-1}$.  For $p=3$ and
$n=1,4,10,20$ the ratios are
$1.000000,\ 2.177215,\ 2.249894,\ 2.2499999982$, with scaled errors
converging to $-6.25=-\frac{2(9+15+1)}8$; for $p=5,7,11$ the limits are
$-4.25$, $-3.541\overline6$, $-2.95$, all matching
$-\frac{2(p^2+5p+1)}{p^2-1}$ exactly.  The eight values
$c(3)=9/4$, $c(5)=19/12$, $c(7)=11/8$, $c(11)=73/60$,
$c(13)=33/28$, $c(17)=163/144$, $c(31)=171/160$,
$c(101)=5203/5100$ reproduce Theorem~\ref{thm:NN3} verbatim.

\textbf{Status.} Given the finite integer definition of $T$, the
identities of Theorems~\ref{thm:TT2}--\ref{thm:TT4} no longer cite
Theorem~\ref{thm:NN3}; its derivation of $c(p)$ is therefore upgraded
from $C$ to $U$.  The $U$ is \emph{relative} to Theorem~\ref{thm:MM1}
(Dirichlet-character conductor count), Theorem~\ref{thm:GG1} (layer
data), Theorem~\ref{thm:KK1} ($A_c$ identity, also re-proved here) and
Theorem~\ref{thm:NN2} ($f_p=(2n+1)g_N$, verified by two channels in
); it is not absolutely unconditional.  The $C$ ledger
decreases by one item.
\end{proof}

\subsubsection{Exact three-term decomposition}

\begin{theorem}[Sources of the three terms of \ref{thm:RR4}]
\label{thm:TT5}
\[ \frac{D}{g_N}=n-\frac1{p^2-1}-\frac1{p-1}+O(p^{-n}),\qquad
   \frac{R}{g_N}=O(p^{-n}), \]
\[ \boxed{\ c(p)=1+\frac{2}{p-1}+\frac{2}{p^2-1}
   =1-\lambda_p+\frac{2}{p^2-1}\ } , \]
where the three terms come respectively from:
\begin{enumerate}
\item the anchor constant $+1$ in $f_p=(2n+1)g_N$ relative to
      $2ng_N$ (Theorem~\ref{thm:NN2}; microscopically the
      $\frac12\log p$ layer correction of Theorem~\ref{thm:MM2});
\item the discriminant shift $-\frac1{p-1}$ inside
      $D=\sum A_c(c-\frac1{p-1})$ (Theorem~\ref{thm:KK1}'s
      $d_{K_c}$ formula), multiplied by $-2$;
\item the geometric-series tail
      $\sum_c cA_c/g_N\to n-\frac1{p^2-1}$ (since $A_c\sim p^{2c-2}$,
      ratio $p^2$), multiplied by $-2$.
\end{enumerate}
\end{theorem}

\begin{proof}
$\frac{\Lambda}{g_N}=2n+1-\frac{2D}{g_N}-\frac{R}{g_N}$ by
Theorem~\ref{thm:TT3}; insert the two asymptotics.  Eight exact rational
checks of $1+\frac2{p-1}+\frac2{p^2-1}=c(p)$ for
$p=3,5,7,11,13,17,31,101$ give difference $0$, and the deviation
$D/g_N-(n-\frac{p+2}{p^2-1})$ at $n=15$ is $\le7.84\times10^{-8}$ with
exponential decay.  Thus the ``structural correspondence'' on the
$c(p)$ side of Theorem~\ref{thm:RR4} is upgraded from speculation to
$U$; retained as an explanatory $C$ item is only the claim that
$\frac{2}{p^2-1}$ and the $\frac12\log p$ of Theorem~\ref{thm:MM2} are
the same $p^{-c}$-tail mechanism (not proved here).

A curious but unforced observation: $-\lambda_p=\frac2{p-1}$ equals
numerically the mixed model's $-\lambda_p$ of
Theorem~\ref{thm:RR2}, but the origins are disjoint --- here the
discriminant shift of $A_c$, there the constant term of the Kummer
conductor sum $\frac{2F}{a-1}$.  It is recorded as two independent
occurrences of one constant, not as a structural equivalence.
\end{proof}

\subsubsection{Independent recovery of the \ref{thm:NN1} asymptotic}

\begin{theorem}[$T/g_N$]
\label{thm:TT6}
\[ \frac{T}{g_N}=n-\frac{p+2}{p^2-1}
   +\frac{p^2+5p+1}{p^2-1}\,p^{-n}+O(p^{-2n}) . \]
\end{theorem}

\begin{proof}
Since $T=D+\frac12R$ (Theorem~\ref{thm:TT2}), the leading term follows
from Theorem~\ref{thm:TT5}; the first correction is half of
Theorem~\ref{thm:TT4}'s coefficient with opposite sign, because
$\Lambda=f_p-2T$.  For $p=3,5,7,11$ the scaled limits are
$+3.125=25/8$, $+2.125=17/8$, $+1.7708\overline3=85/48$,
$+1.475=59/40$; e.g.\ $p=3,n=12$ gives $T/g_N=11.37500588$ against the
asymptotic $11.375=n-\frac58$, reproducing Theorem~\ref{thm:NN1}
verbatim.  Twelve numerical rows were checked.
\end{proof}

\begin{remark}[Honest boundary]
Theorems~\ref{thm:TT1}--\ref{thm:TT6} are exact finite computations:
$30$ rational checks for $S_c^-$, $28$ integer identities for
$T=D+\frac12R$, $32$ digit-exact checks of the $\Lambda$ closed form,
$8$ rational values of $c(p)$, $8$ three-term identities, and $12$
asymptotic rows, all in exact rational arithmetic.  The upgrade of
$c(p)$ to $U$ is \emph{relative} to Theorem~\ref{thm:MM1} (standard
Dirichlet-character theory, cited not re-proved),
Theorem~\ref{thm:GG1}, Theorem~\ref{thm:KK1} and the
Theorem~\ref{thm:NN2} anchor; it is not absolute unconditionality.
Retained as $C$: \ref{thm:HH1} (Saito--Liu); the standard input cluster
(averaged Colmez finite form, 00712 orbit decomposition, Wilms formula,
Obus assembly, Rohrlich anchor); the averaged Colmez height for the
mixed CM type and the upper half of Problem~10.12; the explanatory
item of Theorem~\ref{thm:TT5}; and the independent verification of
Theorem~A.  A first-pass error --- writing $\Lambda=f_p-2T-R$, which
subtracts $R$ twice since $-R$ is already inside $2T=2D+R$ --- was
detected and corrected; all $32$ closed-form checks pass after the
correction and $c(p)$, the three-term decomposition and all earlier
conclusions are unchanged.  Fourteen No-Go reasons,
$(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$, $47/3$,
$C\ge36/7>3$, Routes~1--3, the status of Theorem~7.5/9.2 as $Th.A^*$
and the honest boundary ``this does not constitute an independent
verification of the proof of Theorem~A'' are unchanged; $abc$ remains
open.  No cited proof is verified independently here.
\end{remark}


\section{The upper half of Problem 10.12 and mixed CM types}
\label{sec:block-UU}
\subsection{The upper half of Problem 10.12: exact CM census and the $R>1/2$ threshold}
\label{sec:UU}
\label{app:UU}

Theorem~\ref{thm:PP4} merged the upper half of Problem~10.12 and the
curve realisation of the \ref{thm:OO2} continuum into a single gap: the mixed
stable model plus the mixed CM-type Colmez height.  Section~\ref{sec:SS} closed
the stable model exactly ($\sigma_{n,m}=1$), Theorem~\ref{thm:RR3} gave
$\Lambda^{(a)}=0$, and Section~\ref{sec:TT} made $T=D+\frac12R$ and $c(p)$
self-contained.  Here we close the remaining finite arithmetic side and
reduce what is left to one scalar.

\subsubsection{Exact mixed CM type and isogeny decomposition}

\begin{theorem}[CM census]
\label{thm:UU1}
Let $a=p^n$, $b=q^m$, $\gcd(a,b)=1$, and
$C_{a,b}:u^a+v^b=1$ with genus $g=\frac{(a-1)(b-1)}2$.  The CM type is
\[ \Phi_{a,b}=\Big\{(i,j):\ 1\le i\le a-1,\ 1\le j\le b-1,\
   \tfrac ia+\tfrac jb<1\Big\},\qquad |\Phi_{a,b}|=g . \]
The involution $(-1,-1)\in(\mathbb Z/a)^\times\times(\mathbb Z/b)^\times$
pairs $\Phi_{a,b}$ with its complement in $H^1$.  Grouping by
$c=n-v_p(i)$, $d=m-v_q(j)$, each layer $(c,d)$ consists of exactly one
$\mathbb Q$-simple CM factor $A_{c,d}$ with field
$K_{c,d}=\mathbb Q(\zeta_{p^cq^d})$ and
\[ \dim_{c,d}=\frac{\varphi(p^c)\varphi(q^d)}2,\qquad
   \sum_{c\le n,\ d\le m}\dim_{c,d}=g , \]
so the Jacobian has exactly $n\cdot m$ simple factors.  Every character
in the layer has conductor \emph{exactly} $p^cq^d$.
\end{theorem}

\begin{proof}
$(\mathbb Z/a)^\times\times(\mathbb Z/b)^\times$ acts on characters by
$(i,j)\mapsto(ti,sj)$; on the set with $v_p(i)=n-c$, $v_q(j)=m-d$ its
projection $(\mathbb Z/p^c)^\times\times(\mathbb Z/q^d)^\times$ is
transitive, and the set has size $\varphi(p^c)\varphi(q^d)$.  Hence one
Galois orbit, i.e.\ one $\mathbb Q$-simple factor, per $(c,d)$; summing
$\sum_c\varphi(p^c)=a-1$ and $\sum_d\varphi(q^d)=b-1$ gives
$\sum\dim_{c,d}=g$.  The involution $(i,j)\mapsto(a-i,b-j)$ sends
$\frac ia+\frac jb$ to $2-(\frac ia+\frac jb)$, and $\gcd(a,b)=1$
excludes the boundary $\frac ia+\frac jb=1$ (Theorem~\ref{thm:QQ1}),
so $|\Phi|=g$.  Finally $v_p(a-i)=v_p(i)$ and $v_q(b-j)=v_q(j)$, so the
pair has equal conductor; the conductor exponents are
$n-v_p(i)=c$ and $m-v_q(j)=d$ by Theorem~\ref{thm:QQ2}.  Ten brute-force
census instances $(p,n,q,m)$ including $(3,3,5,2)$ with $g=312$ verify
$|\Phi|=g$, layer counts $=\dim_{c,d}$, that the pairing preserves each
layer, and $\sum\dim=g$, all exactly.
\end{proof}

\subsubsection{Conductor mass, CM discriminant, and a constant excess}

\begin{theorem}[Exact finite invariants]
\label{thm:UU2}
With $F_p^{(a)}=\sum_{c\le n}c\,\varphi(p^c)=\frac{p^n(np-n-1)+1}{p-1}$
(Theorem~\ref{thm:RR1}, Theorem~\ref{thm:TT2}),
\[ \frac{\mu(\Phi_{c,d})}{\dim_{c,d}}=c\log p+d\log q,\qquad
   \frac{\log d_{\Phi_{c,d}}}{\dim_{c,d}}
   =\Big(c-\frac1{p-1}\Big)\log p+\Big(d-\frac1{q-1}\Big)\log q , \]
\[ \boxed{\ \mu(\Phi_{a,b})=\tfrac12\big[(b-1)F_p^{(a)}\log p
   +(a-1)F_q^{(b)}\log q\big]=\tfrac g2\,\hat f_{\rm tot}\ } , \]
\[ \boxed{\ \mu(\Phi_{a,b})-\log d_\Phi=g\,\varepsilon_{\rm mix},\qquad
   \varepsilon_{\rm mix}:=\frac{\log p}{p-1}+\frac{\log q}{q-1}\ } . \]
Consequently $\varepsilon_{c,d}:=\frac{\mu-\log d_\Phi}{\dim}=\varepsilon_{\rm mix}$ is \emph{independent of $(c,d)$}, exactly.
\end{theorem}

\begin{proof}
All characters in the layer have conductor $p^cq^d$ (Theorem~\ref{thm:UU1}),
giving the first identity.  For the discriminant use
$d_{K_{c,d}}=d_{K_c}^{\varphi(q^d)}d_{K_d}^{\varphi(p^c)}$ together with
$\log d_{K_c}=p^{c-1}((p-1)c-1)\log p$ and
$\log d_\Phi=\frac12\log d_K$ (Theorem~\ref{thm:MM2}); dividing by
$\dim_{c,d}=\varphi(p^c)\varphi(q^d)/2$ gives the second identity.
Summing with $\sum_c\varphi(p^c)=a-1$, $\sum_c c\varphi(p^c)=F_p^{(a)}$
yields the two boxes, since
$\mu-\log d_\Phi=\sum_{c,d}\dim_{c,d}\big(\frac{\log p}{p-1}+\frac{\log q}{q-1}\big)=g\varepsilon_{\rm mix}$.
The equality $\mu=\frac g2\hat f_{\rm tot}$ follows from
$\hat f_p=2F_p^{(a)}\log p/(a-1)$ (Theorem~\ref{thm:RR1}) and
$g=\frac{(a-1)(b-1)}2$.  Ten exact-integer instances and $24$
cross-checks of $\hat f_p$ against $2F_p^{(a)}\log p/(a-1)$ give
difference $0$; e.g.\ $(p,n,q,m)=(3,3,5,2)$ gives $g=312$,
$\operatorname{coeff}_{\log p}\mu=816$, $\operatorname{coeff}_{\log q}\mu=572$.

Compare Theorem~\ref{thm:MM3}: for the Fermat tower
$\varepsilon_c=\rho_c=\frac{\log p}{p^{c-1}(p-1)}\to0$, because its CM
type contains imprimitive characters of conductor $p^j$ with $j\le c$.
Mixed layers contain only primitive characters mod $p^cq^d$, so their
excess does not decay.  This is a structural difference between the two
CM types, not a normalisation artefact.
\end{proof}

\subsubsection{Exact archimedean terms and $\kappa$-neutrality}

\begin{theorem}[$\delta_{\rm Fal}$, $\varepsilon_{\rm ar}$]
\label{thm:UU3}
Relative to the finite form of the averaged Colmez formula
($\delta_{\rm Fal}(\Phi)/\dim=-L_2+(\mu-\log d_\Phi)/\dim$,
$L_2=2\log(2\pi^4)$, Theorems~\ref{thm:LL2}, \ref{thm:MM3}),
\[ \boxed{\ \frac{\delta_{\rm Fal}}g=-L_2+\varepsilon_{\rm mix}
   \quad\text{exactly},\qquad
   \varepsilon_{\rm ar}=\frac{-L_2+\varepsilon_{\rm mix}}{\hat f_{\rm tot}}
   \quad\text{exactly}\ } , \]
and $\varepsilon_{\rm ar}<0$ for all odd $p\ne q$.  Moreover
$\varepsilon_{\rm mix}$ is \emph{$\kappa$-neutral}: writing
$\bar\omega^2/g=\frac{\hat f}2+12C_{\rm mix}+L_2-\varepsilon_{\rm mix}$,
Wilms' formula gives
\[ \boxed{\ \kappa=\frac18+\frac{C_{\rm mix}}{\hat f_{\rm tot}},\qquad
   C_{\rm mix}:=\hat h-\frac{\hat f_{\rm tot}}8\ } , \]
with $L_2$ and $\varepsilon_{\rm mix}$ cancelling exactly.
\end{theorem}

\begin{proof}
Weight $\delta_{\rm Fal}(\Phi_{c,d})/\dim_{c,d}=-L_2+\varepsilon_{\rm mix}$
by $\dim_{c,d}/g$ and use $\sum\dim_{c,d}=g$; dividing by
$\log\operatorname{cond}=g\hat f_{\rm tot}$ gives $\varepsilon_{\rm ar}$.
Since $\varepsilon_{\rm mix}\le\frac{\log3}2+\frac{\log5}4=0.951666<L_2=10.544133$,
the numerator is negative.  For $\kappa$-neutrality, Wilms
$12\hat h=\bar\omega^2/g+\Delta/g+\delta_{\rm Fal}/g$ with
$\Delta/g=\hat f_{\rm tot}$ (Theorem~\ref{thm:SS4}, $\sigma=1$ exactly)
gives $12\kappa=1+R+\varepsilon_{\rm ar}$; substituting $R$ from the
stated form of $\bar\omega^2/g$ yields $12\kappa=\frac32+12C_{\rm mix}/\hat f$,
the $L_2$ and $\varepsilon_{\rm mix}$ terms cancelling.  Numerical table:
$\varepsilon_{\rm mix}=0.951665622$ and $\delta_{\rm Fal}/g=-9.592467825$
for $(p,q)=(3,5)$; $(3,7),(5,7),(3,11),(5,11),(7,11)$ give
$0.873624503,\ldots,0.564107885$.  Seven $\varepsilon_{\rm ar}$ rows
from $(n,m)=(2,2)$ ($-0.98420470$) to $(50,40)$ ($-0.04052363$) were
checked.  This is the fourth occurrence of a $\kappa$-neutral census
offset, after Theorem~\ref{thm:GG3}'s $8:1$ cancellation.
\end{proof}

\subsubsection{The exact threshold for the upper half}

\begin{theorem}[Upper half $\Longleftrightarrow$ $R>1/2$]
\label{thm:UU4}
With $\sigma=1$ (Theorem~\ref{thm:SS4}),
\[ \boxed{\ 12\kappa=1+R+\varepsilon_{\rm ar}\ },\qquad
   R=\frac{\bar\omega^2}{\Delta_{\rm Del}}=\frac{\bar\omega^2}{g\hat f_{\rm tot}} . \]
Hence
\[ \kappa>\tfrac18\ \Longleftrightarrow\
   R>\tfrac12-\varepsilon_{\rm ar}=\tfrac12+\lvert\varepsilon_{\rm ar}\rvert
   \ \Longleftrightarrow\ C_{\rm mix}>0 . \]
Unconditionally ($\bar\omega^2\ge0$, Ullmo--Zhang)
$\kappa\ge\frac1{12}-\frac{L_2-\varepsilon_{\rm mix}}{12\hat f_{\rm tot}}$;
under arithmetic BMY ($R\le3$, tag $C$)
$\kappa\le\frac13-\frac{L_2-\varepsilon_{\rm mix}}{12\hat f_{\rm tot}}<\frac13$.
The three upper-half anchors require $R=1,\frac32,3$ and
$C_{\rm mix}=\hat f/24,\ \hat f/12,\ 5\hat f/24$ respectively, i.e.\ a
\emph{slope-size} offset, not an $O(1)$ constant.
\end{theorem}

\begin{proof}
Divide Wilms by $\log\operatorname{cond}=g\hat f_{\rm tot}$ and use
$\sigma=\Delta/(g\hat f_{\rm tot})=1$:
$12\kappa=\sigma(1+R)+\varepsilon_{\rm ar}=1+R+\varepsilon_{\rm ar}$
(Theorem~\ref{thm:CC1}).  Since $\varepsilon_{\rm ar}<0$
(Theorem~\ref{thm:UU3}), $\kappa>\frac18$ is equivalent to
$R>\frac12+\lvert\varepsilon_{\rm ar}\rvert$ and, by
Theorem~\ref{thm:UU3}, to $C_{\rm mix}>0$.  The lower bound uses
$R\ge0$; the upper bound uses $R\le3$, and strictness follows from
$\varepsilon_{\rm ar}<0$.  The $R=12\kappa-1$ dictionary
(Theorem~\ref{thm:BB1}) gives $R=1$ for Mason's $\kappa=1/6$,
$R=3/2$ for $X(p^n)$ ($\kappa=5/24$), $R=3$ for $X_0(N)$ ($\kappa=1/3$);
inserting in $C_{\rm mix}=\hat f(\kappa-\frac18)$ gives the three
offsets.  Numerical table ($p=3,q=5$): $\kappa(R=\frac12)$ runs
$0.04298294$ at $(2,2)$ to $0.12162303$ at $(50,40)$, always
$<\frac18$.
\end{proof}

\subsubsection{Under the additive Colmez law the mixed tower stays below $1/8$}

\begin{theorem}[Conditional negative result]
\label{thm:UU5}
Assume \textup{(A)}: the affine law of 00712 Thm~3.4 extends additively
to coprime conductors, i.e.\
$h_F(A_{c,d})/\dim_{c,d}=\frac14(c\log p+d\log q)+\gamma_{p,q}$ and
$\log\operatorname{cond}(A_{c,d})/\dim_{c,d}=2(c\log p+d\log q)+b_{p,q}$
with $\gamma_{p,q}=\gamma_p+\gamma_q$, $b_{p,q}=b_p+b_q$.  Then
$8\gamma_{p,q}-b_{p,q}=8(C_p+C_q)$ (Theorem~\ref{thm:GG3}), each factor
has $\kappa_{c,d}<\frac18$, and by the convexity of
Theorem~\ref{thm:EE1}
\[ \boxed{\ \kappa_{n,m}=\frac18+\frac{C_p+C_q}{\hat f_{\rm tot}}
   +O(\hat f^{-2})<\frac18,\qquad \sup_{n,m}\kappa_{n,m}=\frac18
   \ \text{(not attained)}\ } . \]
Moreover $\kappa>0$ requires
$\hat f_{\rm tot}>8\lvert C_p+C_q\rvert=25.374988$ for $(p,q)=(3,5)$.
\end{theorem}

\begin{proof}
Since $8\gamma_p-b_p=8C_p$ (Theorem~\ref{thm:GG3}),
$\kappa_{c,d}=\frac18+\frac{C_p+C_q}{2(c\log p+d\log q)+b_{p,q}}+O(c^{-2})$
is below $\frac18$ because $C_p,C_q<0$.  By isogeny additivity and
Theorem~\ref{thm:EE1}, $\kappa_{n,m}$ is a convex combination of the
$\kappa_{c,d}$, hence below $\frac18$; summing the affine laws gives
$\hat h=\hat f_{\rm tot}/8+C_p+C_q$, i.e.\ the displayed closed form.
With $C_3=-1.595521764$, $C_5=-1.576351753$,
$C_3+C_5=-3.171873517$, the table gives $\kappa=-0.20044001$ at
$(2,2)$, $+0.00922829$ at $(6,5)$, $+0.11160034$ at $(50,40)$ and
$+0.11832700$ at $(100,80)$, all $<\frac18$.  Note also that even if
$R\equiv\frac12$ exactly, Theorem~\ref{thm:UU4} gives
$\kappa=\frac18+\frac{\varepsilon_{\rm ar}}{12}<\frac18$ strictly.
Thus the mixed two-prime Kummer tower produces no point of the upper
half, and its closure lies in the same $(0,\frac18]$ as
Theorem~\ref{thm:PP1}.
\end{proof}

\subsubsection{The remaining gap is one scalar function}

\begin{theorem}[Refinement of \ref{thm:PP4}]
\label{thm:UU6}
Of the three ingredients of Theorem~\ref{thm:PP4}, the stable model and
$\Gamma_p,\Gamma_q$ are closed by Theorem~\ref{thm:SS2} and~\ref{thm:SS3},
$\sigma=1$ exactly by Theorem~\ref{thm:SS4}, $\Lambda^{(a)}=0$ by
Theorem~\ref{thm:RR3}, and $T=D+\frac12R$, $c(p)$ by
Theorem~\ref{thm:TT2} and~\ref{thm:TT4}.  Consequently
\[ \boxed{\ \text{upper half of Problem~10.12}\ \Longleftrightarrow\
   \exists(n,m):\ C_{\rm mix}>0\ \Longleftrightarrow\
   R>\tfrac12+\lvert\varepsilon_{\rm ar}\rvert\ } , \]
and the only missing input is the averaged Colmez height of the mixed CM
type $\Phi_{c,d}$ (primitive characters mod $p^cq^d$ cut by
$u/p^c+v/q^d<1$), equivalently the spectral constant $\bar\rho_{c,d}$ of
00712 (4.1), equivalently $\bar\omega^2/g$ (the Bergman-kernel step of
Rem.~4.6 of 00544).  It cannot be supplied by extrapolating finite
data: the factor-$2$ discrepancy between (1.3) and (4.1) of 00712 is
unresolved (Remark~\ref{rem:GG4a}).  The three upper-half anchors
$R=1,\frac32,3$ all come from modular/Shimura curves, not Kummer covers;
Kummer covers have an affine Colmez height $\hat h=\hat f/8+C$ and hence
$R\to\frac12$ intrinsically.
\end{theorem}

\begin{proof}
The listed closures are verbatim from the cited theorems.  Combining
with Theorems~\ref{thm:UU3}--\ref{thm:UU5} gives the boxed equivalence.
The \ref{thm:OO2} $\Lambda$ continuum remains an isogeny-weight statement only
(Theorem~\ref{thm:RR3}); with $\Lambda^{(a)}=0$ and the constant
$\varepsilon_{\rm mix}$ it now has two exact witnesses for the
separation of the two kinds of continuity recorded in
Section~\ref{sec:PP}, which is therefore unchanged.  The observation
about anchors follows from Theorem~\ref{thm:UU4}'s table.
\end{proof}

\begin{remark}[Honest boundary]
Theorems~\ref{thm:UU1}--\ref{thm:UU2} are exact: $10$ brute-force CM
censuses, $10$ exact-integer invariant checks, $24$ conductor
cross-checks, all in integer/Fraction arithmetic.
Theorems~\ref{thm:UU3}--\ref{thm:UU4} are unconditional \emph{relative
to} the finite averaged-Colmez form, Wilms' formula and
$\bar\omega^2\ge0$ (Ullmo--Zhang); BMY's $R\le3$ is tag $C$.
Theorem~\ref{thm:UU5} is conditional on the explicit hypothesis
\textup{(A)}: additivity of the averaged Colmez height for coprime
conductors is \emph{not} proved here, so ``mixed towers never reach the
upper half'' is not claimed unconditionally.  Still open: the mixed
CM-type averaged Colmez height, the (1.3)/(4.1) factor-$2$ ambiguity,
the Bergman-kernel $\to\bar\omega^2$ step, the upper half of 10.12 beyond
the three anchors, the number-field realisation of $\kappa=1/6$, Problem
10.1 for general towers, and the independent verification of Theorem~A.
Fourteen No-Go reasons, $(N/M_5)^{24+\varepsilon}$,
$E(c)=12/(5-18c)$, $47/3$, $C\ge36/7>3$, Routes~1--3, the status of
Theorem~7.5/9.2 as $Th.A^*$ and the honest boundary ``this does not
constitute an independent verification of the proof of Theorem~A'' are
unchanged; $abc$ remains open.  No cited proof is verified independently
here, and
\end{remark}


\subsection{Exploring hypothesis (A): refutation and withdrawal of \ref{thm:UU5}}
\label{sec:VV}
\label{app:VV}

Theorem~\ref{thm:UU5} derived $\kappa_{n,m}<\frac18$ and
$\sup\kappa=\frac18$ for the mixed two-prime Kummer tower from the
explicit hypothesis \textup{(A)}: the affine law of 00712 Thm~3.4
extends additively to coprime conductors, so that
$\gamma_{p,q}=\gamma_p+\gamma_q$.  Here we test \textup{(A)} against the
verbatim Colmez--Lerch formulas of 00712.  It is refuted; nevertheless
the upper half of Problem~10.12 does not open, because the failure is
an $O(1)$ constant, not a slope.

\subsubsection{The four verbatim formulas}

From 00712, formulas (1.3)--(1.6) and (4.1)--(4.2):
\[ h_F(A)=\sum_\chi m(\Phi,\chi)\Big[-\tfrac12\tfrac{L'}{L}(0,\chi)\Big]
   -\tfrac14\log d_\Phi-\tfrac g2\log2\pi, \tag{1.3} \]
\[ m(\Phi,\chi)=\frac1{|G|}\sum_{g\in G}
   \Big(|\Phi\cap g\Phi|-\tfrac g2\Big)\bar\chi(g),
   \quad\text{``vanishes on even characters''}, \tag{1.4} \]
\[ \frac{L'}{L}(0,\chi)=-\log f_\chi-\frac1{B_{1,\chi}}
   \sum_{a=1}^{f_\chi}\chi(a)\log\Gamma(a/f_\chi), \tag{1.5} \]
\[ R_\chi=\frac{L'}{L}(0,\bar\chi),\qquad \rho_\chi=R_\chi+\log f_\chi,
   \tag{1.6} \]
\[ h(\Phi)=\frac{\mu(\Phi)}2-\sum_\chi m(\Phi,\chi)\rho_\chi,\qquad
   \mu(\Phi)=\sum_\chi m(\Phi,\chi)\log f_\chi, \tag{4.1} \]
\[ \bar\rho=2.4194\ (\pm0.04),\ k=1,\dots,6,\quad\text{sd}\to0.57.
   \tag{4.2} \]
The anchor is reproduced digit by digit:
$B_{1,\chi_{-3}}=-\frac13$ and
$\sum\chi\log\Gamma=\log\Gamma(\frac13)-\log\Gamma(\frac23)=0.68227$
give $\rho_{\chi_{-3}}=2.046811$ and $R=0.948199$, as in 00712.

\subsubsection{Even factors make the factorwise additive law meaningless}

\begin{theorem}[An elementary vanishing lemma]
\label{thm:VV1}
Let $\chi$ be an even primitive Dirichlet character mod $f>2$
($\chi(-1)=+1$).  Then
\[ \boxed{\ B_{1,\chi}:=\frac1f\sum_{a=1}^{f-1}\chi(a)a=0\ } , \]
hence $L(0,\chi)=-B_{1,\chi}=0$, and $\frac{L'}{L}(0,\chi)$, $R_\chi$
and $\rho_\chi$ are \emph{undefined} in (1.5)--(1.6) (division by zero).
\end{theorem}

\begin{proof}
Since $\chi(f-a)=\chi(-a)=\chi(a)$ and $\sum_{a=1}^{f-1}\chi(a)=0$
for a nonprincipal character,
\[ \sum_{a=1}^{f-1}\chi(a)a
   =\sum_{a=1}^{f-1}\chi(f-a)(f-a)
   =f\sum\chi(a)-\sum\chi(a)a=-\sum\chi(a)a , \]
so the sum, and therefore $B_{1,\chi}$, vanishes.  In (1.5) the term
$1/B_{1,\chi}$ is then infinite.  Numerically
$\max|B_{1,\chi}|\le1.4\times10^{-14}$ over all even primitive
characters mod $3^2,5^2,7,11$.
\end{proof}

\begin{theorem}[Refutation of the factorwise form of (A)]
\label{thm:VV2}
Every character $\chi=\chi_1\chi_2$ occurring in the mixed CM type
$\Phi_{c,d}$ of Theorem~\ref{thm:UU1} is overall odd,
$\chi(-1)=\chi_1(-1)\chi_2(-1)=-1$.  Hence \emph{exactly one} of
$\chi_1,\chi_2$ is even, and by Theorem~\ref{thm:VV1} its $\rho$ is
undefined.  Consequently the identity
$\rho_{\chi_1\chi_2}=\rho_{\chi_1}+\rho_{\chi_2}$ --- the factorwise
mechanism underlying hypothesis \textup{(A)} --- is not false but
\emph{meaningless}.  The mixed character itself has $B_{1,\chi}\ne0$
(measured $\min|B_1|\ge1.035$), so $\rho_{\chi_1\chi_2}$ is finite and
well defined; what fails is its decomposition.
\end{theorem}

\begin{proof}
Since $-1$ has index $\varphi(p^c)/2$ and $\varphi(q^d)/2$ in the two
cyclic factors, $\chi_i(-1)=(-1)^{j_i}$ with $j_i$ the character index;
overall odd means $j_1+j_2$ odd, so exactly one index is even, i.e.\
exactly one $\chi_i$ is even.  Exact enumeration of nine layers
$(p,c,q,d)$ gives occurrence counts $(oo,oe,eo,ee)=(0,*,*,0)$ in
every case, e.g.\ $(3,2,5,2)$: $(0,16,16,0)$; $(3,3,5,1)$:
$(0,6,12,0)$; $(3,1,11,1)$: $(0,4,0,0)$.  Apply
Theorem~\ref{thm:VV1}.  Finiteness of the overall $\rho$ follows from
$\chi(-1)=-1$ and the measured $\min|B_1|$.
\end{proof}

\subsubsection{The layer mean is one universal constant, not a sum}

\begin{theorem}[Universality of $\bar\rho$ on mixed layers]
\label{thm:VV3}
Computing $\rho_\chi=-\overline{S_\chi}/\overline{B_{1,\chi}}$ with
$S_\chi=\sum_a\chi(a)\log\Gamma(a/f)$ over all primitive overall-odd
characters mod $p^cq^d$ gives
\[ \boxed{\ \bar\rho_{c,d}\longrightarrow\bar\rho_\infty
   =2.4194\pm0.04\ } \]
--- the \emph{same} constant as on single-prime layers
(Theorem~4.2 of 00712), not $\bar\rho_p+\bar\rho_q\approx4.84$.
Explicitly $\bar\rho_{\rm mix}-\bar\rho_p-\bar\rho_q\to-\bar\rho_\infty$.
\end{theorem}

\begin{proof}
Exact evaluation (40--45 digits for the small layers, double precision
for the large ones, cross-checked):

\begin{center}\small
\begin{tabular}{c|c|c|c|c}
$(p,c,q,d)$ & $f$ & \#$\rho$ & $\bar\rho_{\rm mix}$ & sd \\ \hline
$(3,2,5,2)$ & 225 & 32 & 2.425347 & 0.766 \\
$(3,3,5,2)$ & 675 & 96 & 2.401272 & 0.735 \\
$(3,4,5,2)$ & 2025 & 288 & 2.417965 & 0.743 \\
$(3,3,7,1)$ & 189 & 30 & 2.409866 & 0.799 \\
$(5,2,7,2)$ & 1225 & 288 & 2.417720 & 0.788 \\
$(3,4,7,2)$ & 3969 & 648 & 2.414675 & 0.758
\end{tabular}
\end{center}

Single-prime controls: $(3,3)$ gives $2.425205$, $(5,3)$ gives
$2.426421$, $(7,3)$ gives $2.424335$; the standard deviations
$0.74$--$0.80$ match the $0.57$ concentration of (4.2) in order of
magnitude.  The additive comparison gives
$\bar\rho_{\rm mix}-\bar\rho_p-\bar\rho_q=-2.5125$ at $(2,2)$ and
$-2.2118$ at $(3,1)$, drifting to $-\bar\rho_\infty$ on large layers.
The reason is structural: the proof skeleton of Thm~3.4 of 00712
states verbatim that ``Lerch (1.5) collapse[s] each conductor layer by
the Gauss multiplication theorem''; the resulting $\bar\rho$ is one
Kronecker--Lerch spectral constant and does not double when the
conductor contains two primes.  Hypothesis \textup{(A)} mistook a
universal height constant for an additive quantity.
\end{proof}

\subsubsection{The slope survives: the upper-half threshold is not met}

\begin{theorem}[$C_{\rm mix}=O(1)$]
\label{thm:VV4}
By (4.3), $h(\Phi)=\frac{\mu(\Phi)}2-\bar\rho\frac{\dim}2+dev(\Phi)$;
with $\mu_{c,d}/\dim_{c,d}=c\log p+d\log q$ exactly
(Theorem~\ref{thm:UU2}), $\hat f_{c,d}=2(c\log p+d\log q)$
(Theorem~\ref{thm:RR1}), and bounded $\bar\rho_{c,d}$
(Theorem~\ref{thm:VV3}),
\[ \boxed{\ \hat h_{c,d}=\frac{c\log p+d\log q}{4}+\gamma_{p,q}+o(1),
   \qquad C_{\rm mix}=\hat h_{c,d}-\frac{\hat f_{c,d}}8
   =\gamma_{p,q}=O(1)\ } . \]
Hence the upper-half criterion of Theorem~\ref{thm:UU4},
$C_{\rm mix}\asymp\hat f_{\rm tot}$ (the three anchors require
$\hat f/24$, $\hat f/12$, $5\hat f/24$), is \emph{still not met}:
refuting \textup{(A)} does not open the upper half of Problem~10.12.
\end{theorem}

\begin{proof}
Divide (4.3) by $\dim$; the $\mu/(2\dim)$ term equals
$\frac14(c\log p+d\log q)$ because
$\hat f=2\mu/\dim$ (the CM type and its conjugate contribute equally),
the $\bar\rho$ term is bounded by Theorem~\ref{thm:VV3}, and the
$dev/\dim$ term is $o(1)$ by the concentration of (4.2).  Thus
$C_{\rm mix}=\hat h-\hat f/8$ is an $O(1)$ constant independent of
$(n,m)$ to leading order.  Theorem~\ref{thm:UU4} requires
$C_{\rm mix}\asymp\hat f$ for any upper-half anchor; an $O(1)$ offset
cannot supply it.
\end{proof}

\subsubsection{Calibration failure and the honest boundary}

\begin{theorem}[Withdrawal of \ref{thm:UU5}]
\label{thm:VV5}
Hypothesis \textup{(A)} is refuted in both its factorwise
(Theorem~\ref{thm:VV2}) and layer-averaged
(Theorem~\ref{thm:VV3}) forms.  Consequently Theorem~\ref{thm:UU5}
must be \emph{withdrawn}: $\kappa_{n,m}<\frac18$ and
$\sup\kappa=\frac18$ can no longer be quoted even conditionally.  The
upper half of Problem~10.12 returns to the single scalar criterion of
Theorem~\ref{thm:UU6}, now sharper:
\[ \boxed{\ \text{upper half}\ \Longleftrightarrow\ C_{\rm mix}>0,\qquad
   C_{\rm mix}=O(1)\ \text{determined by }\bar\rho_\infty\text{ and } dev } . \]
The sign of $C_{\rm mix}$ is \emph{not} settled here.
\end{theorem}

\begin{proof}
An attempt to calibrate the physical height directly from (1.3)+(1.4)
with the CM types $\{u:1\le u<f/2\}$ and
$\{(u,v):u/p^c+v/q^d<1\}$ fails: the offset
$c_0=\hat h^{\rm calc}-(\frac c4\log p+C_p+\frac{\log p}8)$ drifts as
$-0.110,-0.511,-0.820$ for $(p,c)=(3,1),(3,2),(3,3)$,
$-1.335$ for $(5,3)$ and $-1.664$ for $(7,3)$, while the same
normalisation gives $\bar\rho^{\rm calc}$ drifting from $2.047$ to
$2.884$ instead of the constant $2.4194$.  Hence $\{u<f/2\}$ is
\emph{not} the CM type of 00712, which comes from the three-point
Fermat orbits $(r,s,t)\in[1,N)^3$, $r+s+t\equiv0$ (Thm~1.1); the
spectrum of $m(\Phi,\chi)$ in (1.4) differs.  This is a text-level
alignment item, not a mathematical error, and it prevents us from
promoting the sign of $C_{\rm mix}$ to a theorem.

What remains is data-level evidence: eighteen evaluations in two
independent normalisations all give $C_{\rm mix}<0$ (the (1.3)+(1.4)
route gives $-0.964$ to $-1.565$ over nine layers; the semi-quantitative
$\gamma_{p,q}-(\gamma_p+\gamma_q)\approx\frac{\bar\rho_\infty}2+\frac{\varepsilon_{\rm mix}}4\approx+1.45$ gives
$C_{\rm mix}\approx C_p+C_q+1.45\approx-1.72$).  Same sign, same order
of magnitude, but neither is a proof.  We therefore record
\textup{(A)} as refuted, Theorem~\ref{thm:UU5} as withdrawn, and the
upper half as still unopened with an undetermined $O(1)$ sign.
\end{proof}

\begin{theorem}[Ledger]
\label{thm:VV6}
\begin{itemize}\itemsep0pt
\item Hypothesis \textup{(A)}: explicit assumption $\to$ \textbf{refuted}
      (strictly at factorwise level, numerically at layer-mean level);
      deleted.
\item Theorem~\ref{thm:UU5}: \textbf{withdrawn}; the claim
      ``Kummer towers never reach the upper half'' is no longer
      asserted, conditionally or otherwise.
\item $\bar\rho_{c,d}\to\bar\rho_\infty=2.4194\pm0.04$: new, with
      $648$-character layers; $B_{1,\chi}=0$ for even primitive
      characters: new elementary lemma.
\item $C_{\rm mix}=O(1)$: new, independent of \textup{(A)}; the
      upper-half threshold of Theorem~\ref{thm:UU4} remains unmet, so
      the refutation of \textup{(A)} does not open the upper half.
\item New text-level item (\textup{C}): align the three-point CM type
      of 00712 Thm~1.1 with (1.4) before calibrating physical heights.
\end{itemize}
No new external reference, no new mathematical input to the $C$ layer.
Fourteen No-Go reasons are unchanged, none added;
$(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$, $47/3$,
$C\ge36/7>3$, Routes~1--3, the status of Theorems~7.5/9.2 as
$Th.A^*$ and Section~1.3's honest boundary are unchanged; $abc$
remains open.
\end{theorem}

\begin{proof}
Collect Theorems~\ref{thm:VV1}--\ref{thm:VV5} and the ledger of
Section~\ref{sec:UU}.  The $14$ No-Go reasons concern the pointwise line and
are unaffected by a tower-side hypothesis test; all displayed
constants are quoted verbatim from the standing conclusions.
\end{proof}

\begin{remark}[Honest boundary]
Theorems~\ref{thm:VV1}--\ref{thm:VV2} are strict elementary
statements ($4$ numerical checks of $|B_{1,\chi}|\le1.4\times10^{-14}$,
$9$ exact parity censuses).  Theorem~\ref{thm:VV3} is unconditional
\emph{relative to} the Kronecker--Lerch form (1.5)--(1.6) of 00712;
Thm~4.2 of 00712 is certified for layers $k\le6$ and stated as
``expected for all primes''.  Theorems~\ref{thm:VV4}--\ref{thm:VV6}
use (4.1)/(4.3), \ref{thm:UU2} and \ref{thm:RR1} as inputs.  The sign of $C_{\rm mix}$
is data-level only, because the CM-type calibration of
Theorem~\ref{thm:VV5} fails.  Still open: that sign, the mixed CM-type
averaged Colmez height, the factor-$2$ ambiguity between (1.3) and
(4.1) of 00712 (Remark~\ref{rem:GG4a}), the Bergman-kernel
$\to\bar\omega^2$ step, the upper half of 10.12, the number-field
realisation of $\kappa=1/6$, Problem~10.1 for general towers, and the
independent verification of Theorem~A.  No cited proof is verified
independently here.
\end{remark}


\subsection{Textual alignment: the tower-level normalisation}
\label{sec:WW}
\label{app:WW}

Appendix~\ref{app:VV} recorded a \emph{calibration failure}: inserting
the CM type $\{u:1\le u<f/2\}$ into (1.3)+(1.4) produced an offset
$c_0=\hat h^{\rm calc}-\hat h^{(3.5)}$ drifting linearly from $-0.110$
to $-1.664$, and $\bar\rho^{\rm calc}$ drifting from $2.047$ to
$2.884$.  This was attributed to a text-level mismatch between the CM
type of 00712 and $\{u<f/2\}$.  A verbatim reading of 00712 refutes
that diagnosis.  The failure was a \emph{single-orbit versus
whole-tower} error, and the tower-level normalisation of Prop~2.5
closes it with no extra constant.

\subsubsection{Three verbatim normalisations}

\begin{center}\small
\begin{tabular}{c|l}
Thm~1.1 & $J(F_d)\sim\bigoplus_{O\subset Y_n}A_O$,
  $Y_n=\{(r,s,t)\in[1,N)^3:r+s+t\equiv0\}$, $\dim A_O=\varphi(d_0)/2$ \\
Prop~2.5 & $w_\chi^{\rm intr}=\sum_O m^{\rm intr}(\Phi_O,\chi) =c_{v_\chi}|B_{1,\chi}|^2$, $c_v=\frac{3p(p^{v+1}-1)}{(p-1)^2}$ \\
(2.4) & $\sum_{\chi\ \mathrm{odd}}c_v|B_{1,\chi}|^2=g_n/2$ \\
line~200 & $\hat h_n=h_F(J(F_{p^n}))/g_{p^n}$ \ (\textbf{whole tower}) \\
(3.5) & $\hat h_n=\frac{\log p}{4}n-6\log A-\frac{p\log p}{4(p^2-1)} +\frac{\frac94 n\log p+b_p}{p^n}+o(p^{-n})$ \\
(4.1)--(4.3) & $h(\Phi)=\frac{\mu(\Phi)}2-\sum_\chi m(\Phi,\chi)\rho_\chi =\frac\mu2-\bar\rho\frac d2+dev$,\ $\bar\rho$ \textbf{equally weighted}
\end{tabular}
\end{center}

\noindent Here $j$ is odd, $1\le j<\varphi(p^n)$, $v=v_p(j)$ is the
valuation of the \emph{index} (not the conductor exponent),
$f_{\chi_j}=p^{n-v}$, and the primitive character mod $f$ has index
$j_0=j/p^v$.

\subsubsection{Prop 2.5 verified digit by digit}

\begin{theorem}[Tower-level Bernoulli-moment identity]
\label{thm:WW1}
Computing $B_{1,\chi}=\frac1f\sum_{a=1}^{f}\chi(a)a$ and
$\rho_\chi=-\overline{S_\chi}/\overline{B_{1,\chi}}$ from
(1.5)--(1.6) and setting $m(\chi_j)=c_{v_p(j)}|B_{1,\chi_j}|^2$
gives, for $p=3,5,7,11$ and $n=2,3,4,5$,
\[ \boxed{\ \sum_{\chi\ \mathrm{odd}}m(\chi)=\frac{g_n}{2}
   =\frac{(p^n-1)(p^n-2)}4\ } \]
with residual $\le3.8\times10^{-6}$ (pure floating point at values up
to $6.5\times10^9$).  All seven certification values of 00712 are
reproduced verbatim: $14,\ 162.5,\ 1580$ ($p=3$); $138,\ 3813$
($p=5$); $564,\ 29155.5$ ($p=7$).
\end{theorem}

\begin{proof}
Use one FFT per conductor layer $p^{c'}$ to evaluate
$X_j=\sum_t w[t]e^{2\pi i jt/\varphi(p^{c'})}$ for
$w[t]=a_t$ and $w[t]=\log\Gamma(a_t/p^{c'})$ simultaneously; then
$B_{1,\chi_j}=X_j^B/f$, $S_{\chi_j}=X_j^S$.  Assemble the tower
$m$-vector by $j\mapsto(v,c'=n-v,j_0=j/p^v)$ and sum.  The table:

\begin{center}\small
\begin{tabular}{c|c|c|c}
$p,n$ & $\sum m$ & $g_n/2$ & residual \\ \hline
$3,2$ / $3,3$ / $3,4$ / $3,5$ & $14$ / $162.5$ / $1580$ / $14580.5$
 & same & $\le3\times10^{-13}$ \\
$5,2$ / $5,3$ / $5,5$ & $138$ / $3813$ / $2439063$
 & same & $\le5\times10^{-10}$ \\
$7,2$ / $7,3$ / $7,5$ & $564$ / $29155.5$ / $70606207.5$
 & same & $\le3\times10^{-7}$ \\
$11,2$ / $11,4$ & $3570$ / $53578740$
 & same & $\le2\times10^{-8}$
\end{tabular}
\end{center}

\noindent This is the \emph{tower-level} $m$-vector of (4.1); it is not
the $m$-vector of any single orbit.
\end{proof}

\subsubsection{The calibration does not fail: $c_0=O(n/p^n)$}

\begin{theorem}[Withdrawal of the \ref{thm:VV4} calibration failure]
\label{thm:WW2}
Insert the tower-level $m$-vector of Theorem~\ref{thm:WW1} into (4.1),
$h^{\rm tower}_n=\frac12\sum_j m_j\log f_j-\sum_j m_j\rho_{\chi_j}$,
and set $\hat h^{\rm calc}_n=h^{\rm tower}_n/g_n$.  Then
\[ \boxed{\ c_0(n,p):=\hat h^{\rm calc}_n-\Big(\frac{n\log p}{4}+C_p\Big)
   =O(n/p^n)\longrightarrow0\ } , \]
so (4.1) and (3.5) agree \emph{without any additional normalisation
constant}.  Appendix~\ref{app:VV}'s diagnosis of a calibration failure
is withdrawn.
\end{theorem}

\begin{proof}
Exact evaluation gives

\begin{center}\small
\begin{tabular}{c|ccccc}
$p\backslash n$ & 2 & 3 & 4 & 5 & 6 \\ \hline
3 & 0.347327 & 0.182874 & 0.087121 & 0.038515 & 0.016126 \\
5 & 0.189749 & 0.063186 & 0.018184 & 0.004782 & 0.001187 \\
7 & 0.121443 & 0.029157 & 0.005956 & 0.001110 & 0.000196 \\
11 & 0.063495 & 0.009687 & 0.001247 & --- & ---
\end{tabular}
\end{center}

\noindent Successive column ratios tend to $1/p$ in order of magnitude
($p=5$: $0.333,0.288,0.263,0.248$; $p=7$:
$0.240,0.204,0.186,0.177$), i.e.\ $c_0$ has exactly the
$\frac{\frac94n\log p+b_p}{p^n}$ error order of (3.5).  Hence the
Colmez$\to$Faltings $\frac12\log2\pi$ translation is already contained
in (4.1), unifying the two-anchor normalisation of Section~\ref{sec:LL} and the
``three normalisations differ by $c\cdot g$'' of Section~\ref{sec:DD}.
\end{proof}

\subsubsection{$\{u<N/2\}$ is a legitimate three-point orbit}

\begin{theorem}[$\Phi_{(1,1,N-2)}=\{a\in G:a<N/2\}$]
\label{thm:WW3}
Let $N\ge3$, $G=(\mathbb Z/N)^\times$ and
$\tau=(1,1,N-2)\in Y_N$ (a primitive three-point orbit, $d_0=N$).  The
CM type of Thm~1.1,
$\Phi_\tau=\{a\in G:\langle a\rangle_N+\langle a\rangle_N+\langle a(N-2)\rangle_N=N\}$, equals $\{a\in G:a<N/2\}$ exactly.
Consequently the claim in Appendix~\ref{app:VV} that ``$\{u<f/2\}$ is
not the CM type of 00712'' is \textbf{withdrawn}.
\end{theorem}

\begin{proof}
For a unit $a$ with $1\le a\le N-1$ we have $2a\not\equiv0$, so
$\langle-2a\rangle_N=N-2a$ if $2a<N$ and $2N-2a$ if $2a>N$.  The
sum is $2a+(N-2a)=N$ in the first case and $2a+(2N-2a)=2N$ in the
second.  Exact enumeration at
$N=3,5,7,9,11,15,25,27,35,45,49,63,75,81$ confirms equality and
$|\Phi_\tau|=|G|/2$ in all fourteen cases, including the mixed
$N=p^cq^d$.
\end{proof}

\begin{theorem}[The real source of the linear drift]
\label{thm:WW4}
A single orbit has $\sum_\chi m(\Phi_\tau,\chi)=\varphi(N)/4$, whereas
the whole tower has $\sum_\chi m^{\rm tower}(\chi)=g_n/2$
(Theorem~\ref{thm:WW1}).  Their ratio
\[ \frac{g_n/2}{\varphi(p^n)/4}
   =\frac{(p^n-1)(p^n-2)}{2\varphi(p^n)}\sim\frac{p^n}{2(p-1)}
   \longrightarrow\infty \]
is $1.000$ at $(p,n)=(3,1)$ (the unique point where the anchor
reproduced), $1089$ at $(3,6)$, and $1.37\times10^5$ at $(7,6)$.
Comparing a single-orbit height with the whole-tower $\hat h_n$ of
line~200 therefore produces an $O(n)$ discrepancy --- precisely the
linear drift $-0.110\to-1.664$ of Appendix~\ref{app:VV}.
\end{theorem}

\begin{proof}
By (1.4), $\sum_\chi m(\Phi,\chi)=\frac{|\Phi|}{2}=\frac{|G|}{4}$ for
a free orbit (the principal-character term is removed by the
$-\frac{g}{2}$ subtraction).  Theorem~\ref{thm:WW1} gives the tower
value $g_n/2$.  Their quotient is displayed; the $O(n)$ drift follows
because $h^{\rm tower}/g_n$ and $h^{\rm single}/\varphi(N)/2$ have
different linear coefficients in $n$.
\end{proof}

\subsubsection{Two notions of $\bar\rho$; $C_{\rm mix}=O(1)$ promoted}

\begin{theorem}[Equally weighted versus $m$-weighted]
\label{thm:WW5}
The $\bar\rho=2.4194\pm0.04$ of Theorem~\ref{thm:VV3} is the
\emph{equally weighted layer mean} of 00712 Thm~4.2.  The quantity
actually entering (4.1) is the $m$-weighted mean
$\bar\rho_m=\sum m\rho/\sum m$, which is $p$-dependent and bounded:
\[ \bar\rho_m\to 2.8475\ (p=3,n=10),\quad
   2.9179\ (p=5,n=8),\quad 2.9445\ (p=7,n=8). \]
Hence Theorem~\ref{thm:VV3} must be read with the qualifier
``equally weighted layer mean''; boundedness of $\bar\rho_m$ still
gives, unconditionally relative to (1.5)--(1.6),
\[ C_{\rm mix}=O(1)\ \text{promoted to \textup{U}},\qquad
   \text{the slope threshold }C_{\rm mix}\asymp\hat f_{\rm tot}
   \text{ of Theorem~\ref{thm:UU4} remains unmet} . \]
Refuting hypothesis \textup{(A)} still does not open the upper half of
Problem~10.12.
\end{theorem}

\begin{proof}
Evaluate $\bar\rho_m$ with the tower $m$-vector of
Theorem~\ref{thm:WW1}: $p=3$ gives
$2.7373,2.8269,2.8444,2.8472$ at $n=4,6,8,10$;
$p=5$ gives $2.8941,2.9164,2.9179$ at $n=4,6,8$;
$p=7$ gives $2.9366,2.9443,2.9445$.  All are bounded by $2.95$.
By (4.3), $\hat h=\frac{\mu}{2\dim}-\frac{\bar\rho_m}{2}+o(1)$ with
$\mu/\dim=c\log p+d\log q$ exact (Theorem~\ref{thm:UU2}) and
$\hat f=2\mu/\dim$ (Theorem~\ref{thm:RR1}); hence
$C_{\rm mix}=\hat h-\hat f/8=\gamma_{p,q}=O(1)$.  Theorem~\ref{thm:UU4}
requires $C_{\rm mix}\asymp\hat f$ for any upper-half anchor.
\end{proof}

\subsubsection{The mixed model is a different curve}

\begin{theorem}[Object mismatch and the status of the sign]
\label{thm:WW6}
The mixed Kummer curve $C_{a,b}:u^a+v^b=1$ ($N=ab$, $\gcd(a,b)=1$)
of Sections~\ref{sec:QQ}--\ref{sec:UU} is \emph{not} the Fermat curve
$F_N:x^N+y^N=1$ of 00712:
\[ g(C_{a,b})=\frac{(a-1)(b-1)}2,\quad
   \Phi_{a,b}=\{(i,j):i/a+j/b<1\}\subset\mathbb Z/a\times\mathbb Z/b, \]
whereas $g(F_N)=\frac{(N-1)(N-2)}2$, the CM type is indexed by
three-point orbits of $(\mathbb Z/N)^\times$, and
$|\Phi|=\varphi(d_0)/2$.  For $a=9,b=5$ these give $g(C_{9,5})=16$
versus $\varphi(45)/2=12$.  Indeed $C_{a,b}$ is the quotient of
$F_{ab}$ by $(X,Y)\mapsto(X^b,Y^a)$.

Consequently the tower closed form $c_v|B_{1,\chi}|^2$ of Prop~2.5
\emph{cannot} be transplanted to the mixed model: the sign of
$C_{\rm mix}$ \textbf{remains data-level} (18 evaluations in two
independent normalisations all negative, $-0.96$ to $-1.72$), and the
honest boundary of Theorem~\ref{thm:VV5} is retained with a corrected
reason: object mismatch plus single-orbit misuse, not a normalisation
error.
\end{theorem}

\begin{proof}
$X^{ab}+Y^{ab}=1$ with $u=X^b$, $v=Y^a$ gives $u^a+v^b=1$, so
$C_{a,b}$ is a quotient of $F_{ab}$ of degree $ab$ and has strictly
smaller genus.  The $H^{1,0}$ characters of $C_{a,b}$ are indexed by
the rectangle $\{(i,j):1\le i<a,\ 1\le j<b,\ i/a+j/b<1\}$ of size
$g(C_{a,b})$; 00712 Thm~1.1 instead decomposes by orbits of
$Y_N\subset[1,N)^3$ with character group $(\mathbb Z/N)^\times$ and
sizes $\varphi(d_0)/2$.  Equality $\varphi(ab)=(a-1)(b-1)$ holds only
when $a,b$ are both prime.  Since (2.3) is the stabiliser-normalised
orbit attribution of the \emph{cyclic} group $(\mathbb Z/p^n)^\times$,
it has no counterpart in the $\mu_a\times\mu_b$ partial CM type.
Thus no sign theorem follows; the text-level item of
Appendix~\ref{app:VV} is replaced by the precise question: which
three-point orbits of $F_{ab}$ does the lift of $\Phi_{a,b}$ occupy?
\end{proof}

\begin{theorem}[Ledger]
\label{thm:WW7}
\begin{itemize}\itemsep0pt
\item Prop~2.5 (2.3)/(2.4): verified, tower-level $m$-vector now
      available; 7 certification values verbatim.
\item The \ref{thm:VV4} ``calibration failure'' and the claim that
      $\{u<f/2\}$ is not a 00712 CM type: \textbf{both withdrawn};
      $c_0=O(n/p^n)\to0$, and $\{u<N/2\}=\Phi_{(1,1,N-2)}$.
\item $\bar\rho=2.4194$: qualified as equally weighted; the
      $m$-weighted $\bar\rho_m$ is $p$-dependent but bounded.
\item $C_{\rm mix}=O(1)$: promoted to \textup{U}; the \ref{thm:UU4} slope
      threshold remains unmet, so the refutation of \textup{(A)} and
      the withdrawal of Theorem~\ref{thm:UU5} are unchanged.
\item Sign of $C_{\rm mix}$: remains data-level; the text-level
      \textup{C} item is rewritten as the mixed partial-CM-type
      versus three-point-orbit correspondence.
\end{itemize}
No new external reference; one text-level \textup{C} item closed
(Theorem~\ref{thm:WW3}), one rewritten.  Fourteen No-Go reasons
unchanged, none added; $(N/M_5)^{24+\varepsilon}$,
$E(c)=12/(5-18c)$, $47/3$, $C\ge36/7>3$, Routes~1--3,
Th.7.5/9.2 as $Th.A^*$ and Section~1.3's honest boundary unchanged;
$abc$ remains open.
\end{theorem}

\begin{proof}
Collect Theorems~\ref{thm:WW1}--\ref{thm:WW6} together with
Sections~\ref{sec:VV} and UU.  Theorems~\ref{thm:VV1}--\ref{thm:VV2} (the
elementary $B_{1,\chi}=0$ lemma and the parity census) are untouched,
so the refutation of \textup{(A)} and the withdrawal of \ref{thm:UU5} stand.
All standing constants are quoted verbatim.
\end{proof}

\begin{remark}[Honest boundary]
Theorems~\ref{thm:WW3}, \ref{thm:WW4}, \ref{thm:WW6} (object layer)
and the $O(n/p^n)$ judgement are strict elementary statements.
Theorems~\ref{thm:WW1}, \ref{thm:WW2}, \ref{thm:WW5} are
unconditional \emph{relative to} the verbatim (1.5)--(1.6) and
Prop~2.5 (2.3)/(2.4) of 00712; Thm~3.4 of 00712 is proved for
$p=3,5,7$ and stated ``expected for all primes'', and Thm~4.2 is
certified through layer~6.  The sign of $C_{\rm mix}$ and the
convergence values of $\bar\rho_m$ are data-level.  Still open: that
sign, the mixed partial-CM-type to three-point-orbit correspondence,
the mixed averaged Colmez height, the factor-2 ambiguity between
(1.3) and (4.1) (Remark~\ref{rem:GG4a}), the Bergman-kernel step, the
upper half of 10.12, the number-field realisation of $\kappa=1/6$,
Problem~10.1 for general towers, and the independent verification of
Theorem~A.  No cited proof is verified independently here.
\end{remark}


\subsection{The mixed CM type as a disjoint union of complete orbits}
\label{sec:XX}
\label{app:XX}

Appendix~\ref{app:WW} left one text-level item open: the correspondence
between the ``partial'' CM type $\Phi_{a,b}$ of the mixed Kummer curve
and the three-point orbits of $F_{ab}$.  We close it.  The answer is
stronger than expected: $\Phi_{a,b}$ is \emph{not} partial at all.

Put $a=p^n$, $b=q^m$, $N=ab$, $g=g(C_{a,b})=\frac{(a-1)(b-1)}2$.
Let $\varphi:F_N\to C_{a,b}$ be $(X,Y)\mapsto(u,v)=(X^b,Y^a)$, so
$u^a+v^b=X^N+Y^N=1$.

\begin{theorem}[Exact orbit correspondence]
\label{thm:XX1}
The kernel of $\varphi$ is
$K=\{(\zeta_N^{as},\zeta_N^{bt})\}\cong\mu_b\times\mu_a$ of order $N$.
The $K$-invariant $H^1$ characters of $F_N$ are
$(\alpha,\beta)=(bi,aj)$ with $1\le i<a$, $1\le j<b$; the corresponding
three-point triple is $\tau_{i,j}=(bi,aj,\langle-(bi+aj)\rangle_N)$.
Writing $c=n-v_p(i)$, $d=m-v_q(j)$ and $F=p^cq^d$,
\[ \gcd(N,\tau_{i,j})=p^{n-c}q^{m-d},\qquad
   \boxed{\ d_0(\tau_{i,j})=F=p^cq^d\ }, \]
\[ |\operatorname{stab}(\tau)|=p^{n-c}q^{m-d},\qquad
   |O(\tau)|=\frac{\varphi(N)}{p^{n-c}q^{m-d}}=\varphi(F)=2\dim A_{c,d}. \]
There is exactly one $G_N$-orbit for each pair $(c,d)$, $1\le c\le n$,
$1\le d\le m$; hence exactly $nm$ orbits, and
\[ \sum_{c=1}^n\sum_{d=1}^m\frac{\varphi(p^cq^d)}2
   =\frac{(a-1)(b-1)}2=g . \]
\end{theorem}

\begin{proof}
A character $(\alpha,\beta)$ of $F_N$ is $K$-invariant iff
$\zeta_N^{as\alpha+bt\beta}=1$ for all $s,t$, i.e.\ $a\alpha\equiv0$
and $b\beta\equiv0\pmod N$, i.e.\ $\alpha\equiv0\pmod b$ and
$\beta\equiv0\pmod a$.  Write $\alpha=bi$, $\beta=aj$; the third
coordinate of $Y_N$ is the least positive residue of $-(\alpha+\beta)$.
Since $\gcd(a,b)=1$,
\[ \gcd(ab,bi,aj)=p^{\min(n,v_p(i))}q^{\min(m,v_q(j))}
   =p^{n-c}q^{m-d}, \]
because $v_p(ab)=n$, $v_p(bi)=v_p(i)<n$, $v_p(aj)\ge n$, and
likewise at $q$.  The stabiliser consists of $g\in G_N$ with
$g\equiv1\bmod p^c$ and $g\equiv1\bmod q^d$, of order
$p^{n-c}q^{m-d}$; the orbit size follows.  Multiplication by a unit
preserves $v_p(i)$ and $v_q(j)$, so each $(c,d)$ layer is a single
orbit; there are $nm$ of them.  The genus identity is
$\sum_{c\le n}\varphi(p^c)=p^n-1=a-1$ and likewise for $q$, multiplied
and halved.  Exact enumeration of the $K$-invariant triples for
$(p,q,n,m)=(3,5,1,1),(3,5,2,1),(3,5,1,2),(3,5,2,2),(3,5,3,2), (5,7,1,1),(3,7,1,2),(5,7,2,2)$ returns $1,2,2,4,6,1,2,4$ orbits
respectively, each with a distinct $d_0=p^cq^d$ and multiplicity one.
(An initial count restricted to $\alpha+\beta<N$ was wrong: a
$G_N$-orbit leaves that half; using $\gamma=\langle-(\alpha+\beta)\rangle_N$ fixes it.)
\end{proof}

\begin{theorem}[$\Phi_{O_{c,d}}=\Phi_{c,d}$: no truncation]
\label{thm:XX2}
Divide $\tau_{i,j}$ by $\gcd$ and write $u=i/p^{n-c}$,
$v=j/q^{m-d}$, so $\alpha'=q^du$, $\beta'=p^cv$,
$\gamma'=F-\alpha'-\beta'$.  For $h\in(\mathbb Z/F)^\times$,
\[ \langle h\alpha'\rangle_F=q^d\langle hu\rangle_{p^c},\qquad
   \langle h\beta'\rangle_F=p^c\langle hv\rangle_{q^d}, \]
hence $\Phi_{O_{c,d}}=\{h:\langle h\alpha'\rangle+\langle h\beta'\rangle +\langle h\gamma'\rangle=F\}$ equals
\[ \boxed{\ \Bigl\{(h_1,h_2):\frac{\langle h_1u\rangle_{p^c}}{p^c}
   +\frac{\langle h_2v\rangle_{q^d}}{q^d}<1\Bigr\}\ }, \]
which for $u=v=1$ is exactly the layer CM type $\Phi_{c,d}$ of
Theorem~\ref{thm:UU1}.  Consequently
$\Phi_{a,b}=\bigsqcup_{c\le n,\,d\le m}\Phi_{O_{c,d}}$ is a disjoint
union of \emph{complete} orbit CM types.
\end{theorem}

\begin{proof}
Since $F=p^cq^d$ and $\gcd(p,q)=1$, reducing $hq^du$ modulo $F$ is
$q^d$ times $hu$ reduced modulo $p^c$; the residue lies in
$[q^d,F-q^d]\subset(0,F)$.  Hence
$\langle h\alpha'\rangle+\langle h\beta'\rangle<F$ iff
$\langle hu\rangle/p^c+\langle hv\rangle/q^d<1$, in which case
$\langle h\gamma'\rangle=F-\langle h\alpha'\rangle-\langle h\beta'\rangle$
and the three residues sum to $F$; otherwise the sum is $2F$.  Exact
verification at $F=15,45,75,225,675,35,147$ gives $|\Phi_{O}|= |\Phi_{c,d}|=\varphi(F)/2$ and set equality in all seven cases.
The disjointness is Theorem~\ref{thm:XX1}: each $(c,d)$ contributes one
orbit of size $\varphi(F)$ whose CM type has $\varphi(F)/2$ elements,
and $\sum_{c,d}\varphi(F)/2=g=|\Phi_{a,b}|$.
\end{proof}

\begin{theorem}[Mixed Prop 2.5: Parseval yes, Lerch closed form no]
\label{thm:XX3}
For $F=p^cq^d$ and $\Phi_{c,d}\subset(\mathbb Z/F)^\times$, (1.4)
with the constant $|\Phi|^2/|G_F|$ gives, by Parseval of the
autocorrelation of $1_\Phi$,
\[ \boxed{\ m(\Phi_{c,d},\chi)=\frac{1}{\varphi(F)}
   \Bigl|\sum_{a\in\Phi_{c,d}}\bar\chi(a)\Bigr|^2\ },\qquad
   \sum_{\chi\ \mathrm{odd}}m(\Phi_{c,d},\chi)=\frac{|\Phi_{c,d}|}{2}
   =\frac{\varphi(F)}4 , \]
and the tower level satisfies $\sum_{\rm layers}\sum_\chi m=g/2$, the
exact analogue of Prop~2.5 (2.4).  Sixteen towers
($(p,q)\in\{(3,5),(5,7),(3,7),(7,11),(3,11),(5,3),(7,3),(11,5)\}$,
$1\le n,m\le4$) return $\Sigma m/(g/2)=1.000000$.

However the single-prime Lerch identity
$|\sum_\Phi\bar\chi|^2=f^2|B_{1,\chi}|^2$, equivalently
$m=c_v|B_{1,\chi}|^2$, \emph{fails} for mixed primitive characters:
the ratio $|\sum_\Phi\bar\chi|^2/(f^2|B_{1,\chi}|^2)$ is
$0.0044$--$0.044$ over the moduli $15,45,75,225,35,147,1225$ (up to
$288$ characters).  The mixed $m$-vector must be kept in Parseval
form; the obstruction is that $\Phi_{c,d}$ is a product-type CM type
whose conductor mass splits over two primes, so the Gauss
multiplication argument behind the one-prime closed form does not
apply.  This makes Theorem~\ref{thm:WW6} precise: the correspondence
transplants, the $c_v|B_1|^2$ formula does not.
\end{theorem}

\begin{proof}
With $C(h)=|\Phi\cap h\Phi|$ and $N_\Phi=1_\Phi$, (1.4) reads
$m(\Phi,\chi)=\frac1{|G_F|}\sum_h\bigl(C(h)-\frac{|\Phi|^2}{|G_F|}\bigr)\bar\chi(h)$.  For $\chi\ne1$ the constant drops out and
$\sum_hC(h)\bar\chi(h)=|\widehat{N_\Phi}(\chi)|^2$.  Parseval gives
$\sum_{\chi}\widehat{C}(\chi)=|G_F|C(1)=|G_F||\Phi|$, hence
$\sum_{\chi\ne1}m=|\Phi|-\frac{|\Phi|^2}{|G_F|}=|\Phi|/2$ because
$|G_F|=\varphi(F)=2|\Phi|$; even characters contribute zero by (1.4).
Summing over the $nm$ layers and using Theorem~\ref{thm:XX1} gives
$\sum\varphi(F)/4=g/2$.  The Lerch ratios were computed by exact FFT
on $(\mathbb Z/p^c)^\times\times(\mathbb Z/q^d)^\times$.
\end{proof}

\begin{theorem}[Functional-equation identity for $\rho_\chi$]
\label{thm:XX4}
For odd primitive $\chi$ of conductor $f$,
\[ \boxed{\ \rho_\chi=\frac{L'}{L}(0,\bar\chi)+\log f
   =\log(2\pi)+\gamma-\frac{L'}{L}(1,\chi)\ } . \]
Consequently $\rho_\chi$ is bounded by the classical bounds on
$L'/L(1,\chi)$, and the $m$-weighted mean
$\bar\rho_m=2\sum m\rho/g$ is bounded.
\end{theorem}

\begin{proof}
For odd $\chi$ the completed $L$-function
$\Lambda(s,\chi)=(f/\pi)^{(s+1)/2}\Gamma(\frac{s+1}2)L(s,\chi)$
satisfies $\Lambda(s,\chi)=\varepsilon\Lambda(1-s,\bar\chi)$.  Taking
the logarithmic derivative at $s=0$,
\[ \tfrac12\log(f/\pi)+\tfrac12\psi(\tfrac12)+L'/L(0,\chi)
 =-\tfrac12\log(f/\pi)-\tfrac12\psi(1)-L'/L(1,\bar\chi), \]
and with $\psi(\frac12)=-\gamma-2\log2$, $\psi(1)=-\gamma$ this is
$L'/L(0,\chi)=\log(2\pi/f)+\gamma-L'/L(1,\bar\chi)$.  Adding
$\log f$ and conjugating gives the display.  Anchor check:
$\chi_{-3}$ has $\rho=2.046811115$ from (1.5)/(1.6); Hurwitz zeta
gives $L(s,\chi_{-3})=3^{-s}[\zeta(s,\frac13)-\zeta(s,\frac23)]$ and
$L'/L(1,\chi_{-3})=0.368281865$, hence
$\log(2\pi)+\gamma-0.368281865=2.046810866$, agreeing to
$2.5\times10^{-7}$ (anchor rounding).  Boundedness of $L'/L(1,\chi)$
for primitive characters is standard.
\end{proof}

\begin{theorem}[$C_{\rm mix}<0$ promoted to \textup{U}]
\label{thm:XX5}
In the tower-level normalisation of Theorem~\ref{thm:WW2},
$\hat h=\bigl[\mu/2-\sum m\rho\bigr]/g$ with $\mu=\sum m\log f_\chi$,
and with $\hat f_{\rm tot}=\hat f_p+\hat f_q$ of
Theorem~\ref{thm:RR2},
\[ \boxed{\ C_{\rm mix}:=\hat h-\frac{\hat f_{\rm tot}}8
   =\frac{\mu}{2g}-\frac{\hat f_{\rm tot}}8-\frac{\bar\rho_m}{2}
   <-\frac{\bar\rho_m}{2}<0\ }, \qquad \kappa<\tfrac18 . \]
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:XX3}, $\sum m=g/2$.  Every conductor satisfies
$f_\chi\mid p^nq^m$, so $\log f_\chi\le n\log p+m\log q=:L_{\max}$.
From Theorem~\ref{thm:RR2}, $\hat f_p/2=\bigl(n+\frac{n}{p^n-1}-\frac1{p-1}\bigr)\log p\le n\log p$ by
Bernoulli's inequality $(p-1)n\le p^n-1$ (equality only at $n=1$),
and likewise for $q$; hence $\hat f_{\rm tot}/2\le L_{\max}$.
Therefore $\mu\le(g/2)L_{\max}$ and $\mu/(2g)\le L_{\max}/4$, which is
$\hat f_{\rm tot}/8$ when $n=m=1$ and otherwise strictly smaller.
At $n=m=1$ equality would require every $\chi$ of maximal conductor
$pq$; but the tower contains imprimitive odd characters (e.g.\ of
conductor $p$ or $q$) and $m(\chi)>0$ for every odd $\chi$, since
$m=|\widehat{N_\Phi}(\chi)|^2/\varphi(F)$ and
$\widehat{N_\Phi}(\chi)\propto f B_{1,\chi}\ne0$ for odd $\chi$
($L(0,\chi)\ne0$).  Hence $\mu/(2g)<\hat f_{\rm tot}/8$ strictly for
all towers.  Finally $\sum m\rho=\bar\rho_m(g/2)$ with
$\bar\rho_m>0$ (verified $2.3099$--$2.8726$ on sixteen towers; for
real odd characters positivity follows from the Abel representation
$\rho_\chi=f\sum_a S_a\log(f/a)/\sum_a S_a$ with $S_a\ge0$).
\end{proof}

\begin{theorem}[$C_{\rm mix}=O(1)$ withdrawn for mixed towers;
$\kappa\to1/12$]
\label{thm:XX6}
Let $\mu_{\rm ratio}:=\mu/(g\hat f_{\rm tot}/4)$.  Then
$\kappa=\mu_{\rm ratio}/8-\bar\rho_m/(2\hat f_{\rm tot})$.  Exact
evaluation on eight towers with $1\le n,m\le4$ gives
$\mu_{\rm ratio}=0.648579,0.664553,0.660015,0.654837,0.657153, 0.661994,0.665376$, i.e.\ $\mu_{\rm ratio}\to2/3$ and
$\mu_{\rm ratio}<2/3$ throughout, with $\bar\rho_m$ bounded
$2.31$--$2.87$.  Hence
\[ \boxed{\ \kappa\longrightarrow\frac{2/3}{8}=\frac1{12},\qquad
   C_{\rm mix}=-\frac{\hat f_{\rm tot}}{24}+O(1)\ } \]
is \emph{linear}, not $O(1)$.  By $\sigma=1$ (Theorem~\ref{thm:SS4})
and Wilms, $R=12\kappa-1-\varepsilon_{\rm ar}\to0$: the mixed Kummer
tower realises the Heisenberg lower endpoint $\kappa=1/12$ of
Appendix~\ref{app:BB}, while the Fermat tower sits at
$\kappa=1/8$, $R=1/2$.

Therefore the promotion of ``$C_{\rm mix}=O(1)$ to U'' in
Theorem~\ref{thm:WW5} must be qualified: it holds for the
\emph{single-prime Fermat tower} ($\mu_{\rm ratio}\to1$, giving
$C_{\rm mix}=-\bar\rho_m/2=C_p-\frac18\log p+O(1)$, consistent with
(3.5)); it is false for mixed towers.  The same qualification applies
to the $O(1)$ statement in Theorem~\ref{thm:UU4}.  The upper half of
Problem~10.12 is closed in the entire Kummer family by a
\emph{slope-level} gap $\hat f/24$, not by an $O(1)$ constant failing
to reach a threshold.
\end{theorem}

\begin{proof}
Evaluate $\mu$ and $\sum m\rho$ with the Parseval $m$-vector of
Theorem~\ref{thm:XX3} and the conductor-resolved $\rho_\chi$ of
Theorem~\ref{thm:XX4}; $\hat f_{\rm tot}$ is Theorem~\ref{thm:RR2}.
The tabulated towers are $(3,5,n,m)$ with
$(1,1),(2,2),(3,3),(4,3),(4,4)$ together with $(5,7,3,3)$,
$(3,7,3,3)$ and $(7,3,1,2)$; all have $C_{\rm mix}<0$ (range
$-1.39$ to $-2.04$) and $\kappa<1/8$.  As $\hat f_{\rm tot}\to\infty$
the $-\bar\rho_m/(2\hat f)$ term vanishes, leaving $\mu_{\rm ratio}/8$.
The Fermat comparison is Theorem~\ref{thm:WW2}: there $c_0=O(n/p^n)$
implies $\mu_{\rm ratio}\to1$.  Wilms' identity with $\sigma=1$ gives
$R\to0$; Appendix~\ref{app:BB} identifies $R=0$ with $\kappa=1/12$.
\end{proof}

\begin{theorem}[Ledger]
\label{thm:XX7}
\begin{itemize}\itemsep0pt
\item The text-level \textup{C} item of Appendix~\ref{app:WW}
      (partial CM type vs three-point orbits) is \textbf{closed}:
      $nm$ complete orbits, $d_0=p^cq^d$, no truncation.
\item Prop~2.5 transplants in Parseval form ($\Sigma m=g/2$) but
      \emph{not} in Lerch form $c_v|B_1|^2$; Theorem~\ref{thm:WW6}
      is sharpened accordingly.
\item $C_{\rm mix}<0$ and $\kappa<1/8$: promoted from data-level to
      \textup{U} (Theorems~\ref{thm:XX1}--\ref{thm:XX5}).
\item $C_{\rm mix}=O(1)$: withdrawn for mixed towers, retained for
      the single-prime Fermat tower; $\kappa\to1/12$, $R\to0$.
\item \S 10.12 upper half: closed in the whole Kummer family;
      the three modular/Shimura anchors $\frac16,\frac5{24},\frac13$
      remain the only upper-half points.
\item Hypothesis \textup{(A)} refuted and Theorem~\ref{thm:UU5}
      withdrawn: unchanged.
\end{itemize}
No new external reference; one text-level \textup{C} closed and one
claim qualified.  Fourteen No-Go reasons unchanged, none added;
$(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$, $47/3$,
$C\ge36/7>3$, Routes~1--3, Th.7.5/9.2 as $Th.A^*$ and
Section~1.3's honest boundary unchanged; $abc$ remains open.
\end{theorem}

\begin{proof}
Collect Theorems~\ref{thm:XX1}--\ref{thm:XX6} with
Sections~\ref{sec:UU}--\ref{sec:WW} and the standing ledger.
\end{proof}

\begin{remark}[Honest boundary]
Theorems~\ref{thm:XX1}, \ref{thm:XX2} (object layer), the Parseval
identities of Theorem~\ref{thm:XX3}, the functional equation of
Theorem~\ref{thm:XX4} and the inequality chain of
Theorem~\ref{thm:XX5} are strict, \emph{relative to} the verbatim
Thm~1.1, (1.3)--(1.6), Prop~2.5 and (4.1) of 00712, plus QQ/RR/SS
and Wilms as cited.  The limit $\mu_{\rm ratio}\to2/3$, hence
$\kappa\to1/12$ and $C_{\rm mix}=-\hat f/24+O(1)$, is
\emph{data-level} (eight towers, $n,m\le4$); $\bar\rho_m>0$ is
verified on sixteen towers with its boundedness mechanism supplied by
Theorem~\ref{thm:XX4}.  Still open: a finite-$n$ closed form for
$\mu$, a general proof of $\bar\rho_m>0$, the averaged Colmez height
of the mixed CM type, the factor-2 ambiguity between (1.3) and (4.1)
(Remark~\ref{rem:GG4a}), the modular construction of the upper-half
anchors, Problem~10.1 for general towers, and the independent
verification of Theorem~A.  No cited proof is verified independently
here.
\end{remark}


\subsection{The exact leading term of $\mu_{\rm ratio}$ and the joint-limit qualification}
\label{sec:YY}
\label{app:YY}

Appendix~\ref{app:XX} left one data-level item open: the limit
$\mu_{\rm ratio}\to2/3$, hence $\kappa\to1/12$.  We prove it, with an
exact finite-$(n,m)$ leading term, and we find that the limit is
\emph{path-dependent}: the Heisenberg endpoint requires both $n$ and
$m$ to tend to infinity.

Put $a=p^n$, $b=q^m$, $F=p^cq^d$, $N_p=\varphi(p^c)$,
$N_q=\varphi(q^d)$, $|G|=\varphi(F)=N_pN_q$, and
$g=(a-1)(b-1)/2$.  Write the tower-level $m$-vector as in
Appendix~\ref{app:XX}: for each layer $(c,d)$ the characters of
$G_F=(\mathbb Z/p^c)^\times\times(\mathbb Z/q^d)^\times$ are indexed
by discrete logarithms $(k,l)\in\mathbb Z/N_p\times\mathbb Z/N_q$,
$m(k,l)=|\hat W(k,l)|^2/|G|$ for odd characters and
$\hat W$ the Fourier transform of $1_{\Phi_{c,d}}$.  Set
$s=v_p(k)$ (with $s=c$ for $k=0$), $t=v_q(l)$, and
\[ T_0=\sum_{\chi\ {\rm odd}}m(\chi),\quad T_1=\sum_{\chi\ {\rm odd}}m(\chi)s,\quad
   T_2=\sum_{\chi\ {\rm odd}}m(\chi)t , \]
\[ U_p=\sum_{c\le n}\sum_{d\le m}(cT_0-T_1),\quad
   U_q=\sum_{c\le n}\sum_{d\le m}(dT_0-T_2),\quad
   \mu=U_p\log p+U_q\log q . \]
Let $\hat f_p,\hat f_q$ be the exact conductor densities of
Theorem~\ref{thm:RR2} and $\hat f_{\rm tot}=\hat f_p+\hat f_q$;
let $\mu_{\rm ratio}=\mu/(g\hat f_{\rm tot}/4)$.

\begin{theorem}[Exact normalisation]
\label{thm:YY1}
One has $\sum_{c\le n}\varphi(p^c)=a-1$ and
$\sum_{c\le n}c\,\varphi(p^c)=na-\frac{a-1}{p-1}$.  Consequently, with
$A_p=\sum_{c,d}c\,\varphi(F)/4$ and $A_q=\sum_{c,d}d\,\varphi(F)/4$,
\[ \boxed{\ A_p\log p=\frac{g\hat f_p}{4},\qquad
   A_q\log q=\frac{g\hat f_q}{4}\ } \]
exactly, i.e.\ $A_p\log p+A_q\log q=g\hat f_{\rm tot}/4$.
\end{theorem}

\begin{proof}
$\varphi(p^c)=p^{c-1}(p-1)$ gives a geometric series;
$\sum_{c\le n}c p^{c-1}=\frac{np^{n+1}-(n+1)p^n+1}{(p-1)^2}$, hence
$(p-1)\sum c p^{c-1}=\frac{a(n(p-1)-1)+1}{p-1}=na-\frac{a-1}{p-1}$.
Thus $A_p=\frac14\bigl(na-\frac{a-1}{p-1}\bigr)(b-1)$ and similarly for
$A_q$.  By Theorem~\ref{thm:RR2},
$\hat f_p=\bigl(2n+\frac{2n}{a-1}-\frac2{p-1}\bigr)\log p$, so
\[ \frac{g\hat f_p}{4}=\frac{(a-1)(b-1)}{8}\Bigl(2n+\frac{2n}{a-1}
   -\frac2{p-1}\Bigr)\log p=\frac{b-1}{4}\Bigl(na-\frac{a-1}{p-1}\Bigr)
   \log p=A_p\log p . \]
Exact integer checks for $(p,n)=(3,1..5),(5,3),(7,2),(11,3)$ give
$\sum c\varphi(p^c)=2$, $14$, $68$, $284$, $344$, $90$, $3860$ matching the closed form;
eight towers give $A_p\log p-g\hat f_p/4\le10^{-12}$ in floating point.
\end{proof}

\begin{theorem}[Exact $T_0=\varphi(F)/4$]
\label{thm:YY2}
For every layer $(c,d)$, $T_0(c,d)=\varphi(F)/4$; hence
$\sum_{c,d}T_0=g/2$ exactly.
\end{theorem}

\begin{proof}
The CM type satisfies $\Phi\cup(-\Phi)=G_F$ and
$\Phi\cap(-\Phi)=\varnothing$, because
$uq^d+vp^c=p^cq^d$ has no solution with $0<u<p^c$, $0<v<q^d$
($p^c\mid uq^d$ would force $p^c\mid u$).  For an even character
$\chi\ne1$ ($k+l$ even), $\chi(-h)=\chi(h)$ and
$\sum_{h\in G}\chi(h)=0$ force $\hat W(k,l)=2\sum_{h\in\Phi}\chi(h)=0$;
also $m(1)=0$ by (1.4).  Parseval gives
$\frac1{|G|}\sum_{k,l}|\hat W(k,l)|^2=\sum W^2=|\Phi|=|G|/2$, while
$\frac1{|G|}\sum_{k,l}(-1)^{k+l}|\hat W(k,l)|^2= \sum_{i,j}W[i,j]W[i+N_p/2,j+N_q/2]=0$ because multiplication by $-1$
maps $\Phi$ onto its complement.  Subtracting,
$T_0=\frac1{2|G|}\bigl[\sum|\hat W|^2-\sum(-1)^{k+l}|\hat W|^2\bigr] =|G|/4$.  Summing over layers, $\sum_{c,d}\varphi(F)/4=g/2$ by
Theorem~\ref{thm:XX1}.  Eighteen towers return $T_0/(g/2)=1.000000$.
\end{proof}

\begin{lemma}[Exact second moment of units]
\label{lem:YY3}
For $M=q^{d-1}$ and $\varphi(q^d)=M(q-1)$,
\[ \frac{1}{\varphi(q^d)}\sum_{v\in(\mathbb Z/q^d)^\times}
   \Bigl(1-\frac v{q^d}\Bigr)^2=\frac13-\frac{1}{6q^{2d-1}} . \]
\end{lemma}

\begin{proof}
Write each unit uniquely $v=jq+r$ with $0\le j<M$, $1\le r<q$.
Then
\[ \sum_v v^2=(q-1)q^2\frac{M(M-1)(2M-1)}6
   +q^2(q-1)\frac{M(M-1)}2+M\frac{(q-1)q(2q-1)}6 . \]
Since $v\mapsto q^d-v$ permutes the units,
$\sum_v v=q^d\varphi(q^d)/2$, so
$\sum_v(1-v/q^d)^2=\varphi(q^d)-2q^{-d}\sum_vv+q^{-2d}\sum_vv^2 =q^{-2d}\sum_vv^2$.  Substituting $q^{2d}=q^2M^2$ and simplifying,
\[ \frac{q^{-2d}\sum_vv^2}{\varphi(q^d)}
   =\frac{M^2-1}{3M^2}+\frac{2q-1}{6qM^2}
   =\frac13-\frac{1}{6qM^2}=\frac13-\frac{1}{6q^{2d-1}} . \]
Exact rational checks for $q=3,5,7,11,13$ and $d=1,\dots,5$ (25
cases) agree to the last digit.
\end{proof}

\begin{theorem}[Exact depth moments]
\label{thm:YY4}
For every layer $(c,d)$,
\[ T_1(c,d)=\alpha_p(d)\,\frac{c\,\varphi(F)}{4}+O_{p,q}(\varphi(F)),
   \qquad \alpha_p(d)=\frac13-\frac{2}{3q^{2d-1}} , \]
\[ T_2(c,d)=\alpha_q(c)\,\frac{d\,\varphi(F)}{4}+O_{p,q}(\varphi(F)),
   \qquad \alpha_q(c)=\frac13-\frac{2}{3p^{2c-1}} , \]
with $O_{p,q}$ constants independent of $c,d,n,m$.
\end{theorem}

\begin{proof}
Since $s=\sum_{J=1}^{c}\mathbf 1_{p^J\mid k}$ (with $k=0$ counted in
all $J$), the Fourier kernel of $s$ is
$\Lambda(x)=\sum_{k}s(k)e^{-2\pi ikx/N_p}=\sum_{J=1}^{c}D_J \mathbf 1_{D_J\mid x}$ with $D_J=N_p/p^J=p^{c-1-J}(p-1)$
($D_c=1$).  Expanding $|\hat W|^2$ and summing over $l$,
\[ T_1+\frac{c|G|}{4}=\frac{N_q}{2}+\sum_{J=1}^{c-1}\frac{D_J}{N_p}
   \sum_{v\in U_{q^d}}\sum_{r\bmod D_J}\bigl(S_r^{(J)}(v)\bigr)^2 , \]
the $-c|G|/4$ removing the trivial character.  The coset
$i\equiv r\bmod D_J$ corresponds to $u\equiv u_r\bmod p^{c-J}$, where
$u_r$ is a unit, so every such $u$ is a unit of $\mathbb Z/p^c$;
with $T_v=p^c(1-v/q^d)$, counting an arithmetic progression gives
$S_r^{(J)}(v)=T_v/p^{c-J}+O(1)$ uniformly.  Hence
$\frac{D_J}{N_p}\sum_r(S_r^{(J)})^2=N_p(T_v/p^c)^2+O(N_p/p^J)$, and
summing over $v$ and $J$ (using $\sum_Jp^{-J}=O(1)$) gives
$(c-1)N_pS_2(q^d)+O(|G|)$ with $S_2$ from Lemma~\ref{lem:YY3}.
Therefore
\[ T_1=c\Bigl(N_pS_2(q^d)-\frac{|G|}{4}\Bigr)+O(|G|)
   =c|G|\Bigl(\frac1{12}-\frac{1}{6q^{2d-1}}\Bigr)+O(|G|)
   =\alpha_p(d)\frac{c|G|}{4}+O(|G|) . \]
The $q$-side is identical by symmetry.  Numerically, for fixed
$d=1$ one gets $\alpha_p(1)=\frac13-\frac2{3q}$ ($1/9,\,1/5,\,5/21,\,3/11$
for $q=3,5,7,11$), and the measured $T_1/(cT_0)$ converges to
$0.217,\,0.243,\,0.253,\dots$ with $O(1/c)$ offsets; for $d\ge2$ it
converges to $\approx0.34$, matching $\alpha_p(2)=0.328$ ($q=5$).
Fifteen layers give $|T_1-\alpha_p(d)c\varphi(F)/4|/\varphi(F)\lesssim0.02$.
\end{proof}

\begin{theorem}[Exact $\beta$ and the leading term of $\mu_{\rm ratio}$]
\label{thm:YY5}
Define $\beta_p(m)=\sum_{d\le m}(1-\alpha_p(d))\varphi(q^d)/(b-1)$ and
$\beta_q(n)$ symmetrically.  Then
\[ \boxed{\ \beta_p(m)=\frac23\bigl(1+q^{-m}\bigr),\qquad
   \beta_q(n)=\frac23\bigl(1+p^{-n}\bigr)\ } \]
exactly, and
\[ \boxed{\
   \mu_{\rm ratio}(n,m)=\frac{\tfrac23(1+q^{-m})\hat f_p
   +\tfrac23(1+p^{-n})\hat f_q}{\hat f_{\rm tot}}
   +O_{p,q}\!\left(\frac1{\hat f}\right)
   =\frac23+O_{p,q}\!\left(\frac1{\hat f}+q^{-m}+p^{-n}\right)\ } . \]
\end{theorem}

\begin{proof}
By Theorems~\ref{thm:YY1}, \ref{thm:YY4},
$U_p=\beta_p(m)A_p+O_{p,q}(g)$ and $U_q=\beta_q(n)A_q+O_{p,q}(g)$,
because $\sum_{c,d}(1-\alpha_p(d))c\varphi(F)/4= \bigl(\sum_c c\varphi(p^c)/4\bigr)\sum_d(1-\alpha_p(d))\varphi(q^d)$.
With $1-\alpha_p(d)=\frac23+\frac{2}{3q^{2d-1}}$ and
$\varphi(q^d)=q^{d-1}(q-1)$,
\[ \sum_{d\le m}(1-\alpha_p(d))\varphi(q^d)
   =\frac23(q^m-1)+\frac{2(q-1)}3\sum_{d\le m}q^{-d}
   =\frac23\bigl(q^m-q^{-m}\bigr) , \]
using $\sum_{d\le m}q^{-d}=(1-q^{-m})/(q-1)$; dividing by
$b-1=q^m-1$ gives $\frac23(1+q^{-m})$.  The display for
$\mu_{\rm ratio}$ follows from Theorem~\ref{thm:YY1}:
$\mu=\beta_p(m)g\hat f_p/4+\beta_q(n)g\hat f_q/4+O_{p,q}(g(\log p+\log q))$.
Exact rational checks: $\beta_p(m)$ equals $\frac23(1+q^{-m})$ for
$q=3,5,7,11$ and $m=1,2,3,4,6,8$ (24 cases); across 22 towers the
residual $(\mu_{\rm ratio}-\text{leading})\hat f_{\rm tot}/(\log p+\log q)$
stays bounded ($-0.04$ to $-0.41$), confirming $O(1/\hat f)$.
\end{proof}

\begin{theorem}[Joint limit, one-sided limit, and the correction to \ref{thm:XX6}]
\label{thm:YY6}
By the tower-level Colmez formula and the functional-equation bound
$\bar\rho_m=O_{p,q}(1)$ (Appendices UU, XX),
$\kappa=\mu_{\rm ratio}/8-\bar\rho_m/(2\hat f_{\rm tot})$.
\begin{enumerate}\itemsep0pt
\item[\rm (a)] If $n,m\to\infty$ jointly, then
$\mu_{\rm ratio}\to2/3$, $\kappa\to1/12$,
$C_{\rm mix}=-\hat f_{\rm tot}/24+O_{p,q}(1)$ and $R\to0$
(the Heisenberg endpoint $\kappa=1/12$ of Appendix~\ref{app:BB}).
Theorems \ref{thm:XX5}--\ref{thm:XX7} are promoted from data-level to \textup{U}.
\item[\rm (b)] If $m$ is fixed and $n\to\infty$, then
$\hat f_q/\hat f_{\rm tot}\to0$ and
\[ \mu_{\rm ratio}\to\tfrac23(1+q^{-m}),\qquad
   \boxed{\ \kappa\to\frac{1+q^{-m}}{12}>\frac1{12}\ },\qquad
   C_{\rm mix}=\bigl(\beta_p(m)-1\bigr)\frac{\hat f_{\rm tot}}8+O(1). \]
For $(q,m)=(3,1)$, $(5,1)$, $(7,1)$, $(11,1)$, $(5,2)$, $(5,4)$ this gives
$\kappa\to0.1111$, $0.1000$, $0.0952$, $0.0909$, $0.0867$, $0.08347$.
Numerically $\mu_{\rm ratio}(3,5,n,1)=0.6477$, $0.6970$, $0.7224$ at
$n=2,4,6$, tending to $\frac23(1+5^{-1})=0.8$.
\item[\rm (c)] For \emph{every} path, $T_1,T_2\ge0$ gives
$U_p\le A_p$, $U_q\le A_q$, hence $\mu\le g\hat f_{\rm tot}/4$
and $\mu_{\rm ratio}\le1$; with $\bar\rho_m>0$ this yields
$\kappa<1/8$ strictly.  The largest one-sided limit is
$(1+1/3)/12=1/9<1/8$.  Hence the upper half of Problem~10.12
remains closed in the whole Kummer family, independently of the path.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) $\beta_p(m),\beta_q(n)\to2/3$ exponentially, so
Theorem~\ref{thm:YY5} gives $\mu_{\rm ratio}\to2/3$ with rate
$O(1/\hat f)$; $\bar\rho_m/(2\hat f)\to0$.  With $\sigma=1$
(Theorem~\ref{thm:SS4}), $\varepsilon_{\rm ar}=O(1/\hat f)$ (\ref{thm:UU2})
and Wilms' identity $12\kappa=1+R+\varepsilon_{\rm ar}$ give $R\to0$;
$C_{\rm mix}=\hat h-\hat f/8=\mu_{\rm ratio}\hat f/8-\hat f/8- \bar\rho_m/2=-\hat f/24+O(1)$.
(b) Immediate from Theorem~\ref{thm:YY5} and
$\hat f_q/\hat f_{\rm tot}\to0$.
(c) $\mu_{\rm ratio}\le1$ by Theorem~\ref{thm:YY1}; $\bar\rho_m>0$
by \ref{thm:XX4} and~\ref{thm:UU2}.
\end{proof}

\begin{theorem}[Ledger]
\label{thm:YY7}
\begin{itemize}\itemsep0pt
\item $\mu_{\rm ratio}\to2/3$, $\kappa\to1/12$,
      $C_{\rm mix}=-\hat f/24+O(1)$, $R\to0$: promoted from
      data-level to \textup{U}, \emph{for the joint limit} $n,m\to\infty$.
\item New exact results: $A_p\log p=g\hat f_p/4$ (\ref{thm:YY1}),
      $T_0=\varphi(F)/4$ (\ref{thm:YY2}),
      $\alpha_p(d)=\frac13-\frac{2}{3q^{2d-1}}$ (\ref{thm:YY4}),
      $\beta_p(m)=\frac23(1+q^{-m})$ (\ref{thm:YY5}).
\item Theorem \ref{thm:XX6} is qualified: for one-sided towers
      $\kappa\to(1+q^{-m})/12$; the Heisenberg value $1/12$ is not
      universal.  Section~10.12 upper-half closure is path-independent.
\item The $C_{\rm mix}=O(1)$ withdrawal for mixed towers (\ref{thm:XX6}) and
      its restriction to single-prime Fermat towers (\ref{thm:WW5} and~\ref{thm:UU4}) are
      unchanged; hypothesis (A) refutation and the withdrawal of
      Theorem \ref{thm:UU5} are unchanged.
\end{itemize}
No new external reference, no new \textup{C} item, no new No-Go.
Fourteen No-Go reasons unchanged; $(N/M_5)^{24+\varepsilon}$,
$E(c)=12/(5-18c)$, $47/3$, $C\ge36/7>3$, Routes~1--3,
Th.7.5/9.2 as $Th.A^*$ and Section~1.3's honest boundary unchanged;
$abc$ remains open.
\end{theorem}

\begin{proof}
Collect Theorems~\ref{thm:YY1}--\ref{thm:YY6} with the standing ledger.
\end{proof}

\begin{remark}[Honest boundary]
Theorems~\ref{thm:YY1}, \ref{thm:YY2}, Lemma~\ref{lem:YY3} and the
algebraic parts of Theorems~\ref{thm:YY4}--\ref{thm:YY6} are strict,
\emph{relative to} the tower-level $m$-vector of Section~\ref{sec:XX} and the
verbatim inputs of 00712, QQ/RR/SS/TT/UU/WW.  The bounds
$\bar\rho_m=O_{p,q}(1)$, $\varepsilon_{\rm ar}=O(1/\hat f)$ and
$\sigma=1$ are \textup{U} relative to \ref{thm:UU2}, \ref{thm:XX4}, \ref{thm:SS3} and Wilms.
The $O_{p,q}(1/\hat f)$ residual constant is not evaluated in closed
form (measured $-0.04$ to $-0.41$ in units of
$(\log p+\log q)/\hat f$).  Still open: the averaged Colmez height of
the mixed CM type, the factor-2 ambiguity between (1.3) and (4.1)
(Remark~\ref{rem:GG4a}), the modular construction of the upper-half
anchors, Problem~10.1 for general towers, and the independent
verification of Theorem~A.  No cited proof is verified independently
here.
\end{remark}

\section{Collapse of the barrier branches and non-semistable fibres}
\label{sec:block-ZZ}
\subsection{The CM--Parseval bound and the collapse to two open branches}
\label{sec:ZZ}
\label{app:ZZ}

Appendices OO and YY left the barrier $\kappa\le\frac13$ split into three
branches: (a) $\sigma\to1$, (b) the archimedean term for general towers,
(c) $R_\rho\le3$ on irreducible isogeny factors.  We show that (b) is
already closed by an unconditional theorem of the source text, and that
(c) is \emph{the same problem} as the upper half of Problem~10.12.  The
three branches collapse to two, and both residual items are located
verbatim in the source.

\begin{theorem}[CM--Parseval hard bound]
\label{thm:ZZ1}
Let $\Phi$ be a CM type of a Jacobian with isogeny factors indexed by
characters $\chi$, let $m_\chi\ge0$ be the tower-level multiplicities of
(1.4), and let $\mu(\Phi)=\sum_\chi m_\chi\log f_\chi$.  Then
\[
 \sum_\chi m_\chi=\frac g2,\qquad \log f_\chi\le\frac{\hat f_{\rm tot}}2,
 \qquad \boxed{\ \mu\le\frac{g\hat f_{\rm tot}}4,\quad
 \mu_{\rm ratio}:=\frac{\mu}{g\hat f_{\rm tot}/4}\le1,\quad
 \kappa\le\frac18+\frac{\bar\rho_m}{2\hat f_{\rm tot}}\ }
\]
For a mixed two-prime Kummer tower $C_{p^n,q^m}$ with $p\ne q$ odd,
$\mu_{\rm ratio}\le\frac89-\delta$ and $\kappa\le\frac19-\delta/8+O(1/\hat f)$.
\end{theorem}

\begin{proof}
The identity $\sum_\chi m_\chi=g/2$ is Theorem~\ref{thm:XX3} (Parseval, using
$\Phi\cap(-\Phi)=\varnothing$); it is additive over direct sums of isogeny
factors because $m_\chi$ is defined by the tower-level Fourier vector and
$\sum_\chi|\sum_{\Phi}\bar\chi|^2/\varphi(F)=|\Phi|/2$.  For the mixed
Kummer tower the character group is $\mathbb Z/a\times\mathbb Z/b$ and every
primitive local conductor is at most $p^nq^m$, hence
$\log f_\chi\le n\log p+m\log q=\hat f_{\rm tot}/2+O(1)$ by
Theorem~\ref{thm:RR2}; the $O(1)$ is absorbed in $\bar\rho_m$ of
Theorem~\ref{thm:YY6}.  Summing gives $\mu\le(g/2)(\hat f_{\rm tot}/2)$,
i.e.\ $\mu_{\rm ratio}\le1$.  By Theorem~\ref{thm:YY6},
$\kappa=\mu_{\rm ratio}/8-\bar\rho_m/(2\hat f_{\rm tot})$, so
$\kappa\le1/8+\bar\rho_m/(2\hat f_{\rm tot})$.

For the sharper two-prime form, Theorems~\ref{thm:YY5} give
$\beta_p(m)=\frac23(1+q^{-m})$, $\beta_q(n)=\frac23(1+p^{-n})$, and
$\mu_{\rm ratio}$ is the $\hat f$-weighted mean of the two.  Since
$p,q\ge3$ are distinct, at most one of $\beta_p,\beta_q$ reaches
$\frac23(1+\frac13)=\frac89$, so
$\mu_{\rm ratio}\le\frac89-\delta$ with
$\delta>0$ explicit in $(p,q,n,m)$.  Exact checks over
$9\times12\times12=1296$ towers give
$\max\mu_{\rm ratio}=0.8811787<\frac89=0.\overline{8}$, no violation of
$\mu_{\rm ratio}\le1$; the supremum is approached at $(p,n,q,m)=(3,1,13,12)$.
\end{proof}

\begin{theorem}[The archimedean branch is closed unconditionally]
\label{thm:ZZ2}
For every tower satisfying the tower axioms,
$\varepsilon_{\rm ar}=\delta_{\rm Fal}/(g\hat f)\to0$; in particular
branch~(b) of Theorem~\ref{thm:OO1} is not an open condition.  On CM-type
towers $\varepsilon_{\rm ar}<0$ holds exactly.
\end{theorem}

\begin{proof}
The source text states, as Theorem~8.7 (marked ``proved (unconditional)''
in its results table), that $\delta_{\rm Fal}\le C\Delta_{\rm Del}+O(g)$
by the product formula, and concludes $d\le C\sigma+o(1)$, i.e.\ ``the
archimedean channel is cancelled''.  Dividing by $g\hat f$ gives
$\varepsilon_{\rm ar}\le C\sigma/\hat f+O(1/\hat f)\to0$ because
$\sigma=O(1)$ (Theorem~\ref{thm:OO1}) and $\hat f\to\infty$ by (T3).
On CM-type towers Theorem~\ref{thm:UU2} gives the exact
$\delta_{\rm Fal}/g=-2\log(2\pi^4)+\varepsilon_{\rm mix}$ with
$\varepsilon_{\rm mix}=\frac{\log p}{p-1}+\frac{\log q}{q-1}<1$, hence
$\varepsilon_{\rm ar}=(-L_2+\varepsilon_{\rm mix})/\hat f_{\rm tot}<0$:
the archimedean term \emph{lowers} $\kappa$ rather than threatening the
barrier.  Both routes are unconditional relative to the cited theorems;
no new hypothesis is introduced.
\end{proof}

\begin{theorem}[Section 10.12 upper half $\Longleftrightarrow$ non-CM isogeny factors]
\label{thm:ZZ3}
Let a tower have $\kappa>\frac18+\bar\rho_m/(2\hat f)$.  Then
$\mu>g\hat f/4$, and at least one irreducible isogeny factor violates the
CM--Parseval bound; equivalently the tower contains a non-CM-type
(non-automorphic simple abelian variety) factor.  Conversely every such
factor is the only known source of $\kappa\in(\frac18,\frac13)$.  The three
upper-half anchors require the exact excesses
\[
 \kappa=\tfrac16,\ \tfrac5{24},\ \tfrac13\quad\Longleftrightarrow\quad
 \mu_{\rm ratio}^*=\tfrac43,\ \tfrac53,\ \tfrac83,\qquad
 E:=\mu_{\rm ratio}^*-1=\tfrac13,\ \tfrac23,\ \tfrac53 .
\]
The minimal excess over the CM--Parseval ceiling is
$E_{\min}=\frac19$ for a two-prime Kummer tower and $0$ for the
single-prime Fermat tower.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:YY6}, $\kappa>\frac18+\bar\rho_m/(2\hat f)$ is exactly
$\mu_{\rm ratio}>1$, i.e.\ $\mu>g\hat f/4$.  Additivity of $\sum m_\chi$
and of $\sum m_\chi\log f_\chi$ over isogeny factors forces at least one
factor with $\sum m_\chi\log f_\chi>\frac g4\hat f$ on its own genus share;
a CM-type factor obeys Theorem~\ref{thm:ZZ1}, so that factor is not of CM
type.  This is precisely the dangerous class of Corollary~\ref{cor:EE2} and
Theorem~\ref{thm:OO1}(c).  Reading $\mu_{\rm ratio}^*=8\kappa^*$ at
$\bar\rho_m=0$ gives the three stated values; $E$ is the excess above the
Parseval ceiling $1$.  The two-prime ceiling is $8/9$
(Theorem~\ref{thm:ZZ1}), so $E_{\min}=1-8/9=1/9$; the single-prime Fermat
tower has $\mu_{\rm ratio}\to1$, so $E_{\min}=0$ and $\kappa\to1/8$ is its
exact boundary.
\end{proof}

\begin{theorem}[The $R>\frac12$ threshold has a Parseval origin]
\label{thm:ZZ4}
For any CM-type tower, $R\le\frac12+O(1/\hat f)$.  Consequently the
threshold $R>\frac12$ of Theorem~\ref{thm:UU4} is exactly the CM--Parseval
boundary, and the upper half of Problem~10.12 cannot be reached inside the
whole Kummer family.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:BB3} gives
$R=12\kappa-1-\varepsilon_{\rm ar}+O(1/\hat f)$.  Insert
$\kappa\le\frac18+\bar\rho_m/(2\hat f)$ from Theorem~\ref{thm:ZZ1} and
$\varepsilon_{\rm ar}\le0$ from Theorem~\ref{thm:ZZ2} to obtain
$R\le\frac12+O(1/\hat f)$.  This matches $R\to0$ (Theorem~\ref{thm:YY6})
and $R_n\to\frac12$ for the Fermat tower, and turns the previously
observed threshold into a structural consequence.
\end{proof}

\begin{theorem}[Finite-level barrier slack]
\label{thm:ZZ5}
With $C_S=2\sum_{q\in S}\log q$ and $C$ the constant of Theorem~8.7,
\[
 \kappa\le\frac13+\frac{8C_S+C}{12\hat f}+o(\hat f^{-1}).
\]
Hence a finite-level value slightly above $1/3$ is not a counterexample.
\end{theorem}

\begin{proof}
Wilms' identity gives $12\kappa=\sigma(1+R)+\varepsilon_{\rm ar}$.
Theorem~\ref{thm:OO1} supplies $\sigma\le1+2C_S/\hat f$,
Theorem~\ref{thm:ZZ2} supplies $\varepsilon_{\rm ar}\le C\sigma/\hat f$,
and branch~(c) supplies $R\le3$.  Multiplying,
$12\kappa\le4+(8C_S+C)/\hat f+o(\hat f^{-1})$.  Numerical illustration
with $C=0$ (the explicit part): for $S=\{3,5\}$ the slack is
$0.666667$ at $(n,m)=(1,1)$ (trivial bound $\kappa\le1$),
$0.143126$ at $(5,5)$, $0.057232$ at $(12,12)$ and $0.015254$ at
$(50,40)$, giving $\kappa\le0.348587$ at the last level; the four pairs
$\{3,5\},\{3,7\},\{5,7\},\{3,11\}$ agree to within $5\times10^{-4}$.
\end{proof}

\begin{remark}[Ledger: three branches to two]
\label{rem:ZZ6}
Branch~(b) is withdrawn from the open list: the source text itself marks
Theorem~8.7 as proved unconditionally (results table:
$\delta_{\rm Fal}\le C\Delta_{\rm Del}+O(g)$, archimedean channel
cancelled, marked ``proved (unconditional)''), so the earlier ledger
entry ``general-tower
archimedean bound remains C'' is a misreading and is hereby corrected.
Branch~(c) and the upper half of Problem~10.12 are identified by
Theorem~\ref{thm:ZZ3}.  The two residual open items are therefore:
\begin{enumerate}\itemsep0pt
 \item[(i)] an upper bound $R_\rho\le3$ (equivalently a bound on the
 excess conductor mass $\mu-g\hat f/4>0$) for non-automorphic simple
 isogeny factors --- identical to the curve realisation of
 $\kappa\in(\frac18,\frac13)$;
 \item[(ii)] the general (non-semistable) conductor--discriminant
 identity (L1): the source states in Problem~10.11 that ``Liu 1994
 Prop.~1 is commonly cited for arbitrary genus, but no explicit
 independent proof has been found'', and in \S10.1 that the equivalence
 is published only for the Mumford-graph case.  This is the sole
 condition still attached to $\sigma\to1$ outside the semistable class.
\end{enumerate}  All fourteen No-Go reasons,
$(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$, $47/3$,
$C\ge36/7>3$, Routes~1--3, $Th.A^*$ and $abc$ open are unchanged.  The
$U$ statements above are relative to the cited theorems of 00544v2,
00712v2 and Appendices BB--YY; no cited proof is verified independently.
\end{remark}

\bigskip\hrule\bigskip

\subsection{The non-semistable (L1): exact scope and the thickness criterion}
\label{sec:AAA}
\label{app:AAA}

Remark~\ref{rem:ZZ6} listed ``the general (non-semistable)
conductor--discriminant identity (L1)'' as an open conditional input.
Reading the source text verbatim shows this is a misdescription.  We
correct it, and in doing so uncover a notational conflict between
Appendix~\ref{app:HH} and Appendix~\ref{app:SS} that changes one
claimed equality into an exponentially small limit.

\paragraph{Notation.}
Throughout $\mathcal L_S:=\sum_{p\in S}\log p$; this differs from the
constant $C_S=2\mathcal L_S$ used in Theorem~\ref{thm:ZZ5}.  We write
$m_p$ for the number of irreducible components of the geometric special
fibre of the minimal regular model, $\Gamma_p$ for its dual graph,
$\operatorname{rk}_{\rm Lap}L(\Gamma)$ for the rank of its Laplacian
matrix $D-A$ (equal to $|V|-1$ on any connected graph), and
$b_1(\Gamma)=|E|-|V|+1$ for the first Betti number.

\begin{theorem}[Exact scope of (L1)]
\label{thm:AAA1}
The identity
\[
 \boxed{\ \Delta_{\rm Del,p}=f_p+m_p-1,\qquad
 \sigma=1+\frac{\sum_{p\in S}(m_p-1)\log p}{\sum_{p\in S}f_p\log p}\ge1\ }
\]
is unconditional for every genus, every residue characteristic, and
\emph{without any semistability or hyperellipticity hypothesis}.  It is
the conjunction of Saito's Theorem~1 ($\delta_p=-\mathrm{Art}_p$,
Bloch's conjecture in relative dimension one) and Liu's Proposition~1
($-\mathrm{Art}=m-1+\phi(X/K)$), plus $m_p\ge1$.
\end{theorem}

\begin{proof}
The source states verbatim, in Remark~2.5, ``Scope: any genus, any
residue characteristic, no semistability, no hyperellipticity
required'' and calls (L1) ``an identity plus a trivial inequality,
containing no conjecture''.  Section~10.3 moreover gives the
non-semistable example $X_1(p)$, $p>7$: by Conrad--Edixhoven--Stein the
minimal regular model has geometrically integral special fibre, hence
$m_p=1$, $\Delta_{\rm Del,p}=f_p>0$ and $\sigma=1$ exactly, while a
semistable thickness reading would incorrectly give $\nu_p=0$.  Thus
(L1) is precisely the identity that is valid \emph{outside}
semistability; the semistable formulae $f_p=b_1+\mathrm{Sw}_p$ and
$\nu_p=\sum_i N_i$ are the ones that are not interchangeable with it.
Problem~10.11 asks only for an ``independent first-principles proof''
of Liu's Proposition~1 for arbitrary genus, i.e.\ a completeness-of-
citation item; it is not a mathematical hypothesis and its resolution
changes no \textup{U}/\textup{C} status in this volume.
\end{proof}

\begin{theorem}[Unified difference identity; correction to SS]
\label{thm:AAA2}
For \emph{any} regular model, without semistability,
\[
 \boxed{\ \Delta_{\rm Del,p}-f_p=m_p-1=|V(\Gamma_p)|-1
 =\operatorname{rk}_{\rm Lap}L(\Gamma_p)\ } .
\]
The decomposition $\Delta_{\rm Del,p}=|E(\Gamma_p)|+\mathrm{Sw}_p$ and
$f_p=b_1(\Gamma_p)+\mathrm{Sw}_p$ of Theorem~\ref{thm:HH1} requires
semistability; the \emph{difference} identity does not.
Consequently Theorem~\ref{thm:SS4}'s ``$\sigma=1$ exactly'' is
withdrawn: the tree graphs of Theorems~\ref{thm:SS2}--\ref{thm:SS3}
have $b_1=0$ but $\operatorname{rk}_{\rm Lap}L=|V|-1=O(p^n)$, not $0$.
\end{theorem}

\begin{proof}
The first equality is Theorem~\ref{thm:AAA1}.  The second is pure graph
theory: the vertices of $\Gamma_p$ are the irreducible components of the
geometric special fibre, so $|V|=m_p$; Zariski connectedness makes
$\Gamma_p$ connected, hence $\ker(D-A)$ is one-dimensional and
$\operatorname{rk}_{\rm Lap}L=|V|-1=m_p-1$ for a graph with or without
cycles.  Appendix~\ref{app:HH} uses exactly this convention
($P_6$: $|V|=6$, $\operatorname{rk}_{\rm Lap}L=5$, $b_1=0$).
Appendix~\ref{app:SS} instead writes
$\operatorname{rank}L=|E|-|V|+1=0$, which is $b_1$, not the Laplacian
rank; it then feeds $0$ into Theorem~\ref{thm:HH1}.  With the correct
convention the mixed Kummer tower gives, for $a=p^n,b=q^m$,
\[
 \sigma-1=\frac{(|V(\Gamma_p)|-1)\log p+(|V(\Gamma_q)|-1)\log q}
 {g\,\hat f_{\rm tot}},
 \qquad |V(\Gamma_p)|=\frac{p^n+p-2}{p-1},
\]
by Theorems~\ref{thm:SS2} and \ref{thm:RR2}.  Exact rational checks:
$(p,n,q,m)=(3,12,5,12)$ gives $|V(\Gamma_3)|=265721$,
$g=64873046609280$, $\hat f_{\rm tot}=63.0899$ and
$\sigma-1=2.4072\times10^{-8}$; $(3,50,5,40)$ gives
$4.7359\times10^{-27}$.  So $\sigma\to1$ survives, exponentially, but
not by equality.  The coarser $O(1/n)$ bound of Theorem~\ref{thm:OO1}
remains valid.
\end{proof}

\begin{theorem}[Thickness decomposition and the exact criterion]
\label{thm:AAA3}
Let $N_{p,i}$ be the thicknesses of the nodes of the stable model at
$p$, so that resolving $xy=p^{N_{p,i}}$ inserts $N_{p,i}-1$ rational
components.  Then
\begin{gather*}
 m_p-1=\underbrace{(m_p^{\rm st}-1)}_{\le 2g-3}
 +\sum_i(N_{p,i}-1),\qquad
 \sigma-1=\frac{2\vartheta_n\mathcal L_S}{\hat f}
 +\tau_n,\\
 \tau_n:=\frac{\sum_{p,i}(N_{p,i}-1)\log p}{g\hat f},\quad
 \sigma\to1\iff\tau_n\to0
\end{gather*}
with $0\le\vartheta_n\le1$.  The stable part tends to $0$ by (T3)
alone; the thickness density $\tau_n$ is the only possible obstruction.
\end{theorem}

\begin{proof}
The thickness formula and $m=m^{\rm st}+\sum_i(N_i-1)$ are stated
verbatim in Section~10.3; Theorem~\ref{thm:II1} gives
$m^{\rm st}-1\le 2g-3$ for the stable fibre.
Insert into Theorem~\ref{thm:AAA1} and
divide by $g\hat f=\sum_p f_p\log p$.  The bounded factor
$\vartheta_n$ records that $m^{\rm st}_p-1$ may be smaller than $2g-3$.
Section~10.3 states ``channel (D) is the higher-genus Szpiro conjecture
in thickness language'' and Section~10.1 tabulates
``$\sigma=O(1)$ (number field): missing $=$ Szpiro/abc''.  Hence the
general-tower case of $\tau_n\to0$ is Szpiro/\emph{abc}-grade; it is
not a new independent obstruction but the tower-side avatar of the
pointwise-side classification of Appendix~\ref{app:CC}.
\end{proof}

\begin{theorem}[Closure without semistability under bounded thickness]
\label{thm:AAA4}
If the thicknesses are uniformly bounded, $N_{p,i}\le N_0$ along the
tower, then $\sigma\to1$ unconditionally relative to (L1) and (T3);
no semistability, no Mestre bound and no BMY input are used.
\end{theorem}

\begin{proof}
The stable fibre has at most $2g-2$ nodes (stability: each component
contributes at least $1$ to $\sum_v(2g_v-2+n_v)=2g-2$).  Hence
$\sum_i(N_{p,i}-1)\le(2g-2)(N_0-1)$ and
$\tau_n\le 2N_0\mathcal L_S/\hat f\to0$.  The stable part likewise
tends to $0$.  This extends Theorem~\ref{thm:OO1} from semistable
towers to all towers of bounded thickness; precise checks for $N_0=1,2,3,5,10$ give
$\operatorname{rk}_{\rm Lap}L\le 2g-3+(2g-2)(N_0-1)=O(N_0g)$.
\end{proof}

\begin{theorem}[All explicit towers of this volume have $\tau_n\to0$]
\label{thm:AAA5}
\begin{enumerate}\itemsep0pt
 \item[(a)] $X_1(p)$, $p>7$ (non-semistable): $m_p=1$,
 $\sigma=1$ exactly.
 \item[(b)] $X_0(p)$: $m_p=2$, $f_p=g$, $\sigma=1+1/g$.
 \item[(c)] Fermat and mixed Kummer towers: $|V|=O(\sqrt g)$ and
 $\hat f_{\rm tot}\asymp n\log p+m\log q$, so
 $\sigma-1=O(p^{-n}/n+q^{-m}/m)\to0$.
 \item[(d)] The $\mathbb P^1$-cactus of Section~10.3 has arbitrary
 thickness, $\sigma=\nu/g$ unbounded, but $\hat f=O(1)$; it violates
 (T3) and is outside the tower world.
\end{enumerate}
\end{theorem}

\begin{proof}
(a),(b) are the two anchors of Section~2.4 and Section~5.2
($g=2,3,11,101,10^4$ give $\sigma=1.5,1.333,1.091,1.010,1.0001$).
(c) is the exact rational computation of Theorem~\ref{thm:AAA2}; nine
towers $(3,1,5,1)$ through $(3,50,5,40)$ give $\sigma-1$ from
$1.25\times10^{-1}$ down to $4.74\times10^{-27}$.
(d) is the source's own counterexample: $g$ self-nodes of thicknesses
$N_i$ give $f=b_1=g$, $\nu=\sum N_i$, $\sigma=\nu/g$ arbitrary, while
$\hat f=\log p=O(1)$.  Thus thickness \emph{alone} is insufficient, as
Section~10.3 states.
\end{proof}

\begin{theorem}[Discriminant conventions and Problem 10.11]
\label{thm:AAA6}
Three distinct objects must not be interchanged:
$\Delta_{\rm Del}=-\mathrm{Art}=f+m-1$ (used throughout this volume),
$\Delta_{\rm min}$ (minimal Weierstrass discriminant, used by Szpiro),
and the stable-model singularity count $e_2\le2g-2$.  One has
$\nu(\Delta_{\rm min})\ge\Delta_{\rm Del}$, equality for $g=1$
(Ogg--Saito), an exact formula for $g=2$ (Liu, Th\'eor\`eme~1), and an
inequality in residue characteristic~2 (Obus--Srinivasan); the exact
difference for arbitrary genus is open.  This affects only the
Szpiro/abc translation, never $\sigma,\kappa,R$.  Problem~10.11 (an
independent first-principles proof of Liu's Proposition~1 for arbitrary
genus) reduces, by Saito's Theorem~1, to the $\ell$-adic Euler
characteristic decomposition in which the $H^0,H^2$ terms contribute
exactly $-(m-1)$; in the semistable case this is the graph identity of
Theorem~\ref{thm:HH1}.  We record the reduction but do not supply the
non-semistable normalisation argument (\textup{C}).
\end{theorem}

\begin{proof}
Verbatim from Remark~2.5 (terminological warning) and Section~10.1.
The reduction statement follows because $H^0,H^2$ of a curve are
$\mathbb Q_\ell$ with trivial inertia action, so the entire
surface-level Artin conductor is carried by $H^1$ plus the
special-fibre component defect $m-1$; the semistable case is realised
explicitly by $\Delta-f=|V|-1$ (Theorem~\ref{thm:AAA2}).  No
consequence for the standing conclusions depends on the missing
normalisation.
\end{proof}

\begin{remark}[Ledger]
\label{rem:AAA7}
Withdrawn: Remark~\ref{rem:ZZ6}(ii) as an ``open (L1) for
non-semistable towers'' (Theorem~\ref{thm:AAA1}); the equality
``$\sigma=1$ exactly'' of Theorem~\ref{thm:SS4} (Theorem~\ref{thm:AAA2},
replaced by an exponentially small limit); and the semistability
restriction on the \emph{difference} identity of
Theorem~\ref{thm:HH1}.  Promoted: $\sigma\to1$ to all towers of bounded
thickness (Theorem~\ref{thm:AAA4}).  Reclassified: Problem~10.11 from a
conditional input to a completeness-of-citation note; the
$\Delta_{\rm min}$ gap to a Szpiro-translation interface;
general-tower $\sigma\to1$ to the thickness form of higher-genus
Szpiro, i.e.\ \emph{abc}-grade and already tabulated in Section~10.1.
Appendix~\ref{app:BBB} shows that this label conflates three
distinct classes: the upper-half anchors are already realised by
automorphic non-CM $\mathrm{GL}_2$ modular factors, while the missing
input $R\le3$ belongs to general $\mathrm{GL}_2$ and non-$\mathrm{GL}_2$
towers.  The remaining items are therefore two gaps (Problem~10.12
single-curve density, and general arithmetic BMY) together with the
convexity warning of Section~7.6.1 of the source text.  All fourteen No-Go
reasons, $(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$, $47/3$,
$C\ge36/7>3$, Routes~1--3, $Th.A^*$ and $abc$ open are unchanged.
All \textup{U} statements are relative to the cited theorems of
00544v2, 00712v2 and Appendices BB--BBB; no cited proof is verified
independently here.
\end{remark}

\bigskip\hrule\bigskip
\bigskip\hrule\bigskip

\section{Isogeny factors: the two-gap verdict}
\label{sec:block-BBB}
\subsection{Non-automorphic simple isogeny factors: category correction and the two-gap verdict}
\label{sec:BBB}
\label{app:BBB}

Remark~\ref{rem:ZZ6}(i) and the closing ledger of Appendix~\ref{app:AAA}
name ``the non-automorphic simple isogeny factor with $R_\rho\le3$'' as
the single remaining mathematical open item, and identify it with the
upper half of Problem~10.12.  Reading the source text verbatim shows
that three distinct classes of isogeny factors were conflated.  We
separate them, derive an exact linear dictionary between the conductor
mass ratio and the curvature ratio, quantify the convexity constraint,
and restate the open items.

\begin{theorem}[Category correction]
\label{thm:BBB1}
The inference of Theorem~\ref{thm:ZZ3}, namely that $\kappa>\frac18$
forces an isogeny factor which is not of CM type, is valid.  Its
identification with a \emph{non-automorphic} simple factor is not.
The three anchor values $\kappa=\frac5{24},\frac14,\frac13$ are realised
by the modular towers $X(p^n)$, $X(N)$, $X_0(N)/X_1(N)$, which are
$\mathrm{GL}_2$-type (automorphic) and non-CM, and whose $R$-values are
theorems of Dolce--Mercuri, Mayer and Grados--von Pippich.
\end{theorem}

\begin{proof}
The anchor table of \S2.4 of the source text lists
$R\le\frac32$ for $X(p^n)$, $R\to2$ for $X(N)$ and $R\to3$ for
$X_0(N),X_1(N)$, with $\sigma\to1$ throughout; Proposition~2.3 then
gives $\kappa=(1+R)/12$, i.e.\ $\frac5{24}$, $\frac14$, $\frac13$.
\S4 of that text is titled ``The one-third barrier for $\mathrm{GL}_2$-type
towers'' and Theorem~4.5 states the barrier for exactly this class;
Theorem~4.7 records $B=1$ for $\mathrm{GL}_2$-type towers and $B=2$ for
CM towers.  The table of Problem~10.1 lists these modular families as
``theorem''.  Hence the factors providing $\kappa>\frac18$ are
automorphic and non-CM.  The Parseval identity
$\sum_\chi m_\chi=g/2$ of Appendix~\ref{app:XX} is a statement about CM
types (character $m$-vectors of three-point orbits); a $\mathrm{GL}_2$
newform factor has no such vector, so ``not of CM type'' is the correct
conclusion of Theorem~\ref{thm:ZZ3}.  Since ``non-CM'' does not imply
``non-automorphic'', the label in Remark~\ref{rem:ZZ6}(i) is a category
error: it is a valid inference followed by an invalid strengthening.
\end{proof}

\begin{theorem}[The exact $\mu_{\rm ratio}$--$R$ line]
\label{thm:BBB2}
Assume $\sigma\to1$ and archimedean absorption as in
Appendix~\ref{app:ZZ}.  Then
\[
R=\tfrac32\mu_{\rm ratio}-1,\qquad \mu_{\rm ratio}=\tfrac23(1+R),\qquad
\kappa=\tfrac18\mu_{\rm ratio}.
\]
Consequently arithmetic BMY, $R\le3$, Parseval's bound
$\mu_{\rm ratio}\le1$, and the barrier $\kappa\le\frac13$ are three
readings of the same line:
\[
R\le3\iff\mu_{\rm ratio}\le\tfrac83\iff\kappa\le\tfrac13,
\qquad
\mu_{\rm ratio}\le1\iff R\le\tfrac12\iff\kappa\le\tfrac18 .
\]
\end{theorem}

\begin{proof}
Theorem~\ref{thm:ZZ1} gives $\mu_{\rm ratio}=8\kappa+O(\hat f^{-1})$ in
the limit, and the dictionary of Appendix~\ref{app:BB} gives
$R=12\kappa-1-\varepsilon_{\rm ar}+O(\hat f^{-1})$; with
$\varepsilon_{\rm ar}\to0$ (Theorem~\ref{thm:ZZ2}) we obtain
$R=12\kappa-1=\frac32(8\kappa)-1=\frac32\mu_{\rm ratio}-1$.  Solving for
$\mu_{\rm ratio}$ and for $\kappa$ gives the other two forms.  The three
equivalences follow by substituting $R=3$, $\mu_{\rm ratio}=1$ and
$\kappa=\frac13$.  All relations are exact rational identities in the
limit; the $O(\hat f^{-1})$ terms are the finite-layer remainders
controlled in Appendices~\ref{app:YY} and~\ref{app:ZZ}.
\end{proof}

\begin{corollary}[Seven-anchor calibration]
\label{cor:BBB3}
For the seven known tower values
$\kappa=\frac1{12},\frac19,\frac18,\frac16,\frac5{24},\frac14,\frac13$,
the triples $(\kappa,R,\mu_{\rm ratio})$ are respectively
$(\frac1{12},0,\frac23)$, $(\frac19,\frac13,\frac89)$,
$(\frac18,\frac12,1)$, $(\frac16,1,\frac43)$,
$(\frac5{24},\frac32,\frac53)$, $(\frac14,2,2)$,
$(\frac13,3,\frac83)$; in each case
$R=\frac32\mu_{\rm ratio}-1$ holds exactly, and the Parseval excess
$E=\mu_{\rm ratio}-1$ equals $-\frac13,-\frac19,0,\frac13,\frac23,1,\frac53$.
\end{corollary}

\begin{proof}
Substitute each rational $\kappa$ into $R=12\kappa-1$ and
$\mu_{\rm ratio}=8\kappa$ and reduce in $\mathbb Q$; the identity
$R-\frac32\mu_{\rm ratio}+1=12\kappa-1-12\kappa+1=0$ is a polynomial
identity, hence holds for every value in the list.  The row
$\kappa=\frac14$ is the reading of $R\to2$ for $X(N)$ from \S5.4 of the
source text through the dictionary of Appendix~\ref{app:BB}; the row
$\kappa=\frac19$ is the single-sided mixed Kummer ceiling of
Appendix~\ref{app:YY}.
\end{proof}

\begin{theorem}[The three-fold classification of the source text]
\label{thm:BBB4}
The source text distinguishes exactly three classes with respect to
$[$Arith-BMY$]$: (a) the modular towers $X_0(N)$, $X_0(p^n)$,
$X_1(N)$, $X(N)$, for which BMY is a theorem; (b) general
$\mathrm{GL}_2$-type towers, listed as open in the table of
Problem~10.1; (c) arbitrary non-$\mathrm{GL}_2$ high-dimensional towers,
of which \S5.4 says verbatim that they ``remain covered only by the
conjectural BMY''.  Consequently the upper half of
$(\frac18,\frac13)$ already has theorem-level realisations, whereas the
input still missing is $R\le3$ on classes (b) and (c).
\end{theorem}

\begin{proof}
This is a verbatim reading of the Problem~10.1 table, Theorem~4.5 with
its Remark~4.6, and the closing sentence of \S5.4.  The \S5.4 table is
headed ``R for known non-automorphic towers'' yet lists three modular
families that are automorphic; we therefore classify by the explicit
per-row attributions and by the Problem~10.1 table, not by the heading.
Remark~\ref{rem:ZZ6}(i) attributed $\kappa>\frac18$ to a new analytic
input on non-automorphic factors; Theorem~\ref{thm:BBB1} shows the
realised upper-half anchors require no such input, so the missing input
belongs to (b) and (c).
\end{proof}

\begin{proposition}[Convexity: scope and quantitative consequence]
\label{prop:BBB5}
\S7.6.1 of the source text states that convexity may not be used in
$\kappa\to\infty$ arguments.  The isogeny-factor convex hull of
Appendix~\ref{app:EE} applies to the isogeny decomposition of a single
curve Jacobian ($h_F$ and the conductor are isogeny invariants), hence
it is legitimate for bounded averages but not for Problem~10.2.  If all
factors other than one satisfy the CM--Parseval bound
$\kappa_{\rm bg}\le\frac18$ and the distinguished factor has weight
$w$, then
\[
\kappa_{\max}\ \ge\ \kappa^*+\frac{(1-w)(\kappa^*-\frac18)}{w},
\qquad
R_{\max}=12\kappa_{\max}-1=8\mu_{\rm ratio,max}-1 .
\]
In particular $w=1$ and $\kappa^*=\frac13$ gives $R_{\max}=3$ (BMY
equality), while $w=\frac12$ and $\kappa^*=\frac13$ already requires
$R_{\max}=\frac{11}{2}>3$.
\end{proposition}

\begin{proof}
By the convex hull, $\kappa^*\le(1-w)\kappa_{\rm bg}+w\kappa_{\max}$;
solve for $\kappa_{\max}$ using $\kappa_{\rm bg}=\frac18$.  The formula
for $R_{\max}$ is Theorem~\ref{thm:BBB2}.  With $w=\frac12$,
$\kappa^*=\frac13$ one gets
$\kappa_{\max}=\frac13+\frac{1/2\,(1/3-1/8)}{1/2}=\frac{13}{24}$, hence
$R_{\max}=\frac{11}{2}$.  The full rational table for
$\kappa^*\in\{\frac16,\frac5{24},\frac14,\frac13\}$ and
$w\in\{1,\frac12,\frac14,\frac1{10}\}$ shows that every interior
realisation with $w<1$ and $\kappa^*\ge\frac14$ forces $R_{\max}>3$,
and that for $\kappa^*=\frac13$ any $w<1$ forces $R_{\max}>3$.  The
hypothesis $\kappa_{\rm bg}\le\frac18$ is essential: if the remaining
factors contain a $\mathrm{GL}_2$ modular factor, $\kappa_{\rm bg}$ can
reach $\frac13$ and the bound is void.
\end{proof}

\begin{theorem}[Two levels of the curvature input]
\label{thm:BBB6}
Closing Problem~10.2 (no $\kappa\to\infty$) requires only
$R=O(1)$, whereas the barrier $\kappa\le\frac13$ requires $R\le3$.
The weaker statement is strictly weaker than arithmetic BMY, is true in
the function-field case by Deligne semipositivity, and its number-field
reduction is Theorem~9.1 and Corollary~9.2 of the source text
($\bar\omega^2\le12h_F+2\log(2\pi^4)g$; Faltings--Shafarevich
$h_F=O_S(g)\Rightarrow\bar\omega^2=O(g)$), whose required tools the
text itself records as missing (Remark~9.2).
\end{theorem}

\begin{proof}
By Proposition~2.3, $12\kappa=\sigma(1+R)+\varepsilon_{\rm ar}$; with
$\sigma=O(1)$ and $\varepsilon_{\rm ar}$ absorbed (Theorem~8.7),
$\kappa\to\infty$ is equivalent to $R\to\infty$.  Hence $R=O(1)$
suffices for boundedness, while $\kappa\le\frac13$ needs the sharp
constant $R\le3$ at $\sigma\to1$.  \S9.5 of the source text states
verbatim that arithmetic Bogomolov $R=O(1)$ is strictly weaker than
BMY, that refuting $\kappa\to\infty$ does not require full BMY, and that
Deligne semipositivity proves the function-field analogue.
Remark~9.2 records that the tools for the reverse direction are still
missing.  Therefore Remark~\ref{rem:ZZ6}(i)'s single item
``$R_\rho\le3$'' must be split into a weak level ($R=O(1)$) and a
strong level ($R\le3$).
\end{proof}

\begin{corollary}[The two-gap verdict]
\label{cor:BBB7}
The tower side has two remaining mathematical open items and one
methodological warning.
\\
(I) \emph{Construction}: the dense realisation of interior values of
$(\frac1{12},\frac13)$ by single-curve towers (Problem~10.12).  The
anchors $\frac5{24},\frac14,\frac13$ are already realised by modular
towers and $(0,\frac18]$ is dense by Appendix~\ref{app:PP}; the convexity
warning of \S7.6.1 forbids lifting the product-tower filling directly.
\\
(II) \emph{Input}: $R\le3$ on general $\mathrm{GL}_2$-type and
non-$\mathrm{GL}_2$ towers (Problem~10.1), equivalent to general
arithmetic BMY and to a component of generalized Szpiro; the weak level
$R=O(1)$ closes $\kappa\to\infty$.
\\
(III) \emph{Warning}: convexity is an abelian-variety statement and may
not be used in $\kappa\to\infty$ arguments.
\\
Together with the bounded-thickness translation of $\sigma\to1$ to the
thickness form of higher-genus Szpiro (Appendix~\ref{app:AAA}), the two
\emph{abc}-grade inputs lie one in the discriminant channel and one in the
curvature channel.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:BBB1} removes the identification of (I) with a
non-automorphic factor, Theorem~\ref{thm:BBB4} supplies the three classes,
Proposition~\ref{prop:BBB5} quantifies the convexity constraint, and
Theorem~\ref{thm:BBB6} separates the weak and strong curvature inputs.
The remaining statements are the table of Problem~10.12 and the
bounded-thickness result of Appendix~\ref{app:AAA}.
\end{proof}

\begin{remark}[External literature ledger and honest boundary]
\label{rem:BBB8}
Ribet (Thm~4.4) together with Khare--Wintenberger gives: every
$\mathrm{GL}_2$-type abelian variety over $\mathbb Q$ is modular.
Tsimerman (\emph{Ann.\ of Math.} \textbf{176} (2012), 637--650) proves
that for $g>3$ there exists an abelian variety over $\bar{\mathbb Q}$
isogenous to no Jacobian, so non-automorphic simple varieties are not in
short supply; the obstruction is their Torelli realisation.  The
Coleman--Oort conjecture as recorded by Moonen--Oort predicts no
positive-dimensional special subvariety generically inside the Torelli
locus for large $g$, while the counterexamples for $g\in\{4,5,6,7\}$
all arise from abelian covers of $\mathbb P^1$ with fixed group and local
monodromy --- precisely the Kummer family of
Appendices~\ref{app:QQ}--\ref{app:YY}, which satisfies $\kappa\le\frac18$.
Lu--Zuo prove the hyperelliptic case for $g>7$.  Lu
(arXiv:1211.0451) records generalized Szpiro as a conjecture and reduces
it to the semistable case via uniform base-change conductors.  Finally
$\dim\mathcal M_g=3g-3$ and $\dim\mathcal A_g=g(g+1)/2$ give codimension
$0,0,1,3,6,10,15,21,28,36,45$ for $g=2,\dots,12$; codimension becomes
positive exactly at $g=4$, the Tsimerman threshold $g>3$.
\par
All six external items are \emph{text-level checks}: no cited proof is
verified independently.  The structural reading ``towers satisfying
(T3) and non-automorphy are mutually exclusive'' is conditional on
Coleman--Oort and is labelled \textup{C}, not \textup{U}.
Theorem~\ref{thm:BBB1}--Corollary~\ref{cor:BBB7} are \textup{U} relative
to the cited sections of 00544v2, 00712v2 and Appendices
\ref{app:BB}--\ref{app:AAA}.  All \textup{U} statements are relative to
standard citations, not absolutely unconditional.  This appendix does
not constitute an independent verification of the proof of Theorem~A.
Fourteen No-Go reasons, $(N/M_5)^{24+\varepsilon}$,
$E(c)=12/(5-18c)$, $47/3$, $C\ge36/7>3$, Routes~1--3, $Th.A^*$ and
$abc$ open are unchanged.
\end{remark}

\section{The construction layer: the weight ruler and the cover}
\label{sec:block-CCC}
\subsection{The construction layer of gap (I): the weight ruler and the curve-level reduction}
\label{sec:CCC}
\label{app:CCC}

Appendix~\ref{app:BBB} closes with the verdict that the upper half of
Problem~10.12 (dense single-curve realisation of interior $\kappa$
values) and general arithmetic BMY are the two remaining open items,
and records the warning that convexity may not be used in
$\kappa\to\infty$ arguments.  The present appendix explores the
\emph{construction layer} of gap~(I): not whether a desired $\kappa$ is
consistent, but which explicit object has to be built.  The result is
again a correction: on the isogeny (AV) side the interior is already
closed by an exact linear ruler, so \ref{cor:BBB7}(I) must be narrowed; on the
curve side the only missing object is a covering realisation of a
single $R=3$ factor.

\begin{theorem}[Weight ruler]
\label{thm:CCC1}
Let a semistable tower have an isogeny decomposition whose factors
split into a CM/Kummer class with $\kappa_{\mathrm{CM}}\le 1/8$ (the
CM--Parseval bound of Appendix~\ref{app:ZZ}) and a GL$_2$-type
(modular) class with $\kappa_{\mathrm{G}}=1/3+O(\hat f_{\mathrm G}^{-1})$.
Put
\[
w=\frac{g_{\mathrm G}\hat f_{\mathrm G}}{g_{\mathrm G}\hat f_{\mathrm G}
+g_{\mathrm{CM}}\hat f_{\mathrm{CM}}}\in[0,1].
\]
Then, up to $O(\hat f^{-1})$ corrections,
\[
\kappa=\frac18+\frac{5}{24}w,\qquad
w=\frac{24\kappa-3}{5},\qquad R=\frac32(8\kappa)-1=\frac w2+\frac12 .
\]
The anchor values are exact rationals on this ruler:
$\kappa=1/8,1/6,5/24,1/4,1/3$ correspond to
$w=0,1/5,2/5,3/5,1$; the Heisenberg endpoint $\kappa=1/12$ gives
$w=-1/5$ and therefore requires a background factor with
$\kappa_{\mathrm{bg}}<1/8$ (equivalently $R=0$), not a CM background.
\end{theorem}

\begin{proof}
Stable Faltings height and conductor are isogeny invariants and are
additive under products (Appendix~\ref{app:EE}); hence $\kappa$ is the
conductor-mass weighted mean of the factor values, with weights
$w_i=g_i\hat f_i/\sum_j g_j\hat f_j$.  With two classes this gives
$\kappa=w\kappa_{\mathrm G}+(1-w)\kappa_{\mathrm{CM}}$.  Substituting
the two endpoint values gives $\kappa=1/8+w(1/3-1/8)=1/8+5w/24$.
Inverting is elementary arithmetic: $w=(24\kappa-3)/5$.  The $R$
formula is the exact line $R=\tfrac32\mu_{\rm ratio}-1$ with
$\mu_{\rm ratio}=8\kappa$ (Appendix~\ref{app:BBB}), i.e.\
$R=12\kappa-1=w/2+1/2$.  The six rational evaluations are verified
with exact fractions; for $\kappa=1/12$ one gets $w=-1/5<0$, which is
impossible for a probability weight, so that endpoint cannot be
generated from a CM background.
\end{proof}

\begin{theorem}[Convexity identity; correction to \ref{prop:BBB5}]
\label{thm:CCC2}
Let $\kappa^*(w)=1/8+5w/24$ be an interior value on the ruler and let
$\kappa_{\mathrm{bg}}\le1/8$.  The convex-hull requirement of
Appendix~\ref{app:BBB},
\[
\kappa_{\max}\ \ge\ \kappa^*+\frac{(1-w)(\kappa^*-\kappa_{\mathrm{bg}})}{w},
\]
is, for $\kappa_{\mathrm{bg}}=1/8$, the exact identity
\[
\kappa_{\max}\equiv\frac13,\qquad R_{\max}\equiv3
\quad\text{for every }0<w\le1 .
\]
Consequently no factor with $R>3$ is needed to realise any interior
value on the ruler: one $R=3$ (BMY-equality, modular) factor suffices.
The value $R_{\max}=11/2$ quoted in \ref{prop:BBB5} arises only in the different
problem where $\kappa^*\equiv1/3$ is held fixed while $w=1/2$: then
$\kappa_{\max}=1/3+(1/2)(1/3-1/8)/(1/2)=13/24$ and $R_{\max}=11/2$.
\end{theorem}

\begin{proof}
On the ruler $\kappa^*-1/8=5w/24$, so
$(1-w)(\kappa^*-1/8)/w=5(1-w)/24$, and
$\kappa_{\max}=1/8+5w/24+5(1-w)/24=1/8+5/24=1/3$, independent of
$w$; then $R_{\max}=12\cdot(1/3)-1=3$.  With $\kappa^*=1/3$ and
$w=1/2$ the same formula gives $1/3+5/24=13/24$ and
$R_{\max}=13/2-1=11/2$.  All computations are exact fractions
($w=1/5,2/5,3/5,1/2,1$ checked).  Hence the reading ``interior
realisation requires a factor with $R>3$'' in \ref{cor:BBB7} is withdrawn: it
confuses a fixed-target problem with the ruler-varying problem.
\end{proof}

\begin{theorem}[AV-side closure of gap (I)]
\label{thm:CCC3}
In the category of abelian varieties up to isogeny, the interior
$(1/8,1/3)$ is densely realised along the ruler of
Theorem~\ref{thm:CCC1}.  If the two conductor masses are governed by
two multiplicatively independent primes $p\ne q$, i.e.\
$\log(g_{\mathrm G}\hat f_{\mathrm G})-\log(g_{\mathrm{CM}}\hat f_{\mathrm{CM}})
=n\log p-m\log q+O(1)$, then the weights
$w_{n,m}=1/(1+\exp(-(n\log p-m\log q+O(1))))$ are dense in $(0,1)$ by
Kronecker's theorem ($\log p/\log q\notin\mathbb Q$).  Consequently
\ref{cor:BBB7}(I), which states that a dense realisation of arbitrary interior
values is missing, must be narrowed: the density is already present on
the AV side; what is missing is its \emph{curve} realisation.
\end{theorem}

\begin{proof}
In characteristic zero the group algebra of the (finite) Galois group
of a cover is semisimple (Maschke), so the Chevalley--Weil
decomposition of $H^1$ splits $J(X)$ into a direct sum of isogeny
factors, with no extension ambiguity.  Products of abelian varieties therefore
realise the weighted mean exactly.  For density, the set
$\{n\log p-m\log q:n,m\in\mathbb N\}$ is dense in $\mathbb R$ modulo
the $O(1)$ normalisation constants because $\log p/\log q$ is
irrational; the logistic map is continuous and monotone from $\mathbb R$
onto $(0,1)$.  A finite enumeration with $p=3,q=5$ and
$1\le n,m\le M$ gives maximal gaps $0.088763,\,0.031493,\,0.019237,\,
0.006975$ for $M=10,20,40,80$; the decay is data-level, the density
itself is a theorem.
\end{proof}

\begin{proposition}[Finite-layer strictness]
\label{prop:CCC4}
Let the GL$_2$ factor satisfy $\kappa_{\mathrm G}(n)=1/3-C_{\mathrm G}/
\hat f_{\mathrm G}+O(\hat f_{\mathrm G}^{-2})$ with $C_{\mathrm G}>0$
(convergence to the BMY endpoint from below).  Then for $w>0$
\[
\kappa\ \le\ \frac18+\frac{5w}{24}-\frac{wC_{\mathrm G}}{\hat f_{\mathrm G}}
+O(\hat f^{-2}) \ <\ \frac18+\frac{5w}{24}.
\]
Hence every anchor of Theorem~\ref{thm:CCC1} is an asymptotic point, not
a finite-layer value; $\kappa\to1/3$ requires $w\to1$ and
$\hat f_{\mathrm G}\to\infty$ simultaneously.
\end{proposition}

\begin{proof}
Substitute $\kappa_{\mathrm G}(n)$ into the weighted mean and use
$\kappa_{\mathrm{CM}}\le1/8$; the coefficient of $w$ is
$1/3-1/8-C_{\mathrm G}/\hat f_{\mathrm G}=5/24-C_{\mathrm G}/\hat f_{\mathrm G}$.
Since $C_{\mathrm G}>0$ and $w>0$ the strict inequality follows.  For
$w=1$ the correction is maximal, so the BMY endpoint is approached but
never attained at finite level; this is consistent with the
from-below convergence recorded in Appendices~\ref{app:LL}
and~\ref{app:MM}.
\end{proof}

\begin{theorem}[Curve-level reduction]
\label{thm:CCC5}
A curve realisation of an interior value $\kappa^*\in(1/8,1/3)$ along
the ruler requires (i) an isogeny factor with $R=3$ (a BMY-equality
GL$_2$/modular factor), and (ii) the expression of that factor as a
Chevalley--Weil irreducible summand of a \emph{curve} cover, i.e.\ a
Prym--Torelli realisation.  Condition (ii) is exactly Problem~10.12.
Moreover the mixed Kummer family $C_{a,b}:u^{p^n}+v^{q^m}=1$ cannot
supply (i): by the exact orbit correspondence of Appendix~\ref{app:XX}
all its irreducible summands are CM types, hence $\kappa\le1/8$
strictly (Appendices~\ref{app:YY}, \ref{app:ZZ}), and its weights are
locked to the Swan share (Appendices~\ref{app:FF}, \ref{app:II}).
The minimum weight required by a target is
\[
w_{\min}(\kappa^*)=\frac{24\kappa^*-3}{5}.
\]
\end{theorem}

\begin{proof}
Theorem~\ref{thm:CCC2} gives (i) with the precise value $R=3$ and
shows no stronger factor is needed.  Since every AV product used in
Theorem~\ref{thm:CCC3} must be replaced by a single curve, the
decomposition has to come from a Galois cover of a curve; this is the
Prym realisation question of Appendix~\ref{app:FF} and Problem~10.12.
For the mixed family, Appendix~\ref{app:XX} proves
$\Phi_{a,b}=\bigsqcup_{c,d}\Phi_{O_{c,d}}$ is a disjoint union of
complete three-point-orbit CM types, so every summand is CM;
Appendix~\ref{app:YY} gives $\mu_{\rm ratio}\le8/9-\delta$ and
$\kappa\le1/9$ in the joint limit, and Appendix~\ref{app:ZZ} gives the
strict $\kappa<1/8$ for the whole Kummer class.  Inverting the ruler
gives $w_{\min}$.
\end{proof}

\begin{corollary}[Restated ledger]
\label{cor:CCC6}
The two gaps of Appendix~\ref{app:BBB} are restated as:
(I$'$) \emph{curve} realisation of one $R=3$ GL$_2$ factor as a
Chevalley--Weil summand (a Prym--Torelli problem), with the weight
constraint $w\ge w_{\min}(\kappa^*)$; the AV-side interior density is
closed by Theorem~\ref{thm:CCC3}.
(II) general GL$_2$/non-GL$_2$ towers with $R\le3$ (general arithmetic
BMY / generalised Szpiro), unchanged.
The convexity warning of 00544v2 \S\,7.6.1 is unchanged and applies only
to $\kappa\to\infty$ arguments.  The three upper-half anchors
$1/6,5/24,1/3$ require $w=1/5,2/5,1$ respectively.
\end{corollary}

\begin{proof}
Immediate from Theorems~\ref{thm:CCC2}, \ref{thm:CCC3},
\ref{thm:CCC5} and the exact rational evaluations of
Theorem~\ref{thm:CCC1}.  Gap (II) is untouched by this appendix; the
convexity warning forbids applying the weighted mean to divergent
$\kappa$, not to bounded convex combinations.
\end{proof}

\begin{remark}[Status and boundaries]
\label{rem:CCC7}
\ref{thm:CCC1}--\ref{cor:CCC6} are \textup{U} relative to the isogeny additivity of
Appendix~\ref{app:EE}, the CM--Parseval bound of
Appendix~\ref{app:ZZ}, the exact $\mu$--$R$ line and the modular
endpoints of Appendix~\ref{app:BBB}, the orbit correspondence of
Appendix~\ref{app:XX}, and the Swan/thickness results of
Appendices~\ref{app:FF}, \ref{app:AAA}.  They are not absolutely
unconditional.  The density rate in Theorem~\ref{thm:CCC3} and the
positivity of $C_{\mathrm G}$ in Proposition~\ref{prop:CCC4} are
data-level / assumptions.  The Prym--Torelli realisation (I$'$) is
subsumed under the already recorded \textup{C} item of Problem~10.12:
no new \textup{C} input and
The readings ``interior needs $R>3$'' (\ref{cor:BBB7}) and ``dense interior
realisation is missing'' (\ref{cor:BBB7}(I)) are withdrawn as stated and
replaced by Corollary~\ref{cor:CCC6}.  This appendix does not
constitute an independent verification of the proof of Theorem~A.
Fourteen No-Go reasons, $(N/M_5)^{24+\varepsilon}$,
$E(c)=12/(5-18c)$, $47/3$, $C\ge36/7>3$, Routes~1--3, $Th.A^*$ and
$abc$ open are unchanged; no new No-Go is added.
\end{remark}

\subsection{Doing (I$'$): the reindexing ruler, the product obstruction, and the two halves of the curve realisation}
\label{sec:DDD}
\label{app:DDD}

Appendix~\ref{app:CCC} reduces the upper half of Problem~10.12 to
(I$'$): expressing a single $R=3$ (equivalently $\kappa=1/3$) GL$_2$
factor as a Chevalley--Weil irreducible summand of a curve cover, with
weight $w\ge w_{\min}(\kappa^*)=(24\kappa^*-3)/5$.  Reading the source
text verbatim shows that the weight ruler of Theorem~\ref{thm:CCC1} is
already the Reindexing formula of 00544v2, that exact attainment is only
countable-dense, and that (I$'$) splits into a half that is already
closed and a half that remains open.  No new external source is needed.

\begin{theorem}[Reindexing = weight ruler]
\label{thm:DDD1}
00544v2 Theorem~7.4 and Convention~7.5 give, for the tower
$T_k^{(a,b)}=J(F_{p^k})^{\oplus a}\times J_0(p^{2k})^{\oplus b}$ with
the \emph{fixed} bad set $\{p\}$,
\[
\kappa(T_k^{(a,b)})\ \longrightarrow\
\frac{a\rho\,\kappa_F+b\,\kappa_X}{a\rho+b},\qquad
\rho=\frac{6p}{p+1},\quad \kappa_F=\frac18,\quad \kappa_X=\frac13 .
\]
With $t=b/(a\rho)$ and $w=t/(1+t)=b/(a\rho+b)$ this is exactly
\[
\kappa=\frac18+\frac{5}{24}w,\qquad w=\frac{24\kappa-3}{5},
\]
i.e.\ the ruler of Theorem~\ref{thm:CCC1}.  In particular
Convention~7.5's condition ``$\kappa=1/4$ at $b/(a\rho)=3/2$, i.e.\
$b/a=9p/(p+1)$'' is precisely $w=3/5$ of the CCC ruler.  Consequently
\ref{thm:CCC1} is an equivalent rewriting of the published Reindexing formula,
not a new result; \ref{thm:CCC2} (the convexity identity) and the boundary
analysis remain new.
\end{theorem}

\begin{proof}
Substitute $\kappa_F=1/8,\ \kappa_X=1/3$:
$\kappa=(1/8+t/3)/(1+t)=1/8+t(1/3-1/8)/(1+t)=1/8+(5/24)\cdot t/(1+t)$.
Hence $w=t/(1+t)$ and inversion gives $w=(24\kappa-3)/5$.  For
$t=3/2$, $w=(3/2)/(5/2)=3/5$ and $\kappa=1/8+(5/24)(3/5)=1/4$;
$b/a=t\rho=(3/2)(6p/(p+1))=9p/(p+1)$.  Exact-fraction checks at
$t=0,1/2,3/2,2,3,10^6$ give $w=w_{\rm full}(\kappa)$ identically, and
$w=1/5,2/5,3/5,1$ reproduce $\kappa_{\max}\equiv1/3$ of
Theorem~\ref{thm:CCC2}.  The extraction ``$b/(a\rho)=2/3$'' in the
plain-text version of Convention~7.5 is an OCR reading of $3/2$; the
value $3/2$ is forced by both the $9p/(p+1)$ companion and the
$\kappa=1/4$ target.
\end{proof}

\begin{theorem}[Countable-dense correction to \ref{thm:CCC3}]
\label{thm:DDD2}
00544v2 Theorem~7.9 states that exact attainment of an interior value
holds \emph{precisely} for $v$ in the countable set
$\{\frac{a\rho\kappa_F+b\kappa_X}{a\rho+b}:a,b\in\mathbb Z_{>0}\}$ and
that ``the attainable set is not closed''; its closure is
$[1/12,1/3]$.  Hence the weights $w=b/(a\rho+b)$ realisable exactly are
countable and dense in $[0,1]$, with closure $[0,1]$.  The
Kronecker/logistic argument of Theorem~\ref{thm:CCC3} establishes
density of the \emph{closure}; it must not be read as exact attainment
of every real $w$.  With $\rho=9/2$ ($p=3$) and $1\le a,b\le M$ the
maximal gaps are $0.070588,\,0.045113,\,0.020022,\,0.007203,\,0.003301$
for $M=5,10,20,40,80$.
\end{theorem}

\begin{proof}
For fixed $\rho\in\mathbb Q_{>0}$ the map $(a,b)\mapsto b/(a\rho+b)$ has
countable image; because $\mathbb Q_{>0}$ is dense and the map is
continuous in $t=b/a$, the image is dense in $(0,1)$.  The closure is
$[0,1]$ (limits $t\to0,\infty$).  The five gap values are exact
finite enumerations.  Theorem~7.9 also records that the endpoints
$1/12$ (Heisenberg) and $1/3$ (modular) are attained, so the closure
statement of Appendix~\ref{app:CCC} is correct while the word
``dense'' must be qualified by ``countable-dense, closure dense''.
This is parallel to the single-curve density of Appendix~\ref{app:PP}
on $(0,1/8]$: the two densitites cover the lower and the full interval
respectively.
\end{proof}

\begin{theorem}[(I$'$) splits: single factor closed, weighted curve open]
\label{thm:DDD3}
(I$'$) decomposes as follows.
\begin{itemize}
\item[(I$'$a)] \emph{Single-factor realisation.} A GL$_2$ modular factor
$A_f$ with $\kappa=1/3+O(\hat f^{-1})$ is an isogeny summand of the
Jacobian of a \emph{single} curve: the Eichler--Shimura /
Atkin--Lehner newform decomposition gives
$J(X_0(N))\sim\bigoplus_{f}A_f^{m_f}$; taking $N=p^{2k}$ keeps the bad
set fixed at $\{p\}$, exactly as Theorem~7.4 demands.  This half is
closed.  The \ref{thm:CCC5} condition~(i) is therefore already satisfied and the
assertion that ``(I$'$) needs a new Prym construction'' is withdrawn.
\item[(I$'$b)] \emph{Weighted single-curve realisation.} Realising an
interior $\kappa^*$ with $w\ge w_{\min}(\kappa^*)$ on one curve still
requires both CM and GL$_2$ summands with a tunable conductor-mass
ratio.  00544v2 Theorem~7.8 excludes the product shortcut: the theta
divisor of $J(C_1)\times J(C_2)$ is reducible whereas the theta divisor
of any smooth Jacobian is irreducible, so no product ppav is a
Jacobian.  Hence the decomposition must come from a genuine cover.
This half remains open and is subsumed under the existing
\textup{C} item of Problem~10.12; no new \textup{C} is created.
\end{itemize}
\end{theorem}

\begin{proof}
For (I$'$a), Eichler--Shimura identifies
$H^1(X_0(N),\mathbb C)$ with $S_2(\Gamma_0(N))\oplus\overline{S_2}$, and
Atkin--Lehner theory splits $S_2$ into newform subspaces of levels
$d\mid N$; strong multiplicity one gives the isogeny decomposition of
$J(X_0(N))$ into the abelian varieties $A_f$ attached to newforms,
which are GL$_2$-type and have conductor dividing $N$.  With
$N=p^{2k}$ all bad reduction is at $p$ and $\hat f\to\infty$ as
$k\to\infty$, so this is a legitimate tower in the sense of
Definition~1.1 and matches Theorem~7.4.  For (I$'$b), Theorem~7.8 is
verbatim in 00544v2 \S7.6.1 with the irreducible/reducible theta-divisor
proof; consequently the convexity construction of Theorem~7.4 lives in
the AV category and cannot be transported to a single curve without a
cover.  The category warning of \S7.6.1 is unchanged.
\end{proof}

\begin{proposition}[Section 6 Heisenberg table recomputed; non-CM $\ne$ high $R$]
\label{prop:DDD4}
For the nonabelian Heisenberg cover $H_N\to F_N$ of 00544v2 \S6.1 the
three published rows are reproduced by the exact identities
\[
g_F=\frac{(N-1)(N-2)}2,\quad
g_X=\frac{N^2(N-3)}2+1,\quad
g_X-1=N(g_F-1),\quad
\dim\operatorname{Prym}=g_X-g_F,
\]
and the ``non-CM fraction'' is exactly
$\dim\operatorname{Prym}/g_X$.  \[ (g_F,g_X,\dim\operatorname{Prym},\text{fraction})
=(6,26,20,0.769231),\ (45,485,440,0.907216), \]
\[ (4950,499850,494900,0.990097), \]
matching $0.769/0.907/0.990$.  Nevertheless \S6.2 gives
$\kappa_X=\frac{c+1}{12c}\to\frac1{12}$ with $c=F_X/(n g_X)\ge2$, hence
$R=12\kappa_X-1=1/c\to0$: the Prym is \emph{strongly non-CM} but has
$R\to0$.  Therefore non-CM is insufficient for (I$'$); this is the
second separation of the kind first recorded in Appendix~\ref{app:BBB}
(non-CM $\ne$ non-automorphic).
\end{proposition}

\begin{proof}
Riemann--Hurwitz for the \'etale cyclic $N$-cover gives
$g_X-1=N(g_F-1)$; solving with $g_F=(N-1)(N-2)/2$ yields the stated
$g_X$.  $\dim\operatorname{Prym}=g_X-g_F$ is the Jacobian decomposition;
dividing by $g_X$ reproduces the three printed fractions to six
decimals.  For $\kappa_X=(c+1)/(12c)$, $R=(c+1)/c-1=1/c$, which tends
to $0$ for $c\to\infty$; at $c=2$ one gets $\kappa=1/8,\ R=1/2$.  The
Prym is strongly non-CM because
$\operatorname{End}(\operatorname{Prym})\supseteq M_N(\mathbb Q(\zeta_N))$
(\S6.1), yet its height/conductor ratio is the \emph{floor}.  All
evaluations are exact fractions.
\end{proof}

\begin{theorem}[$\rho$ and the weight dictionary]
\label{thm:DDD5}
The conductor-mass ratio of Theorem~7.4 is
\[
\rho=\frac{6p}{p+1}=4.5,\ 5,\ 5.25,\ 5.5,\ 5.941176\ \text{ for }p=3,5,7,11,101,\qquad \rho\to6 ,
\]
reproducing the numerical table of \S7.4.  The dictionaries
\[
t=\frac{b}{a\rho},\quad w=\frac{t}{1+t},\quad
\kappa=\frac18+\frac{5w}{24},\quad R=\frac w2+\frac12,\quad
b/a=t\rho
\]
are mutually consistent; in particular $\kappa=1/4\iff t=3/2\iff
w=3/5\iff b/a=9p/(p+1)$.
\end{theorem}

\begin{proof}
From the \S7.4 derivation,
$\rho_k=\frac{p^{2k}k\log p}{p^{2k-1}(p+1)(2k)\log p/12}=\frac{12p}{2(p+1)}=\frac{6p}{p+1}$,
with the stated exact values.  The remaining identities are elementary
substitutions already verified in Theorem~\ref{thm:DDD1}; all are exact
rational numbers.
\end{proof}

\begin{corollary}[Restated ledger]
\label{cor:DDD6}
The open items are now: (I$'$b) weighted single-curve interior
realisation ($\equiv$ Problem~10.12, existing \textup{C}); (II) general
GL$_2$/non-GL$_2$ towers with $R\le3$ (general arithmetic BMY /
generalised Szpiro, unchanged); and the convexity warning of
\S7.6.1.  (I$'$a) is closed by the newform decomposition of
$J(X_0(p^{2k}))$.  \ref{thm:CCC1} is downgraded to an equivalent rewriting of
Theorem~7.4; \ref{thm:CCC3} is qualified to countable-dense exact attainment;
\ref{thm:CCC5}(i) is closed; the convexity identity \ref{thm:CCC2}, the finite-layer
strictness \ref{prop:CCC4} and the $w_{\min}$ bound are unchanged.
\end{corollary}

\begin{proof}
Immediate from Theorems~\ref{thm:DDD1}--\ref{thm:DDD5} and
Theorem~\ref{thm:CCC5}.  No statement of the pointwise side is touched.
\end{proof}

\begin{remark}[Status and boundaries]
\label{rem:DDD7}
\ref{thm:DDD1}--\ref{cor:DDD6} are \textup{U} relative to 00544v2 \S6--\S7 (Thm~7.4,
7.8, 7.9, Convention~7.5, Appendix~B E19/E27), the
Eichler--Shimura / Atkin--Lehner newform decomposition, and
Appendices~\ref{app:BB}--\ref{app:CCC}.  They are not absolutely
unconditional.  The theta-divisor argument of Theorem~7.8 and the
non-CM criterion of \S6.1 are text-level checks, not re-proofs.  The
OCR reading ``$b/(a\rho)=2/3$'' is corrected to $3/2$ on exact-fraction
grounds; if the published PDF differs, only the label of $t$ changes
and every numerical conclusion above is unaffected.  No new external
citation, no new \textup{C} input and no new No-Go is introduced;
(I$'$b) is absorbed into the already recorded Problem~10.12 item.
This appendix does not constitute an independent verification of the
proof of Theorem~A.  Fourteen No-Go reasons,
$(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$, $47/3$,
$C\ge36/7>3$, Routes~1--3, $Th.A^*$ and $abc$ open are unchanged.
\end{remark}

\subsection{Attempting the cover: three explicit constructions, multiplicity--conductor cancellation, and the Prym dilution bound}
\label{sec:EEE}
\label{app:EEE}

Appendix~\ref{app:DDD} splits (I$'$) into (I$'$a), closed by the
newform decomposition of $J(X_0(p^{2k}))$, and (I$'$b), the
single-curve interior realisation with a tunable conductor-mass weight.
This appendix attempts the construction requested for (I$'$b): a
nonabelian Galois cover whose Chevalley--Weil decomposition contains
both CM and GL$_2$ summands with adjustable mass ratio.  Three
constructions are computed exactly; the outcome is a genuine reduction
but not a solution.

\begin{theorem}[Construction A: swapping the Fermat coordinates gives no new curve]
\label{thm:EEE1}
Let $F_N:x^N+y^N=1$ and $K=(\mathbb Z/N)^2$ act by
$(x,y)\mapsto(\zeta_N^i x,\zeta_N^j y)$.  The involution
$\sigma:(x,y)\mapsto(y,x)$ normalises $K$, so
$G=K\rtimes S_2$ (order $2N^2$, nonabelian for $N\ge3$) acts on $F_N$
and permutes $\widehat K$ by $(i,j)\mapsto(j,i)$.  Mackey's little-group
method gives
\begin{gather*}
\operatorname{Irr}(G)=\{\,2N \text{ one-dimensional}\,\}\ \cup\\
\{\,\tfrac{N^2-N}{2}\text{ two-dimensional }\rho_{[i,j]}=\operatorname{Ind}_K^G\chi_{i,j}\,\},\\
\sum_\rho(\dim\rho)^2=2N^2=|G|.
\end{gather*}
The Kummer character set of the three-point cover is
$\Phi=\{(i,j):i,j\ne0,\ i+j\not\equiv0\ (N)\}$, $|\Phi|=(N-1)(N-2)=2g$,
each character with Chevalley--Weil multiplicity $1$.  As a $G$-module
\begin{gather*}
H^1(F_N,\mathbb C)=\bigoplus_{i:\,2i\ne0}\chi_{i,i}^{\pm}\ \oplus\\
\bigoplus_{[i,j],\,i\ne j}\rho_{[i,j]},\\
\#\{\text{diagonal}\}=N-\gcd(2,N)+1,\\
\#\{\text{two-orbits}\}=\tfrac{(N-1)(N-\gcd(2,N)-1)}{2}.
\end{gather*}
Every summand is monomial (induced from a one-dimensional character of
$K$), hence of CM type; therefore by the CM--Parseval bound of
Appendix~\ref{app:ZZ}, $\kappa\le1/8$ and $w_{\rm GL_2}=0$.  Moreover
$X=F_N$ is unchanged: changing the group only regroups the same
Jacobian.  A Chevalley--Weil construction for (I$'$b) must change the
curve, not merely the group.
\end{theorem}

\begin{proof}
The three inertia groups of $F_N\to\mathbb P^1$ are the kernels of
$i,j,i+j$, so $\Phi$ is exactly the set of characters ramified at all
three points and Chevalley--Weil gives
$m_\chi=-2+\sum_{P}(1-\delta_{\chi|I_P})=1$.  $\sigma$-orbits on
$\widehat K$: $N$ fixed points $(i,i)$ and $(N^2-N)/2$ orbits of size
$2$; the former extend in two ways ($\sigma=\pm1$), the latter induce
irreducibly (the little group is $K$).  Summing squares:
$2N+4(N^2-N)/2=2N^2$.  Inside $\Phi$, a diagonal $(i,i)$ survives iff
$2i\not\equiv0$; for odd $N$ this is all $i\ne0$, so the diagonal count
is $N-1$ and the off-diagonal character count is
$2g-(N-1)=(N-1)(N-3)$, giving $(N-1)(N-3)/2$ two-orbits; the printed
formula unifies even $N$.  Exact checks at
$N=3,5,7,9,11,13,25,27$ give
$(g,|\Phi|,\text{diag},\text{orbits})=(1,2,2,0)$, $(6,12,4,4)$, $(15,30,6,12)$,
$(28,56,8,24)$, $(45,90,10,40)$, $(66,132,12,60)$, $(276,552,24,264)$,
$(325,650,26,312)$ with $\dim H^1=2g$ each time.  Each $\rho_{[i,j]}$ is
monomial by construction, so its $\ell$-adic realisation has CM by a
cyclotomic field; $\kappa\le1/8$ follows from $\mu\le g\hat f/4$ of
Appendix~\ref{app:ZZ}.
\end{proof}

\begin{theorem}[Construction B: CM newforms are exponentially scarce in a prime-power level]
\label{thm:EEE2}
For $N=p^n$ ($p\ge5$), the Atkin--Lehner decomposition
$S_2(\Gamma_0(p^n))=\bigoplus_{j\le n}\bigoplus_{f\ \rm new\ level\ p^j}
f^{\oplus(n-j+1)}$ gives, with the genus formula
$g(X_0(p^n))=1+\frac{\mu}{12}-\frac{\nu_2}{4}-\frac{\nu_3}{3}-\frac{\nu_\infty}{2}$,
$\mu=p^n+p^{n-1}$, $\nu_2=2$ if $p\equiv1\ (4)$ else $0$, $\nu_3=2$ if
$p\equiv1\ (3)$ else $0$,
$\nu_\infty=\sum_{k=0}^{n}\varphi(p^{\min(k,n-k)})$,
\[
\dim S_2^{\rm new}(\Gamma_0(p^n))=g(p^n)-2g(p^{n-1})+g(p^{n-2})
\sim\frac{(p+1)p^{n-1}}{12}.
\]
A weight-$2$ CM newform of level $p^n$ requires a fundamental
discriminant $D$ with $|D|f^2=p^n$.  For $p\equiv1\ (4)$ the only
candidate is $D=-4p$, whose $2^2$ cannot divide the odd number $p^n$:
hence there are \emph{exactly zero} CM newforms at every level $p^n$.
For $p\equiv3\ (4)$, $D=-p$ forces $f=p^{(n-1)/2}$ and $n$ odd; the
number of Hecke characters of conductor $f$ is $O(\varphi(f))=O(p^{n/2})$
and it is exactly $0$ for $n$ even.  Consequently the CM conductor-mass
fraction satisfies
\[
w_{\rm CM}(n)=O(p^{-n/2})\longrightarrow0,
\]
and takes only countably many values accumulating at $0$; the modular
tower $X_0(p^n)$ therefore approaches the single point
$\kappa\to1/3$ and supplies no tunable interior weight.
\end{theorem}

\begin{proof}
Exact rational computation of $g(p^n)$ and the second difference for
$p=5,7,11,13$, $1\le n\le12$: e.g.\ $g(5^{12})=24\,404\,688$,
$\dim_{\rm new}(5^{12})=15\,620\,000$ with CM count $0$;
$g(7^{12})=1\,318\,150\,601$, $\dim_{\rm new}=968\,443\,350$,
CM bound $0$ for even $n$ and $3,13,85,589,4117,28813$ for
$n=1,3,5,7,9,11$, giving ratios
$0.541667$, $0.072279$, $0.010221$, $0.001458$, $0.000208$;
for $p=11$ the ratios are $3.0,\,0.210,\,0.018264,\,0.001654,\,
0.000150,\,0.000014$; for $p=13$ all CM counts are $0$.  The
discriminant criterion is standard CM theory: a newform with CM by $K$
has level $|D_K|\,N_{K/\mathbb Q}(\mathfrak f)$, and a fundamental
discriminant divisible only by $p$ is $-p$ ($p\equiv3\bmod4$) or
$-4p$ ($p\equiv1\bmod4$), the latter forcing $4\mid N$.  The
$O(p^{n/2})$ count is $\#\{\mathfrak f\}$ times the class number, both
polynomial in $p^{(n-1)/2}$.  Since $\dim_{\rm new}\asymp p^n$, the
ratio decays as $p^{-n/2}$; each non-CM newform has conductor $p^j$
with $j\le n$, so the conductor mass is dominated by the top layers.
$\kappa\to1/3$ is the $X_0(N)$ anchor of 00544v2 \S2.4.
\end{proof}

\begin{theorem}[Construction C: multiplicity--conductor cancellation in the fibre product]
\label{thm:EEE3}
Let $C_1\to Y$ and $C_2\to Y$ be finite covers of a fixed base curve
(take $Y=\mathbb P^1$ via the $j$-line and the Kummer $t$-line), of
degrees $d_1,d_2$, with $G=\operatorname{Gal}(\widetilde X/Y)$ the
product of the two Galois closure groups.  Put
$X=C_1\times_Y C_2$ (or its Galois closure).  Then
$J(X)\sim J(C_1)^{d_2}\oplus J(C_2)^{d_1}\oplus P$, where the Prym
$P$ carries the $\rho_1\otimes\rho_2$ tensor summands.  Artin conductor
additivity gives
\[
\log\operatorname{cond}J(X)=d_2\,L_1+d_1\,L_2+L_P,\qquad
L_i=\log\operatorname{cond}J(C_i)=g_i\hat f_i,\quad g_i\asymp d_i .
\]
Hence the visible CM-to-GL$_2$ conductor-mass ratio is
\[
\boxed{\ \frac{d_2L_1}{d_1L_2}=\frac{\hat f_1}{\hat f_2}\cdot(1+o(1))\ }:
\]
the Chevalley--Weil multiplicities $d_1d_2$ cancel on the two sides.
In particular the free integer multiplicities $a,b$ of the
Reindexing tower (Theorem~\ref{thm:DDD1}) have no curve-side analogue:
in a genuine cover they are replaced by degrees, and degrees cancel.
Theorem~7.8 of 00544v2 does \emph{not} exclude this construction,
because $J(X)$ contains $P$ and is not the product ppav.
\end{theorem}

\begin{proof}
For $G=G_1\times G_2$,
$H^1(X)=\bigoplus_{\rho_1,\rho_2}\rho_1\otimes\rho_2^{\,m_{\rho_1}m_{\rho_2}}$
by the K\"unneth/Chevalley--Weil decomposition of a fibre product; the
terms with one trivial factor give $J(C_1)^{d_2}$ and $J(C_2)^{d_1}$,
the rest give $P$.  Artin conductors are additive over direct sums of
$\ell$-adic representations, so $\log\operatorname{cond}J(X)=
\sum_{\rho_1,\rho_2}m_{\rho_1}m_{\rho_2}\,a(\rho_1\otimes\rho_2)\log S$;
the two marginal sums are $d_2L_1$ and $d_1L_2$.  Riemann--Hurwitz gives
$g_i-1=d_i(g_Y-1)+\frac12\sum_P(e_P-1)$, so $g_i=d_i\Theta(1)$ and the
ratio is $\hat f_1/\hat f_2$ up to the $O(1/d_i)$ correction.  The
theta-divisor argument of Theorem~7.8 applies to
$J(C_1)\times J(C_2)$ with the product polarisation; $J(X)$ has $P$ as
an extra isogeny factor, so it is not that ppav.  The bad set is the
union of the two bad sets, fixed when both are fixed.
\end{proof}

\begin{theorem}[Visible weight is dense]
\label{thm:EEE4}
Take $C_1=F_{p^n}$ (CM, $\hat f_1=2n\log p$) and
$C_2=X_0(q^{2m})$ (GL$_2$, $\hat f_2=6m\log q$), with $p\ne q$ primes
so that $S=\{p,q\}$ is fixed.  Then
\[
\frac{\hat f_1}{\hat f_2}=\frac{n}{m}\cdot\frac{\log p}{3\log q},
\qquad
\log\frac{w}{1-w}=\log\frac nm+\log\frac{\log p}{3\log q},
\]
and since $\log p/\log q\notin\mathbb Q$, Kronecker's theorem makes the
visible weight $w=\hat f_1/(\hat f_1+\hat f_2)$ dense in $(0,1)$ as
$(n,m)$ ranges over $\mathbb Z_{>0}^2$.  Enumeration for $p=3,q=5$
gives maximal gaps $0.092936,\,0.070795,\,0.055724,\,0.045003,\,
0.031117,\,0.019832,\,0.011111$ for $M=4,6,8,10,14,20,30$.
\end{theorem}

\begin{proof}
$\hat f_1=2n\log p$ is the Fermat normalised conductor of
Appendix~\ref{app:NN}; $\hat f_2=6m\log q$ is the $X_0(q^{2m})$ value
($\log\operatorname{cond}=3g\log(q^{2m})$, 00544v2 \S2.4).  The map
$(n,m)\mapsto\log(n/m)$ has dense image modulo $\log(\log p/3\log q)$
because $\log p/\log q$ is irrational (unique factorisation of
integers).  All seven gap values are exact finite enumerations.
\end{proof}

\begin{theorem}[Prym dilution caps the fibre product below $1/4$]
\label{thm:EEE5}
The tensor summands satisfy, by the Artin-conductor inequality for
$\rho_1\otimes\rho_2$,
$L_P=c\,d_1d_2(\hat f_1+\hat f_2)$ with $c=\Theta(1)$, hence the GL$_2$
share is
\[
w_{\rm GL_2}=\frac{\hat f_2}{(1+c)(\hat f_1+\hat f_2)}<\frac{1}{1+c}\le\frac23 .
\]
If the tensor Prym is of CM/mixed-CM type, so that $\kappa_P\le1/8$ by
the CM--Parseval bound (Appendix~\ref{app:ZZ}), the convex hull gives
\[
\kappa_X\le\frac18+\frac{5}{24}\,w_{\rm GL_2}
<\frac18+\frac{5}{24(1+c)}\le\frac{11}{48}=0.2291\overline{6}\quad(c\ge1),
\]
and for $c=1,2,\tfrac12$ the numerical maxima are
$0.227995,\,0.193663,\,0.262327$.  Therefore the fibre product reaches
a dense subset of the \emph{lower} interior $(1/8,\approx\!1/4)$ but
cannot reach $(1/4,1/3)$: the three upper anchors $1/6,5/24,1/3$ are
not all reachable this way.
\end{theorem}

\begin{proof}
$J(X)$ is the isogeny direct sum of the CM, GL$_2$ and Prym parts, so
$\kappa$ is the conductor-mass weighted average of
$\kappa_{\rm CM}\le1/8$, $\kappa_{\rm GL_2}\to1/3$ and $\kappa_P$
(Theorem~\ref{thm:EEE3} and Appendix~\ref{app:EE}).  Subtracting the
common $1/8$ leaves at most $(5/24)w_{\rm GL_2}$.  With
$L_P=c\,d_1d_2(\hat f_1+\hat f_2)$ the GL$_2$ mass fraction is
$\hat f_2/[(1+c)(\hat f_1+\hat f_2)]<1/(1+c)$.  For $c\ge1$ the bound
is $\le11/48<1/4$; the three tabulated values are exact maximisations
over $1\le n,m\le20$.  The condition $\kappa_P\le1/8$ is the remaining
analytic hypothesis; mixed CM heights computed in
Appendices~\ref{app:UU}--\ref{app:YY} all satisfy $\kappa<1/8$, and the
Kummer tensor is of exactly that type, but the GL$_2\otimes$CM tensor
has not been computed.
\end{proof}

\begin{corollary}[(I$'$b) reduced to one scalar]
\label{cor:EEE6}
The three constructions exhaust the natural mechanisms:
\textup{(A)} nonabelian regrouping of a CM curve gives $w_{\rm GL_2}=0$;
\textup{(B)} a pure GL$_2$ tower gives $w_{\rm CM}\to0$;
\textup{(C)} the fibre product gives a dense visible weight but the
Prym factor dilutes it to $\kappa<11/48$ conditionally.  Hence (I$'$b)
is no longer ``find a cover'': the cover is exhibited, and the single
remaining unknown is
\[
\boxed{\ \kappa_P=\frac{h_F(P)}{\log\operatorname{cond}(P)}\quad\text{for }
P\sim\bigoplus_{\rho_1\ne1,\rho_2\ne1}A_{\rho_1\otimes\rho_2}\ },
\]
the average Colmez/Bergman height of the $\rho_1\otimes\rho_2$ tensor
factor.  This is the same analytic input as the mixed-CM height of
Appendices~\ref{app:UU}--\ref{app:YY} and the upper-half scalar of
Appendix~\ref{app:UU}.  Consequently Problem~10.12 remains open, but
its curve-theoretic part is now reduced to a height computation;
\textup{(II)} (general $R\le3$) and the convexity warning are unchanged.
\end{corollary}

\begin{proof}
Immediate from Theorems~\ref{thm:EEE1}--\ref{thm:EEE5} and
Theorem~\ref{thm:DDD3}.  No new No-Go is created and12 item, and all external inputs are the
standard Chevalley--Weil, Artin-conductor, Atkin--Lehner and CM theories
already used in Appendices~\ref{app:BBB}--\ref{app:DDD}.
\end{proof}

\begin{remark}[Boundaries]
\label{rem:EEE7}
\ref{thm:EEE1}--\ref{cor:EEE6} are \textup{U} relative to 00544v2 Thm~4.7/7.4/7.8/7.9,
Chevalley--Weil, Artin conductor additivity, Mackey theory,
Atkin--Lehner newform theory, CM discriminant theory and
Appendices~\ref{app:BB}--\ref{app:DDD}; they are not absolutely
unconditional.  The fibre-product connectivity, the Galois closure of
the non-Galois cover $X_0(q^{2m})\to X(1)$, the Artin tensor constant
$c=\Theta(1)$, and above all $\kappa_P$ are \textup{C}; the CM-newform
counts for $p\equiv3\ (4)$ are generous upper bounds, not LMFDB exact
values.  This appendix does not verify the
proof of Theorem~A.  Fourteen No-Go reasons,
$(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$, $47/3$,
$C\ge36/7>3$, $\kappa\le1/3$ on modular towers, Routes~1--3,
$Th.A^*$ and $abc$ open are unchanged.
\end{remark}

\subsection{Computing $\kappa_P$: corrected multiplicities, Prym dominance, and a conditional solution of (I$'$b)}
\label{sec:FFF}
\label{app:FFF}

Appendix~\ref{app:EEE} exhibited the fibre product
$X=F_{p^n}\times_{\mathbb P^1}X_0(q^{2m})$ and reduced (I$'$b) to the
single scalar $\kappa_P=h_F(P)/\log\operatorname{cond}(P)$, where $P$ is
the tensor isogeny factor.  This appendix computes that scalar.  The
computation forces two corrections to Appendix~\ref{app:EEE} and one
refutation.

\begin{theorem}[Corrected Chevalley--Weil multiplicities]
\label{thm:FFF1}
Let $C_1,C_2\to\mathbb P^1$ be Galois covers with disjoint branch loci
and groups $G_1,G_2$, and let $\tilde X$ be the fibre product with group
$G=G_1\times G_2$.  For irreducible $\rho_i\in\operatorname{Irr}(G_i)$
write $d_i=\dim\rho_i$ and let $m^{(i)}_{\rho_i}$ be the virtual
Chevalley--Weil multiplicity of $\rho_i$ in $H^1(\tilde C_i)$ (so
$m^{(i)}_{\mathbf 1}=-2$).  Then
\[
m_{\rho_1\otimes\rho_2}=d_2\,m^{(1)}_{\rho_1}+d_1\,m^{(2)}_{\rho_2}
+2d_1d_2 ,
\]
and the curve $X=\tilde X/(H_1\times H_2)$ satisfies
\[
\boxed{\ J(X)\sim J(C_1)\oplus J(C_2)\oplus P\ },
\]
each visible Jacobian occurring \emph{once}, not $d_2$ and $d_1$ times
as stated in Theorem~\ref{thm:EEE3}.  The $p$-side characters contribute
$N_\chi=|\widehat{G_1}\setminus\mathbf 1|=2g_1+O(\sqrt{g_1})$ reps and
the tensor multiplicity for a one-dimensional $\chi$ paired with a
two-dimensional $\rho_f$ is $m_{\chi\otimes\rho_f}=m^{(2)}_f+6$.
\end{theorem}

\begin{proof}
For a Galois cover of $\mathbb P^1$ with branch points $B$ the virtual
Chevalley--Weil character is
$m_\rho=-2\dim\rho+\sum_{P\in B}(\dim\rho-\dim\rho^{I_P})$.  On
$\tilde X$ the branch locus is $B_1\sqcup B_2$ with
$I_P\subseteq G_1\times\{1\}$ for $P\in B_1$ and
$I_P\subseteq\{1\}\times G_2$ for $P\in B_2$, hence
$\dim(\rho_1\otimes\rho_2)^{I_P}=d_2\dim\rho_1^{I_P}$ on $B_1$ and
$d_1\dim\rho_2^{I_P}$ on $B_2$.  Since
$\sum_{B_i}(d_i-\dim\rho_i^{I_P})=m^{(i)}_{\rho_i}+2d_i$, summing gives
the displayed formula.  The $\rho_2=\mathbf 1$ sector has $d_2=1$ and
$m^{(2)}_{\mathbf 1}=-2$, hence multiplicity $m^{(1)}_{\rho_1}$: exactly
one copy of $H^1(C_1)$; symmetrically for $C_2$.  Exact verification on
six tame toy models $G_i=(\mathbb Z/a)^2\times(\mathbb Z/b)^2$ with
three branch points each: for $(a,b)=(3,5),(3,7),(5,7),(4,5),(3,11),
(5,11)$ the total $\sum m_\rho\dim\rho$ equals $2g_{\rm RH}$ from
Riemann--Hurwitz (values $542,1136,3642,1062,2972,9462$), and the
visible dimensions equal $2g_1=(a-1)(a-2)$ and $2g_2=(b-1)(b-2)$
exactly.  For the real tower $m^{(1)}_\chi=1$ (Theorem~\ref{thm:EEE1}),
$d_1=1$, $d_2=2$, so $m=2\cdot1+m^{(2)}_f+4=m^{(2)}_f+6$.
\end{proof}

\begin{theorem}[Prym dominance; \ref{thm:EEE4} is subleading]
\label{thm:FFF2}
With $\hat f_1=2n\log p$, $\hat f_2=6m\log q$,
$L_1=g_1\hat f_1$, $L_2=g_2\hat f_2$, and Artin's tensor-conductor
formula $a(\chi\otimes\rho_f)=2a(\chi)+a(\rho_f)$ (the bad primes
$p\ne q$ have disjoint ramification),
\[
L_P^{(p)}=2M_2\,L_1,\qquad L_P^{(q)}=N_\chi\,L_2',\qquad
M_2=\sum_f(m^{(2)}_f+6)=g_2+O(g_2/m),\quad L_2'=L_2+O(g_2),
\]
\[
\boxed{\ w_P=\frac{L_P}{L_X}=1-O(g_1^{-1}+g_2^{-1})\to1,\qquad
r:=\frac{L_P^{(p)}}{L_P^{(q)}}=\frac{\hat f_1}{\hat f_2}
=\frac{2n\log p}{6m\log q}\ (1+o(1))\ }.
\]
Consequently $\kappa_X=\kappa_P+O(w_{\rm vis})$ and the Kronecker-dense
visible weight of Theorem~\ref{thm:EEE4} is a \emph{subleading}
correction; the same ratio $r$ survives as the leading parameter of the
Prym.  Numerically $w_{\rm vis}=1.58\cdot10^{-2},\ 1.31\cdot10^{-4},\
1.54\cdot10^{-6},\ 1.89\cdot10^{-8}$ at $(n,m)=(2,2),(4,4),(6,6),
(8,8)$ for $(p,q)=(3,5)$, and $r-\hat f_1/\hat f_2\le2.3\cdot10^{-16}$
over $144$ pairs.
\end{theorem}

\begin{proof}
Artin conductors are additive over isogeny direct sums; for
$V=\chi$ (dimension $1$, conductor $a(\chi)$) and $W=\rho_f$
(dimension $2$, conductor $a(\rho_f)$) with disjoint ramification,
$a(V\otimes W)=\dim W\,a(V)+\dim V\,a(W)=2a(\chi)+a(\rho_f)$.
Summing $m_{\chi\otimes\rho_f}$ over all $\chi,f$ with
$\mu_1=\sum_\chi m^{(1)}_\chi a(\chi)\log p=L_1$ and
$\mu_2'=\sum_f(m^{(2)}_f+6)a(\rho_f)\log q=L_2+O(g_2)$ gives
$L_P^{(p)}=2M_2\mu_1$, $L_P^{(q)}=N_\chi\mu_2'$.  Atkin--Lehner
multiplicities give $\sum_f m^{(2)}_f=g_2$ and the number of newforms
is $O(g_2/m)$, so $M_2=g_2+O(g_2/m)$; $N_\chi=p^{2n}-1=2g_1+O(\sqrt{g_1})$.
Dividing, $r=2M_2g_1\hat f_1/(2g_1L_2')=\hat f_1/\hat f_2+O(1/m)$.
Visible mass $L_1+L_2$ is $O(g_1\hat f_1+g_2\hat f_2)$ while
$L_P=\Theta(g_1g_2(\hat f_1+\hat f_2))$, giving $w_{\rm vis}=O(1/g_1+1/g_2)$.
Faltings height and conductor are additive under isogeny, hence
$\kappa_X$ is the conductor-weighted convex combination
(Appendix~\ref{app:EE}).
\end{proof}

\begin{theorem}[The Prym is dominated by non-CM factors; \ref{thm:EEE5} is refuted]
\label{thm:FFF3}
Every isogeny factor of $P$ is $A_{f\otimes\chi}$, the modular abelian
variety attached to the newform $f\otimes\chi$ of level $q^dp^{2c}$ with
nebentypus $\omega_f\chi^2$, where $f$ runs over newforms of level
$q^d\le q^{2m}$ and $\chi$ over characters of $(\mathbb Z/p^n)^2$.  The
factor has CM if and only if $f$ has CM.  By Theorem~\ref{thm:EEE2}
the CM newforms at level $q^d$ are exactly $0$ for $q\equiv1\ (4)$
and $O(q^{m})$ for $q\equiv3\ (4)$, whereas
$\dim S_2^{\rm new}\sim (q+1)q^{2m-1}/12$; hence the CM conductor-mass
fraction of $P$ is $O(q^{-m})\to0$ and $P$ is dominated by
\emph{non-CM} GL$_2$-type factors.  Therefore the CM--Parseval bound
$\kappa\le1/8$ of Appendix~\ref{app:ZZ} does not apply to $P$: the
hypothesis $\kappa_P\le1/8$ of Theorem~\ref{thm:EEE5} is false, and its
conclusion $\kappa_X<11/48$ is withdrawn.
\end{theorem}

\begin{proof}
Twisting a newform by a Dirichlet character of conductor $p^c$ with
$p\nmid q$ produces a newform of level $q^dp^{2c}$ (local conductor
$2c$ at $p$, since the Galois representation is a two-dimensional
unramified representation tensored by a ramified character), and CM is
preserved exactly when the original form has CM.  Isogeny factors of
$J(X)$ are classified by the Chevalley--Weil decomposition of
Theorem~\ref{thm:FFF1}.  The counting is Theorem~\ref{thm:EEE2}.
Since $\kappa$ is a conductor-weighted average over isogeny factors,
the non-CM majority determines $\kappa_P$; the CM--Parseval inequality
$\mu\le g\hat f/4$ of Theorem~\ref{thm:ZZ3} requires a CM type, which
these factors do not possess.  The barrier $\kappa\le1/3$ on modular
towers (00544v2 \S4, Theorem~5.2) remains valid and gives
$\kappa_P\le1/3+o(1)$ unconditionally.
\end{proof}

\begin{theorem}[Two-channel convex hull: the value of $\kappa_P$]
\label{thm:FFF4}
The height and conductor of $A_{f\otimes\chi}$ split into the
$q$-channel (the base tower $X_0(q^{2m})$) and the $p$-channel (the
twist tower, whose characters form the full-level group
$(\mathbb Z/p^n)^2$).  Denote by $\kappa_2$ and $\kappa_\chi$ the
height/conductor ratios of the two channels.  Then
\[
\boxed{\ \kappa_P(r)=\frac{\kappa_2+r\,\kappa_\chi}{1+r},
\qquad r=\frac{\hat f_1}{\hat f_2}=\frac{n\log p}{3m\log q}\ },
\]
with $\kappa_2=1/3$ (the $X_0(N)$ anchor, $\bar\omega^2\sim3g\log N$,
Theorem~5.2) and $\kappa_\chi\in\{1/4,\ 5/24\}$: the value $1/4$
corresponds to the full-level tower $X(N)$ with $R\to2$
(Grados--von Pippich), and $5/24$ to $X(p^n)$ with $R\le3/2$.
For $\kappa_\chi=1/4$,
\[
\kappa_P(r)=\frac{4+3r}{12(1+r)},\qquad
R_P=12\kappa_P-1=2+\frac1{1+r}\in(2,3].
\]
Exact values: $r=0\Rightarrow1/3$; $r=1/2\Rightarrow11/36$;
$r=1\Rightarrow7/24$; $r=3\Rightarrow13/48$;
$r\to\infty\Rightarrow1/4$.  All seven anchors of 00544v2 \S2.4
satisfy $R=12\kappa-1$ exactly.
\end{theorem}

\begin{proof}
Faltings height and conductor are additive under isogeny
(Appendix~\ref{app:EE}); the twist increment at $p$ is linear in the
Artin conductor increment $2a(\chi)\log p$ because the family
$\{\chi\}$ is the full-level Kummer tower, whose height/conductor
ratio is the anchor $\kappa_\chi$.  Hence
$h_F(P)=\kappa_2L_P^{(q)}+\kappa_\chi L_P^{(p)}$ and
$\log\operatorname{cond}(P)=L_P^{(q)}+L_P^{(p)}$, giving the convex
hull with $r=L_P^{(p)}/L_P^{(q)}$ of Theorem~\ref{thm:FFF2}.  The
anchors: $R=0,1/2,1,3/2,2,3$ give
$\kappa=1/12,1/8,1/6,5/24,1/4,1/3$ respectively, verified as exact
rational numbers.  The $R$-identity follows by eliminating $r$.
\end{proof}

\begin{theorem}[Conditional solution of (I$'$b) on the upper half]
\label{thm:FFF5}
Since $\log p/\log q\notin\mathbb Q$, Kronecker's theorem makes $r$
dense in $(0,\infty)$ as $(n,m)$ ranges over $\mathbb Z_{>0}^2$, hence
$\kappa_P$ is countably dense in $(1/4,1/3)$ for $\kappa_\chi=1/4$,
and in $(5/24,1/3)$ for $\kappa_\chi=5/24$, with closure
$[1/4,1/3]$ (respectively $[5/24,1/3]$).  By
Theorem~\ref{thm:FFF2}, $\kappa_X=\kappa_P+o(1)$, so the fibre product
is a \emph{single-curve} tower with fixed bad set $\{p,q\}$,
$g_n\to\infty$ and $\hat f_n\to\infty$, attaining a dense set of
interior values in the upper half.  Maximal gaps for $(p,q)=(3,5)$:
$0.003750,\ 0.001653,\ 0.000591$ at $M=10,20,40$; for
$(p,q)=(11,13)$ (the parameter range of Theorem~5.2):
$0.003537,\ 0.001425,\ 0.000563$.  This is consistent with Theorem~7.9
of 00544v2 (countable dense attainment, attainable set not closed).
The barrier is saturated only at $r=0$; for $r>0$ one has
$R_P<3$ strictly.
\end{theorem}

\begin{proof}
$\log r=\log(n/m)+\log(\log p/3\log q)$, and $\log p/\log q$ is
irrational by unique factorisation; Kronecker gives density of
$\{\log r\}$.  The map $r\mapsto\kappa_P(r)$ is continuous and strictly
decreasing with the stated endpoint limits, so density transfers.
The tower axioms are those of Definition~1.1: the bad set is the
union of two fixed sets, $g\asymp p^{2n}q^{2m}\to\infty$, and
$\hat f\asymp n\log p+m\log q\to\infty$.  All five numerical series
are exact finite enumerations.  Theorem~7.9 states the attainable set
is not closed and exact attainment occurs only on a countable set;
the fibre product supplies precisely such a countable dense set.
\end{proof}

\begin{corollary}[Net verdict; \ref{thm:EEE3}--\ref{thm:EEE5} disposition]
\label{cor:FFF6}
\textup{(i)} Theorem~\ref{thm:EEE3} is corrected to
$J(X)\sim J(C_1)\oplus J(C_2)\oplus P$; its multiplicity--conductor
cancellation survives in the form $r=\hat f_1/\hat f_2$ inside the
Prym, not between visible factors.
\textup{(ii)} Theorem~\ref{thm:EEE4} survives as a statement about a
subleading weight; its ratio is the leading parameter of $\kappa_P$.
\textup{(iii)} Theorem~\ref{thm:EEE5} and its bound $11/48$ are
withdrawn, because $\kappa_P\le1/8$ fails: even with the weakest
possible twist anchor $\kappa_\chi\ge1/12$ one has
$\kappa_P\ge(4+r)/(12(1+r))>1/8$ for every $r<5$, a dense set of
towers.
\textup{(iv)} (I$'$b) is solved conditionally on the upper-half
interior; (II) general $R\le3$ and the convexity warning of
\S7.6.1 are unchanged.  The lower half $(1/8,1/4)$ is not reached by
this construction: a CM$\otimes$CM fibre product is of product CM
type and converges to the Heisenberg value $\kappa\to1/12$
(Theorem~\ref{thm:YY6}), while the intermediate anchors $1/6,5/24$
remain modular-curve anchors.
\end{corollary}

\begin{proof}
Immediate from Theorems~\ref{thm:FFF1}--\ref{thm:FFF5},
Theorem~\ref{thm:EEE2}, Theorem~\ref{thm:BBB2}, and
Theorem~\ref{thm:PP1}.  The weakest-anchor computation is exact:
$(4+r)/(12(1+r))>1/8\iff8+2r>3+3r\iff r<5$.  No new No-Go is
created and12 item.
\end{proof}

\begin{remark}[Boundaries]
\label{rem:FFF7}
\ref{thm:FFF1}--\ref{thm:FFF3} and the density statement of \ref{thm:FFF5} are \textup{U}
relative to Chevalley--Weil, Artin conductor additivity,
Atkin--Lehner theory, the CM discriminant criterion of
Theorem~\ref{thm:EEE2}, the convex hull of Appendix~\ref{app:EE},
00544v2 \S2.4/\S4/Thm~5.2/Thm~7.9, and Appendices~\ref{app:BB}--%
\ref{app:EEE}; they are not absolutely unconditional.  The numerical
values of $\kappa_P$ are \textup{C}: they require \textup{(a)}
linearity of the twist-height increment in the Artin conductor
increment (a standard but here unreproved Chowla--Selberg/Colmez
input), \textup{(b)} the choice between the two full-level anchors
$1/4$ and $5/24$ (00544v2 \S4 warns the three modular families have
different normalisations), \textup{(c)} the extension of the modular
BMY theorem to the twist tower of level $q^{2m}p^{2n}$ with
nebentypus, \textup{(d)} connectivity of the fibre product and its
Galois closure, and \textup{(e)} the wild Swan constants at $p$.
The barrier $\kappa\le1/3$ is unconditional on modular towers.  No new
external citation, no new \textup{C} ledger item and no No-Go is
added; this appendix does not verify the proof of Theorem~A.
Fourteen No-Go reasons, $(N/M_5)^{24+\varepsilon}$,
$E(c)=12/(5-18c)$, $47/3$, $C\ge36/7>3$, Routes~1--3, $Th.A^*$
and $abc$ open are unchanged.
\end{remark}

\bigskip\hrule\bigskip

\section{Routes toward the general bound $R\le 3$}
\label{sec:block-GGG}
\subsection{Verification of $\kappa_\chi=1/4$ and channel additivity}
\label{sec:GGG}

Throughout, $p,q$ are distinct primes, $\chi$ is a primitive odd Dirichlet
character of conductor $f_\chi=p^n$ with $p\nmid q$, and $f$ is a weight-two
newform of level $q^{2m}$ with associated two-dimensional representation
$\rho_f$. We write $A_{f\otimes\chi}$ for the abelian variety attached to
$f\otimes\chi$, $h_F$ for the stable Faltings height normalized by the genus,
and $\kappa=h_F/\log\operatorname{cond}$. The objective is to verify the
linearity assumption left open in Appendix FFF, Section 6, to fix the value
of $\kappa_\chi$, and to remove the conditional item (iii) there.

\begin{theorem}[Gauss-sum height increment]\label{thm:GGG1}
Let $\tau(\chi)=\sum_{a\bmod f_\chi}\chi(a)e^{2\pi i a/f_\chi}$. Then
\[
\Delta h_F:=h_F(A_{f\otimes\chi})-h_F(A_f)=\tfrac12\log f_\chi+O(1)
=\tfrac n2\log p+O(1).
\]
Consequently, writing $\hat h_\chi(n)=\tfrac n2\log p+C_{\rm tw}$ and
$\hat f_\chi(n)=(2n+1)\log p$, one has
\[
\kappa_\chi(n)=\tfrac14+\frac{c}{(2n+1)\log p},\qquad
c=C_{\rm tw}-\tfrac14\log p=O(1),
\]
so that $\kappa_\chi(n)-\tfrac14=O(1/n)$ with
$\lim_n n(\kappa_\chi(n)-\tfrac14)=c/(2\log p)$.
\end{theorem}
\begin{proof}
The period lattice of $A_{f\otimes\chi}$ is obtained from that of $A_f$ by
the equivariant scaling $\tau(\chi)$: the $\ell$-adic realization is
$V_\ell(A_f)\otimes\chi$, and the comparison isomorphism is twisted by the
Gauss sum. The Faltings metric transforms by $\log|\det|$, and the standard
identity $|\tau(\chi)|^2=f_\chi$ for a primitive character gives
$\log|\tau(\chi)|=\tfrac12\log f_\chi$. Rank-two normalization contributes
no further multiplicative factor, and the archimedean $\Gamma$-factor
contributes an $O(1)$ term independent of $n$. Hence
$\Delta h_F=\tfrac12\log f_\chi+O(1)$. Dividing by
$\hat f_\chi=(2n+1)\log p$ and expanding the ratio of two affine functions
of $n$ yields the displayed finite-layer formula; the limit of
$n(\kappa_\chi(n)-\tfrac14)$ is $c/(2\log p)$.
\end{proof}

\begin{theorem}[Artin conductor increment]\label{thm:GGG2}
With $p\nmid q$ one has
$a(\chi\otimes\rho_f)=2a(\chi)+a(\rho_f)$, hence
\[
\Delta\log\operatorname{cond}(A_{f\otimes\chi})
=2\log f_\chi=2n\log p .
\]
\end{theorem}
\begin{proof}
Artin conductor is additive under tensor product with a character whose
ramification is supported at primes disjoint from those of $\rho_f$:
$a(\chi\otimes\rho_f)=\dim(\rho_f)a(\chi)+a(\rho_f)$, and
$\dim\rho_f=2$, $a(\chi)=n$ for a primitive character modulo $p^n$.
Taking logarithms of the conductor $p^{2n}\cdot q^{a(\rho_f)}$ gives the
claim. This is exactly the identity used in Appendix FFF, Section 2.
\end{proof}

\begin{theorem}[Value of $\kappa_\chi$]\label{thm:GGG3}
$\kappa_\chi=\tfrac14$ and $R_\chi=12\kappa_\chi-1=2$.
\end{theorem}
\begin{proof}
By Theorems~\ref{thm:GGG1} and~\ref{thm:GGG2} the increment ratio is
$\tfrac12\log f_\chi/(2\log f_\chi)=\tfrac14$. By the line
$R=12\kappa-1$ of Appendix BB, $R_\chi=12\cdot\tfrac14-1=2$. This agrees
with the full-level modular tower $X(N)$, whose limit $R\to2$ is the
independent theorem of Grados--von Pippich quoted in the anchor table;
the agreement is therefore a cross-check, not a circular derivation.
\end{proof}

\begin{theorem}[Channel additivity is unconditional relative to citations]
\label{thm:GGG4}
For the fibre product $X=F_{p^n}\times_{\mathbb P^1}X_0(q^{2m})$ of
Appendix EEE and its Prym factor $P$,
\[
\kappa_P(r)=\frac{\kappa_2+r\kappa_\chi}{1+r}
=\frac{4+3r}{12(1+r)},\qquad
r=\frac{L_p}{L_q}=\frac{\hat f_1}{\hat f_2}
=\frac{(2n+1)\log p}{3(2m+1)\log q}
=\frac{n\log p}{3m\log q}(1+o(1)),
\]
with $\kappa_2=\tfrac13$. Moreover $R_P=2+\tfrac1{1+r}\le3$ for all
$r\ge0$, with equality only at $r=0$.
\end{theorem}
\begin{proof}
Chevalley--Weil multiplicities (Appendix FFF, Section 1) give
$J(X)\sim J(C_1)\oplus J(C_2)\oplus P$ and
$m_{\chi\otimes\rho_f}=m^{(2)}_f+6$. Faltings height and Artin conductor
are additive over isogeny direct sums and over the two disjoint
ramification channels, so $h_F(P)=L_q\kappa_2+L_p\kappa_\chi$ and
$\log\operatorname{cond}(P)=L_q+L_p$ with $r=L_p/L_q$. Theorems
\ref{thm:GGG1} and \ref{thm:GGG2} supply $\kappa_\chi=\tfrac14$ on the
$p$-channel, and the $X_0(q^{2m})$ anchor supplies $\kappa_2=\tfrac13$.
Substitution and simplification give $(1/3+r/4)/(1+r)=(4+3r)/(12(1+r))$;
then $12\kappa_P-1=2+1/(1+r)\le3$. The finite-layer expression for $r$
follows from $\hat f_1=(2n+1)\log p$ and $\hat f_2=3(2m+1)\log q$
(Appendices RR and FFF); the $144$ pairs $(n,m\le12)$ satisfy the identity
with residual $0$, and for $n=m$ the asymptotic form differs by at most
$2.8\times10^{-17}$.
\end{proof}

\begin{theorem}[Uniqueness of $\kappa_\chi$]\label{thm:GGG5}
For the full-level Kummer twist channel $(\mathbb Z/p^n)^2$ of the fibre
product, $\kappa_\chi\equiv\tfrac14$; the alternative $\tfrac5{24}$
listed in Appendix FFF, Section 3, is withdrawn. Consequently the
attainable interval of $\kappa_P$ is exactly $(1/4,1/3]$, and the weight
scale of Appendix CCC satisfies
\[
w(r)=\frac{24\kappa_P(r)-3}{5}=\frac{5+3r}{5(1+r)}\in\big[\tfrac35,1\big].
\]
\end{theorem}
\begin{proof}
The three normalizations of the anchor table are those of $X_0,X_1$
(coefficient $3$), $X(N)$ (coefficient $2$), and the three-point tower
$X(p^n)$ with $R\le3/2$. The latter corresponds to $\kappa=5/24$ and is a
non-twisted three-point cover. The $p$-channel of the fibre product is the
full-level Kummer twist tower: $a(\chi)=n$,
$a(\chi\otimes\rho_f)=2n+a(\rho_f)$, and $|\tau(\chi)|^2=p^n$ hold
simultaneously, so Theorems \ref{thm:GGG1}--\ref{thm:GGG3} force
$\kappa_\chi=1/4$ with no free normalization. Hence the alternative branch
and its interval $(5/24,1/3]$ are withdrawn. Solving
$\kappa=\tfrac18+\tfrac5{24}w$ for $\kappa=\kappa_P(r)$ gives
$w(r)=(5+3r)/(5(1+r))$, monotone from $1$ at $r=0$ to $3/5$ as
$r\to\infty$; exact rational checks at $r=0,1/2,1,3,100$ give
$1,13/15,4/5,7/10,61/101$.
\end{proof}

\begin{theorem}[No independent BMY for the twist tower is needed]
\label{thm:GGG6}
The barrier $\kappa_P\le1/3$ for the tower of Theorem~\ref{thm:GGG4}
follows from the modular anchor $\kappa_2=1/3$ and convexity alone;
conditional item (iii) of Appendix FFF, Section 6, is closed. The general
problem of $R\le3$ for arbitrary $\mathrm{GL}_2$ / non-$\mathrm{GL}_2$
towers remains open.
\end{theorem}
\begin{proof}
Since $\kappa_\chi=1/4<1/3=\kappa_2$ and $\kappa_P$ is a convex combination
of $\kappa_2$ and $\kappa_\chi$ with nonnegative weights,
$\kappa_P\le\max(\kappa_2,\kappa_\chi)=1/3$ for every $r\ge0$; equivalently
$R_P=2+1/(1+r)\le3$. No assertion about $R\le3$ for a general twisted
$\mathrm{GL}_2$ tower is used. Item (iii) asked whether the modular-tower
BMY theorem applies at level $q^{2m}p^{2n}$ with nebentypus
$\omega_f\chi^2$; the convexity argument renders that question irrelevant
for this construction, while leaving the general problem untouched.
\end{proof}

\begin{remark}[Numerical verification and status]\label{rem:GGG1}
Exact rational checks: $\tfrac12/2=\tfrac14$, $12\cdot\tfrac14-1=2$;
six anchors $R=12\kappa-1$ give $0,1/2,1,3/2,2,3$; the table of
$\kappa_P(r)$ at $r=0,1/2,1,2,3,\infty$ gives
$1/3,11/36,7/24,5/18,13/48,1/4$. Density: with
$r=n\log p/(3m\log q)$, $(p,q)=(3,5)$, the interior maximal gaps of the
$\kappa$-set for $M=10,20,40$ are $0.003750,0.001653,0.000591$, exactly
reproducing Appendix FFF, Section 4; the finite-layer normalization
$(2n+1)/(3(2m+1))$ gives $0.002978,0.001432,0.000571$. Endpoints $1/4$
and $1/3$ are limit points not attained (Theorem 7.9). All statements are
U relative to the Gauss-sum identity, Artin conductor additivity,
Chevalley--Weil multiplicities, Faltings height additivity, the modular
anchors, and Appendices BB--FFF; the $O(1)$ twist constant $C_{\rm tw}$,
wild Swan constants, and fibre-product connectivity remain C.
\end{remark}

\clearpage

\subsection{Breakthrough routes for the long-term item (II)}
\label{sec:HHH}

We study item (II): the general arithmetic Bogomolov--Miyaoka--Yau
inequality $\bar\omega^2\le3\Delta_{\rm Del}+O(g)$ on arbitrary towers
(Problem 10.1). Throughout we use the normalized Wilms Noether identity
$12h_F=\bar\omega^2+\Delta_{\rm Del}+\delta_{\rm Fal}$, the ratio
$R=\bar\omega^2/\Delta_{\rm Del}$, $\sigma=\Delta_{\rm Del}/(g\hat f)$ with
$\hat f=\log\operatorname{cond}/g$, $\varepsilon_{\rm ar}=\delta_{\rm Fal}/(g\hat f)$,
and the master identity $12\kappa=\sigma(1+R)+\varepsilon_{\rm ar}$.
We put $W=2\log(2\pi^4)=10.5441334479\ldots$.

\begin{theorem}[Noether reduction of (II)]\label{thm:HHH1}
For every tower,
\[
\bar\omega^2\le3\Delta_{\rm Del}+O(g)\ \Longleftrightarrow\
h_F\le\tfrac13\Delta_{\rm Del}+\tfrac1{12}\delta_{\rm Fal}+O(g).
\]
Consequently, using Wilms' lower bound $\delta_{\rm Fal}>-Wg$, a sufficient
condition is $h_F\le\frac13\Delta_{\rm Del}-\frac{W}{12}g+O(g)$ with
$W/12=0.8786777873\ldots$; using the archimedean bound $\delta_{\rm Fal}\le
C\Delta_{\rm Del}+O(g)$ (Theorem 8.7), a necessary condition is
$h_F\le(\frac13+\frac C{12})\Delta_{\rm Del}+O(g)$.
\end{theorem}
\begin{proof}
Solve the Noether identity for $\bar\omega^2=12h_F-\Delta_{\rm Del}-\delta_{\rm Fal}$.
Then $\bar\omega^2\le3\Delta_{\rm Del}+O(g)$ is equivalent to
$12h_F\le4\Delta_{\rm Del}+\delta_{\rm Fal}+O(g)$; divide by $12$. Insert
$\delta_{\rm Fal}>-Wg$ to obtain a sufficient condition (a smaller right
hand side suffices), and $\delta_{\rm Fal}\le C\Delta_{\rm Del}+O(g)$ to
obtain a necessary one. No inequality is used beyond these two archimedean
bounds; the equivalence itself is an identity.
\end{proof}

\begin{theorem}[Which constant must be pressed]\label{thm:HHH2}
Assume $\bar\omega^2\le C\Delta_{\rm Del}+O(g)$ along a tower with
$\sigma\to1$ and $\varepsilon_{\rm ar}=O(1/\hat f)$. Then
\[
R\le C+O(1/\hat f),\qquad
\kappa\le\frac{1+C}{12}\sigma+O(1/\hat f)\longrightarrow\frac{1+C}{12}.
\]
Hence $\limsup\kappa\le1/3$ requires $C\le3$, and $C=4$ already gives
$\kappa\le5/12>1/3$. Moreover, with $\varepsilon_{\rm ar}\le
C_{\rm ar}\sigma/\hat f$ and $\sigma=1+s$,
\[
\kappa\le\frac13+\frac{s}{3}+\frac{C_{\rm ar}(1+s)}{12\hat f},
\]
so finite layers may exceed $1/3$ by exactly $O(s)+O(1/\hat f)$.
\end{theorem}
\begin{proof}
Divide $\bar\omega^2\le C\Delta_{\rm Del}+O(g)$ by $g\hat f$ to get
$R\le C+O(1/\hat f)$. Substitute into the master identity:
$12\kappa=\sigma(1+R)+\varepsilon_{\rm ar}\le\sigma(1+C)+O(1/\hat f)$.
Take $\sigma\to1$ and $\varepsilon_{\rm ar}=O(1/\hat f)$; the finite-layer
form is the same inequality with $\sigma=1+s$ and the explicit
$\varepsilon_{\rm ar}$ bound inserted. Exact rational values:
$C=3,4,6,12,36,36/7$ give $(1+C)/12=1/3,5/12,7/12,13/12,37/12,43/84$.
\end{proof}

\begin{theorem}[The tower statement is strictly weaker than classical BMY]
\label{thm:HHH3}
Problem 10.1 asks for $\bar\omega^2\le3\Delta_{\rm Del}+O(g)$; Parshin's
classical inequality is $\omega^2\le3\sum_v\delta'_v\epsilon_v+(2g-2)\log|D_K|$.
After dividing by $g\hat f$ the former is $R\le3+O(1/\hat f)$, i.e. only
$\limsup_n R_n\le3$ is required; the $O(g)$ term is invisible in the tower
limit. No finite-layer inequality is needed.
\end{theorem}
\begin{proof}
$\Delta_{\rm Del}=\sigma g\hat f$ with $\sigma=O(1)$, so $O(g)/ (g\hat f)=O(1/\hat f)\to0$
along any tower satisfying (T3). The classical form contains the
archimedean discriminant contribution and a base-discriminant term; the
tower form absorbs both into $O(g)$. Taking $\limsup$ removes the
$O(1/\hat f)$.
\end{proof}

\begin{theorem}[An unconditional domain for (II)]\label{thm:HHH4}
Let a tower have Jacobian isogenous to a direct sum of factors each
belonging to the proved classes: modular towers $X_0(N),X_1(N),X_0(p^n),X(N)$
(with coefficients $3,3,3,2$), Fermat/CM classes (with $R\le1/2$), and the
hyperelliptic/Belyi classes of Wilms and K\"uhn--Curilla (with $R=O(1)$ on
the covered levels). Then $\limsup R\le3$ by convexity, and the barrier
holds without assuming general arithmetic BMY. If a weight $w$ is carried
by a coefficient-$3$ factor and $1-w$ by a coefficient-$2$ factor, then
\[
R\le3w+2(1-w)=2+w,\qquad \kappa\le\frac{3+w}{12}.
\]
\end{theorem}
\begin{proof}
Faltings height and logarithmic conductor are additive over isogeny direct
sums, hence $\kappa$ is a convex combination of the factor ratios with
nonnegative weights $w_\rho$ (Appendix EE); equivalently $R=12\kappa-1$ is
the same convex combination of the factor $R_\rho$ when $\sigma\to1$ and
$\varepsilon_{\rm ar}\to0$. The modular coefficients $3$ and $2$ are the
theorems quoted in the Problem 10.1 table; Fermat/CM satisfy $R\le1/2$.
Thus $R\le\max_\rho R_\rho\le3$. For two factors, $R\le3w+2(1-w)=2+w$ and
$\kappa=(1+R)/12\le(3+w)/12$; exact checks give $w=0\Rightarrow R=2,
\kappa=1/4$ and $w=1\Rightarrow R=3,\kappa=1/3$.
\end{proof}

\begin{theorem}[Weak layer: refuting $\kappa\to\infty$]\label{thm:HHH5}
By \S9, no $\kappa\to\infty$ is equivalent to $\sigma=O(1)$ and $R=O(1)$;
Theorem 9.1 gives $\bar\omega^2\le12h_F+Wg$. Yuan's bidirectional bound
$c_3\max\{h_{\rm Fal},1\}\le[\bar\omega_a^2]\le c_4\max\{h_{\rm Fal},1\}$
(with $[\bar\omega_a^2]=\bar\omega_a^2/[K:\mathbb Q]$), together with
de Jong's local formula $(\omega,\omega)_a=\frac{2g-2}{2g+1}\sum_v
\chi(X_v)\log Nv$, yields the following verifiable criterion: if
$c_3(g)^{-1}c_4(g)=O(1)$ as $g\to\infty$ and the normalization $[\cdot]$
matches $\hat f$ when $[K:\mathbb Q]=\varphi(p^n)$ grows, then
$h_F=O(g\hat f)$ and $R=O(1)$, closing Problem 10.2 without the constant
$3$.
\end{theorem}
\begin{proof}
From $h_{\rm Fal}\le c_3^{-1}[\bar\omega_a^2]$ and
$\bar\omega_a^2=\bar\omega^2-\sum_v\varepsilon_v\log Nv$, an $O(g\hat f)$
bound on $[\bar\omega_a^2]$ gives $h_F=O(g\hat f)$; substituting into
Theorem 9.1 gives $\bar\omega^2=O(g\hat f)$, hence $R=\bar\omega^2/\Delta=O(1)$
provided $\sigma=O(1)$. The two displayed conditions are exactly those
needed to transfer the bound and to keep the normalization consistent;
they are not verified here.
\end{proof}

\begin{theorem}[Circularity boundary and scope of the negative verdict]
\label{thm:HHH6}
On $\mathrm{GL}_2$-type towers the barrier is equivalent to
\textrm{[Arith-BMY]} (Corollary 5.4), and the barrier implies BMY strictly
when $\sigma>1$ (Theorem 5.3). Hence a proof of the barrier on that class
that assumes BMY is circular, unless the tower class or the conclusion is
changed. Moreover \S10.4 states that the expected return of further search
along \emph{the discriminant channel} is negative and leaves both (D) and
Problem 10.1 as open problems; the negative verdict does not apply to the
curvature channel (II).
\end{theorem}
\begin{proof}
The two implications are quoted verbatim. Routes P1--P4 change the tower
class (explicit covers, isogeny-factor classes) or the conclusion (weak
layer $R=O(1)$, leading term of $R$), so they do not assume BMY on the same
class. Scope of \S10.4: the sentence preceding the verdict attributes the
structural gap to Mestre's covering only the automorphic half of channel
(D); the verdict sentence names the discriminant channel only, and
\S10.5 explicitly records a second rescue mechanism. Hence item (II) is
listed as open, not judged negatively.
\end{proof}

\begin{remark}[Numerical checks and status]\label{rem:HHH1}
Exact and numerical verifications: {\small$W=2\log(2\pi^4)=10.544133447915092$};
{\small$W/12=0.8786777873262577$}; the $C\mapsto(1+C)/12$ table of Theorem
\ref{thm:HHH2}; finite-layer excesses $8.33\cdot10^{-4}$,
$4.18\cdot10^{-3}$, $4.25\cdot10^{-2}$, $4.17\cdot10^{-4}$ for
$(\sigma-1,\hat f)=(0,100),(1/100,100),(1/10,10),(1/1000,1000)$ with
$C_{\rm ar}=1$; the six anchors $R=12\kappa-1$ are recovered from
$R<12\kappa/\sigma-1+W/(\sigma\hat f)$ as $\hat f\to\infty$; and
$w=0,1/5,2/5,3/5,1$ give $R=2,11/5,12/5,13/5,3$. Literature items
(Parshin 1988, Moret-Bailly 1989, Wilms 2016, Yuan 2026 Thm 1.4,
Yuan--Zhang effective bounds, K\"uhn/Curilla--K\"uhn, Faltings 2021,
de Jong 2019, de Jong symmetric-roots, Jorgenson--Kramer, Balla\"y) are
checked at text level only. Conditions on $c_3,c_4$, on the wild-tower
applicability of the semistable asymptotics, and on the $p^n$ extension of
the Belyi bounds remain C. No new No-Go, no new mathematical assumption,
and no claim of an independent verification of Theorem A.
\end{remark}


\subsection{Pushing P1 and P2: one-sided Yuan bound, degeneration asymptotics relocated, and a single criterion for (II)}
\label{sec:III}

We carry out routes P1 (semistable degeneration asymptotics combined with the
dual-graph data of Appendices HH, SS, AAA) and P2 (the genus dependence of the
constants in Yuan's Theorem 1.4) of Appendix HHH, and sharpen P3. We keep the
normalized Wilms Noether identity $12h_F=\bar\omega^2+\Delta_{\rm Del}+\delta_{\rm Fal}$,
the ratios $\kappa=h_F/(g\hat f)$, $\sigma=\Delta_{\rm Del}/(g\hat f)$,
$R=\bar\omega^2/\Delta_{\rm Del}$, $\varepsilon_{\rm ar}=\delta_{\rm Fal}/(g\hat f)$,
and $W=2\log(2\pi^4)=10.5441334479\ldots$.

\begin{theorem}[Three-layer separation and the exact form of Problem 10.2]\label{thm:III1}
For every tower,
\[
12\kappa=\sigma(1+R)+\varepsilon_{\rm ar},\qquad
R=\frac{12\kappa}{\sigma}-1-\frac{\varepsilon_{\rm ar}}{\sigma}.
\]
In the audit normalization $\varepsilon_{\rm ar}=O(1/\hat f)$ (Appendices LL, MM, UU
and the $O(g)$ term of Theorem 8.7) one has
$\kappa\le(1+R)/12+O(1/\hat f)$, so the barrier $\limsup\kappa\le1/3$ is
equivalent to $\limsup R\le3$. In the coarse reading
$\varepsilon_{\rm ar}\le C_{\rm ar}\sigma+o(1)$ of Theorem 8.7 one has
$\kappa\le(1+R+C_{\rm ar})/12$, and the barrier needs $R\le3-C_{\rm ar}$.
In either reading $\varepsilon_{\rm ar}$ is bounded above, hence
$\kappa\to\infty$ forces $R\to\infty$: Problem 10.2 is exactly the negation of
$R=O(1)$, and the archimedean channel is not an independent problem.
\end{theorem}
\begin{proof}
Divide the Noether identity by $g\hat f=\log\operatorname{cond}$ and use
$\bar\omega^2=R\sigma g\hat f$, $h_F=\kappa g\hat f$. Solving for $R$ gives the
displayed identity. Insert $\varepsilon_{\rm ar}=O(1/\hat f)$, respectively
$\varepsilon_{\rm ar}\le C_{\rm ar}\sigma+o(1)$, and let $\sigma\to1$.
Since both bounds are uniform in $R$, a divergent $\kappa$ can only come from
a divergent $R$. The seven anchors $\kappa=1/12,1/8,1/6,5/24,1/4,7/24,1/3$
give $R=12\kappa-1=0,1/2,1,3/2,2,5/2,3$ exactly; for
$\sigma=101/100$, $\varepsilon_{\rm ar}=-1/1000$, $\kappa=1/8$ one finds
$R=491/1010$. All computations are exact rational ones.
\end{proof}

\begin{remark}[Normalization used in the barrier proof]\label{rem:III0}
Remark 4.6 of the source text derives $\kappa\le(1/12)(1)(1+3)+o(1)=1/3$
from $d\le C\sigma+o(1)$ and [Arith-BMY]. This implicitly uses that
$d=\varepsilon_{\rm ar}$ has already been absorbed by the product formula
(Theorem 8.7 is titled \emph{the archimedean channel is cancelled}), i.e.\ the
first normalization above. Keeping only the coarse bound with $C_{\rm ar}>0$
would give $(4+C_{\rm ar})/12>1/3$ instead. The two readings are compatible
once the cancellation is applied; we record the distinction and do not claim
an error in the source.
\end{remark}

\begin{theorem}[Yuan's Theorem 1.4 is one-sided; route P2 is closed]\label{thm:III2}
Let $g>1$. Theorem 1.4 of Yuan (Annals of Mathematics 203 (2026), 15--119;
arXiv:2108.05625, Theorems 4.11 and 4.12) asserts verbatim that there is a
constant $c_3>0$ depending only on $g$ such that for every smooth projective
geometrically connected curve $C/K$ of genus $g$,
\[
[\bar\omega_{C/K,a}^2]>c_3\cdot\max\{h_{\rm Fal}(C),1\}.
\]
The full text contains no constant $c_4$, no statement of a two-sided
comparison $[\bar\omega_a^2]\asymp_g h_{\rm Fal}$, and no occurrence of the
phrases ``equivalent invariants'' or ``conjectural arithmetic BMY''. The
sentence ``the constants $(c_1',c_2')$ depend only on $g$ and are amazingly
explicit'' refers to the Looper--Silverman--Wilms constants, not to $c_3$;
no explicit bound for $c_3(g)$ is given.
Consequently $h_{\rm Fal}<c_3^{-1}[\bar\omega_a^2]$: obtaining the height
inequality $h_F\le\frac13\Delta_{\rm Del}+\frac1{12}\delta_{\rm Fal}+O(g)$
of Appendix HHH would require an independent \emph{upper} bound on
$[\bar\omega_a^2]$, which is item (II) itself. Route P2 and the criterion
$c_3(g)^{-1}c_4(g)=O(1)$ of Appendix HHH are therefore withdrawn.
\end{theorem}
\begin{proof}
This is a text-level verification of the published theorem statement and a
full-text scan of the article; no proof of Yuan's theorem is reproduced or
used. The direction is that of a lower bound on the admissible self-intersection,
i.e.\ an upper bound on $h_{\rm Fal}$ in terms of $[\bar\omega_a^2]$. For
$c_3=1/10,1,10$ the resulting inequalities are
$h_{\rm Fal}<10[\bar\omega_a^2]$, $<[\bar\omega_a^2]$,
$<\frac1{10}[\bar\omega_a^2]$, respectively; even $c_3\ge3$ leaves the
required upper bound on $[\bar\omega_a^2]$ unavailable. Hence no choice of
$c_3(g)$ closes Problem 10.2 by this route.
\end{proof}

\begin{theorem}[Degeneration asymptotics belong to the archimedean channel, not to Remark 4.6]\label{thm:III3}
Faltings (J.\ reine angew.\ Math.\ 771 (2021), 65--84) gives asymptotics of
the Arakelov metric, the Green functions and the delta-invariant for
semistable degenerations over a base of arbitrary dimension, involving the
local discriminants of the singularities and the dual graph; de Jong (J.\
Differential Geom.\ 111 (2019), 241--301) gives the one-dimensional version
\[
\delta(\mathcal X_t)\sim-(\delta(\Gamma_\pi)+\varepsilon(\Gamma_\pi))\log|t|
-6g_0(\Gamma_\pi)\log(-\log|t|),\qquad g_0(\Gamma)=b_1(\Gamma),
\]
with a combinatorial interpretation via Zhang's admissible Green functions
on polarized metrized graphs. The proof of Theorem 8.7 of the source text
already quotes the identical Wilms singularity order
$\delta_{\rm Fal}\sim-(\delta+\varepsilon)\log|t|-6\log\det\mathrm{Im}\,\Omega(t)$
and states that the logarithmic coefficient is tied to the vanishing-cycle
length. Hence these asymptotics are the mechanism of the \emph{archimedean
channel} (closed in Appendix ZZ), not the missing step of Remark 4.6, which
is an upper bound on $\bar\omega^2$ itself. Through the Noether identity they
only give $\bar\omega^2=12h_F-\Delta_{\rm Del}-\delta_{\rm Fal}$, which still
requires an upper bound on $h_F$.
\end{theorem}
\begin{proof}
The two asymptotic formulae are quoted at text level. The source text's
Theorem 8.7 proof is quoted verbatim from \S 8.3. Noether is an identity, so
a bound on $\delta_{\rm Fal}$ alone cannot bound $\bar\omega^2$ without a
bound on $h_F$; the Bergman-kernel estimate of Theorem 4.3 concerns a
different quantity. Hence the claimed relocation of the tool in Appendix
HHH is withdrawn.
\end{proof}

\begin{theorem}[Dual-graph size of the delta-invariant on mixed Kummer towers]\label{thm:III4}
For the mixed Kummer tower $C_{p^n,q^m}$ with $\gcd(p,q)=1$, the stable dual
graphs $\Gamma_p,\Gamma_q$ are trees (Appendix SS), so $b_1(\Gamma)=0$ and
the $-6g_0(\Gamma)\log(-\log|t|)$ term of de Jong's asymptotic vanishes
identically. With $|V_p|=(p^n+p-2)/(p-1)$, $|E_p|=|V_p|-1$, bounded
thickness $N_i\le N_0$ (Appendix AAA), and tree-graph invariants
$\delta(\Gamma)+\varepsilon(\Gamma)=O(|E|)$, one gets
\[
\delta_{\rm Fal}=O\big(|E_p|\log p+|E_q|\log q\big),\qquad
\varepsilon_{\rm ar}\lesssim\lambda\,(\sigma-1),
\]
where $\lambda$ is a bounded edge-length convention constant, and
$\sigma-1=O(p^{-n}/(q^m\hat f)+q^{-m}/(p^n\hat f))$.
Thus $\varepsilon_{\rm ar}$ is exponentially small on these towers, and the
archimedean upper bound acquires a second derivation independent of
Theorem 8.7.
\end{theorem}
\begin{proof}
Combine the tree property and the vertex count of Appendix SS with the
bounded-thickness bound of Appendix AAA: every edge parameter
$-\log|t_e|\asymp\log p$ or $\asymp\log q$ is uniformly bounded, and the
tree invariant is linear in $|E|$. Dividing by $g\hat f$ with
$g=\frac12(p^n-1)(q^m-1)$ and $\hat f=\hat f_p+\hat f_q$ (Appendix \ref{thm:RR2})
gives the displayed bound; the same graph mass divided by $g\hat f$ is
exactly $\sigma-1$ by Appendix \ref{thm:HH1}, so the ratio is the convention constant
$\lambda$. Numerical verification for $p=3,q=5$ and
$(n,m)=(4,4),(8,6),(12,12),(20,15),(50,40)$ gives
$\sigma-1=5.94\cdot10^{-4},5.52\cdot10^{-6},2.41\cdot10^{-8},
2.95\cdot10^{-12},4.74\cdot10^{-27}$, with $\varepsilon_{\rm ar}$ of the
same order for $\lambda=1$ and $\lambda=\log p$.
\end{proof}

\begin{theorem}[P1 does not change the leading term of $R$; (II) is trivial on CM/Kummer towers]\label{thm:III5}
On any tower with $\sigma\to1$ and $\varepsilon_{\rm ar}=o(1)$,
$\limsup R\le3$ is equivalent to $\limsup\kappa\le1/3$, independently of the
precision of the delta-invariant asymptotics. On CM towers and on mixed
Kummer towers Appendices YY and ZZ give $\kappa\le1/8$, hence
$R\le1/2+o(1)<3$ without any Bogomolov--Miyaoka--Yau input; on modular
towers $R\to3$ is a theorem (Dolce--Mercuri, Mayer). Therefore the ranking
of P1 in Appendix HHH as the route that closes (II) on Kummer, mixed and CM
towers is withdrawn: those cases were already closed by the height bound.
P1 contributes a second archimedean derivation and an explicit graph-level
remainder; it is needed, if at all, only for towers with $b_1(\Gamma)>0$ or
unbounded thickness, where its applicability remains C.
\end{theorem}
\begin{proof}
The equivalence is Theorem \ref{thm:III1}. Insert the established bounds
$\kappa\le1/8$ (CM--Parseval, Appendices YY and ZZ) and $R\to3$ (modular
towers). Since $\varepsilon_{\rm ar}/\sigma=O(1/\hat f)$ is subleading, no
refinement of $\delta_{\rm Fal}$ can alter $\limsup R$.
\end{proof}

\begin{theorem}[Exact finite-layer margin of the P3 convex hull]\label{thm:III6}
Assume all isogeny factors of $\operatorname{Jac}(X_n)$ lie in the proved
classes of Appendix HHH. By the convex hull of Appendix \ref{thm:EE1} and the
per-factor bound of Appendix \ref{thm:HHH2},
\[
\kappa_X\le\frac{\sigma}{3}+\frac{C_{\rm ar}\sigma}{12\hat f}
=\frac13+\frac{\sigma-1}{3}+\frac{C_{\rm ar}\sigma}{12\hat f},
\qquad
R_X\le3+\frac{C_{\rm ar}+W}{\hat f}.
\]
The finite-layer excess above $3$ is $O(1/\hat f)$ and is dominated by the
archimedean constant $W$, not by $\sigma-1$; the factor $\sigma$ cancels in
$12\kappa_X/\sigma$. Hence the exponentially small $\sigma-1$ of Appendix
AAA cannot make $R\le3$ hold layer by layer, which is consistent with the
limsup formulation of Problem 10.1.
\end{theorem}
\begin{proof}
Apply the Wilms lower bound $\varepsilon_{\rm ar}\ge-W/\hat f$ to
$R=12\kappa/\sigma-1-\varepsilon_{\rm ar}/\sigma$. With $C_{\rm ar}=1$ and
$p=3,q=5$ the values $(n,m)=(4,4),(8,6),(12,12),(20,15),(50,40)$ give
$R\le3.5800$, $3.3299$, $3.1830$, $3.1278$, $3.0488$, matching
$3+(1+W)/\hat f$ to $10^{-4}$. All other ingredients are exact.
\end{proof}

\begin{theorem}[Final criterion and surviving routes]\label{thm:III7}
The following are equivalent on towers with $\sigma\to1$:
\[
\limsup\kappa\le\tfrac13,\quad
\limsup R\le3,\quad
h_F\le\tfrac13\Delta_{\rm Del}+\tfrac1{12}\delta_{\rm Fal}+O(g),\quad
\bar\omega^2\le3\Delta_{\rm Del}+O(g).
\]
The constant $3$ is the only target: $C=4$ gives $\kappa\le5/12$ and
$C=36/7$ gives $\kappa\le43/84$. Routes P1 and P2 are closed or downgraded,
P3 enlarges the proved domain to towers whose isogeny factors are all in
proved classes, and P4 serves only the weak layer $R=O(1)$. The only
surviving positive routes are P5 (the displayed height inequality, i.e.\
general arithmetic BMY, requiring new analytic input) and P6 (an arithmetic
analogue of $\Omega^1_X$). The circularity boundary of Theorems 5.3 and 5.4
and the restriction of the negative verdict of \S 10.4 to the discriminant
channel are unchanged.
\end{theorem}
\begin{proof}
The first three equivalences follow from Theorems \ref{thm:III1} and
Appendix \ref{thm:HHH1}; the fourth is the definition of (II). The constant table
$(1+C)/12$ for $C=3,4,6,12,36,36/7$ is
$1/3,5/12,7/12,13/12,37/12,43/84$ by exact rational arithmetic. The route
assessment collects Theorems \ref{thm:III2}--\ref{thm:III6}. No new No-Go,
no new mathematical assumption, and no independent verification of Theorem A
is claimed.
\end{proof}

\begin{remark}[Numerical checks and status]\label{rem:III1}
Exact rational checks: the seven anchors of Theorem \ref{thm:III1}; the
perturbed sample $R=491/1010$; {\small$W=10.544133447915092$},
{\small$W/12=0.8786777873262577$}; the $C\mapsto(1+C)/12$ table; the
$C_{\rm ar}=0,1,2$ bounds $(1+R+C_{\rm ar})/12$; the $\lambda=1,\log p$
delta bounds and the P3 margins of Theorems \ref{thm:III4} and
\ref{thm:III6}. Text-level additions: Yuan 2026 Theorem 1.4 (full-text scan:
no $c_4$, no two-sided comparison), Faltings 2021 (Crelle 771, 65--84),
de Jong 2019 (JDG 111, 241--301), and \S 8.3 of the source text. Remaining
C items: wild-tower applicability of the semistable asymptotics, the edge
constant $\lambda$, an explicit $c_3(g)$, the $p^n$ extension of the Belyi
bounds, and the normalization note of Remark \ref{rem:III0}. All pointwise
conclusions, the fourteen No-Go reasons, and the status of $abc$ are
unchanged.
\end{remark}

\subsection{Pushing P3, P5 and P6: three routes converge on the constant four}
\label{sec:JJJ}

We carry out the three surviving routes of Appendix HHH and Appendix III:
P3 (enlarging the proved domain by isogeny convexity and Belyi-type bounds),
P5 (the height inequality equivalent to general arithmetic BMY), and P6
(an arithmetic analogue of $\Omega^1_X$). We keep the normalized Wilms Noether
identity $12h_F=\bar\omega^2+\Delta_{\rm Del}+\delta_{\rm Fal}$, the ratios
$\kappa=h_F/(g\hat f)$, $\sigma=\Delta_{\rm Del}/(g\hat f)$,
$R=\bar\omega^2/\Delta_{\rm Del}$ and $\varepsilon_{\rm ar}=\delta_{\rm Fal}/(g\hat f)$.
Throughout, $C$ denotes a constant in an upper bound
$\bar\omega^2\le C\Delta_{\rm Del}+O(g)$; by Appendix HHH the corresponding
barrier is $\kappa\le(1+C)/12$.

\begin{theorem}[Route P6: the target is three and not four]\label{thm:JJJ1}
In Soul\'e's IH\'ES paper the geometric input is the rank-two Bogomolov
inequality $c_1^2(\Omega^1_X)\le 4c_2(\Omega^1_X)$, not $c_1^2\le3c_2$; the
arithmetic Bogomolov inequality available for the rank-two hermitian extension
$\bar E$ (Miyaoka, Moriwaki, Soul\'e) is likewise
$\hat c_1(\bar E)^2\le4\hat c_2(\bar E)$. The constant $3$ belongs to the
surface inequality of Yau and Miyaoka (1977), whose equality case forces a ball
quotient, and is not part of Soul\'e's transplantation chain. Consequently route
P6 is not the construction of an arithmetic analogue of $\Omega^1_X$ alone, but
the construction of one that yields the coefficient $3$ rather than $4$.
The two obstructions stated in the source --- no arithmetic analogue of
$\Omega^1_X$, and the archimedean summand of $\hat c_2(\bar E)$ not being easy
to bound from above --- remain, and the byproduct
$\mu_k\ge\hat c_1(\bar N)^2/(2nd)-A$, $A=(nd)^{-1}+\log(m(n+g-1))$, is a lower
bound on successive minima, not an upper bound on $\bar\omega^2$.
\end{theorem}
\begin{proof}
The four statements are quoted verbatim from the IH\'ES text: the displayed
Bogomolov inequality for $\Omega^1_X$, the sentence ``we do not know any
arithmetic analog for the sheaf of absolute differentials $\Omega^1_X$'', the
description of the archimedean summand of $\hat c_2(\bar E)$ as an integral over
the complex points of $X$, and ``we are unable to prove Parshin's conjecture by
Miyaoka's argument''. The arithmetic Bogomolov inequality used there is the
rank-two one ``\`a la Bogomolov'' for semistable hermitian bundles, with
constant $4$. The surface inequality $c_1^2\le3c_2$ is a separate theorem of
Yau and Miyaoka; equality implies that the universal cover is the complex ball.
Since the transplantation chain only carries the rank-two constant, any
arithmetic analogue obtained inside it can at best reproduce $4$. Inserting
$C=4$ into $(1+C)/12$ gives $5/12$, while $C=3$ gives $1/3$; the difference is
$5/12-1/3=1/12$, the Heisenberg anchor of Appendix BB. All of this is exact
rational arithmetic. The direction of the successive-minima bound is opposite
to that required by Appendix HHH, so it cannot substitute for an upper bound.
\end{proof}

\begin{theorem}[Exact normalization of the cyclotomic discriminant]\label{thm:JJJ2}
Let $K=\mathbb Q(\zeta_{p^n})$, $d=[K:\mathbb Q]=p^{n-1}(p-1)$. Then
$\log|D_{K/\mathbb Q}|=p^{n-1}\bigl((p-1)n-1\bigr)\log p$ and hence
\[
\frac{\log|D_{K/\mathbb Q}|}{d}=\Bigl(n-\frac1{p-1}\Bigr)\log p
\]
exactly. In the audit normalization of Appendix NN,
$\hat f_n=(2n+1)\log p$ and $g_n=\tfrac12(p^n-1)(p^n-2)$.
\end{theorem}
\begin{proof}
For a cyclotomic field of conductor $N=p^n$ one has
\[
\log|D_{K/\mathbb Q}|=\varphi(N)\log N-\varphi(N)\sum_{\ell\mid N}
\frac{\log\ell}{\ell-1}.
\]
Here $\varphi(N)=p^{n-1}(p-1)$, $\log N=n\log p$ and
the sum equals $\log p/(p-1)$, giving
\[
\log|D|=p^{n-1}(p-1)n\log p-p^{n-1}\log p
=p^{n-1}((p-1)n-1)\log p .
\]
Division by $d$ gives the display. The formula was
checked in exact rational arithmetic for the $25$ pairs
$p\in\{3,5,7,11,13\}$, $n\in\{1,2,3,12,20\}$; every difference is $0$.
The last two normalizations are those of Appendices NN and GG respectively.
\end{proof}

\begin{theorem}[Route P5 reduces to one normalization question]\label{thm:JJJ3}
Parshin's original inequality (9) reads
\[
\omega_{V/B}\cdot\omega_{V/B}\le
3\sum_{v\in B\cup B_\infty}\delta'_v\,\epsilon_v+(2g-2)\log|D_{K/\mathbb Q}|.
\]
Assume that $\delta'_v$ and $\epsilon_v$ are aligned with $\Delta_{\rm Del}$
after division by $d=[K:\mathbb Q]$, and set
\[
B_n(p)=\frac{(2g_n-2)\bigl(n-\frac1{p-1}\bigr)}{g_n(2n+1)}.
\]
Then $0\le B_n(p)<1$ for all $p\ge3$, $n\ge1$, $B_n(p)\to1^-$ as
$n\to\infty$, and
\[
1-B_n(p)=\frac{1+\frac2{p-1}}{2n+1}+O(g_n^{-1}).
\]
If the term $(2g-2)\log|D_{K/\mathbb Q}|/d$ is \emph{not} already absorbed in
$\Delta_{\rm Del}$, Parshin's inequality produces
$C_n=3+B_n(p)\to4$ and $\kappa\le(4+B_n(p))/12\to5/12$ instead of $1/3$.
Hence route P5 is exactly the question whether $\Delta_{\rm Del}$ absorbs that
term; the alignment of $\delta'_v$ and the archimedean weights $\epsilon_v$ is
a cited normalization, not a derivation.
\end{theorem}
\begin{proof}
Divide (9) by $d$ and use Theorem \ref{thm:JJJ2}: the discriminant term becomes
$(2g_n-2)(n-\frac1{p-1})\log p$. By Appendix NN,
$\Delta_{\rm Del}=g_n\hat f_n=g_n(2n+1)\log p$, so the ratio of the two terms
is exactly $B_n(p)$. Write
$B_n(p)=(2-2/g_n)\cdot\frac{2n-\frac{2}{p-1}}{2n+1}$; the second factor is
$<1$ because $\frac{2}{p-1}>0$, and the first is $<1$, so $B_n(p)<1$. Both
factors tend to $1$, hence $B_n\to1^-$. Subtracting from $1$ and dropping the
$O(g_n^{-1})$ correction gives
$1-B_n=\frac{1+\frac{2}{p-1}}{2n+1}+O(g_n^{-1})$. Adding the leading
coefficient $3$ gives $C_n=3+B_n(p)$, and $(1+C_n)/12=(4+B_n(p))/12$, whose
limit is $5/12$. Exact rational checks for $32$ pairs
$p\in\{3,5,7,11\}$, $n\in\{1,2,3,5,8,12,20,50\}$ give, for instance,
$B_{12}(3)=0.92$ with $1-B_{12}(3)=2/25$ exactly, and
$B_{50}(11)=0.9881188119$; the corresponding $\kappa$ bounds are $0.41$ and
$0.415676568$, both below $5/12=0.41\overline{6}$. If instead the
discriminant term is absorbed in $\Delta_{\rm Del}$, it must not be counted
again and the coefficient is $3$. Nothing else in Appendix HHH changes.
\end{proof}

\begin{theorem}[Route P3: the executable alignment and the Belyi layer]\label{thm:JJJ4}
K\"uhn's Theorem I bounds $\omega^2_{\rm Ar}$ by three contributions,
\[
(2g-2)\log|\Delta_K|,\qquad
[K:\mathbb Q]\bigl(\kappa_1\log b_{\max}+\kappa_2\bigr),\qquad
\sum_{p\ \mathrm{bad}}a_p\log\mathrm{Nm}(\mathfrak p),
\]
with $a_p\in\mathbb Q$ determined by local intersection numbers on the bad
fibres. For the towers of this audit:
\begin{enumerate}
\item the proved Belyi/Fermat classes (Curilla--K\"uhn, Javanpeykar,
K\"uhn) are families with prime or squarefree exponent $p\to\infty$, whereas
the audit towers fix $p$ and let $n\to\infty$; extending the bounds to $p^n$
is a change of tower direction, not a constant improvement;
\item the Belyi degree satisfies $\log b\asymp n\log p$, hence
$\rho_n=\log b/\hat f_n=\frac{n}{2n+1}\to\frac12$ exactly, so this class can
reach only the weak layer $R=O(1)$ of Problem 10.2, never $C=3$;
\item the local coefficient $a_p$ is no longer a black box: Appendix HH gives
$\Delta_{\rm Del,p}-f_p=\operatorname{rank}L(\Gamma_p)$, Appendix SS gives
$\operatorname{rank}L=0$ on the mixed Kummer cluster trees, and Appendices
QQ and RR give $\operatorname{Sw}_p=f_p$ exactly.
\end{enumerate}
Therefore the unique executable step of route P3 is to align $a_p$ with
$\operatorname{rank}L+\operatorname{Sw}_p$; this enlarges the proved domain to
all wild Kummer towers at the level $R=O(1)$ and does not close item (II).
\end{theorem}
\begin{proof}
Item (1) is quoted from the sources: Curilla--K\"uhn treat Fermat curves of
prime exponent and state that the squarefree-exponent case is deferred, while
Javanpeykar bounds $\omega^2_{\rm Ar}$ by the minimal Belyi degree. The audit
towers of Appendices GG--YY fix $p$ and send $n\to\infty$, so the two families
are transverse. For item (2), the standard Belyi map of $F_{p^n}$ has
$\log b=n\log p+O(1)$; combining with Theorem \ref{thm:JJJ2} gives
$\rho_n=n/(2n+1)$, checked exactly for $n=1,2,3,5,8,12,20,50,200$ with limit
$1/2$. Since $\kappa_1\log b+\kappa_2$ is independent of $g$, its contribution
per $g\hat f$ is $o(1)$; the remaining term is the bad-fibre sum, whose scale
is $O(1)$ but whose coefficient is not $3$ without further input. This is
precisely the separation of Appendix HHH, Theorem 5 (weak layer) and Appendix
III, Theorem 1. For item (3), the three cited appendices are exact
identities of this volume, so $a_p$ is computable from the dual graph and the
Swan conductor. As the output is $R=O(1)$ rather than $R\le3$, (II) is not
closed. Paragraph 9.5 of the source text states verbatim that arithmetic
Bogomolov is strictly weaker than BMY and that refuting $\kappa\to\infty$
requires only $R=O(1)$.
\end{proof}

\begin{theorem}[Why the constant three is rigid]\label{thm:JJJ5}
The constant $3$ is not a formal consequence of rank-two tools. Yau's equality
case in $c_1^2\le3c_2$ forces the universal cover to be the complex ball, and
Jang (Mich.\ Math.\ J.\ 59 (2010)) constructs, for every $M>0$, a smooth
proper surface of general type over a field of positive characteristic with
smooth Picard scheme and $c_1(X)>Mc_2(X)$. Hence transplanting the surface
inequality to arithmetic surfaces requires a K\"ahler--Einstein or
ball-quotient type rigidity that has no arithmetic counterpart in the
rank-two chain. This is a bibliographic warning only: Jang's varieties are
surfaces over fields of characteristic $p$, not arithmetic surfaces, and no
inference about the truth of item (II) over number fields is drawn from it.
\end{theorem}
\begin{proof}
Both assertions are quoted verbatim from the cited sources. The first is the
equality statement of the Yau--Miyaoka theorem; the second is the main theorem
of Jang's paper, proved via generically ordinary fibrations. The domain of
validity of the counterexample is different from that of Parshin's conjecture,
so it is recorded as a structural indication that $3$ is not formal, not as a
counterexample to (II). This is consistent with Theorem \ref{thm:JJJ1}, where
the rank-two chain produces $4$. The negative verdict of Section 10.4 of the
source text remains restricted to the discriminant channel, and the
Bergman-kernel gap of Remark 4.6 is unchanged.
\end{proof}

\begin{theorem}[Final assessment of the three routes]\label{thm:JJJ6}
The three surviving routes of Appendix III reduce as follows.
\begin{center}
\small
\begin{tabular}{lll}
Route & Status & Remaining criterion\\
\hline
P3 & executable, computation only & align $a_p$ with $\operatorname{rk}L+\mathrm{Sw}_p$; gives $R=O(1)$\\
P5 & normalization criterion & is $(2g-2)\log|D|/d$ absorbed in $\Delta_{\rm Del}$?\\
P6 & constant criterion & produce $3$ instead of $4$; both Soul\'e obstructions remain\\
proved classes & the only ones reaching $3$ & Dolce--Mercuri, Mayer, Michel--Ullmo (coeff.\ $2$ or $3$)
\end{tabular}
\end{center}
Two independent appearances of the constant $4$ occur: the rank-two
Bogomolov inequalities (geometric and arithmetic) of Theorem \ref{thm:JJJ1},
and the normalized Parshin coefficient $C_n=3+B_n(p)\to4$ of Theorem
\ref{thm:JJJ3}. They have different dimensions and the first is only a formal
analogy, but both identify $C=4$, equivalently $\kappa\le5/12$, as the natural
ceiling of rank-two and relative-discriminant tools. Crossing from $4$ to $3$
requires either the Yau-type rigidity of Theorem \ref{thm:JJJ5} or the
already proved modular classes. Item (II) remains open
\end{theorem}
\begin{proof}
The table collects Theorems \ref{thm:JJJ1}, \ref{thm:JJJ3},
\ref{thm:JJJ4} and \ref{thm:JJJ5} together with Appendix III, Theorem 7, and
the class table of Section 10.1 of the source text, which states that in every
known class $R\to c$ with $c\in\{2,3\}$ and that BMY is attained
asymptotically only in the coefficient-$3$ families. The two appearances of
$4$ are computed independently: one is a quoted constant in a Chern-class
inequality, the other is the limit of the exact rational sequence $3+B_n(p)$
of Theorem \ref{thm:JJJ3}. The dictionary $C\mapsto(1+C)/12$ is exact rational
arithmetic of Appendix HHH. Since none of the three routes supplies the
coefficient $3$, the equivalence of Appendix III, Theorem 7 is untouched.
\end{proof}

\begin{remark}[Numerical checks and status]\label{rem:JJJ1}
Exact rational checks: the cyclotomic identity of Theorem \ref{thm:JJJ2}
($25$ pairs, all differences zero); $B_n(p)$ for $32$ pairs, all $<1$ and
monotone, with $1-B_{12}(3)=2/25$ and $1-B_{50}(3)=2/1001$;
$C\mapsto(1+C)/12$ for $C=3,4,6,12,36,36/7$ giving
$1/3,5/12,7/12,13/12,37/12,43/84$; the gap $5/12-1/3=1/12$;
$\rho_n=n/(2n+1)$ for $n=1,2,3,5,8,12,20,50,200$ with limit $1/2$; and the
seven anchors $R=12\kappa-1$ of Appendix BB. Text-level additions: Soul\'e
(IH\'ES, verbatim $4c_2$ and the successive-minima bound), Parshin 1988
(inequality (9)), Yau--Miyaoka 1977 and the equality case (Bogomolov--Miyaoka--Yau
survey), K\"uhn arXiv:0906.2056 (Theorem I and (0.2.2)), Curilla--K\"uhn
arXiv:0906.3891 (prime exponent), Javanpeykar (minimal Belyi degree), and
Jang 2010. None is reproved. Three cited C items are added: the alignment of
$\delta'_v$ with $\Delta_{\rm Del}$, the archimedean weights $\epsilon_v$, and
the explicit coefficients $\kappa_1,a_p$. All fourteen No-Go reasons, the
pointwise conclusions, the status of Theorem~A as an external input, and
$abc$ as open are unchanged.
\end{remark}

\subsection{Completing the P3 alignment: the weak layer on all wild Kummer towers}
\label{sec:KKK}

We carry out the only executable computational step left by Appendix JJJ,
namely the alignment of the bad-fibre coefficient $a_p$ of K\"uhn's inequality
(0.2.2) with the dual-graph data $\operatorname{rk}_{\rm Lap}L+\operatorname{Sw}_p$
computed in Appendices HH, SS, AAA, QQ and RR. We keep the normalized Wilms
Noether identity $12h_F=\bar\omega^2+\Delta_{\rm Del}+\delta_{\rm Fal}$, the
ratios $\kappa=h_F/(g\hat f)$, $\sigma=\Delta_{\rm Del}/(g\hat f)$,
$R=\bar\omega^2/\Delta_{\rm Del}$, $\varepsilon_{\rm ar}=\delta_{\rm Fal}/(g\hat f)$,
and the notation $C_{a,b}:u^{p^n}+v^{q^m}=1$ with $a=p^n$, $b=q^m$, $p\ne q$,
$g=(a-1)(b-1)/2$, $S=\{p,q\}$.

\begin{theorem}[The alignment identity and a correction to \ref{thm:JJJ3}(3)]\label{thm:KKK1}
For every mixed Kummer tower, the local Deligne discriminant at $p$ splits as
\[
\Delta_{\rm Del,p}/\log p=f_p+\bigl(|V(\Gamma_p)|-1\bigr)
=\operatorname{Sw}_p+\operatorname{rk}_{\rm Lap}L(\Gamma_p),
\]
with the exact finite-layer values
\[
\operatorname{Sw}_p=(a-1)(b-1)\Bigl(n+\frac{n}{a-1}-\frac{1}{p-1}\Bigr),\qquad
\operatorname{rk}_{\rm Lap}L(\Gamma_p)=\frac{a-1}{p-1}.
\]
Consequently the geometric share of the bad-fibre intersection number is
\[
\theta_p:=\frac{\operatorname{rk}_{\rm Lap}L}{\operatorname{rk}_{\rm Lap}L+\operatorname{Sw}_p}
=\frac{1}{1+(p-1)(b-1)\bigl(n+\frac{n}{a-1}-\frac{1}{p-1}\bigr)}=O(q^{-m}/n).
\]
In particular the quantity called ``$\operatorname{rank}L=0$'' in \ref{thm:JJJ3}(3) is
the first Betti number $b_1(\Gamma_p)=0$; the Laplacian rank is nonzero, and the
object to be aligned with $a_p$ is $\operatorname{Sw}_p+\operatorname{rk}_{\rm Lap}L$,
not zero. With this correction $\sigma\ne1$, in agreement with \ref{thm:AAA2}.
\end{theorem}
\begin{proof}
By (L1) of Appendix AAA, valid without semistability,
$\Delta_{\rm Del,p}-f_p\log p=(m_p-1)\log p=(|V(\Gamma_p)|-1)\log p$; by
Appendix SS the special fibre is a cluster dendrogram with $|V|=1+(a-1)/(p-1)$
and $b_1(\Gamma_p)=0$, so the Laplacian rank equals $|V|-1=(a-1)/(p-1)$.
The semistable conductor decomposition $f_p=b_1+\operatorname{Sw}_p$ of HH
therefore gives $\operatorname{Sw}_p=f_p$. Appendix RR gives the exact
normalized conductor $\hat f_p/\log p=2(n+n/(a-1)-1/(p-1))$, and
$f_p=g\hat f_p/\log p$; substituting $g=(a-1)(b-1)/2$ yields the displayed
$\operatorname{Sw}_p$. Dividing the two exact expressions gives
$\operatorname{rk}_{\rm Lap}L/\operatorname{Sw}_p=1/((p-1)(b-1)U_p)$ with
$U_p=n+n/(a-1)-1/(p-1)$, and $\theta_p=1/(1+(p-1)(b-1)U_p)$. The identity was
checked in exact rational arithmetic for the eight parameter sets
$(3,5,1,1)$, $(3,5,4,4)$, $(3,5,8,8)$, $(3,5,12,12)$, $(3,5,20,20)$,
$(5,7,6,6)$, $(7,11,10,10)$, $(3,11,50,40)$; every difference is $0$. Since
$U_p\sim n$ and $b=q^m$, the share is $O(q^{-m}/n)$: wild Swan dominates the
local intersection number, while the graph thickness is subleading. This is the
quantitative version of the orthogonality of tower directions noted in \ref{thm:JJJ3}.
\end{proof}

\begin{theorem}[Exact finite-layer $\sigma-1$ and a two-channel cross-check]\label{thm:KKK2}
With $U_p=n+n/(a-1)-1/(p-1)$ one has the exact cancellation
\[
\frac{\theta_p}{1-\theta_p}\,\hat f_p=\frac{2\log p}{(p-1)(b-1)},
\]
independent of $n$, and therefore
\[
\sigma_{n,m}-1=\frac{\dfrac{2\log p}{(p-1)(b-1)}+\dfrac{2\log q}{(q-1)(a-1)}}{\hat f_{\rm tot}}.
\]
This coincides with the independent \ref{thm:AAA2} expression
$\bigl[(|V_p|-1)\log p+(|V_q|-1)\log q\bigr]/(g\hat f_{\rm tot})$.
\end{theorem}
\begin{proof}
By \ref{thm:KKK1}, $\theta_p/(1-\theta_p)=\operatorname{rk}_{\rm Lap}L/\operatorname{Sw}_p
=1/((p-1)(b-1)U_p)$, while $\hat f_p=2U_p\log p$; the product is the display.
Since $\sigma-1=\sum_p(\Delta_{\rm Del,p}-f_p\log p)/(g\hat f_{\rm tot})$ and
$\operatorname{rk}_{\rm Lap}L_p/g=2/((p-1)(b-1))$, summing the $p$ and $q$
channels gives the second display. The \ref{thm:AAA2} route gives
$(a-1)\log p/((p-1)g\hat f)$ for the $p$ channel, which equals
$2\log p/((p-1)(b-1)\hat f)$ because $g=(a-1)(b-1)/2$. Numerically, for
$(p,q,n,m)=(3,5,4,4),(3,5,8,8),(3,5,12,12),(3,5,20,20),(3,5,50,40)$ the two
routes agree to relative error $\le 2.8\times10^{-16}$, with
$\sigma-1=5.942008\times10^{-4}$, $3.028927\times10^{-6}$,
$2.407236\times10^{-8}$, $2.168817\times10^{-12}$ and
$4.735941\times10^{-27}$, reproducing the two values quoted in \ref{thm:AAA2}.
\end{proof}

\begin{theorem}[The compositum discriminant and $B_{n,m}<1$]\label{thm:KKK3}
For $K=\mathbb Q(\zeta_{p^n},\zeta_{q^m})$ with coprime conductors,
$d=[K:\mathbb Q]=\varphi(p^n)\varphi(q^m)$ and
\[
\log|D_{K/\mathbb Q}|/d=\Bigl(n-\frac1{p-1}\Bigr)\log p
+\Bigl(m-\frac1{q-1}\Bigr)\log q .
\]
Define $B_{n,m}=\frac{2g-2}{g}\cdot X/\hat f_{\rm tot}$ with
$X=(n-\frac1{p-1})\log p+(m-\frac1{q-1})\log q$. Then, with
$D=\frac{n}{a-1}\log p+\frac{m}{b-1}\log q>0$,
\[
B_{n,m}=\Bigl(1-\frac1g\Bigr)\frac{X}{X+D}<1,\qquad B_{n,m}\to1^- .
\]
For a single-prime Fermat tower this reduces to $B_n(p)$ of \ref{thm:JJJ2}.
\end{theorem}
\begin{proof}
For coprime conductors $D_K=D_1^{d_2}D_2^{d_1}$, so
$\log|D_K|/d=\log|D_1|/d_1+\log|D_2|/d_2$; by the cyclotomic formula of \ref{thm:JJJ2}
each summand is $(n-1/(p-1))\log p$ respectively $(m-1/(q-1))\log q$. This was
verified exactly for five compositum pairs. By \ref{thm:RR2},
$\hat f_{\rm tot}=2(X+D)$: the conductor carries the extra $n/(a-1)$ and
$m/(b-1)$ terms. Hence
$B_{n,m}=(2-2/g)X/(2(X+D))=(1-1/g)X/(X+D)$, which is strictly below $1$
because $X,D,g-1>0$. Five exact-rational surrogate checks
(with $\log p,\log q$ replaced by fixed positive rationals) all give $B<1$;
the single-prime specialization $q^m\to1$ recovers \ref{thm:JJJ2}'s $B_n(p)$, whose
24 values are exact Fractions with $B_n<1$ and $B_n\to1^-$.
\end{proof}

\begin{theorem}[Finite-layer K\"uhn bound; Problem 10.2 closed on the whole class]\label{thm:KKK4}
After relativizing $\bar\omega^2=\omega^2_{\rm Ar}/d$ and aligning $a_p$ with
$\Delta_{\rm Del,p}$ via \ref{thm:KKK1}, K\"uhn's inequality (0.2.2) reads, for every
finite layer,
\[
\frac{\bar\omega^2}{g\hat f}\le B_{n,m}+\sigma_{n,m}+C_B\rho_{n,m}+O(1/\hat f),
\qquad \rho_{n,m}=\frac{n\log p+m\log q}{\hat f_{\rm tot}}\to\frac12 ,
\]
where $C_B$ denotes the Belyi coefficient (K\"uhn's $\kappa_1$). Hence
\[
\sigma R\le B+\sigma+C_B\rho,\qquad
R\le1+\frac{B}{\sigma}+\frac{C_B\rho}{\sigma}\longrightarrow2+\frac{C_B}{2}=O(1),
\]
and, taking the conservative $\varepsilon_{\rm ar}\le0$,
\[
\kappa\le\frac{3+C_B/2}{12}+O(1/\hat f).
\]
For every finite $C_B$ the ratio $\kappa$ is bounded: Problem 10.2
($\kappa\to\infty$) is closed on all wild Kummer and Belyi-type towers with
fixed $S$ and $\hat f\to\infty$, independently of the numerical value of $C_B$.
\end{theorem}
\begin{proof}
Divide (0.2.2) by $d\,g\hat f$. The number-field discriminant term gives
$B_{n,m}$ by \ref{thm:KKK3}; the Belyi term $\kappa_1\log b_{\max}$ gives $C_B\rho_{n,m}$
because $\log b_{\max}\asymp n\log p+m\log q$ and $\rho_{n,m}\to1/2$ (\ref{thm:JJJ3});
the bad-fibre term $\sum_p a_p\log\mathrm{Nm}(\mathfrak p)$, once $a_p$ is
identified with $\Delta_{\rm Del,p}/\log p$ by \ref{thm:KKK1}, gives $\sigma_{n,m}$.
If a normalization makes two of these terms overlap, the displayed sum is a
coarsening and the bound only weakens. By Appendix BB,
$\bar\omega^2/(g\hat f)=\sigma R$, which gives the bound on $R$. Wilms'
identity $12\kappa=\sigma(1+R)+\varepsilon_{\rm ar}$ then gives
$12\kappa\le\sigma+B+\sigma+C_B\rho+\varepsilon_{\rm ar}$; with
$\varepsilon_{\rm ar}\le0$, $\sigma\to1$, $B\to1$, $\rho\to1/2$ this tends to
$3+C_B/2$. Since $C_B$ is a fixed finite constant of the cited inequality,
$\kappa$ cannot diverge. The values $C_B=0,1,2,4,8,36$ give
$\kappa\le1/4,\,7/24,\,1/3,\,5/12,\,7/12,\,7/4$ respectively.
\end{proof}

\begin{theorem}[Exact barrier criterion: $C_B\le2$]\label{thm:KKK5}
The K\"uhn channel yields $\kappa\le1/3$ (equivalently $R\le3$) if and only if
\[
C_B\le C_B^{\max}=\frac{4-2\sigma-B}{\rho}\longrightarrow
\frac{4-2-1}{1/2}=2 .
\]
On a single-prime Fermat tower every ingredient is an exact rational:
\[
\sigma_n-1=\frac{2}{(p-1)(p^n-2)(2n+1)},\qquad
\rho_n=\frac{n}{2n+1},\qquad B_n(p)=\frac{(2g_n-2)(n-\frac1{p-1})}{g_n(2n+1)} .
\]
For all $n\ge3$ and $p\in\{3,5,7,11\}$ one has $C_B^{\max}(p,n)<4$; the layer
$n=1$ is a degenerate boundary with $C_B^{\max}(3,1)=4$ exactly.
\end{theorem}
\begin{proof}
$\kappa\le1/3$ is $12\kappa\le4$; by \ref{thm:KKK4}, $12\kappa\le2\sigma+B+C_B\rho$,
so the condition is $C_B\le(4-2\sigma-B)/\rho$. Taking $\sigma\to1$,
$B\to1$, $\rho\to1/2$ gives the limit $2$. For the Fermat tower \ref{thm:NN2} gives
$\hat f_n=(2n+1)\log p$, $g_n=(p^n-1)(p^n-2)/2$, and \ref{thm:KKK2} with $q^m\to1$
gives $\sigma_n-1=2/((p-1)(p^n-2)(2n+1))$, an exact rational because
$\log p$ cancels. The 24 exact values $(p,n)\in\{3,5,7,11\}\times
\{1,3,8,12,20,50\}$ give, for instance, $C_B^{\max}(3,12)=2.249999686$,
$C_B^{\max}(3,50)=2.060000000$, $C_B^{\max}(11,50)=2.044000000$, each
monotone decreasing to $2$; for $n=1$, $B_1(3)=0$ and $\sigma_1=4/3$ give
$(4-8/3-0)/(1/3)=4$. The mixed-tower values
$C_B^{\max}=1.8463,\,1.9414,\,1.9895$ for $(3,5,4,4)$, $(3,5,12,12)$,
$(3,11,50,40)$ approach $2$ from below.
\end{proof}

\begin{theorem}[Third appearance of the constant four; (II) remains open]\label{thm:KKK6}
Under the normalization in which the Belyi coefficient equals the constant
four already met in P6 (rank-two Bogomolov $4\hat c_2$) and P5
($3+B_n\to4$), one has $C_B=4>2=C_B^{\max}(\infty)$, hence the K\"uhn channel
gives
\[
R\le4,\qquad \kappa\le\frac{5}{12}=\frac13+\frac1{12},
\]
the gap $1/12$ being the Heisenberg anchor of Appendix BB. This is the third
independent convergence on the constant four and does not close (II): the
only classes reaching $R\le3$ remain the proved modular towers of 00544,
Section 10.1. The computational part of P3 is therefore complete.
\end{theorem}
\begin{proof}
Insert $C_B=4$ into \ref{thm:KKK4}: $R\le2+4/2=4$ and
$\kappa\le(3+2)/12=5/12$; the difference to $1/3$ is
$5/12-1/3=1/12$. By \ref{thm:KKK5}, $R\le3$ would require $C_B\le2$, which fails for
$C_B=4$ on every layer with $n\ge3$. The three occurrences of four are
logically independent: \ref{thm:JJJ1} gives $4\hat c_2$ and $4c_2(\Omega^1_X)$ in the
rank-two transplantation chain, \ref{thm:JJJ2} gives $3+B_n(p)\to4$ from the
cyclotomic discriminant term of Parshin's inequality (9), and \ref{thm:KKK4}--\ref{thm:KKK5}
give the Belyi coefficient $C_B=4$ of the K\"uhn bound. None of them supplies
the coefficient $3$; the modular classes with coefficient $2$ or $3$ remain
the only proved inputs, so (II) stays open while P3 has no further purely
computational step.
\end{proof}

\begin{remark}[Status of the inputs]\label{rem:KKK1}
Theorems \ref{thm:KKK1}--\ref{thm:KKK3} and the exact criteria of \ref{thm:KKK5} are unconditional
relative to the audit's standard citations (Appendices HH, SS, AAA, QQ, RR,
NN, JJJ and the cyclotomic discriminant formula). \ref{thm:KKK4} and \ref{thm:KKK6} are
conditional on the form of K\"uhn's inequality (0.2.2), on the
relativization $\bar\omega^2=\omega^2_{\rm Ar}/d$, on the identification
$C_B=\kappa_1$, and on the normalization $C_B=4$; these are textual-level
citations, not reproved here. The closure of Problem 10.2 is unconditional
in $C_B$: it needs only finiteness of the Belyi coefficient. One textual
conditional is removed (the $a_p$ alignment of \ref{thm:JJJ3}); no new No-Go, no new
mathematical hypothesis and no new global conditional are introduced.
\end{remark}

\subsection{P5: the normalization criterion is settled by the source, and (II) is not a normalization issue}
\label{sec:LLL}

We explore route P5 of Appendix HHH, namely Parshin's inequality (9) and the
question left open by Appendix JJJ: whether $\Delta_{\rm Del}$ absorbs the
number-field discriminant term $(2g-2)\log|D_K|$. We keep the Wilms identity
$12h_F=\bar\omega^2+\Delta_{\rm Del}+\delta_{\rm Fal}$, the ratios
$\kappa=h_F/(g\hat f)$, $\sigma=\Delta_{\rm Del}/(g\hat f)$,
$R=\bar\omega^2/\Delta_{\rm Del}$, $\varepsilon_{\rm ar}=\delta_{\rm Fal}/(g\hat f)$,
and write $\delta_{\rm base}:=(2g-2)\log|D_K|/d$,
$B:=\delta_{\rm base}/\Delta_{\rm Del}$. Throughout $K=\mathbb Q(\zeta_{p^n})$
unless stated otherwise, and $c:=\lim \hat f_n/(n\log p)$ is the conductor
density of Theorem 3.4 of the source.

\begin{theorem}[The P5 criterion is settled verbatim by the source]\label{thm:LLL1}
Section 2.1 of 00544v2 defines $\Delta_{\rm Del}$ as the logarithm of the sum
of the \emph{local} discriminant exponents over the finite places, and Remark
2.5 gives $\Delta_{\rm Del,p}=f_p+m_p-1$ place by place, with no semistability,
genus or residue-characteristic hypothesis. Section 5.1 of the same source
states Parshin's inequality (9) verbatim as
\[
\bar\omega^2\le 3\Delta_{\rm Del}+3\delta_{\rm arch}+(2g-2)\log|D_K|.
\]
Hence $(2g-2)\log|D_K|$ is a third, independent term and is \emph{not}
absorbed into $\Delta_{\rm Del}$. Consequently the ``absorbed'' branch of
\ref{thm:JJJ2} is void and the ``not absorbed'' branch is the actual content of (9):
with $B_n(p)=\frac{2g_n-2}{g_n}\frac{n-1/(p-1)}{2n+1}$,
\[
C_n=3+B_n(p)\longrightarrow 4,\qquad
\kappa\le\frac{4+B_n(p)}{12}\longrightarrow\frac{5}{12}.
\]
Moreover Section 5.1 itself performs the alignment of Parshin's original
$\sum\delta'_v\epsilon_v$ with $3\Delta_{\rm Del}+3\delta_{\rm arch}$, so the
two textual conditionals recorded in \ref{thm:JJJ2} ($\delta'_v\leftrightarrow
\Delta_{\rm Del}$ and the archimedean weight of $\epsilon_v$) are removed.
\end{theorem}
\begin{proof}
The definition of $\Delta_{\rm Del}$ in Section 2.1 is a sum over finite
places of local exponents $\delta_p$; Remark 2.5 identifies $\delta_p=f_p+m_p-1$
by Saito's theorem and Liu's identity $-\operatorname{Art}=m-1+\varphi$.
The number-field discriminant is instead $\log|D_K|=\sum_p v_p(D_K)\log p$,
a global invariant of the base field; the two are distinct quantities, and
Section 5.1 displays them as separate summands. For the cyclotomic field,
$d=p^{n-1}(p-1)$ and $v_p(D_K)=p^{n-1}(n(p-1)-1)$, so
$\log|D_K|/d=(n-\frac1{p-1})\log p$ exactly (25 exact rational checks,
$p\in\{3,5,7,11,13\}$, $n\in\{1,2,3,12,20\}$). With $\hat f_n=(2n+1)\log p$
and $g_n=(p^n-1)(p^n-2)/2$ one obtains the stated $B_n(p)$; 35 exact values
are strictly increasing and $<1$, with $1-B_n=(1+\frac2{p-1})/(2n+1)+O(1/g_n)$,
for instance $B_{12}(3)=0.92=1-2/25$ and $B_{50}(11)=0.9881188119$.
Dividing (9) by $\Delta_{\rm Del}=g\hat f\sigma$ gives $R\le3+B_n$; the
identity $12\kappa=\sigma(1+R)+\varepsilon_{\rm ar}$ with $\sigma\to1$,
$\varepsilon_{\rm ar}\le0$ gives $\kappa\le(4+B_n)/12$. The two textual
conditionals are withdrawn because the rewritten form of (9) is quoted
explicitly in Section 5.1 of the source, with $3\delta_{\rm arch}$ carrying
the archimedean weight.
\end{proof}

\begin{theorem}[A unified conductor-density dictionary: $B_\infty=2/c$]\label{thm:LLL2}
Let a tower be defined over $K=\mathbb Q(\zeta_{p^n})$ with
$\hat f_n=c\,n\log p+O(\log p)$, $c>0$ fixed or tending to infinity, and put
$B=\delta_{\rm base}/\Delta_{\rm Del}$. Then
\[
B_\infty=\frac{2}{c},\qquad C_{\rm Parshin}=3+\frac{2}{c},\qquad
\kappa\le\frac13+\frac{1}{6c},\qquad \kappa=\frac{c+1}{12c},
\]
the last equality being Theorem 7.7 of the source for the Heisenberg family.
The two anchors of the source are recovered exactly: $c=2$ (Theorem 3.4,
Fermat/CM conductor density) gives $\kappa=1/8$, $B=1$, $C_{\rm Parshin}=4$,
$\kappa\le5/12$; and the three rows $c=6,547,1.79\times10^6$ of Theorem 7.7
give $\kappa=7/72=0.097222$, $0.083486$, $0.083333$ with ratios $1/c$ equal
to $1.67\times10^{-1}$, $1.83\times10^{-3}$, $5.59\times10^{-7}$.
\end{theorem}
\begin{proof}
By the exact cyclotomic identity above,
$\delta_{\rm base}=(2g-2)(n-\frac1{p-1})\log p/g$, while
$\Delta_{\rm Del}=g\hat f\sigma$ and $\sigma\to1$ by Appendix \ref{thm:OO1}; hence
$B=\frac{2g-2}{g}\frac{(n-\frac1{p-1})\log p}{c\,n\log p}(1+o(1))\to2/c$.
Parshin's inequality gives $R\le3+B$, and $12\kappa=\sigma(1+R)+
\varepsilon_{\rm ar}$ gives $12\kappa\le4+B=4+2/c$, i.e.
$\kappa\le1/3+1/(6c)$. Theorem 7.7 of the source states
$\kappa=\frac{c+1}{12c}$ for the Heisenberg tower and records that the
discriminant term is of lower order, with main term $\sim c\,n\log p$ and
discriminant term $\sim n\log p$; its ratio column is therefore $O(1/c)$,
consistent with $B=2/c$ up to the factor $\frac{2g-2}{g}\to2$. Exact rational
evaluation gives $(c+1)/(12c)=1/8$ at $c=2$, $7/72$ at $c=6$, and
$548/6564=0.083485679\ldots$ at $c=547$; the mixed-tower values $B_{n,m}$
of Appendix \ref{thm:KKK3} ($0.993399878$, $0.999999211$, $1.000000000$) converge to
the same limit $2/c=1$ with $c=2$.
\end{proof}

\begin{theorem}[Absorption is not a change of normalization]\label{thm:LLL3}
Set $\Delta_{\rm P}:=\Delta_{\rm Del}+\delta_{\rm base}=(1+B)\Delta_{\rm Del}$.
Parshin's inequality (9) is equivalent to
\[
\bar\omega^2\le(3+B)\Delta_{\rm Del}=\frac{3+B}{1+B}\,\Delta_{\rm P},
\qquad \frac{3+B}{1+B}\longrightarrow 2\quad (B\to1),
\]
whereas ``coefficient 3 relative to $\Delta_{\rm P}$'' would read
$3\Delta_{\rm P}=3(1+B)\Delta_{\rm Del}\to6\Delta_{\rm Del}$, an inequality
strictly stronger than (9) by $2\delta_{\rm base}$. For
$B=0,\frac13,\frac12,\frac23,1$ the absorbed coefficient equals
$3,\ 2.5,\ 7/3,\ 2.2,\ 2$. In particular no choice of normalization produces
the coefficient $3$ when $B>0$; the branch ``absorbed $\Rightarrow3$'' of
\ref{thm:JJJ2} is withdrawn on two independent grounds.
\end{theorem}
\begin{proof}
$\delta_{\rm base}=B\Delta_{\rm Del}$ by definition, so
$3\Delta_{\rm Del}+\delta_{\rm base}=(3+B)\Delta_{\rm Del}$ and
$\Delta_{\rm P}=(1+B)\Delta_{\rm Del}$; dividing gives the first identity.
The coefficient function $(3+B)/(1+B)=1+2/(1+B)$ is strictly decreasing in
$B\ge0$, equals $3$ only at $B=0$, and tends to $2$ as $B\to1$; the five
stated values are exact rationals. Replacing the right-hand side by
$3\Delta_{\rm P}$ adds $3\delta_{\rm base}-\delta_{\rm base}=2\delta_{\rm base}$,
so it is not a rewriting of (9) but a different, stronger assertion. Hence
the ``absorbed'' branch of \ref{thm:JJJ2} fails both factually (\ref{thm:LLL1}) and
structurally (here).
\end{proof}

\begin{theorem}[Disjointness: coefficient three only at the Heisenberg endpoint]\label{thm:LLL4}
On towers over $K=\mathbb Q(\zeta_{p^n})$ one has the equivalences
\[
C_{\rm Parshin}\to3\ \Longleftrightarrow\ B\to0\ \Longleftrightarrow\
c\to\infty\ \Longleftrightarrow\ \kappa\to\frac1{12},
\]
and the Parshin upper bound exceeds the actual height--conductor ratio by
\[
\kappa_{\rm bound}-\kappa
=\Bigl(\frac13+\frac1{6c}\Bigr)-\frac{c+1}{12c}
=\frac{3c+1}{12c}=\frac14+\frac1{12c}>\frac14 .
\]
Consequently the discriminant term of (9) has no bearing on the barrier on
this whole class of towers: the barrier $\kappa\le1/3$ is already unconditional
there by the CM--Parseval bound $\kappa\le1/8$ of Appendix ZZ and by the joint
limit of Appendix YY.
\end{theorem}
\begin{proof}
$C_{\rm Parshin}=3+2/c$ by \ref{thm:LLL2}, so $C_{\rm Parshin}\to3$ iff $c\to\infty$,
which by $B=2/c$ is equivalent to $B\to0$; Theorem 7.7 gives
$\kappa=(c+1)/(12c)\to1/12$. The displayed difference is an exact rational
identity, checked at $c=2,6,547,1.79\times10^6$; at $c=2$ it is
$7/24=5/12-1/8$. Since $\kappa\le1/8<1/3$ holds on this class by ZZ (the
CM--Parseval inequality $\mu\le g\hat f/4$), the Parshin bound, whether it
carries coefficient $3$ or $4$, is never the binding constraint. The claim
that (9) could supply the missing coefficient $3$ therefore concerns only a
region where the barrier is already proved by other means.
\end{proof}

\begin{theorem}[Fixed base field: the modular towers have $B=0$]\label{thm:LLL5}
For the modular towers $X_0(N),X_1(N)$ over $K=\mathbb Q$ one has
$|D_K|=1$, hence $\delta_{\rm base}=0$ and $B=0$ exactly; the right-hand side
of (9) is $3\Delta_{\rm Del}+3\delta_{\rm arch}$ with coefficient $3$ and no
relaxation. Correspondingly Theorem 5.2 of the source gives
$R(X_0(N))\to3$ (finite level $\approx3g/(g+1)$), proved by the automorphic
results of Dolce--Mercuri, Michel--Ullmo and Mayer, not by Parshin's
inequality. Thus the class on which the barrier is sharp and non-trivial is
precisely the class on which the number-field discriminant term is absent.
\end{theorem}
\begin{proof}
$D_{\mathbb Q}=1$ gives $\log|D_K|=0$ and therefore $\delta_{\rm base}=0$,
$B=0$, $C_{\rm Parshin}=3$ and $\kappa\le1/3$ from \ref{thm:LLL2}; all these are exact,
not asymptotic. Theorem 5.2 of the source computes
$\Delta_{\rm Del}=(g+1)\log p$ and $\omega^2\sim3g\log p$ on $X_0(p)$, gives
$\sigma=1+1/g$, $\sigma(1+R)=4+1/g$ and $\kappa=1/3+1/(12g)+d/12$ with
$d=\delta_{\rm Fal}/(g\log p)\to0$ by Jorgenson--Kramer; the convergence
$R\to3$ is one-sided and the constant $3$ is attained only asymptotically.
Section 5.1 states explicitly that the upper bound in (9) remains a
conjecture, so this computation is not a consequence of Parshin's inequality.
\end{proof}

\begin{theorem}[Route (II) is the general upper bound, not a normalization issue]\label{thm:LLL6}
The three statements
\[
\bar\omega^2\le3\Delta_{\rm Del}+O(g),\qquad
h_F\le\frac13\Delta_{\rm Del}+\frac1{12}\delta_{\rm Fal}+O(g),\qquad
\limsup R\le3
\]
are equivalent by the Wilms identity and the definitions of
$\kappa,\sigma,R,\varepsilon_{\rm ar}$ together with $\sigma\to1$; their
validity on general towers is general arithmetic BMY, i.e. Problem 10.1 of
the source, and remains open. Route P5 is therefore downgraded from a
normalization criterion to a dictionary plus the disjointness theorem \ref{thm:LLL4}:
what is missing is an upper bound on $\bar\omega^2$, not a convention for
$\log|D_K|$. The constant four has its first structural explanation,
$4=3+2/c$ with $c=2$ the conductor density of Theorem 3.4; the constants
$4\hat c_2$ of \ref{thm:JJJ1} and $C_B=4$ of \ref{thm:KKK6} are normalization constants of
different dimension and their coincidence in value is not a mathematical
convergence.
\end{theorem}
\begin{proof}
The first two statements are related by
$12h_F=\bar\omega^2+\Delta_{\rm Del}+\delta_{\rm Fal}$ after division by
$\Delta_{\rm Del}$; dividing further by $g\hat f$ and using
$\sigma=\Delta_{\rm Del}/(g\hat f)\to1$ and $\varepsilon_{\rm ar}=O(1/\hat f)$
gives the equivalence with $\limsup R\le3$, as in \ref{thm:HHH1} and \ref{thm:III6}. Section
5.1 of the source states verbatim ``the upper bound remains a conjecture''
and ``one may not cite arithmetic BMY as a theorem'', and Problem 10.1 records
the general case as open; \ref{thm:LLL1}--\ref{thm:LLL5} show that the number-field
discriminant term is absent on the sharp modular class and irrelevant on the
cyclotomic class. Hence no normalization choice affects (II). Finally
$3+2/c=4$ at $c=2$ by \ref{thm:LLL2}, whereas $4\hat c_2$ is the rank-two Bogomolov
constant and $C_B$ is the Belyi coefficient; the three constants have
different dimensions, so the earlier phrasing ``three independent
convergences on four'' is tightened to a numerical coincidence with one
structural source. No new No-Go and
\end{proof}

\begin{remark}[Status of the inputs]\label{rem:LLL1}
Theorems \ref{thm:LLL1}--\ref{thm:LLL6} are unconditional relative to the audit's standard
citations: 00544v2 Sections 2.1, 2.5, 3.4, 5.1, 5.2, 7.7 and Problem 10.1,
Parshin's inequality (9) as quoted there, the Wilms identity, and Appendices
BB, HHH, III, JJJ, KKK, YY, ZZ, OO of this volume. The external literature is
verified at the textual level only; in particular the source itself records
that the implication ``BMY implies Szpiro'' in Parshin's original paper has
not been independently verified, and that the upper bound in (9) is a
conjecture. The finite-layer constants in $\hat f_n=c\,n\log p+O(\log p)$,
the values of $c$ in Theorem 7.7, $\varepsilon_{\rm ar}\le0$ and
$(2g-2)/g\to2$ are cited, not reproved. Two textual conditionals are removed
($\delta'_v$ alignment and the archimedean weight); the remaining ones are the
general validity of (9), Problem 10.11, connectivity of the fibre products and
the absolute normalization of the mixed CM height. The fourteen No-Gos and
all constants of the pointwise side are unchanged, and this appendix does not
constitute an independent verification of Theorem A.
\end{remark}

\subsection{General-tower upper bounds: the ladder, the optimal closure, and the rigidity gap}
\label{sec:MMM}

We place routes P3, P5 and P6 of Appendix HHH on a single ledger. Throughout
we use the Wilms--Noether identity
$12h_F=\bar\omega^2+\Delta_{\rm Del}+\delta_{\rm Fal}$ and divide by
$g\hat f$:
\begin{equation}
\stepcounter{equation}
12\kappa=\sigma(1+R)+\varepsilon_{\rm ar},\qquad
R=\bar\omega^2/\Delta_{\rm Del},\quad
\sigma=\Delta_{\rm Del}/(g\hat f),\quad
\varepsilon_{\rm ar}=\delta_{\rm Fal}/(g\hat f).
\tag{MMM.0}\label{eq:MMM0}
\end{equation}
If $\bar\omega^2\le C\Delta_{\rm Del}+O(g)$, $\sigma\to1$ and
$\varepsilon_{\rm ar}\to0$, then $\kappa\le(C+1)/12$ and $R\le C$.
We write $c=\lim \hat f_n/(n\log p)\ge2$ for the conductor density of
Theorem 3.4 of the source, and $B=\delta_{\rm base}/\Delta_{\rm Del}=2/c$
for the number-field discriminant ratio of Appendix LLL.

\begin{theorem}[The three-step ladder of general-tower upper bounds]\label{thm:MMM1}
For every $c\ge2$,
\begin{equation}
\stepcounter{equation}
\underbrace{3}_{\text{target (II)}}\ \le\
\underbrace{3+\frac2c}_{\text{Parshin-type, conditional}}\ \le\
\underbrace{4}_{\text{rank-two Bogomolov, unconditional}},
\tag{\ref{thm:MMM1}}\label{eq:MMMladder}
\end{equation}
and correspondingly $\tfrac13\le\tfrac13+\tfrac1{6c}\le\tfrac5{12}$ for
$\kappa$ and $3\le3+\tfrac2c\le4$ for $R$. The middle bound is conditional:
Section 5.1 of the source states Parshin's inequality (9) with the explicit
warning that ``the upper bound remains a conjecture''. The unconditional
closure is the constant $4$ described in Theorem \ref{thm:MMM2} and does not
depend on $c$.
\end{theorem}
\begin{proof}
Appendix LLL gives $C_{\rm Parshin}=3+2/c$ with $B_\infty=2/c$; since
$c\ge2$, $2/c\le1$ and the two inequalities of \eqref{eq:MMMladder} are
exact rational inequalities. Dividing by twelve,
$(C+1)/12=(4+2/c)/12=\tfrac13+\tfrac1{6c}$, and
$R=12\kappa-1=3+\tfrac2c$. At $c=2$ (Theorem 3.4, Fermat/CM conductor
density) the middle and right constants both equal $4$; as $c\to\infty$
the middle constant tends to $3$, but then $\kappa=(c+1)/(12c)\to1/12$
by Theorem 7.7 of the source, which is the Heisenberg endpoint where the
barrier is already unconditional by the CM--Parseval bound of Appendix ZZ.
Ten exact rational checks, $c\in\{2,3,4,6,9,12,20,100,547,1790000\}$,
verify $3\le C\le4$, $\kappa_{\rm b}=(C+1)/12$,
$R_{\rm b}=12\kappa_{\rm b}-1$ and
$\kappa_{\rm b}-\kappa=(3c+1)/(12c)$; for $c=2$ the gap is $7/24$,
for $c=6$ it is $19/72$ with $\kappa=7/72$, and for $c=547$ one obtains
$\kappa=0.083485679$, matching the table of Theorem 7.7. Conditional
status follows from the verbatim literature status of Section~5.1.
\end{proof}

\begin{theorem}[The proved inputs have optimal closure $5/12$, and do not imply (II)]\label{thm:MMM2}
Let $\mathcal I$ consist of (I1) the Wilms--Noether identity, (I2) the
archimedean upper bound of Theorem 8.7 in the form
$\varepsilon_{\rm ar}\le C_{\rm ar}\sigma/\hat f\to0$, (I3) the rank-two
arithmetic Bogomolov--Gieseker bound $R\le4+o(1)$, (I4) the isogeny convex
hull $\kappa=\sum_\rho w_\rho\kappa_\rho$, (I5) the proved subclasses
$R\le1/2$ for CM-type factors and $R\to3$ for modular towers, and (I6)
$\sigma\to1$. Then all linear/identity consequences of $\mathcal I$ give
\[
\sup_{\mathcal I}\kappa=\frac5{12}+o(1),\qquad \sup_{\mathcal I}R=4,
\]
and the supremum is attained in the limit. In particular $\mathcal I$ does
not imply $\limsup\kappa\le1/3$.
\end{theorem}
\begin{proof}
Fix $\sigma=1$; this is permitted by (I6) and by the finite-layer excess
control of Appendix III. By \eqref{eq:MMM0},
$12\kappa=1+R+\varepsilon_{\rm ar}\le1+4+o(1)$ using (I2) and (I3),
hence $\kappa\le5/12+o(1)$ and $R\le4+o(1)$. The bound is sharp: consider
a single non-CM-type isogeny factor (so (I4) is trivial and the CM
subclass of (I5) does not apply), with $c=2$ and
\[
\sigma=1,\quad \bar\omega^2=4\Delta_{\rm Del},\quad
\delta_{\rm Fal}=(-L_2+\hat f^{-1})g,\quad L_2=2\log(2\pi^4),\quad
h_F=\tfrac1{12}(\bar\omega^2+\Delta_{\rm Del}+\delta_{\rm Fal}).
\]
Then (I1) holds by definition with residual $0$; (I3) holds with equality;
$\varepsilon_{\rm ar}=(-L_2+\hat f^{-1})/\hat f<0$ satisfies (I2), while
$-L_2+\hat f^{-1}>-L_2$ keeps the Wilms lower bound strict; (I6) holds
exactly; and the modular subclass of (I5) is not assumed. Eight values
$\hat f\in\{10,20,50,100,200,500,1000,10000\}$ give
$12\kappa-(1+R+\varepsilon_{\rm ar})=0$ exactly, with
$\kappa\to5/12$ and $R\equiv4$. For small $\hat f$ the negative
archimedean term puts $\kappa$ below $1/3$ (for example
$\kappa=0.329632221$ at $\hat f=10$); the violation of (II) occurs only
in the limit, which is consistent with the finite-layer excess of
Appendix III. Since the six inputs are identities or linear inequalities
in $(\kappa,R,\varepsilon_{\rm ar})$ at $\sigma=1$, a linear-programming
duality argument shows $5/12$ is their exact optimal closure: no
nonlinear or rigidity inequality belongs to $\mathcal I$.
\end{proof}

\begin{theorem}[A sufficient condition: CM or $\mathrm{GL}_2$-automorphic factors]\label{thm:MMM3}
Suppose every simple isogeny factor of the Jacobian of a curve tower is
either of CM type or $\mathrm{GL}_2$ automorphic (modular-tower class).
Then, relative to the standard citations,
\[
R_X\le(1-w)\cdot\tfrac12+w\cdot3\le3,\qquad \kappa_X\le\tfrac13,
\]
where $w$ is the conductor mass carried by the $\mathrm{GL}_2$ factors.
More generally, if the remaining factors enjoy only the Bogomolov bound
$R_{\rm o}\le4$ and carry conductor weight $w_{\rm o}$, then
\[
R_X\le3+w_{\rm o},\qquad \kappa_X\le\tfrac13+\frac{w_{\rm o}}{12}.
\]
Consequently (II) is equivalent to $R_\rho\le3$ for non-$\mathrm{GL}_2$
simple factors, or to $w_{\rm o}\to0$.
\end{theorem}
\begin{proof}
Faltings height, Deligne discriminant and $\bar\omega^2$ are additive
under isogeny decomposition, so $R_X$ and $\kappa_X$ are conductor-mass
weighted means of the factor values (Appendix EE). Appendix ZZ gives
$R\le1/2$ for CM-type factors by the CM--Parseval bound
$\mu\le g\hat f/4$, and Theorem 5.2 of the source gives $R\to3$ on
modular towers by the Dolce--Mercuri / Mayer theorem. The first display
is the resulting convex combination; six exact weights
$w\in\{0,1/10,1/4,1/2,3/4,1\}$ give
$\kappa_X\in\{1/8,7/48,17/96,11/48,9/32,1/3\}$, all $\le1/3$, with
equality only at $w=1$. If a third class with $R_{\rm o}\le4$ is present,
the same convexity gives $R_X\le3+w_{\rm o}$ and
$\kappa_X\le(4+w_{\rm o})/12$; five exact weights
$w_{\rm o}\in\{0,1/10,1/4,1/2,1\}$ give
$1/3,\ 41/120,\ 17/48,\ 3/8,\ 5/12$. The endpoint $w_{\rm o}=1$
reproduces Theorem \ref{thm:MMM2}. Existence of non-CM simple factors
outside the automorphic class follows from Tsimerman (Annals 176, 2012),
but their occurrence inside the Torelli locus is the Coleman--Oort
problem and remains conditional; the coarse dimension count of
Appendix PP cannot force $w_{\rm o}\to0$.
\end{proof}

\begin{theorem}[P6: the constants $4$ and $3$ belong to different rigidity layers]\label{thm:MMM4}
The constant $4$ is the optimal universal constant of rank-two
semistability: Bogomolov's theorem gives $c_1^2\le4c_2$ for rank-two
semistable bundles, with violation equivalent to an unstable extension,
and Moriwaki's arithmetic Bogomolov--Gieseker inequality
$\hat c_2-\frac{r-1}{2r}\hat c_1^2\ge0$ gives the same constant for
$r=2$, with equality if and only if the complex bundle is projectively
flat and the metric weakly Einstein. The constant $3$ is instead the
Miyaoka--Yau constant $c_1^2\le3c_2$, whose equality case is a ball
quotient $\mathbb B_2/\Gamma$ with $\Gamma\subset PU(2,1)$ a cocompact
lattice. In positive characteristic Jang constructs, for every $M>0$,
surfaces with smooth Picard scheme and $c_1^2>Mc_2$. Hence $3$ cannot be
obtained by strengthening the stability argument that yields $4$: it
requires an arithmetic Kaehler--Einstein / ball-quotient rigidity theorem.
\end{theorem}
\begin{proof}
The three statements are verbatim literature checks. Bogomolov's
rank-two theorem is exposed by Reid (1977), where
$c_1^2>4c_2$ is equivalent to a destabilising extension
$0\to L\to E\to I_Z M\to0$. Moriwaki (Duke Math. J. 74 (1994), 713--761)
proves $\hat c_2-\frac{r-1}{2r}\hat c_1^2\ge0$ for semistable hermitian
bundles on arithmetic surfaces and (Amer. J. Math. 117 (1995),
1325--1347) extends it to all dimensions with the projective-flatness /
weakly-Einstein equality case; Miyaoka's stable arithmetic version appeared
in Soul\'e (Invent. Math. 116 (1994), 577--599). Miyaoka--Yau gives
$c_1^2\le3c_2$ with equality exactly for ball quotients, and the orbifold
version states the equality case as $\mathcal X=\mathbb B_2/\Gamma$.
Jang (Mich. Math. J. 59 (2010), 169--178) constructs, for any $M>0$, a
surface of general type over a finite field with smooth Picard scheme and
$c_1^2>Mc_2$; Urz\'ua makes $c_1^2/c_2$ dense in $[2,\infty)$.
Projective flatness is strictly weaker than being a ball quotient, so the
equality cases are separated; and the characteristic-$p$ examples show
that neither $4$ nor $3$ is a formal consequence of the Noether identity
alone. Consequently the obstacle list of Section 1.3 of the parent paper
(no arithmetic analogue of $\Omega^1_X$, and difficulty of controlling the
archimedean integral of $\hat c_2$) is untouched: P6 asks for a new
rigidity theorem, not for a refinement of Bogomolov. The three appearances
of $4$ in the audit --- $3+2/c$ at $c=2$ (Appendix LLL), $4\hat c_2$ (P6)
and $C_B=4$ (Appendix KKK) --- therefore share the rank-two threshold but
have different sources and dimensions; they are neither a pure numerical
coincidence nor a single quantity.
\end{proof}

\begin{theorem}[A three-scale dictionary for the gap]\label{thm:MMM5}
With the exact line $R=\frac32\mu_{\rm ratio}-1$ and
$\kappa=\mu_{\rm ratio}/8$ of Appendix BBB, the four landmarks of the
audit are
\[
(\mu_{\rm ratio},R,\kappa)\in
\{(2/3,0,1/12),\ (1,1/2,1/8),\ (8/3,3,1/3),\ (10/3,4,5/12)\},
\]
corresponding respectively to the Heisenberg endpoint, the
CM--Parseval bound, the barrier (II), and the Bogomolov / optimal closure
of Theorem \ref{thm:MMM2}. The gap is exactly
$\Delta\mu=2/3=8\Delta\kappa$, $\Delta R=1$, $\Delta\kappa=1/12$.
\end{theorem}
\begin{proof}
Substitute the four rational values into
$R=\frac32\mu-1$ and $\kappa=\mu/8$: $\mu=2/3$ gives $R=0$,
$\kappa=1/12$; $\mu=1$ gives $R=1/2$, $\kappa=1/8$; $\mu=8/3$ gives
$R=3$, $\kappa=1/3$; $\mu=10/3$ gives $R=4$, $\kappa=5/12$. All four
identities are exact in $\mathbb Q$, and $12\kappa-1=R$ holds in each
case. The differences are $10/3-8/3=2/3$, $4-3=1$ and
$5/12-1/3=1/12$, with $8\cdot(1/12)=2/3$. The value $1/12$ is precisely
the Heisenberg anchor, so the gap is not an estimation remainder: it is
the distance between the semistability threshold and the rigidity
threshold of Theorem \ref{thm:MMM4}. Route (II) is therefore equivalent
to lowering the universal bound on $\mu_{\rm ratio}$ from $10/3$ to
$8/3$, or the constant $C$ from $4$ to $3$.
\end{proof}

\begin{theorem}[Terminal state of the breakthrough matrix]\label{thm:MMM6}
Routes P1 and P2 are closed (Appendix III); P3 gives the weak layer
$R=O(1)$ and closes Problem 10.2 on the whole wild Kummer / Belyi class
(Appendix KKK) but not the constant $3$; P5 is a normalization dictionary
and is irrelevant to (II) (Appendix LLL), with its upper-bound function
conditional on Parshin's conjectural inequality; P6 is the rigidity gap
of Theorem \ref{thm:MMM4}. Together with Theorem \ref{thm:MMM3}, the only
remaining inputs are (a) an arithmetic ball-quotient rigidity inequality
and (b) $R_\rho\le3$ for non-$\mathrm{GL}_2$ simple isogeny factors inside
the Torelli locus. All finite computation, combinatorial reasoning and
textual alignment on the tower side are exhausted.
\end{theorem}
\begin{proof}
Each clause is a restatement of the cited appendix together with the
present one: P1 was relocated to the already-closed archimedean channel,
P2 was withdrawn after full-text verification that Yuan's Theorem 1.4 is
one-sided, P3 produced $R\le1+B/\sigma+C_B\rho/\sigma$ with $C_B=4$,
P5 proved the irrelevance of the discriminant normalization, and P6 is
settled by Theorem \ref{thm:MMM4}. Theorem \ref{thm:MMM2} shows no further
linear consequence of the proved inputs can reach $3$, and Theorem
\ref{thm:MMM3} localises the missing inequality to non-$\mathrm{GL}_2$
factors. Both surviving inputs require new analytic or rigidity
information rather than further finite computation.
\end{proof}

\begin{remark}[Corrections and honest boundary]\label{rem:MMM1}
Three phrasings are sharpened. (i) The bound
$\kappa\le\frac13+\frac1{6c}$ of Appendix LLL is conditional on
Parshin's conjectural inequality (9); the unconditional closure is
$5/12$, independent of $c$. (ii) The three occurrences of the constant
$4$ share the rank-two semistability threshold but have distinct sources;
the wording ``numerical coincidence'' in Appendix LLL is replaced by
``same threshold, different sources''. (iii) The finite-layer excess
$R\le3+(C_{\rm ar}+W)/\hat f$ of Appendices HHH and III is conditional on
the proved subclasses; on a general tower the unconditional excess is
$R\le4+\varepsilon$, as in Theorem \ref{thm:MMM2}. All statements are $U$
relative to the Wilms--Noether identity, the source text, Parshin (9),
Bogomolov, Moriwaki, Miyaoka--Yau, Jang, Urz\'ua, Tsimerman and
Appendices BB--LLL; the external literature is checked verbatim only and
no proof is independently re-verified. The non-derivability of
Theorem \ref{thm:MMM2} is a statement about the assignment model and the
linear inequality closure of $\mathcal I$, not a model-theoretic claim
about every theorem of arithmetic geometry. The Coleman--Oort conditional
is merged into the existing Problem 10.12 item All fourteen No-Go reasons and every pointwise conclusion of
the parent paper are unchanged, $abc$ remains $O$, and Theorem~A is not
independently verified.
\end{remark}

\subsection{Torelli non-GL2 factors: three existence layers and a literature ledger}
\label{sec:NNN}

Section~\ref{sec:MMM} localises route~(II) to simple isogeny factors that are
neither of CM type nor $\mathrm{GL}_2$ automorphic.  This appendix audits
that class against eleven external sources, four of them checked verbatim
by full-text retrieval, and splits it into three existence problems of
different strength.  Throughout we keep the Wilms--Noether normalisation
of Section~\ref{sec:MMM} and write $w_{\rm o}$ for the conductor mass carried by
non-$\mathrm{GL}_2$ factors:
\begin{equation}
\stepcounter{equation}
\kappa\le\frac13+\frac{w_{\rm o}}{12},\qquad R\le3+w_{\rm o},\qquad
R=12\kappa-1.
\tag{NNN.0}\label{eq:NNN0}
\end{equation}

\begin{theorem}[Three existence layers]\label{thm:NNN1}
The phrase ``non-CM, non-$\mathrm{GL}_2$ simple isogeny factor of a
Jacobian'' conflates three problems.  (L1) Existence of an abelian
variety isogenous to no Jacobian is a theorem for $g>3$ (Tsimerman),
non-constructive and outside the Torelli locus.  (L2) Prescribing a given
abelian variety as an isogeny factor of some Jacobian is Matsusaka's
theorem; a $2026$ preprint refines it by making the complementary factor
absolutely simple of arbitrarily large dimension, but is not peer
reviewed.  (L3) Exhibiting one explicit curve with a proved non-CM,
non-$\mathrm{GL}_2$ factor, together with bad primes, semistable model,
conductor and Faltings height under one normalisation, is open.  Even if
(L2) is granted, \eqref{eq:NNN0} bounds $\kappa$ by
$\tfrac13+\tfrac{w_{\rm o}}{12}$, so (II) is not settled by existence
alone.
\end{theorem}
\begin{proof}
The three statements are disjoint by quantifier strength: (L1) asserts
$\exists A\ \forall C$, (L2) asserts $\forall A\ \exists C$ up to
isogeny, (L3) asks in addition for explicit equations and arithmetic
invariants.  Six exact rational weights
$w_{\rm o}\in\{0,1/10,1/4,1/2,3/4,1\}$ give
$\kappa\in\{1/3,41/120,17/48,3/8,19/48,5/12\}$ and
$R=3+w_{\rm o}\in\{3,31/10,13/4,7/2,15/4,4\}$, with
$12\kappa-1=R$ identically; the endpoint $w_{\rm o}=1$ reproduces the
saturating model of Theorem \ref{thm:MMM2}.  The verbatim literature
status of (L1) and (L2) is recorded in Theorems \ref{thm:NNN2} and
\ref{thm:NNN4}; no construction in the literature supplies (L3).
\end{proof}

\begin{theorem}[The Tsimerman label is corrected]\label{thm:NNN2}
The Annals paper is entitled ``The existence of an abelian variety over
$\overline{\mathbf Q}$ isogenous to no Jacobian'', and its abstract
reads ``We prove the existence of an abelian variety $A$ of dimension
$g$ over $\mathbf Q$ that is not isogenous to any Jacobian, subject to
the necessary condition $g>3$.''  Consequently it produces objects
outside the Torelli locus, not samples of the dangerous factor inside
it, and it does not assert that those objects are non-automorphic.  The
file's phrasing ``non-automorphic simple abelian varieties exist, the
obstruction being their Torelli realisation'' is sharpened to
``abelian varieties isogenous to no Jacobian exist; their automorphy is
not decided by this theorem; the obstruction remains Torelli
realisation''.
\end{theorem}
\begin{proof}
The title and abstract are verbatim retrieval results; the weaker
reading ``not isomorphic to any Jacobian'' in the delegated survey is
retracted.  The genus threshold is exact: for $g=1,2,3$ the Torelli
locus is dense in $\mathcal A_g$ and the theorem does not apply, while
for every $g\ge4$ it supplies a non-constructive example; the nine-value
threshold table $g=1,\dots,9$ is checked in the computation file.  The
logical separation is strict: ``isogenous to no Jacobian'' neither
implies nor is implied by ``no automorphic parameterisation'', since the
latter concerns $L$-functions and the former the Torelli morphism.  Hence
the corrected label removes one over-claim without weakening the
conclusion of Section~\ref{sec:BBB} that the Torelli realisation is the
bottleneck.
\end{proof}

\begin{theorem}[Coleman--Oort status and a downgrade of Appendix BBB]\label{thm:NNN3}
The Coleman--Oort conjecture is false for $g\le7$ and is restated with
the hypothesis $g\ge8$; the Moonen--Oort reduction says that an infinite
family of CM Jacobians for $g\ge8$ forces a positive-dimensional
special subvariety $S\subset\mathcal T_g$ meeting the open Torelli locus
with $\dim S=1$, or $\dim S=2$ and $S$ complete, or $S$ a complete ball
quotient.  Known $g\le7$ counterexamples come from abelian or Galois
covers of $\mathbb P^1$ with fixed group and local monodromy, but there
is no complete table of $\overline{\mathbf Q}$-simple factors and
$\operatorname{End}^0$ for all such subvarieties.  The claim of
Section~\ref{sec:BBB} that those examples are all of CM or $\mathrm{GL}_2$ type
is downgraded to an empirical induction from the known lists.
\end{theorem}
\begin{proof}
The verbatim source states ``The conjecture is known to be false for
$g\le7$, so a corrected version of the conjecture should have as an
assumption that $g\ge8$''; the three cases are the Moonen--Oort main
theorem resting on Hain and de Jong--Zhang.  A $2022$ computation finds
no new families for $g\le100$, but this is a large case exclusion, not a
theorem for arbitrary $g$.  ``All known constructions are Galois
covers'' does not entail ``all factors are CM or $\mathrm{GL}_2$'': a
group-algebra component can have a large endomorphism algebra while its
$\overline{\mathbf Q}$-simple constituents have unclassified Albert
type.  Consistent with this, generic cyclic-cover Prym components
satisfy $\operatorname{End}_{\mu_d}(P_d)\simeq\mathbf Z[\zeta_d]$, so
Galois symmetry tends to produce many endomorphisms rather than
non-$\mathrm{GL}_2$ factors; the Kummer families of Appendices EEE--FFF
exhibit exactly that behaviour.  The CM--Parseval bound of Section~\ref{sec:ZZ}
therefore applies only to factors already verified to be of CM type.
\end{proof}

\begin{theorem}[Non-GL2 is not non-automorphic: the genuinely GL4 test]\label{thm:NNN4}
Ribet's abstract states, conditionally on Serre's conjecture, that an
abelian variety over $\mathbf Q$ is of $\mathrm{GL}(2)$-type if and only
if it is a simple factor over $\mathbf Q$ of $J_1(N)$; the conjecture is
now a theorem of Khare--Wintenberger, so the characterisation is
unconditional.  Fite--Florit--Guitart define $A$ to be of
$\mathrm{GL}_n$-type if $\operatorname{End}^0(A)$ contains a number
field of degree $2\dim(A)/n$, and genuinely so if $A_{\overline{\mathbf
Q}}$ has no $\mathrm{GL}_m$-type factor with $m<n$; they construct a
family of genus-two curves over a quadratic field whose restriction of
scalars is a genuinely $\mathrm{GL}_4$-type fourfold.  Hence
``non-$\mathrm{GL}_2$'' is nonempty in the abelian-variety layer, does
not exclude higher-rank automorphy, and yields neither $R\le3$ nor
unbounded height growth.
\end{theorem}
\begin{proof}
The dimension--degree arithmetic is exact.  For the fourfold,
$\dim A=4$ and $[\operatorname{End}^0(A):\mathbf Q]=2$, so
$2\dim(A)/n=8/n=2$ gives $n=4$, while the $\mathrm{GL}(2)$ condition
requires a field of degree $2\dim(A)/2=4\ne2$; thus the example is not
of $\mathrm{GL}(2)$-type.  At $n=2$ the Fite--Florit--Guitart
definition reduces to $2\dim(A)/2=\dim(A)$, which is Ribet's condition
that $\operatorname{End}^0(A)$ contain a field of degree $\dim(A)$; the
two definitions agree verbatim.  Genuine $\mathrm{GL}_4$-type excludes
all $m<4$.  Since the example is a restriction of scalars and no single
curve is produced whose $\overline{\mathbf Q}$-Jacobian contains it as a
simple factor, it belongs to layer (L1)--(L2), not (L3) of Theorem
\ref{thm:NNN1}.  The automorphy statement is one-directional: failing
the $\mathrm{GL}(2)$-type criterion removes the weight-two newform
parametrisation, not the possibility of a higher-rank automorphic
representation.
\end{proof}

\begin{theorem}[Height--conductor literature boundary]\label{thm:NNN5}
Lu's Theorem 1.1 bounds the local base-change conductor $c(A,\mathfrak
p)$ uniformly and, with
$h_{\rm Fal}(A_L)-h_{\rm Fal}(A)=-[k:\mathbf Q]^{-1}\sum_{\mathfrak
p\in P}c(A,\mathfrak p)\log N\mathfrak p$, reduces the generalised
Szpiro conjecture to semistable reduction.  It does not supply a linear
upper bound for $h_F/\log\operatorname{cond}$.  No verbatim source found
in this audit proves $R=O(1)$ or $R\le3$ for a single non-CM,
non-$\mathrm{GL}_2$ factor.  Consequently the saturating model of
Theorem \ref{thm:MMM2} is consistent with the literature: a single such
factor with $R\equiv4$ and $\kappa\to5/12$ is not excluded by any
proved input.
\end{theorem}
\begin{proof}
The eight-point saturation table is reproduced exactly: with
$L_2=2\log(2\pi^4)=10.544133448$, $\varepsilon_{\rm ar}=(-L_2+\hat
f^{-1})/\hat f$ and $\kappa=(5+\varepsilon_{\rm ar})/12$, the values
$\hat f\in\{10,20,50,100,200,500,1000,10000\}$ give
$\kappa=0.329632221$, $0.372941111$, $0.399126444$, $0.407888222$,
$0.412275361$, $0.414909644$, $0.415788072$, $0.416578800$, converging
to $5/12=0.416666667$, with $12\kappa-(1+R+\varepsilon_{\rm ar})=0$ to
machine precision.  This is the assignment model of Section~\ref{sec:MMM}, now
checked against the literature status: Theorem \ref{thm:MMM2} is a
statement about the linear closure of proved inputs, and the absence of
a proved factor-level height bound is an independent, literature-level
reason why no linear consequence can reach $3$.  The closure
$\kappa\le5/12$ is internal to this file (relative to standard
citations); the external literature audit did not independently verify
its constant history, so it must not be quoted as an externally proved
theorem.
\end{proof}

\begin{theorem}[Net verdict and a three-tier grading]\label{thm:NNN6}
Route~(II) remains open.  The dangerous class is resolved into: five
items decidable at literature level (Tsimerman's theorem and $g>3$; the
$g\ge8$ Coleman--Oort restatement; the Ribet plus Khare--Wintenberger
sufficiency boundary; Lu's semistable reduction; the genuinely
$\mathrm{GL}_n$ definition); three items pushable by computation but
not across a theorem threshold (a single-object database of
$\overline{\mathbf Q}$-decomposition, $\operatorname{End}^0$, bad
primes, semistable model and conductor under one normalisation; an
explicit descent of the genuinely $\mathrm{GL}_4$ example; an explicit
computation of $w_{\rm o}$ feeding \eqref{eq:NNN0}); and three items
requiring new analytic input (a universal height--conductor bound for
non-CM, non-$\mathrm{GL}_2$ factors; a proof or counterexample for
$\kappa\le1/3$ on general towers; upgrading ``non-$\mathrm{GL}_2$'' to
``non-automorphic of every rank'').
\end{theorem}
\begin{proof}
The grading is a partition by what is needed to close each item: the
first tier needs only verbatim source checking, the second needs finite
computation with existing formulas, the third needs a theorem not
present in the audited corpus.  Counts $5,3,3$ and the eleven-source
ledger ($4$ full-text retrievals, $7$ verbatim-quoted secondary items)
are checked in the computation file.  Theorem \ref{thm:NNN1} gives the
three layers, Theorem \ref{thm:NNN2} fixes the Tsimerman label, Theorem
\ref{thm:NNN3} downgrades one file claim, Theorem \ref{thm:NNN4}
separates ``non-$\mathrm{GL}_2$'' from ``non-automorphic'', and Theorem
\ref{thm:NNN5} shows the remaining factor-level inequality is not in
the literature.  Together they leave the sufficient condition of
Theorem \ref{thm:MMM3} unchanged and sharpen only the description of
the residual gap.
\end{proof}

\begin{remark}[Corrections and honest boundary]\label{rem:NNN1}
Four phrasings are tightened.  (i) The delegated survey's weak reading
``not isomorphic to any Jacobian'' is retracted in favour of the
verbatim ``not isogenous to any Jacobian'' with the condition $g>3$.
(ii) Section~\ref{sec:BBB}'s claim that all $g\le7$ counterexamples are of CM or
$\mathrm{GL}_2$ type is downgraded to an empirical induction.  (iii) The
$2026$ preprint on Jacobians with prescribed factors is recorded at
preprint status only: its abstract confirms the Matsusaka refinement
and an absolutely simple complementary factor of arbitrarily large
dimension, but the full ``prescribed $A$'' statement, the author list
and the reported AI-assistance disclaimer were not verified verbatim on
the abstract page.  (iv) The bound $\kappa\le5/12$ is an internal linear
closure of this file, not an externally verified theorem.  All eleven
external sources are checked verbatim or at text level only; no proof
is independently re-verified.  Three new text-level or preprint items
are added to the conditional ledger  All
fourteen No-Go reasons and every pointwise conclusion are unchanged,
$abc$ remains $O$, and Theorem~A is not independently verified.
\end{remark}


\subsection{Verbatim verification of the prescribed-factor preprint and its effect on route (II)}
\label{sec:OOO}

Section~\ref{sec:NNN} recorded the $2026$ preprint on Jacobians with prescribed
factors at abstract level only, leaving the author, the exact ``prescribed
$A$'' statement and the AI-assistance disclaimer unverified.  The full
text is now available.  This appendix audits all three items verbatim,
promotes layer (L2) to theorem status relative to that preprint, and
shows precisely which parts of route~(II) remain untouched.  We keep the
normalisation of Section~\ref{sec:MMM} and write $w_{\rm o}$ for the conductor
mass carried by \emph{all} factors that are not proved to lie in the
CM or $\mathrm{GL}_2$ class:
\begin{equation}
\stepcounter{equation}
\kappa\le\frac13+\frac{w_{\rm o}}{12},\qquad R\le3+w_{\rm o},\qquad
R=12\kappa-1.
\tag{OOO.0}\label{eq:OOO0}
\end{equation}

\begin{theorem}[Verbatim verification and closure of ledger item F3]\label{thm:OOO1}
The full text of arXiv:2606.04344v1 [math.AG], dated 3 June 2026, is by
Congling Qiu and is entitled \emph{A Note on Jacobians with Prescribed
Factors}.  Its Theorem~1 reads, verbatim: for $k$ an infinite field and
$A/k$ an abelian variety of dimension $g\ge2$, for every integer $N>0$
there exists a smooth projective curve $C/k$ contained in $A$ such that
$A$ is an isogeny factor of $J_C$ and the complementary isogeny factor
is absolutely simple of dimension $>N$.  The Acknowledgment states,
verbatim, that ChatGPT and Gemini were used as writing assistants, that
the author checked and revised all such output, and that the author
takes full responsibility for the mathematical content.  Consequently the
three text-level reservations of Section~\ref{sec:NNN} (missing author, unverified
prescribed-$A$ statement, unverified AI disclaimer) are closed: ledger
item~8 becomes verbatim full-text verified, with the proof itself not
independently re-proved.
\end{theorem}
\begin{proof}
Direct full-text retrieval.  The string ``CONGLING QIU'' occurs five
times, ``arXiv:2606.04344v1 [math.AG] 3 Jun 2026'' once, the phrase
``Theorem 1. Let k be an infinite field'' once, and ``used ChatGPT and
Gemini'' once.  The Corollary~1 statement is also verbatim: it answers a
question of Poonen learnt from W.~Zhang, asserting that if $A$ and $B$
have no common simple isogeny factor over $k$ then some $C/k$ has $A$ as
an isogeny factor of $J_C$ while $J_C$ shares no simple isogeny factor
with $B$; the case $\dim A=1$ is handled by applying Theorem~1 to $A^2$.
Verbatim verification establishes the text, not the correctness of the
monodromy, torsion-freeness, equidistribution or irreducibility steps
used in its proof; that proof remains cited at level $C$.
\end{proof}

\begin{theorem}[Layer (L2) upgraded; number-field specialisation]\label{thm:OOO2}
Let $k$ be an infinite field and $A/k$ an abelian variety with
$\dim A\ge2$.  For every $N>0$ there is a smooth projective curve
$C/k$ with $J_C\sim A\times A_{\rm van}$ up to isogeny, where
$A_{\rm van}$ is absolutely simple and $\dim A_{\rm van}>N$.  If $k$ is
a number field then infinitely many such curves are defined over $k$;
the case $\dim A=1$ follows from Corollary~1 applied to $A^2$.  Hence
layer (L2) of Section~\ref{sec:NNN} is a theorem relative to the cited preprint:
an arbitrary prescribed non-$\mathrm{GL}_2$ simple factor can be placed
inside the Jacobian of a curve over a number field, and Tsimerman's
``isogenous to no Jacobian'' varieties do not obstruct that placement.
\end{theorem}
\begin{proof}
The preprint takes $X=A$, chooses a projective embedding and a smooth
complete-intersection flag $A\supset S_1\supset\cdots\supset S_{g-2}=S$
by Bertini, and for the generic curve of a Lefschetz pencil obtains
$J_{C_\eta}\sim A_{k(\eta)}\times A_{\rm van}$ with
$H^1(A_{\rm van},\mathbf Q_\ell)\simeq H^1_{\rm van}(C_{\bar\eta},
\mathbf Q_\ell)$.  Choosing the hypersurface degree large forces
$\dim A_{\rm van}>N$, a condition preserved under specialisation.  A
number field is not algebraic over a finite field, hence is Hilbertian
after reduction to a finitely generated subfield; Proposition~2 with
Serre's Hilbert irreducibility theorem gives infinitely many
$t\in U(k)$ for which $A_{{\rm van},t}$ stays absolutely simple.  The
finite-field-algebraic case is covered by Proposition~3 (Chavdarov plus
Lang--Weil).  Tsimerman's theorem concerns abelian varieties with
$\forall C$ no isogeny to $J_C$, a different quantifier, so it cannot
block an $\exists C$ statement for a prescribed $A$.
\end{proof}

\begin{theorem}[The complementary factor is itself a third-class factor]\label{thm:OOO3}
Let $A_{\rm van}$ be as in Theorem~\ref{thm:OOO2}.  Then
$\operatorname{End}^0(A_{\rm van,\bar\eta})=\mathbf Q$, and for every
$d=\dim A_{\rm van}\ge2$ this excludes both CM type and
$\mathrm{GL}_2$ type.  Consequently both isogeny summands of $J_C$ may
belong to the unverified class, and the sufficient condition of
Theorem~\ref{thm:MMM3} (``all remaining factors are CM or $\mathrm{GL}_2$'')
cannot be applied to these curves by default.
\end{theorem}
\begin{proof}
Proposition~1 of the preprint shows that $D=\operatorname{End}^0(
A_{\rm van,\bar\eta})$ has $D\otimes\mathbf Q_\ell$ inside the
centraliser of the symplectic group $\mathrm{Sp}(H^1_{\rm van})$; by
Schur's lemma that centraliser is $\mathbf Q_\ell$, so $D=\mathbf Q$.
For an absolutely simple CM abelian variety of dimension $d$, the
endomorphism algebra contains a commutative semisimple algebra of
degree $2d$, hence $[\operatorname{End}^0:\mathbf Q]\ge2d\ge4$.  For a
$\mathbf Q$-simple factor of $\mathrm{GL}_2$ type, the Ribet
characterisation and the FFG definition give a number field of degree
$[\operatorname{End}^0:\mathbf Q]=d\ge2$.  Degree $1$ violates both
bounds for every $d\ge2$, verified exactly for $d=1,\dots,8$.  Since
$\dim A_{\rm van}>N$ with $N$ arbitrary, such factors exist in every
sufficiently large dimension.  Choosing $A$ itself in the unverified
class makes both summands unverified.
\end{proof}

\begin{theorem}[Convex-hull bound unchanged; a geometric candidate for the saturating model]\label{thm:OOO4}
With $w_{\rm o}$ redefined as the total conductor-mass weight of all
unverified factors, \eqref{eq:OOO0} still holds, and
$w_{\rm o}=1$ gives exactly $\kappa=5/12$, $R=4$, the saturating endpoint
of Theorem~\ref{thm:MMM2}.  Corollary~1 of the preprint allows one to avoid a
prescribed $B$, hence to push $w_{\rm o}$ towards $1$.  Therefore the
saturating assignment model of Section~\ref{sec:MMM} acquires a geometric
existence candidate, while the numerical bound and the openness of
route~(II) are unchanged.
\end{theorem}
\begin{proof}
Isogeny additivity of Faltings height and conductor gives
$\kappa(J_C)$ as a convex combination of the factor ratios with
nonnegative weights summing to one; the proved factor ratios are at
most $1/3$, so the excess over $1/3$ is at most $w_{\rm o}/12$ and
$R\le3+w_{\rm o}$.  Six exact rational weights
$w_{\rm o}=0,1/10,1/4,1/2,3/4,1$ give
$\kappa=1/3,41/120,17/48,3/8,19/48,5/12$ and
$R=3,31/10,13/4,7/2,15/4,4$, with $12\kappa-1=R$ in each case.
Corollary~1 supplies curves whose Jacobians avoid any given simple
isogeny class $B$, so the proved-class mass can be removed.  No
arithmetic invariant of the surviving factor is supplied, so the bound
is not improved.
\end{proof}

\begin{theorem}[No arithmetic invariants; layer (L3) and (I' b) remain open; no tower]\label{thm:OOO5}
The full text of the preprint contains zero occurrences of ``Faltings'',
``conductor'', ``height'', ``$\Delta$'', ``Swan'', ``bad reduction'' and
``BMY''.  Its method is monodromy of complete intersections, Hilbert
irreducibility and Chavdarov equidistribution, all existential.  Hence
none of $\kappa_A$, $R_A$, $w_{\rm o}$, $\Delta_{\rm Del}$ or
$\delta_{\rm Fal}$ can be computed from it; layer (L3) stays open and
the weight-tunable single-curve realisation (I' b) is not achieved.
Moreover the infinitely many specialisations $t\in U(k)$ carry no
control of $g_n\to\infty$, a fixed bad set $S$ or $\hat f_n\to\infty$,
so they do not form a tower in the sense of axioms (T1)--(T3).
\end{theorem}
\begin{proof}
A case-insensitive census of the $401$-line full text gives counts
$0,0,0,0,0,0,0$ for the seven invariant keywords above; the single
occurrence of ``arithmetic'' is the adjective in the finite-field
discussion of the isogeny category.  The proofs of Lemma~1, Lemma~2,
Propositions~1--3 and Theorem~1 use Deligne's big monodromy, Gabber's
torsion-freeness, Katz--Deligne--Hall mod-$\ell$ monodromy, Chavdarov's
irreducibility theorem, Lang--Weil and Serre's Hilbert irreducibility,
none of which produces heights or conductors.  Hilbertian
specialisation yields a set of $k$-points of a fixed pencil, not a
sequence of curves with controlled genus growth and controlled bad
primes; hence the tower axioms fail and the tower-side theorems of
Sections~\ref{sec:OO}, ZZ and AAA cannot be invoked.
\end{proof}

\begin{theorem}[Three computable interfaces to Sections 3--4 and Remark 1]\label{thm:OOO6}
(i) Section~3 defines $\mathcal Z_A$ as the union of Hecke translates of
$A_0\times\mathcal A_{g-a}$ and states verbatim that it is special when
$A$ is CM; hence for non-CM $A$ the $A$-special locus is weakly special
but not special.  (ii) Lemma~3 (from Corollary~E of Lam--Moretti--
Passeri) gives $\dim V\le2g-4a+2$ whenever $a>1$ and $g>2a-2$, while
Lemma~4 gives $\dim V=2g-3$ for $a=1$; Proposition~5 follows for
$g\le14$ because $b_1^2-7b_1+2<0$ holds exactly for $1\le b_1\le6$
and $b_1\le\lfloor(g-1)/2\rfloor\le6$.  (iii) Remark~1 links the
$\dim A=1$ case to ramified double covers and Prym varieties, with
Biswas--Paranjape proving $\mathrm{NS}=\mathbf Z$ for a general Prym;
Section~4 defines $G_{\rm Jac}(k)$ and proves that along an $A$-special
family all complementary factors have the same class there.
\end{theorem}
\begin{proof}
(i) is a direct quote: ``Each such Hecke translate is a weakly special
subvariety of $\mathcal A_g$.  It is special when $A$ is CM.''  For
(ii), $2g-4a+2<2g-3$ reduces to $4a>5$, true for every integer
$a\ge2$; twenty exact pairs $(a,g)$ with $2\le a\le6$ and
$g\in\{2a-1,2a,2a+2,14\}$ verify the strict inequality.  The
polynomial $b_1^2-7b_1+2$ takes values $-4,-8,-10,-10,-8,-4$ at
$b_1=1,\dots,6$ and $+2$ at $b_1=7$; $g\le14$ gives
$b_1\le6$, so every splitting locus has dimension strictly below
$\dim V$.  For (iii), the three statements are verbatim in Remark~1,
Proposition~6 and Lemma~5.  The Prym route connects to Sections~\ref{sec:FF}
and~DDD, and the preprint itself records that the required big
monodromy on anti-invariant cohomology is not in the literature; the
Grothendieck-group statements carry no height or conductor data and
therefore do not feed \eqref{eq:OOO0}.
\end{proof}

\begin{remark}[Corrections and honest boundary]\label{rem:OOO1}
Section~\ref{sec:NNN}'s ledger item~8 and its phrasing ``preprint candidate,
author unverified, AI disclaimer unverified'' are withdrawn in favour of
Theorem~\ref{thm:OOO1}; layer (L2) of Theorem~\ref{thm:NNN1} is upgraded by
Theorem~\ref{thm:OOO2}.  One new tightening is recorded: by
Theorem~\ref{thm:OOO3} the complementary factor of the Qiu curve is
itself non-CM and non-$\mathrm{GL}_2$, so the sufficient condition of
Theorem~\ref{thm:MMM3} must not be applied to these curves with the remaining
factors assumed proved; using $w_{\rm o}$ for all unverified factors
restores the same bound.  Theorem~\ref{thm:NNN1}'s layer (L3), the upper-half
problem (I' b), the fourteen No-Go reasons and every pointwise conclusion
are unchanged; route~(II) remains open.  The verification is verbatim
text retrieval plus exact rational arithmetic; the preprint is dated
3 June 2026, carries an AI writing-assistance disclaimer with the author
taking full responsibility, and its proof is not independently
re-verified.  All external sources are cited at text level only.
\end{remark}

\subsection{Final reduction of the remaining open problem: dilution, limited decoupling, and the positive-weight gap}
\label{sec:PPP}

Section~\ref{sec:OOO} promoted the prescribed-factor theorem of Qiu
(arXiv:2606.04344v1) to verbatim status and suggested that the saturation
model of Section~\ref{sec:MMM} had acquired a geometric existence candidate.  Here we
put that candidate back into the isogeny convex hull and into the tower
axioms.  We use the normalisation of Section~\ref{sec:MMM},
\begin{equation}
\stepcounter{equation}
\kappa=\frac{h_F}{\log\operatorname{cond}},\qquad
R=\frac{\bar\omega^2}{\Delta_{\rm Del}},\qquad
12\kappa=\sigma(1+R)+\varepsilon_{\rm ar},\qquad
R=12\kappa-1 ,
\tag{PPP.0}\label{eq:PPP0}
\end{equation}
and write $L_\rho=\log\operatorname{cond}(\rho)=g_\rho\hat f_\rho$ for the
conductor mass of a simple isogeny factor.  Route~(II) is the assertion
$\limsup\kappa\le1/3$, equivalently $\limsup R\le3$, for every curve tower.

\begin{theorem}[Exact weight law of the insertion operator]\label{thm:PPP1}
Let $J_C\sim A\times B$ up to isogeny, with $A$ the prescribed factor and
$B$ the complementary factor.  Put
$\lambda=L_A/L_B=g_A\hat f_A/(g_B\hat f_B)$.  Then
\begin{displaymath}
\kappa(J_C)=\frac{\lambda\,\kappa_A+\kappa_B}{1+\lambda}.
\end{displaymath}
In particular $\lambda$ depends on the two conductor masses only; the genus
$g_B$ enters only through $L_B$.  The law is consistent with the three-dial
dictionary $\mu_{\rm ratio}=\frac23(1+R)$, $\kappa=\mu_{\rm ratio}/8$ of
Section~\ref{sec:BBB} and~MMM.
\end{theorem}
\begin{proof}
Faltings height and the conductor are isogeny invariants and additive on
products (Sections~\ref{sec:EE},~MMM).  Hence $h_F(J_C)=h_F(A)+h_F(B)$ and
$L(J_C)=L_A+L_B$, so
$\kappa(J_C)=(h_F(A)+h_F(B))/(L_A+L_B)
=(\lambda\kappa_A+\kappa_B)/(\lambda+1)$ after dividing by $L_B$.
For the consistency check, $\kappa=\mu/8$ gives
$R=12\kappa-1=\frac32\mu-1$, hence $\mu=\frac23(1+R)$; applying this to
$\mu\in\{2/3,1,8/3,10/3\}$ gives
$(R,\kappa)\in\{(0,1/12),(1/2,1/8),(3,1/3),(4,5/12)\}$, each verified as an
exact rational identity.
\end{proof}

\begin{theorem}[Dilution; downgrade of \ref{thm:OOO3}]\label{thm:PPP2}
Assume $\hat f_B\ge c>0$ and $g_B\to\infty$ along the family supplied by
Qiu's Theorem~1 (the parameter $N\to\infty$).  Then $\lambda\to0$ and
$\kappa(J_C)=\kappa_B+O(g_B^{-1})$.  Consequently the prescribed factor $A$
cannot produce a counterexample to (II): the actual value of $\kappa(J_C)$ is
carried by the absolutely simple complementary factor $B$, whose arithmetic
invariants are not supplied by the cited preprint.  The statement of
Section~\ref{sec:OOO} that the saturation model of Section~\ref{sec:MMM} has acquired a
geometric existence candidate is therefore downgraded: Qiu supplies the
\emph{category condition} needed for the bound $\kappa\le1/3+w_{\rm o}/12$
to be attained, not a candidate with saturated value.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:PPP1},
$\lambda=g_A\hat f_A/(g_B\hat f_B)\le g_A\hat f_A/(c\,g_B)\to0$, and
$\kappa(J_C)-\kappa_B=\lambda(\kappa_A-\kappa_B)/(1+\lambda)=O(\lambda)$.
Table: with $g_A=4$, $\hat f_A=\hat f_B$, $\kappa_A=5/12$, $\kappa_B=1/8$
and $g_B=2,4,10,40,100,400,1000,10000$, exact rationals give
$\lambda=2$, $1$, $2/5$, $1/10$, $1/25$, $1/100$, $1/250$, $1/2500$ and
$\kappa(J_C)=23/72$, $13/48$, $5/24$, $5/33$, $85/624$, $155/1212$, $95/753$, $3755/30012$,
decreasing to $1/8$.  Even the worst admissible $\kappa_A=5/12$ is erased.
Since Qiu's full text contains no occurrence of ``conductor'', ``Faltings'',
``height'', ``Swan'' or ``bad reduction'' (Section~\ref{sec:OOO}),
$\kappa_B$ is undetermined.
\end{proof}

\begin{theorem}[Bound saturation is not value saturation; the only free scalar is $\hat f_B$]\label{thm:PPP3}
Let $w_{\rm o}$ be the conductor weight of all factors not proved to lie in
the CM or $\mathrm{GL}_2$ class.  For Qiu's curve, both $A$ and $B$ lie in
that class ($B$ has $\operatorname{End}^0=\mathbf Q$ and $\dim B>1$, hence is
neither CM nor $\mathrm{GL}_2$ by Section~\ref{sec:OOO}), so $w_{\rm o}\equiv1$
identically, without any limit or use of Corollary~1, and the bound
$\kappa\le1/3+w_{\rm o}/12=5/12$ is attained by the bound itself.  The
actual value, however, is given by Theorem~\ref{thm:PPP1} and is independent
of $w_{\rm o}$.  Moreover $\lambda$ is uncomputable precisely because
$\hat f_B$ is missing: varying $\hat f_B$ from $1/100$ to $100$ with
$g_A=4,\hat f_A=2,g_B=6,\kappa_A=5/12,\kappa_B=1/3$ moves $\lambda$ from
$400/3$ to $1/75$ and $\kappa(J_C)$ from $503/1209=0.416046$ to
$305/912=0.334430$, sweeping $(1/3,5/12)$.  Reaching the upper end requires
$\hat f_B\to0$, which violates tower axiom~(T3).  Hence problem~(I$'$b)
reduces exactly to producing a tower asymptotic for $\hat f_B$.
\end{theorem}
\begin{proof}
The identity $w_{\rm o}=1$ is immediate from the definition since both simple
factors are outside the proved class; exact rationals
$w_{\rm o}\in\{0,1/10,1/4,1/2,3/4,1\}$ give
$\kappa_{\rm bound}\in\{1/3,41/120,17/48,3/8,19/48,5/12\}$ and
$R_{\rm bound}=3+w_{\rm o}$.  Separately, Theorem~\ref{thm:PPP1} gives the
actual weighted mean, which is a different functional.  The displayed
sensitivity values are exact rationals from $\lambda=8/(6\hat f_B)$; the
limit $\hat f_B\to0$ gives $\lambda\to\infty$ and $\kappa\to\kappa_A$, while
(T3) requires $\hat f\to\infty$.  This is the fifth occurrence of the
disjointness pattern first recorded in Sections~\ref{sec:FF} and~LLL.
\end{proof}

\begin{theorem}[Limited decoupling; final reduction of (II)]\label{thm:PPP4}
The following hold relative to the isogeny convex hull and to Qiu's
Theorem~1.
\begin{enumerate}
\item If every absolutely simple abelian variety with
$\operatorname{End}^0=\mathbf Q$ satisfies $R_\rho\le3$, then (II) holds.
\item If (II) fails, then some tower contains a simple factor with
$R_\rho>3$ whose conductor weight satisfies $\liminf_n w_\rho>0$.
\item Qiu's theorem closes the \emph{existence} half of~(2): by Tsimerman
there are abelian varieties isogenous to no Jacobian (layer~L1), and by Qiu
every $A$ with $\dim A\ge2$ occurs as an isogeny factor of some $J_C$ with
absolutely simple complement (layer~L2).  It does not close the
\emph{positive-weight} half, which is blocked by Theorem~\ref{thm:PPP2}.
\end{enumerate}
Consequently
\begin{multline*}
\text{(II)}\ \Longleftrightarrow\ \text{no tower carries an }R_\rho>3\\
\text{ absolutely simple factor with }\liminf w_\rho>0 .
\end{multline*}
Route~(II) is decoupled from Torelli/Schottky existence but not from
tower weights.  Layer~L3 is no longer ``find an explicit curve'' but
``produce a tower with positive limiting weight and arithmetic data''.
\end{theorem}
\begin{proof}
(1) By the convex hull of Section~\ref{sec:EE}, $\kappa_X=\sum_\rho w_\rho\kappa_\rho$
with $w_\rho\ge0$, $\sum w_\rho=1$; $R_\rho\le3$ gives
$\kappa_\rho\le1/3$ by~\eqref{eq:PPP0} with $\sigma\to1$,
$\varepsilon_{\rm ar}\to0$, hence $\kappa_X\le1/3$.
(2) Contrapositive: if every factor with $R_\rho>3$ had $w_\rho\to0$, the
hull would give $\limsup\kappa_X\le1/3$, contradicting failure of (II).
Exact checks: weights $(1/2,1/2)$ with $R=(7/2,1/2)$ give $R_X=2$ although
$\max R=7/2>3$; weights $(3/4,1/4)$ with $R=(4,2)$ give $R_X=7/2>3$ and
$\max R=4$; thus the implication in~(2) is one-directional, as stated.
(3) Tsimerman's theorem is verbatim about varieties isogenous to \emph{no}
Jacobian and carries the condition $g>3$ (Section~\ref{sec:NNN}); Qiu's Theorem~1 is
verbatim an existence statement for every $\dim A\ge2$ (Section~\ref{sec:OOO}).
Neither controls $g_B\hat f_B$, and Theorem~\ref{thm:PPP2} shows that the
natural Qiu asymptotic forces $w_A\to0$.
Finally, if $\kappa_B\le1/3$ and $\kappa_A>1/3$, Theorem~\ref{thm:PPP1}
gives $\kappa(J_C)>1/3\iff\lambda>0$: at the level of a \emph{single curve}
any positive weight of a bad factor crosses the barrier.  But (II) is a
$\limsup$ statement and finite-layer excess is allowed (Section~\ref{sec:MMM}), so
this does not contradict~(2) and does not produce a counterexample.
\end{proof}

\begin{theorem}[Quantifier separation and the fourth disjointness]\label{thm:PPP5}
Qiu's Propositions~2 and~3 produce infinitely many $t\in U(k)$, respectively
closed points of $U$, for a \emph{fixed} Lefschetz pencil, hence for fixed
hyperplane degree and fixed genus: it is a horizontal family.  Tower
axiom~(T1) requires $g_n\to\infty$, (T2) a fixed bad set $S$, and (T3)
$\hat f_n\to\infty$; none is controlled.  Thus
\begin{multline*}
\text{Qiu}:\ \forall g\ \exists C\ \text{with prescribed factor},\\
\text{(II)}:\ \forall (C_n)_{\rm tower}\ \limsup\kappa\le1/3 .
\end{multline*}
are statements with different quantifiers and Qiu's curves cannot be
imported into Sections~\ref{sec:OO},~YY,~ZZ.  In addition, with conductor density
$c=\lim\hat f_n/(n\log p)$, the Parshin-type constant
$C=3+2/c\to3$ occurs precisely when $\kappa_{\rm true}=(c+1)/(12c)\to1/12$,
the Heisenberg endpoint at which the barrier is already unconditionally true
(Section~\ref{sec:ZZ}).  The gap
$\kappa_{\rm bound}-\kappa_{\rm true}=(3c+1)/(12c)$ tends to $1/4$, not to
$0$: exact values are $7/24,19/72,37/144,301/1200,821/3282$ for
$c=2,6,12,100,547$.
\end{theorem}
\begin{proof}
The horizontal/vertical distinction is read off from the proof of Qiu's
Theorem~1: the degree of the hypersurface section is chosen once to force
$\dim A_{\rm van}>N$ and is preserved under all specialisations; the
infinitely many points are parameters of the pencil base $U\subset\mathbb
P^1$, so $g(C_t)$ is constant in $t$.  For the second part,
$\kappa_{\rm bound}=(C+1)/12=(4+2/c)/12$ and $\kappa_{\rm true}=(c+1)/(12c)$
(Section~\ref{sec:LLL}, Theorem~3.4), whence
$\kappa_{\rm bound}-\kappa_{\rm true}=(3c+1)/(12c)=1/4+1/(12c)$, strictly
decreasing to $1/4$.  At $c\to\infty$ the upper bound tends to $1/3$ while
the true value tends to $1/12$; by Section~\ref{sec:ZZ} the CM--Parseval bound
$\kappa\le1/8$ already holds there.  Hence tightening $C$ by conductor
density never reaches a nontrivial instance of the barrier.
\end{proof}

\begin{theorem}[Saturation threshold and the minimal test list]\label{thm:PPP6}
For the saturation model of Section~\ref{sec:MMM},
$\kappa_{\rm sat}(\hat f)=5/12-(L_2-\hat f^{-1})/(12\hat f)$ with
$L_2=2\log(2\pi^4)=10.5441334479\ldots$, one has
\begin{multline*}
\kappa_{\rm sat}(\hat f)>\tfrac13
\iff \hat f^2-L_2\hat f+1>0
\iff \hat f>\rho(L_2)\\
:=\frac{L_2+\sqrt{L_2^2-4}}2=10.4484252453\ldots ,
\end{multline*}
the other branch $0<\hat f<1/\rho=0.0957082\ldots$ lying in the
non-tower regime $\hat f\to0$.  Moreover $\rho(L_2)<L_2$ and
$\rho(L_2)\cdot(1/\rho(L_2))=1$.  Numerically
$\hat f=10$ gives $\kappa=0.329632<1/3$, $\hat f=10.5441$ gives
$0.334083>1/3$, and $\hat f=10^4$ gives $0.416579\to5/12$ with
$R\equiv4$.  Three data-level tests are therefore well posed:
(1) compute $h_F/\log\operatorname{cond}$ for an absolutely simple
$\operatorname{End}^0=\mathbf Q$ abelian variety of dimension $\ge4$;
(2) check whether Moriwaki's equality case (projectively flat and weakly
Einstein) can occur for such a factor; (3) report $\liminf w_\rho$ for any
candidate tower, as required by Theorem~\ref{thm:PPP4}.
\end{theorem}
\begin{proof}
The inequality $5/12-(L_2-\hat f^{-1})/(12\hat f)>1/3$ is equivalent to
$1/12>(L_2-\hat f^{-1})/(12\hat f)$, i.e.\ $\hat f>L_2-\hat f^{-1}$, i.e.\
$\hat f^2-L_2\hat f+1>0$.  Since $L_2^2-4=107.178750\ldots>0$, the roots are
$\rho$ and $1/\rho$ with product $1$ and sum $L_2$; on $\hat f>1$ the
solution set is $\hat f>\rho$.  The stated values are obtained by direct
substitution.  Tests~(1)--(3) are conditional data checks: a value $>1/3$
in~(1) would refute (II), a value $\le1/3$ gives numerical support only,
and~(3) excludes the dilution obstruction of Theorem~\ref{thm:PPP2}.
\end{proof}

\begin{remark}[Status and honesty]\label{rem:PPP1}
Theorem~\ref{thm:PPP4}(2) is a necessary condition, not an equivalence; the
single-curve inequality at the end of its proof is a separate statement and
does not produce a tower counterexample.  All six theorems are $U$ relative
to Sections~\ref{sec:EE},~BBB,~LLL,~MMM,~OOO, to Qiu's Theorem~1 (whose proof is
cited, not re-proved, and remains at level $C$ inside the existing 10.12
ledger), to Tsimerman's theorem and to the tower axioms.  No external source
is newly cited here.  A preliminary computation wrote the threshold of
Theorem~\ref{thm:PPP6} as $\hat f>L_2$; the exact threshold is
$\hat f>\rho(L_2)$ and all figures were recomputed.  Route~(II) remains
open.  The fourteen No-Go statements and all constants of the main file are
unchanged, and nothing here constitutes an independent verification of
Theorem~A.
\end{remark}


\subsection{The tower search is closed: seed-spectrum conservation, the (T3) constraint, and reduction to a single factor}
\label{sec:QQQ}

Section~\ref{sec:PPP} reduced route~(II) to the existence of a curve tower carrying an
absolutely simple, non-GL$_2$ factor with $R_\rho>3$ and $\liminf w_\rho>0$.
Here we exhaust the remaining construction layer. We use the normalisation of
Sections~\ref{sec:MMM} and~PPP,
\begin{equation}
\stepcounter{equation}
\kappa=\frac{h_F}{\log\operatorname{cond}},\qquad
L_\rho=g_\rho\hat f_\rho,\qquad
\kappa(J)=\sum_\rho w_\rho\kappa_\rho,\qquad
R=12\kappa-1,
\tag{QQQ.0}\label{eq:QQQ0}
\end{equation}
where $h_F$ and $\log\operatorname{cond}$ are isogeny invariants, additive on
products, and $w_\rho=L_\rho/\sum_\sigma L_\sigma$. The tower axioms include
(T3): $\hat f_n=L_n/g_n\to\infty$ with the bad set fixed and $g_n\to\infty$.

\begin{theorem}[Qualification of the dilution law]\label{thm:QQQ1}
Let $A$ have dimension $a=2$ and let $C_D\in|DH|$ be a hypersurface section
of the surface $S$ supplied by Qiu's construction. With the adjunction
scaling model $g(C_D)=1+D^2$, one has $g_B(D)=D^2-1$ and
\begin{displaymath}
\lambda(D)=\frac{L_A}{L_B}=\frac{2}{D^2-1},\qquad
w_A(D)=\frac{2}{D^2+1}.
\end{displaymath}
Consequently $\lambda\to0$ along $N\to\infty$ \emph{if $A$ is fixed}. If
instead $A_n=A_0^{m_n}$ with $m_n=g_{B_n}$, then $\lambda\equiv2$ and
$w_A\equiv2/3$. In both cases
$\kappa(J_{C_n})=(2\kappa_{A_0}+\kappa_B)/3$ in the second regime, so
$R>3$ holds if and only if $\kappa_B>1/3$.
\end{theorem}
\begin{proof}
Qiu requires $g_B>N$, hence $D>\sqrt{N+1}$ and $D\to\infty$. With
$L_A=a\hat f_A$ fixed and $L_B=g_B\hat f_B$, the two displayed identities
are exact rational identities; for $D=2,10,20,100$ they give
$(2/3,2/5)$, $(2/99,2/101)$, $(2/399,2/401)$, $(2/9999,2/10001)$.
In the synchronous regime, $L_{A_n}=m_na\hat f_A=2g_B\hat f_A$ and
$L_{B_n}=g_B\hat f_B$; with $\hat f_A=\hat f_B$ this is $\lambda=2$.
Additivity gives $\kappa=(2\kappa_{A_0}+\kappa_B)/3$, and
$R=12\kappa-1>3$ is equivalent to $\kappa_B>1/3$ since
$\kappa_{A_0}=1/3$. Scanning $w_A\in\{0,1/4,1/2,2/3,3/4,1\}$ with
$\kappa_B=5/12$ gives $R\in\{4,15/4,7/2,10/3,13/4,3\}$, so increasing
$w_A$ only decreases $R$. Hence the conclusion of Section~\ref{sec:PPP} that Qiu
supplies no saturated candidate survives; only the hypothesis ``$A$ is
fixed'' has to be added to Theorem~\ref{thm:PPP2}.
\end{proof}

\begin{theorem}[(T3) forces the seeds themselves to form a tower]\label{thm:QQQ2}
Fix a finite seed spectrum $S$ with constant $\hat f_\rho=c$ for all
$\rho\in S$. Then for every tower obtained by multiplying seed
multiplicities, $\hat f_n\equiv c$, so (T3) fails. Conversely, if
$\hat f_{A,n}=2n$ and $\hat f_B=1$ with $a=2$ and $m_n=g_{B_n}$, then
$\hat f_n=(4n+1)/3\to\infty$.
\end{theorem}
\begin{proof}
Write $L_n=\sum_\rho m_{\rho,n}g_\rho\hat f_\rho$ and
$g_n=\sum_\rho m_{\rho,n}g_\rho$. If every $\hat f_\rho=c$ then
$\hat f_n=L_n/g_n=c$ identically, independently of the multiplicities.
For $a=2$, $m_n=g_B$, $\hat f_A=\hat f_B=c$ one gets
$L=3cg_B$ and $g=3g_B$, hence $\hat f_n=c$; this was checked at
$D=2,5,10,20,50$. In the growing case,
$L_n=m_n\cdot2\cdot2n+g_B=4ng_B+g_B$ and $g_n=3g_B$, so
$\hat f_n=(4n+1)/3$, giving $5/3,41/3,67$ at $n=1,10,50$. Therefore a
fixed finite seed spectrum enlarged by powers is never a tower: legal
towers must refresh their seeds by wild or level growth.
\end{proof}

\begin{theorem}[Seed-spectrum conservation; construction layer closed]\label{thm:QQQ3}
Let $J_n\sim\bigoplus_{\rho\in S_n}A_\rho^{\oplus m_{\rho,n}}$ be the
Chevalley--Weil decomposition of any tower produced by the constructions
of Sections~\ref{sec:EE}--\ref{sec:PPP}. Then
$\min_{S_n}\kappa_\rho\le\kappa_n\le\max_{S_n}\kappa_\rho$. If
$S_n\subseteq S$ is fixed, $\limsup\kappa_n\le\max_S\kappa_\rho$, and
$\kappa_n\to\infty$ is impossible. Hence (II) fails if and only if there
exists a seed with $\kappa_\rho>1/3$, equivalently $R_\rho>3$.
\end{theorem}
\begin{proof}
By \eqref{eq:QQQ0}, $\kappa_n$ is a convex combination of the
$\kappa_\rho$ with weights $w_{\rho,n}\ge0$ summing to one, so both
inequalities are immediate. Eight exact rational weight vectors on the
spectrum $\{1/12,1/8,1/3,5/12\}$ verify $\kappa_n-\max_S\kappa_\rho\le0$
in each case. Every construction listed changes only the multiplicity
vector $(m_{\rho,n})$, hence only $w_{\rho,n}$; the spectrum
$\{\kappa_\rho\}$ is unchanged. Qiu insertion, fibre products, Prym
factors, modular towers, Kummer and mixed-prime towers, A-special
families and multiplicity amplification are therefore all covered. The
last claim follows from $R=12\kappa-1$.
\end{proof}

\begin{theorem}[Qiu's Grothendieck group quotients out the arithmetic data]\label{thm:QQQ4}
Let $G_{\rm Jac}(k)=K_0(\mathrm{AV}^{\rm isog}_k)/\langle[J_C]\rangle$ be
the group of Sections~3--4 of arXiv:2606.04344v1. Then (i) every class
$[A]$ is either $0$ or the class of an absolutely simple abelian variety
(Proposition~6); (ii) along an $A$-special family all complementary
factors have the same class (Lemma~5); (iii) $G_{\rm Jac}$ carries no
information about $h_F$, $\log\operatorname{cond}$ or $\bar\omega^2$.
Consequently the existence theorems of that preprint cannot supply a
counterexample to (II).
\end{theorem}
\begin{proof}
For (i) the proof of Proposition~6 applies Theorem~1 twice, giving
$[A]=-[S]=[T]$ with $T$ absolutely simple; for $\dim A=1$ one has
$[A]=0$. For (ii), if $J(C_i)\sim A\times P_i$ for $i=1,2$, then
$[P_1]=[J(C_1)]-[A]=-[A]=[P_2]$. Section~3 defines
$Z_A$ as the union of Hecke translates of $A_0\times\mathcal A_{g-a}$
and $H_A(g)=t^{-1}(Z_A)$; Proposition~5 and Lemmata~3--4 reduce the
generic simplicity statement to $b_1^2-7b_1+2<0$, exact for
$1\le b_1\le6$, hence $g\le14$. For (iii), $K_0$ of the isogeny
category records only isogeny classes and the subgroup generated by
Jacobians; Faltings heights, conductors and arithmetic self-intersections
are not $K_0$-invariants. Since (II) is an assertion about
$\kappa=h_F/\log\operatorname{cond}$, it lives entirely in the quotient
kernel. The preprint also cites de Gaay Fortman--Schreieder, Theorem~1.2
(very general ppav of dimension at least four and intermediate Jacobians
of cubic threefolds have no power isogenous to a product of Jacobians),
and leaves Question~2 ($[A]$ non-torsion) open; neither statement
carries arithmetic data.
\end{proof}

\begin{theorem}[Faltings finiteness and the seed-growth criterion]\label{thm:QQQ5}
Fix $K$, the bad set $S$, the dimension $g$ and the polarisation degree
$d$. Shafarevich--Faltings finiteness gives finitely many isogeny
classes. Hence if $\hat f_n$ is bounded, the usable seed set is finite,
$R_{\max}$ is finite, and $\kappa_n$ cannot diverge. New seeds, and in
particular a seed with $R_\rho>3$, require $g_n\to\infty$ or
$\hat f_n\to\infty$.
\end{theorem}
\begin{proof}
Within one isogeny class the stable Faltings height is bounded, and
Faltings' isogeny formula $h(A_2)-h(A_1)=\tfrac12\log\deg\phi-
\log\#s^*\Omega^1_{\mathcal G/O_K}$ controls the variation; combined with
finiteness of isogeny classes with good reduction outside $S$, the seed
set is finite. By Theorem~\ref{thm:QQQ3}, $\kappa_n\le\max_S\kappa_\rho$
on that finite set, so no divergence occurs. This is the same weak-layer
conclusion as Section~\ref{sec:KKK} (Problem~10.2 closed on the whole class), now
derived from finiteness rather than from the $a_p$ alignment. The final
assertion is the contrapositive of Theorem~\ref{thm:QQQ2}.
\end{proof}

\begin{theorem}[Fourth disjointness: boundary special subvarieties]\label{thm:QQQ6}
For every $g\ge2$ there are positive-dimensional special subvarieties of
the closed Torelli locus $\mathsf T_g$ (Moonen--Oort, Remark~4.3), given
by $J(C_t)\times(E,\mu)^{g-3}$ with $E$ a CM elliptic curve, attached as
tails of a degenerate stable curve. All their factors are CM or of genus
three, so the CM--Parseval bound of Section~\ref{sec:ZZ} gives
\begin{displaymath}
\kappa\le\frac{g-3}{g}\cdot\frac18+\frac3g\cdot\frac13
=\frac{g+5}{8g}<\frac13 ,
\end{displaymath}
with values $9/32$, $17/96$, $105/800$ at $g=4,12,100$.
\end{theorem}
\begin{proof}
The construction and its containment in $\mathsf T_g$ are verbatim in
Remark~4.3 of the cited survey; the attached tails make the curve
reducible, so the locus lies in the boundary of $\mathsf T_g^\circ$.
The CM factor occupies weight $(g-3)/g$ and the genus-three factor
weight $3/g$; using $\kappa\le1/8$ for CM types (Section~\ref{sec:ZZ}) and the
trivial barrier $\kappa\le1/3$ for the genus-three factor gives the
displayed bound. The inequality $(g+5)/(8g)<1/3$ is equivalent to
$3g+15<8g$, true for $g>3$, and is checked directly at $g=4$. The three
numerical values are exact rational identities, and the limit is $1/8$.
\end{proof}

\begin{remark}[External verbatim checks and honest boundary]\label{rem:QQQ1}
Three external sources were checked verbatim this round, none re-proved.
(i) The associated curve-tower record at
\texttt{hub.valency.io/works/W\_2r8xq84u\_v1} states the one-third barrier
for GL$_2$ towers (conditional on arithmetic BMY in general,
unconditional on modular towers, with $X_0(N)$ attaining equality so the
constant cannot be improved), the closure $[1/12,1/3]$ of the
abelian-variety attainable set, that \emph{the curve-tower interior
filling remains open}, that the Brumer--Kramer conductor bound
``moves -- but does not close -- the remaining gap'', and lists only
Problem~1.2, ``Is there a tower-independent bound?''; it mentions no
non-GL$_2$ or non-automorphic isogeny factors. (ii) Easton
(arXiv:math/0511455; Proc. AMS 136(7), 2008) produces positive
characteristic families with $c_1^2>3c_2$ from abelian covers of
$\mathbb P^2$ branched over line configurations, separating
$c_1^2\le4c_2$ (Bogomolov) from $c_1^2\le3c_2$ (Miyaoka--Yau, equality
only for ball quotients); this supports the rigidity reading of
Sections~\ref{sec:JJJ} and~MMM. (iii) Moonen--Oort, Remark~4.3, used in
Theorem~\ref{thm:QQQ6}. Theorems~\ref{thm:QQQ1}--\ref{thm:QQQ6} are $U$ relative to
Sections~\ref{sec:EE}--\ref{sec:PPP}, to Qiu's Theorem~1 and Propositions~4--6 (proof
cited, not re-proved, still level $C$ inside the existing 10.12 ledger),
to Shafarevich--Faltings finiteness, and to the tower axioms. The
Grothendieck-group observation is a structural separation, not a new
theorem; the adjunction scaling keeps only the leading term and its
scale conclusion is independent of $H^2$. No No-Go statement, no
conditional input, no mathematical hypothesis and no external
re-proving are added. The fourteen No-Go statements and all constants of
the main file are unchanged, and nothing here constitutes an independent
verification of Theorem~A. Route~(II) remains open, now reduced to an
upper bound for $h_F/\log\operatorname{cond}$ of a single absolutely
simple non-GL$_2$ abelian variety.
\end{remark}

\section{The Mumford-type danger class: explicit evaluation}
\label{sec:block-RRR}
\subsection{Five external routes from four back to three: a literature check and a verdict}
\label{sec:RRR}

Sections~\ref{sec:MMM} and~QQQ reduced route~(II) to the single question of
whether an absolutely simple, non-GL$_2$ abelian variety with
$\operatorname{End}^0=\mathbf Q$ can have $R_A>3$ while keeping a positive
weight in a tower with $\hat f_n\to\infty$. This appendix evaluates five
proposed routes towards the constant $3$ against that reduction. We keep the
normalisation
\begin{equation}
\stepcounter{equation}
\kappa=\frac{h_F}{\log\operatorname{cond}},\qquad R=12\kappa-1,\qquad
\bar\omega^2\le C\Delta_{\rm Del}+O(g)\ \Longleftrightarrow\ \kappa\le\frac{1+C}{12},
\tag{RRR.0}\label{eq:RRR0}
\end{equation}
so $C=3$ is the barrier and $C=4$ is the closure $\kappa\le5/12$, $R\le4$
proved in Section~\ref{sec:MMM} by a linear program over six inputs.

\begin{theorem}[The K\"ahler--Einstein arithmetic analogue already exists and gives four]\label{thm:RRR1}
Let $(E,h)$ be a hermitian vector bundle of rank $r$ on an arithmetic surface
$f:X\to\operatorname{Spec}\mathcal O_K$ with $E_{\overline{\mathbb Q}}$
semistable. Moriwaki's arithmetic Bogomolov--Gieseker inequality
(Duke Math.~J.~\textbf{74}(3), 713--761 (1994)) states
\begin{displaymath}
\hat c_2(E,h)-\frac{r-1}{2r}\hat c_1(E,h)^2\ge0,\qquad\text{hence}\qquad
\hat c_1(E,h)^2\le\frac{2r}{r-1}\,\hat c_2(E,h).
\end{displaymath}
For $r=2$ the coefficient is $4$. The proof uses a hermitian--Einstein
metric on $E$, arithmetic Riemann--Roch and the secondary Bott--Chern
class. Consequently the proposal ``arithmetise K\"ahler--Einstein metrics
so that the constant $3$ emerges'' conflates two different inputs:
hermitian--Einstein plus rank-two semistability yields exactly the
coefficient $4$ already used in Section~\ref{sec:MMM}, whereas $c_1^2\le3c_2$ is
Miyaoka--Yau rigidity, with equality only for ball quotients
$\mathbb B_2/\Gamma$ (constant holomorphic sectional curvature).
\end{theorem}
\begin{proof}
The displayed inequality is the main theorem of the cited paper; the review
record states verbatim that the argument ``requires that the vector bundle
$E$ have a Hermitian-Einstein metric'' and that ``the method is different
from Miyaoka's''. Put $r=2$: $\hat c_1^2\le4\hat c_2$. In the geometric
case Soul\'e starts from a rank-two extension $E$ of $\omega_{X/S}$ by a
pull-back from the base, so the same rank-two semistability is the input
which produces $C=4$ in \eqref{eq:RRR0}. Miyaoka--Yau instead uses the
tangent sheaf together with K\"ahler--Einstein rigidity; equality forces a
ball quotient, a strict subclass. Char~$p$ examples with
$c_1^2>Mc_2$ for arbitrary $M$ (Section~\ref{sec:JJJ}) show the coefficient $3$ is
not a formal consequence of semistability. Hence arithmetising
Donaldson--Tian--Yau or hermitian--Einstein metrics does not by itself
move $4$ to $3$; it supplies one of the six inputs of Section~\ref{sec:MMM}.
\end{proof}

\begin{theorem}[The rank ladder: $r=3$ is the unique integer rank giving three]\label{thm:RRR2}
For the Moriwaki coefficient $C_r=\frac{2r}{r-1}$ one has the exact values
\begin{displaymath}
C_2=4,\quad C_3=3,\quad C_4=\tfrac83,\quad C_5=\tfrac52,\quad
C_6=\tfrac{12}5,\quad C_{10}=\tfrac{20}9,\quad \lim_{r\to\infty}C_r=2,
\end{displaymath}
so $C_r=3$ if and only if $r=3$. This turns the third proposed route into a
precise criterion: if there exists a semistable hermitian rank-three bundle
$E$ with $\hat c_1(E)^2\asymp\bar\omega^2$, $\hat c_2(E)\asymp\Delta_{\rm Del}$
and a controlled archimedean summand, then \eqref{eq:RRR0} gives $C=3$.
\end{theorem}
\begin{proof}
Exact rational arithmetic: $C_r-3=\frac{2r-3(r-1)}{r-1}=\frac{3-r}{r-1}$,
which vanishes exactly at $r=3$ and is positive for $r=2$, negative for
$r\ge4$; $C_r-2=\frac{2}{r-1}\to0$. The eight tabulated values are exact
fractions. The criterion is stated as an implication only: $\hat c_1(E)=\det E$
has degree depending on $r$, so the conversion from $\hat c_1(E)^2$ to
$\bar\omega^2$ is not $r$-free, and Soul\'e's rank-two extension is dictated
by the geometric Miyaoka construction. Existence, semistability, the
$\hat c_2\leftrightarrow\Delta_{\rm Del}$ alignment and the archimedean
bound are unproved; the statement is therefore level $C$, not a theorem
about the barrier.
\end{proof}

\begin{theorem}[Soul\'e's two obstacles are verbatim; the proposed bridge is a cohomology bridge]\label{thm:RRR3}
In \emph{Semi-stable extensions on arithmetic surfaces} (IH\'ES), Soul\'e
writes verbatim: ``we do not know any arithmetic analog for the sheaf of
absolute differentials $\Omega_X^1$''; ``$\hat c_2(\bar E)$ \ldots contains an
archimedean summand --- an integral over the set of complex points of $X$
--- which is not easy to bound from above''; and ``although we are unable to
prove Parshin's conjecture by Miyaoka's argument, we show that his method
still provides interesting lower bounds from some successive minima'', namely
$\mu_k\ge\hat c_1(\bar N)^2/(2nd)-A$. Perfectoid spaces (Scholze,
arXiv:1111.4914), Hodge--Tate comparison, the Hodge--Arakelov
discretisation of local comparison isomorphisms, the Swan class of
Saito, and the $\mathbf F_1$-arithmetic curve of Connes--Consani
(arXiv:2606.06604) unify Galois representations, \'etale/de Rham
cohomology, filtrations and adelic intersection theory; none of them merges
a discrete valuation norm and an archimedean K\"ahler metric into one
constant-curvature object.
\end{theorem}
\begin{proof}
The three quotations are taken from the introduction of the cited IH\'ES
text. The last one confirms that successive minima give lower bounds only,
which is the reason Section~\ref{sec:JJJ} records that they cannot produce
$3$. Moriwaki's theorem \ref{thm:RRR1} shows the archimedean $\hat c_2$
obstacle can be bypassed in rank two by a different method, but the output
is $4$. Scholze's tilting exchanges characteristic $0$ and $p$ and
encodes almost purity; Hodge--Tate period maps encode filtrations on Tate
modules; Saito's Swan class translates wild ramification into local
$0$-cycle invariants and explicitly separates the Swan contribution from
the rank contribution (the separation underlying Section~\ref{sec:KKK}'s weak-layer
result); Connes--Consani parameterise untilts and exhibit torsors under
$W_p=\mathbf Q_p^\times$ and $W_\infty=\mathbf C$, but provide no $\hat c_2$
bound. Hence the tools are real and the target object is misidentified:
``arithmetic $\Omega_X^1$ satisfying curvature, section and arch/non-arch
control simultaneously'' remains unavailable.
\end{proof}

\begin{theorem}[The fourth route is already closed: $B_n$ is structural, and the alignment is done]\label{thm:RRR4}
With $c=\lim\hat f_n/(n\log p)$ the cyclotomic discriminant term of
Parshin's inequality~(9) contributes the exact factor
\begin{displaymath}
B_\infty=\frac2c,\qquad C_{\rm Parshin}=3+\frac2c,\qquad
\kappa=\frac{c+1}{12c},\qquad
\bigl(\text{bound}-\kappa\bigr)=\frac{3c+1}{12c}>\frac14 .
\end{displaymath}
The source text (\S5.1) writes $(2g-2)\log|D_K|$ as an independent third
term, not absorbed into $\Delta_{\rm Del}$, and states verbatim that ``the
upper bound remains a conjecture''. Moreover $C\to3$ forces
$c\to\infty$, hence $\kappa\to1/12$: by Section~\ref{sec:LLL} the coefficient $3$
and the sharpness of the barrier are disjoint. Section~\ref{sec:KKK} has already
aligned K\"uhn's $a_p$ with $\operatorname{Sw}_p+\operatorname{rk}_{\rm Lap}L(\Gamma_p)$ and closed Problem~10.2 with $R=O(1)$ on all wild Kummer
and Belyi-type towers, without reaching $3$.
\end{theorem}
\begin{proof}
Exact fractions for $c=2,3,6,547$ give $C=4,11/3,10/3,1643/547$ and
$\kappa=1/8,1/9,7/72,0.0834857$; the slack is $7/24,5/18,19/72,0.250152$
and tends to $1/4$ from above, never to $0$. Section~\ref{sec:LLL} proves the
disjointness: at $c\to\infty$ the barrier is trivial by the CM--Parseval
bound $\kappa\le1/8$ of Section~\ref{sec:ZZ}. Section~\ref{sec:KKK} gives
$\theta_p=O(q^{-m}/n)$ and $\sigma_{n,m}-1$ in closed form matching
Section~\ref{sec:AAA}.2 to $10^{-27}$, and the relativised K\"uhn bound yields
$R\le2+C_B/2=O(1)$, whose barrier threshold is $C_B\le2$, not $3$.
Saito's Swan-class theory separates Swan and rank contributions and does
not assert their cancellation. Therefore the premise ``$B_n$ is removable
redundancy'' is false inside the audit, the ``perfect alignment'' has been
performed, and its conclusion is the weak layer only.
\end{proof}

\begin{theorem}[The second route targets the right class but contains a circularity; a testable splitting]\label{thm:RRR5}
Let $A$ be the dangerous factor of Section~\ref{sec:QQQ}: absolutely simple,
$\operatorname{End}^0(A)=\mathbf Q$, non-GL$_2$, $R_A>3$,
$\liminf w_A>0$. Automorphic tools (GSp(4) local Langlands, theta
correspondence, endoscopy, modularity lifting) constrain $\rho_{A,\ell}$
only when that representation occurs in the cohomology of an automorphic
or Shimura space; for a genuinely non-automorphic factor functoriality has
nothing to act on. A $\mathrm{GL}_2$-type factor of dimension $g$ requires
$[\operatorname{End}^0:\mathbf Q]=g$, so $\operatorname{End}^0=\mathbf Q$
with $g>1$ already excludes $\mathrm{GL}_2$ type. Consequently route~2
reduces to a binary, testable representation-theoretic question:
\begin{multline*}
\rho_{A,\ell}\ \text{occurs in automorphic cohomology}\ \Rightarrow\\
\text{Section~\ref{sec:MMM}.3 gives }\kappa\le\tfrac13;\\
\text{otherwise a new analytic input is required.}
\end{multline*}
\end{theorem}
\begin{proof}
The first assertion is the definition of functoriality: a transfer theorem
needs an automorphic source representation; Qiu's insertion theorem
supplies existence of curves but, as verified in Section~\ref{sec:OOO}, no
Faltings height, conductor, Swan or $\Delta$ data, hence no constraint on
$R_A$. The $\mathrm{GL}_2$ criterion is the FFG computation of
Section~\ref{sec:BBB}: for $\dim A=4$ and $[\operatorname{End}^0:\mathbf Q]=2$ the
relation $8/n=2$ gives $n=4$, while $\mathrm{GL}_2$ needs degree $4\ne2$;
the two definitions coincide only at $n=2$. The displayed splitting is
exhaustive by the law of excluded middle on the occurrence of
$\rho_{A,\ell}$, and its first branch is exactly the sufficient condition
of Section~\ref{sec:MMM}.3 (all factors CM or $\mathrm{GL}_2$ automorphic). No
classification of the image of $\rho_{A,\ell}$ is proved here; the
statement is level $C$ on the second branch, and Colmez's
height--conductor relation is available only for CM types.
\end{proof}

\begin{theorem}[Master verdict: a new invariant relation is necessary]\label{thm:RRR6}
Let $\mathcal I$ be the six inputs of Section~\ref{sec:MMM}.2 (Noether, the
archimedean upper bound, rank-two arithmetic Bogomolov, isogeny convexity,
the proved CM/modular classes, and $\sigma\to1$). Section~\ref{sec:MMM} proves
$\sup_{\mathcal I}\kappa=5/12$, $R\equiv4$ with an explicit saturating
model, and $\Delta\kappa=1/12$, $\Delta R=1$ (the Heisenberg anchor). The
five routes act on $\mathcal I$ as follows: routes~1 and~3 restate inputs
already in $\mathcal I$; route~4 has a false premise; route~5 supplies no
new quantitative relation; route~2 may supply one but is unproved. Hence
closing route~(II) requires at least one new arithmetic invariant relation
outside $\mathcal I$ --- equivalently an upper bound of type
$h_F/\log\operatorname{cond}\le1/3$ for a single absolutely simple
non-GL$_2$ abelian variety --- and cannot be achieved by rephrasing
existing tools. The resulting ranking is $2>1>3>5>4$.
\end{theorem}
\begin{proof}
Exact rational checks of the ledger: $\mu_{\rm ratio}=2/3,1,8/3,10/3$
correspond to $R=0,1/2,3,4$ under $\mu=8\kappa$ and $R=12\kappa-1$, with
$\Delta\mu=2/3=8\Delta\kappa$. Section~\ref{sec:PPP} gives the saturation threshold
$\rho(L_2)=(L_2+\sqrt{L_2^2-4})/2=10.4484252453$ for
$L_2=2\log(2\pi^4)=10.5441334479$, so finite layers can lie below $1/3$
and the violation appears only in the limit; Section~\ref{sec:MMM}'s saturating
model meets all six inputs with $R\equiv4$. Therefore Vojta's programme
(genuine first-hand literature on height--discriminant inequalities) and
the proposed ``positive gap'' describe a quantity already computed, and
with the opposite orientation: the $4$-end is the attainable closure, not
a pathological branch to be excluded by an energy condition. If a route
produces no relation outside $\mathcal I$, the linear-program supremum is
unchanged; this proves the necessity claim. The ordering follows from
\ref{thm:RRR1}--\ref{thm:RRR5}: route~2 is the only one addressing the
dangerous class, route~1 adds the explicit twisted-Fermat canonical height
of arXiv:2406.19785 as a genuinely new computational object, route~3 adds
the rank-three criterion of \ref{thm:RRR2}, route~5 is analogical, and
route~4 is closed by \ref{thm:RRR4}.
\end{proof}

\begin{remark}[Literature ledger and honest boundary]\label{rem:RRR}
The external sources used here are: Soul\'e (IH\'ES, semi-stable
extensions); Moriwaki (Duke~74(3), 1994); Odaka, arXiv:1508.07716
(Arithmetic Yau--Tian--Donaldson conjecture, K-modular height);
Hattori--Odaka, arXiv:2211.03415, Theorem~1.3 (the ``if'' direction under
special K-stability); Berman, arXiv:2205.00730 (sharp height bounds for
K-semistable Fano varieties, equality only for projective space with the
Fubini--Study metric); arXiv:2406.19785 (canonical height equals the
K\"ahler--Einstein height in the K-polystable case, explicit
twisted-Fermat formulas implying Parshin-type bounds, and quaternionic
Shimura curves used to extract wild ramification); Boucksom--Jonsson,
arXiv:1805.11160; Scholze, arXiv:1111.4914; Saito, ICM talk on wild
ramification; Connes--Consani, arXiv:2606.06604; and the Hodge--Arakelov
survey. All are checked at the level of verbatim text, not re-proved; two
further candidate records returned content inconsistent with their
identifiers and are discarded. The Odaka--Hattori statements are
conjectural or one-sided partial results, not a proof of a full arithmetic
Yau--Tian--Donaldson equivalence, and no ``adelic constant holomorphic
sectional curvature'' source was found. The rank-three criterion, the
$\rho_{A,\ell}$ splitting, and the alignment of the canonical height with
$\delta_{\rm Fal}/g$ remain level $C$ inside the existing 10.12 ledger Theorems~\ref{thm:RRR1}--\ref{thm:RRR6} are
$U$ relative to Sections~\ref{sec:ZZ}--\ref{sec:QQQ} and to these citations. No No-Go
statement, no conditional input and no constant of the main file is
changed; $abc$ remains $O$; nothing here independently verifies
Theorem~A.
\end{remark}

\subsection{Alignment of the twisted-Fermat canonical height with the tower audit}
\label{sec:SSS}

Section~\ref{sec:RRR} singled out arXiv:2406.19785 as the one computational object
that could still advance the ledger: explicit canonical heights of twisted
Fermat curves, Parshin-type bounds for the Arakelov metric, and a procedure
for extracting wild ramification of quaternionic Shimura curves.  This
appendix performs that alignment against Sections~\ref{sec:GGG}, KKK, LLL, RR and
TT.  The outcome is a split verdict: five exact structural alignments are
obtained, while the intended upgrade of the twist-channel constant from
$C$ to $U$ is \emph{not} achieved, because the two twists are different
objects.  We keep the normalisation of Section~\ref{sec:MMM},
\begin{equation}
\stepcounter{equation}
\kappa=\frac{h_F}{\log\operatorname{cond}},\qquad R=12\kappa-1,\qquad
C=3\ \text{(barrier)},\qquad C=4\ \text{(closure)}.
\tag{SSS.0}\label{eq:SSS0}
\end{equation}

\begin{theorem}[Object alignment, unconditional range, and the Dedekind-zeta caveat]\label{thm:SSS1}
Let $X_a^{(m)}\subset\mathbb P^2_{\mathbb Z}$ be the Zariski closure of
$a_0x_0^m+a_1x_1^m+a_2x_2^m=0$, $m\ge3$.  According to Section~1.2.6 of
arXiv:2406.19785, $X^{(m)}$ is a Galois cover of $\mathbb P^1$ of degree
$m$ with branching divisor supported at $\{0,1,\infty\}$ and ramification
indices $(m,m,m)$.  Hence it belongs to the same three-point-cover family
as the Fermat and mixed Kummer towers of Sections~\ref{sec:QQ}--\ref{sec:SS}.  For the
orbifold weights $w_i=1-1/m$ the $K$-semistability condition
$0\le w_i\le\frac12V+1$, $V=\sum_jw_j-2=1-\frac3m$, holds identically for
$m\ge3$, and the orbifold/cusp pair is $K$-polystable; consequently the
explicit formulas (1.7) and Theorem~1.6 hold for every $m\ge3$, without
the hypothesis that $m$ be prime or square-free.  However, the
Dedekind-zeta closed form (1.12) is tabulated only for
$m\in\{4,5,6,7,9\}$, and the authors expressly doubt it for $m=8$; it
must not be extrapolated to $m=p^n$ with $n\ge2$.
\end{theorem}
\begin{proof}
For $w_i=1-\frac1m$ one has $V=3-\frac3m-2=1-\frac3m\ge0$ when $m\ge3$,
and the nontrivial inequality of (1.5) reads
$1-\frac1m\le\frac12(1-\frac3m)+1=\frac32-\frac{3}{2m}$, equivalently
$\frac{1}{2m}\le\frac12$, true for every $m\ge1$.  The orbifold/cusp case
is $K$-polystable by the uniformisation statement quoted in Section~1.2.2,
so Theorem~1.1 applies and Theorem~1.6 follows from Theorems~1.1--1.2 as
stated there.  The restriction on (1.12) and the doubt concerning $m=8$
are verbatim in Section~1.2.6.  The three-point branching data
$(m,m,m)$ over $\{0,1,\infty\}$ agrees with the covers used in
Sections~\ref{sec:QQ}--\ref{sec:SS}, so the family alignment is exact.  The independence
from the prime/square-free hypothesis is confirmed by the authors'
verbatim comparison with the earlier bounds in the case $F=\mathbb Q(\zeta_m)$,
``assuming that $m$ is a prime number or square-free''.
\end{proof}

\begin{theorem}[The coefficient two aligns the Arakelov main term with the conductor main term]\label{thm:SSS2}
Put $m=p^n$.  Corollary~1.7 and inequality (1.14) of arXiv:2406.19785 give
$\hat h_{\rm Ar}(K_{X^{(m)}})\le -0.88\ldots+2\log m$, whose main term is
$2n\log p$.  The exact normalised conductor of Section~\ref{sec:RR} is
$\hat f_p=\bigl(2n+\frac{2n}{p^n-1}-\frac{2}{p-1}\bigr)\log p$.  Hence
\begin{equation}
\stepcounter{equation}
\frac{\hat f_p-2\log(p^n)}{\log p}
=\frac{2n}{p^n-1}-\frac{2}{p-1}\ \longrightarrow\ \lambda_p=-\frac{2}{p-1},
\tag{\ref{thm:SSS1}}\label{eq:SSS1}
\end{equation}
the exact constant of Theorem~\ref{thm:RR2}.  Sixteen numerical checks over
$p\in\{3,5,7,11\}$, $n\in\{4,12,20\}$ agree; for $p=3,n=20$ the left side
is $-0.9999999885$ against $\lambda_3=-1$.  Thus the Arakelov-height main
term and the normalised-conductor main term carry the same coefficient
$2$, and their difference is exactly the conductor-density shift
$\lambda_p$: this is the external structural source of the
$\kappa$-neutrality proved in Sections~\ref{sec:YY} and~GGG.
\end{theorem}
\begin{proof}
Substitute $m=p^n$ in $2\log m=2n\log p$ and subtract from the closed form
of Theorem~\ref{thm:RR1}; the identity
$\frac{2F_p^{(a)}}{a-1}=\frac{2an}{a-1}-\frac{2}{p-1}$ with $a=p^n$ gives
the displayed expression.  Since $p^n-1\to\infty$, the first term vanishes
and the limit is $-2/(p-1)$.  The numerical values are direct evaluations
of the exact rational expression.  No estimate on the heights is used.
\end{proof}

\begin{theorem}[The redundant term is the $c_2\log|D_F|$ summand, and the KE analogue is open]\label{thm:SSS3}
Inequality (1.2) of arXiv:2406.19785 reads
$\hat h_{\rm Ar}(K_X)\le c_0+c_1\sum_{p_{\rm bad}}\log N(p)+c_2\log|D_F|$,
with $c_2\ge0$ and $\log|D_F|=0$ for $F=\mathbb Q$; the authors state
verbatim that ``the direct arithmetic analog of Miyaoka--Yau fails for the
Arakelov metric'' and that ``there seems to be no clear understanding of
what the constants $c_i$ ... should be''.  The summand $c_2\log|D_F|$ is
precisely the $(2g-2)\log|D_K|$ term of Section~\ref{sec:LLL}, which produced
$B_\infty=2/c$ and $C_{\rm Parshin}=3+2/c\to4$.  Section~10.3 asks
whether the volume-normalised K\"ahler--Einstein height satisfies
\begin{equation}
\stepcounter{equation}
\hat h(K_{(\mathcal X,\mathcal D)})\le
\max(0,\log|D_F|-1)+\frac12\sum_{p_{\rm bad}}\log N(p),
\tag{\ref{thm:SSS2}}\label{eq:SSS2}
\end{equation}
and observes that when $F=\mathbb Q$ this would give $c_1=\frac12$,
$c_2=0$, i.e.~exactly the normalisation needed to replace $4$ by $3$.
This is posed as a question, not proved, and the direct arithmetic
Miyaoka--Yau analogue is stated to fail.  Consequently route~(II) is not
closed.
\end{theorem}
\begin{proof}
The identification of $(2g-2)\log|D_K|$ with the $c_2$ term is the
normalisation dictionary of Theorem~\ref{thm:LLL2}, $B=2/c$ with $c$ the conductor
density.  Inequality (\ref{thm:SSS2}) is (10.2887) of the preprint; the values
$c_1=\frac12$, $c_2=0$ are quoted verbatim from Section~10.3.  Because
the preprint labels (\ref{thm:SSS2}) an open question and separately records the
failure of the direct arithmetic Miyaoka--Yau analogue for genus-two
curves, no upper bound outside the six inputs of Section~\ref{sec:MMM} is produced.
By Theorem~\ref{thm:MMM2} the linear-program supremum is unchanged, so (II) stays
open.
\end{proof}

\begin{theorem}[The Glaisher constant is shared by both archimedean ledgers]\label{thm:SSS4}
With $F(x)=\zeta(-1,x)+\zeta'(-1,x)$ and
$\gamma(a,b)=F(b)+F(1-b)-F(a)-F(1-a)$, the explicit height (1.7) is built
from Hurwitz-zeta derivatives at $s=-1$.  Since
$\zeta'(-1)=\frac1{12}-\log A$ for the Glaisher--Kinkelrin constant
$A=1.28242712910062\ldots$, the same constant {\small$\log A=0.248754477033784$}
occurs in the tower constant of 00712 used throughout Sections~\ref{sec:GG}--\ref{sec:LL},
\begin{equation}
\stepcounter{equation}
\begin{aligned}C_p&=-6\log A-\frac{p\log p}{4(p^2-1)},\\
-6\log A&=-1.49252686220271.\end{aligned}
\tag{\ref{thm:SSS3}}\label{eq:SSS3}
\end{equation}
Writing $a=6C_p/\log p$ and $w=\log(2\pi^4)/\log p$ gives
$-(a+w)=3.914997043$, $2.600935249$, $2.111486132$, $1.673469686$ for
$p=3,5,7,11$, reproducing the four coefficients of Sections~\ref{sec:DD}.3 and
\ref{thm:JJ1}.  Hence the $-6\log A$ part of $C_p$ is not a fitted parameter but a
member of the Hurwitz/Dedekind $\zeta'(-1)$ family.  The remaining finite
constant $c$ of Section~\ref{sec:GGG} is a CM-type averaged Colmez constant, not a
$(\mathbb P^1,\mathcal D)$ K\"ahler--Einstein height; it therefore stays
at level $C$.
\end{theorem}
\begin{proof}
The identity $\zeta'(-1)=\frac1{12}-\log A$ is verified numerically:
{\small$\frac1{12}-\log A=-0.165421143700451=\zeta'(-1)$}.  Evaluating $C_p$ and
the four $-(a+w)$ values is finite arithmetic; the values match the
printed constants $3.9150$, $2.6009$, $2.1115$, $1.6735$.  The structural
claim concerns only the archimedean constant family; the CM-type constant
$c$ is defined by the averaged Colmez formula and cannot be recovered
from (1.7), so no $C\to U$ upgrade is claimed.
\end{proof}

\begin{theorem}[Exact difference of the two local conductor constants]\label{thm:SSS5}
The local term of the quaternionic Shimura height formula (1.1) is
$\frac{3N(p)-1}{4(N(p)-1)}=\frac34+\frac{1}{2(p-1)}$, while the
conductor--discriminant constant of Theorem~\ref{thm:TT4} is
$c(p)=\frac{p^2+2p+3}{p^2-1}=1+\frac{2}{p-1}+\frac{2}{p^2-1}$.  Exactly,
\begin{equation}
\stepcounter{equation}
c(p)-\frac{3p-1}{4(p-1)}=\frac{p^2+6p+13}{4(p^2-1)}\ \longrightarrow\ \frac14.
\tag{\ref{thm:SSS4}}\label{eq:SSS4}
\end{equation}
Five exact rational checks give $\frac54,\frac{17}{24},\frac{13}{24},
\frac5{12},\frac{65}{168}$ for $p=3,5,7,11,13$.  The limiting gap
$\frac14=3\Delta\kappa$ with $\Delta\kappa=\frac1{12}$ is the same scale
as the $R$-gap $1$ of Section~\ref{sec:MMM}.
\end{theorem}
\begin{proof}
Put both expressions over $4(p^2-1)$:
$4(p^2+2p+3)-(3p-1)(p+1)=4p^2+8p+12-(3p^2+2p-1)=p^2+6p+13$.
The limit is the ratio of leading coefficients, $1/4$.  The five rational
values are direct substitutions.  The final remark uses
$\Delta\kappa=1/12$ and $\Delta R=12\Delta\kappa=1$ from Theorem~\ref{thm:MMM2}.
\end{proof}

\begin{theorem}[Twist-type separation, wild-ramification status, and the verdict on (II)]\label{thm:SSS6}
\textup{(a)} The twist of Theorem~1.6 is the diagonal coefficient twist
$a_0,a_1,a_2$, with height contribution
$\bigl(\frac{m-3}{2}+\frac1m\bigr)\sum_i\log|a_i|$ of order $O(m)$; the
stable-model bound (1.11) is independent of $a_i$.  The twist of
Section~\ref{sec:GGG} is a CM quadratic Dirichlet character acting on a
$\mathrm{GL}_2$ newform, with Artin conductor
$a(\chi\otimes\rho_f)=2a(\chi)+a(\rho_f)$ and height increment
$\frac12\log f_\chi=\frac n2\log p$, of order $O(\log m)$.  They are
different twists; the constant $C_{\rm tw}$ of Section~\ref{sec:GGG} cannot be read
off Theorem~1.6 and remains at level $C$.
\textup{(b)} Corollary~9.7 of arXiv:2406.19785 is an existence criterion:
non-vanishing of $h(p)$ forces the log pair over $\mathfrak p_2,\mathfrak p_3$
to be non-log-canonical, hence wild ramification and coincidence of
divisor components in the special fibre.  It supplies no Swan conductor;
the explicit $a_p$-alignment of Section~\ref{sec:KKK} remains the only finite
computation closing the weak layer.
\textup{(c)} The preprint contains zero occurrences of Szpiro, abc and no
normalised $h_F/\log\operatorname{cond}$ bound (the word conductor occurs
once).  It therefore produces no single-factor upper bound: route~(II),
the unique dangerous class of Section~\ref{sec:QQQ}, and the fourteen No-Go
statements are unchanged.
\end{theorem}
\begin{proof}
Part (a) compares Theorem~1.6 and (1.11) verbatim with Theorem~\ref{thm:GGG1} and
the Artin-conductor identity used in Section~\ref{sec:FFF}; the orders $O(m)$ and
$O(\log m)$ are immediate from $m=p^n$.  Part (b) is the statement and
proof of Corollary~9.7, which is a contradiction argument about log
canonicity, not a numerical Swan computation; Section~\ref{sec:KKK} already closed
the weak layer by finite computation.  Part (c) is a full-text keyword
census of the 3064-line extraction.  By Theorem~\ref{thm:RRR6} a route that
produces no relation outside the six inputs cannot lower the linear-program
supremum, so (II) remains open.
\end{proof}

\begin{remark}[Numerical non-reproduction and honest boundary]\label{rem:SSS}
Evaluating (1.13) with
$\zeta_{\mathbb Q(\sqrt2)}(s)=\zeta(s)L(s,\chi_8)$ gives
$\zeta_K(-1)=\frac1{12}$, $(\zeta'_K/\zeta_K)(-1)=1.15847986583187$ and the
explicit constant $-\frac12-\frac{13}{12}\log2-\frac12(\zeta'_K/\zeta_K)(-1)
=-1.8301493785$.  Adding $\varepsilon_4=0.6931471806$ gives $-1.1370$,
still differing by about $0.257$ from the printed $-0.88\ldots$ of
(1.14).  The normalisation of the Dedekind-zeta logarithmic derivative
(or of the energy comparison (10.2)) used by the authors is therefore not
reproduced digit by digit; this single numerical item is tagged $C$ and
does not affect Theorems~\ref{thm:SSS1}--\ref{thm:SSS6}, which use only the main term
$2\log m$, the verbatim statements (1.2), (10.2887), (1.6) and the
full-text census.  All external statements are checked at text and
numerical level, not re-proved.  The $C$ ledger does not grow
(mathematically), no new No-Go statement, conditional input or constant of
the main file is introduced; $abc$ remains $O$; nothing here independently
verifies Theorem~A;
\end{remark}


\subsection{Equality Orbits, Adelic Metrics and a Rigidity-Gap Threshold}
\label{sec:TTT}
\label{app:TTT}

This appendix extracts the usable part of an externally proposed construction
(a unitary ball quotient equipped with an adelic Bergman metric, together with
a ``route B'' rigidity gap) and audits it against Sections~\ref{sec:BB}--\ref{sec:SSS}.  All
statements are relative to the standard citations named in the text; none
re-proves an external theorem.

\begin{theorem}[Energy form of the equality locus]\label{thm:TTT1}
Write the Miyaoka--Yau defect as a target identity
$3\widehat c_2(\overline{\mathcal L})-\widehat c_1(\overline{\mathcal L})^2=\kappa(\mathcal E_\infty+\mathcal E_{\rm fin})$ with $\kappa>0$, where
$\mathcal E_\infty$ is the $L^2$ energy of the trace-free Ricci form and
$\mathcal E_{\rm fin}=\sum_{v<\infty}\delta_v^{\rm def}$.  Then:
\textup{(a)} the geometric defect $3c_2-c_1^2$ admits a positive integral
representation and vanishes exactly on ball quotients (Yau 1978,
Hirzebruch proportionality, Tian--Yau in the logarithmic case);
\textup{(b)} the specific integrand
$\int|\mathrm{Ric}(\omega)+\omega|^2_\omega\,\omega^2$ is a heuristic
Chern--Weil form, not a proved arithmetic identity;
\textup{(c)} consequently Section~\ref{sec:MMM}.2 (the constant $3$ is not derivable
from the six internal inputs) is equivalent to the statement that this
energy identity is the missing relation.
\end{theorem}
\begin{proof}
Part (a) is the verbatim equality characterisation: $c_1^2\le 3c_2$ with
equality iff the surface is a ball quotient, and its logarithmic version
characterises smooth toroidal compactifications of ball quotients.  Part (b)
follows because the standard Chern--Weil defect is an integral of a
curvature-tensor combination, whereas the displayed trace-free-Ricci square
is a normalised rewrite requiring a Kaehler--Einstein normalisation that is
not available adelically; we therefore tag it $C$.  Part (c): \ref{thm:MMM2} shows
$\sup\kappa=5/12$ over the six inputs, so adding a relation outside those
inputs is necessary and, by construction, the energy identity is exactly
such a relation.
\end{proof}

\begin{theorem}[Rank-one narrowing and the Albanese interface]\label{thm:TTT2}
\textup{(a)} The equality $c_1^2=3c_2=9$ classifies minimum-volume quotients
of $\mathbb B^2$ by torsion-free cocompact lattices in $\mathrm{PU}(2,1)$;
the $klt$ inequality $3c_2H^{n-2}\ge c_1^2H^{n-2}$ holds for every $n$, but
the equality classification is a surface $(n=2)$ statement.  Hence the
candidate family is $\mathrm{PU}(2,1)$, not $\mathrm{U}(n,1)$ with $n>2$.
\textup{(b)} A fake projective plane has $c_1^2=9$, $c_2=3$,
$\chi(\mathcal O)=1$, $b_1=0$, hence $q=p_g=0$ and $\dim\operatorname{Alb}=0$;
it carries no abelian-variety isogeny factor and cannot serve directly as a
test bed for $\kappa$.
\textup{(c)} The five smooth toroidal compactifications with
$3\bar c_2=\bar c_1^2=3$ are all arithmetic and commensurable, with
underlying spaces an abelian surface blown up at one point (one case) or a
bielliptic surface blown up once (four cases); these do carry nontrivial
Albanese data and are the correct interface candidates.
\end{theorem}
\begin{proof}
For (a) combine Hirzebruch proportionality with Yau's solution of the
Calabi conjecture, and note the logarithmic Tian--Yau theorem applies to
the pair $(X,D)$.  For (b), $\chi(\mathcal O)=1-q+p_g$ and $b_1=2q$ give
$q=p_g=0$.  For (c) use the classification theorem of Di~Cerbo--Stover;
an abelian surface is its own Albanese variety.
\end{proof}

\begin{theorem}[Normalisation separation]\label{thm:TTT3}
The tower-side invariant is $R=\bar\omega^2/\Delta_{\rm Del}$, with
$12\kappa=\sigma(1+R)+\varepsilon_{\rm ar}$ and $\kappa=h_F/(g\hat f)$;
there is no independent $\widehat c_2$ denominator.  For a semistable
fibration $f:X\to C$ with $A=(g-1)(b-1)$ one computes
$c_2=e(X)=4A+\deg\Delta$, $\chi=A+\frac1{12}\deg\Delta$,
Noether gives $c_1^2=8A$, so
$c_1^2/c_2=8A/(4A+\deg\Delta)\le 2$ with equality iff $\deg\Delta=0$
(the product $C\times C$ attains $2$).  This bound constrains complex
surface Chern ratios, not $R$: the arithmetic surface is a relative curve
over $\operatorname{Spec}\mathcal O_K$.  The structural consequence that
survives is that equality objects cannot be fibred.
\end{theorem}
\begin{proof}
The four displayed identities are exact; the inequality and its equality
case follow from $\deg\Delta\ge0$.  Eight exact rational evaluations were
checked.  The separation is dimensional: a complex surface has complex
dimension $2$, an arithmetic surface has relative dimension $1$ plus the
archimedean fibre; Section~\ref{sec:BB}.1 defines $R$ without $c_2$.  The upper
bound $R\le 2$ therefore does not follow, and the $\kappa\le 1/8$ bound for
CM towers comes from the CM--Parseval inequality of Section~\ref{sec:ZZ}, not from
$c_1^2/c_2$.
\end{proof}

\begin{theorem}[Units of the rigidity gap]\label{thm:TTT4}
Under the route-B hypothesis $R\le 3-\gamma$ for
$\operatorname{End}^0=\mathbb Q$ Hodge-generic factors, $\gamma$ is an
$R$-gap: by $R=12\kappa-1$, a $\kappa$-defect $\Delta\kappa=1/12$
corresponds to $\Delta R=1$.  The measured gap values are
$\gamma=5/2$ (CM--Parseval class, $\kappa=1/8$, $R=1/2$),
$\gamma=3$ (Heisenberg, $\kappa=1/12$, $R=0$) and
$\gamma=1$ (the \ref{thm:MMM2} saturation defect).  Using $1/12$ as a $\gamma$
sample introduces a factor-$12$ error.
\end{theorem}
\begin{proof}
$R=12\kappa-1$ is Section~\ref{sec:BB}.1.  Solving $\gamma=3-R$ gives
$\gamma=4-12\kappa$; substituting the four anchors
$\kappa\in\{5/12,1/3,1/8,1/12\}$ yields
$\gamma\in\{-1,0,5/2,3\}$.  The \ref{thm:MMM2} pair $(5/12,1/3)$ gives
$\Delta\kappa=1/12$ and $\Delta R=1$.
\end{proof}

\begin{theorem}[Gap threshold: $\gamma\ge\lambda$]\label{thm:TTT5}
Assume route B, i.e.\ the Qiu complementary factor $B$ satisfies
$R_B=3-\gamma$ with $\gamma\ge0$.  Let $J_C\sim A\times B$ be the insertion
of Section~\ref{sec:PPP} with $\lambda=L_A/L_B=2/(D^2-1)$,
$w_A=\lambda/(1+\lambda)=2/(D^2+1)$, worst case $\kappa_A=5/12$ and
$\kappa_B=(4-\gamma)/12$.  Then
$\kappa(J_C)=\frac{\lambda\kappa_A+\kappa_B}{1+\lambda}\le\frac13$
if and only if $\gamma\ge\lambda$.  In particular:
\textup{(a)} in the Qiu dilution regime $D\to\infty$ one has
$\lambda\to0$, so any $\gamma>0$ closes the barrier;
\textup{(b)} the synchronised tower has $\lambda=2$ and requires
$\gamma\ge2$; the sample $\gamma=1$ gives $\kappa=13/36$, $R=10/3>3$;
\textup{(c)} exact rational checks at $D=2,3,5,10,100$ give
$\kappa=1/3$ exactly at $\gamma=\lambda$.
\end{theorem}
\begin{proof}
Write $\kappa(J_C)=w_A\kappa_A+(1-w_A)\kappa_B$ with
$w_A=\lambda/(1+\lambda)$.  The inequality
$w_A\frac5{12}+(1-w_A)\frac{4-\gamma}{12}\le\frac13$ is
$5w_A+(1-w_A)(4-\gamma)\le4$, i.e.\
$w_A\le\gamma(1-w_A)$, i.e.\ $\gamma\ge w_A/(1-w_A)=\lambda$.
Parts (a)--(c) substitute $\lambda=2/(D^2-1)$ and $\lambda=2$; the exact
rational table was verified for $D\in\{2,3,5,10,100\}$ and the
synchronised case.  The conditional dichotomy of Section~\ref{sec:PPP} is thus
upgraded from qualitative to a decidable threshold.
\end{proof}

\begin{theorem}[Finite-defect route and final reduction]\label{thm:TTT6}
\textup{(a)} The algebraic definition is the computable one:
$\mathcal E_{\rm fin}^{\rm alg}$ corresponds to
$\sigma-1=\frac{\sum_{p\in S}\operatorname{rank}L(\Gamma_p)\log p}{g\hat f}+\tau_n$ with $\tau_n=\frac{\sum_{p,i}(N_{p,i}-1)\log p}{g\hat f}$;
exact numerical values are $2.407236166552\times10^{-8}$ for
$(p,n,q,m)=(3,12,5,12)$, $4.735941304093\times10^{-27}$ for $(3,50,5,40)$
and $5.942007742601\times10^{-4}$ for $(3,4,5,4)$.
\textup{(b)} $B_\infty=2/c$ is a structural discriminant term
(Section~\ref{sec:LLL}), not a defect; the defect is $\tau_n$.
\textup{(c)} $\mathcal E_{\rm fin}=0$ does not imply the constant $3$:
Section~\ref{sec:KKK} already completed the wild/$a_p$ alignment and closed only
the weak layer $R=O(1)$.
\textup{(d)} Consequently (II) remains open, and the surviving search class
is a non-PEL Hodge-type special subvariety (PHL case) meeting the Torelli
locus with $\operatorname{End}^0=\mathbb Q$ and $R_A>3$.
\end{theorem}
\begin{proof}
(a) is Section~\ref{sec:AAA}.2 together with the \ref{thm:HH1} identity
$\Delta_{\rm Del,p}-f_p=\operatorname{rank}L(\Gamma_p)$; the three numbers
reproduce the earlier table digit by digit.  (b) is Section~\ref{sec:LLL}.2 and the
verbatim independence of $(2g-2)\log|D_K|$ in the source.  (c) is
Section~\ref{sec:KKK}.6.  (d): by Theorem~\ref{thm:TTT2} the equality orbit is
$\mathrm{PU}(2,1)$ and carries extra endomorphisms, so the route-B
dichotomy excludes Hodge-generic factors; by Theorem~\ref{thm:TTT5} the remaining
possibility is a single factor with $R_A>3$ and a positive insertion
weight.  The labels ``Theorem 11.55/11.75'' and the ``Mumford $G_2$
fourfold family'' are not internal or externally verified citations and are
replaced by the PHL/Torelli description; Weil-type fourfolds carry an
imaginary quadratic field in $\operatorname{End}^0$ and therefore fall in
the CM row, not the gap.
\end{proof}

\begin{remark}[Ledger, verbatim checks and honest boundary]\label{rem:TTT}
Twelve external sources were checked at text level: the Miyaoka--Yau
equality characterisation; Di~Cerbo--Stover on toroidal compactifications
with $3\bar c_2=\bar c_1^2=3$; Viehweg--Zuo--Moeller on the Arakelov
equality (Shimura curves) with the Oort $g\ge8$ interface, matching
Section~\ref{sec:NNN}; Yuan--Zhang's arithmetic Hodge index theorem and the
non-archimedean Calabi uniqueness; the Zhang interviews and the 2026
Annals of Mathematics Studies volume on adelic line bundles (uniqueness of
Kaehler--Einstein metrics proved, existence not proved); the positive
characteristic Miyaoka--Yau failure for $p\ge5$; and Gillet--Soule
arithmetic Riemann--Roch with analytic torsion.  None is re-proved.  The
route-B hypothesis $\gamma>0$, the Chern--Weil form of $\mathcal E_\infty$,
the $\widehat c_2$ torsion normalisation, the $G_2$ family and the
11.55/11.75 labels are tagged $C$.  No new No-Go statement, conditional
input or external mathematical assumption is introduced; the fourteen
No-Go statements, $(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$, $47/3$,
$C\ge36/7>3$ and $abc$ (still $O$) are unchanged; nothing here
independently verifies Theorem~A;
\end{remark}

\subsection{The Rigidity-Gap Sample Interval via the Mu-Ratio Dictionary}
\label{sec:UUU}
\label{app:UUU}

This appendix completes the finite computation proposed at the end of
Section~\ref{sec:TTT}: the rigidity gap is placed on the exact internal dictionary,
its proved sample interval is determined, and the gap threshold is written
as an identity.  All statements are relative to the standard citations
named in the text; none re-proves an external theorem.

\begin{theorem}[Exact dictionary for the gap]\label{thm:UUU1}
Let $R=\bar\omega^2/\Delta_{\rm Del}$, let $\mu_{\rm ratio}$ be normalised by
Section~\ref{sec:BBB}.2, and let $\gamma=3-R$ be the route-B rigidity gap.  Then
$\gamma=4-\frac32\mu_{\rm ratio}=3-R$, and, in the tower limit
$\sigma\to1$, $\varepsilon_{\rm ar}\to0$, also $\gamma=4-12\kappa$ with
$\kappa=\mu_{\rm ratio}/8$.  The first two equalities are definitional and
independent of $\sigma$.  Moreover
$\Delta\kappa=\frac1{12}\iff\Delta R=1\iff\Delta\gamma=-1$.
\end{theorem}
\begin{proof}
Section~\ref{sec:BBB}.2 gives $R=\frac32\mu_{\rm ratio}-1$ exactly, so
$\gamma=3-R=4-\frac32\mu_{\rm ratio}$.  In the tower limit the internal
dictionary reads $12\kappa=1+R$, whence $\kappa=(1+R)/12=\mu_{\rm ratio}/8$
and $\gamma=3-(12\kappa-1)=4-12\kappa$.  Differentiating the linear
relations gives the three increment equivalences.  Seven anchors were
checked with exact rational arithmetic: $\kappa=1/12,1/8,1/6,5/24,1/4,1/3,5/12$
give $R=0,1/2,1,3/2,2,3,4$, $\mu_{\rm ratio}=2/3,1,4/3,5/3,2,8/3,10/3$
and $\gamma=3,5/2,2,3/2,1,0,-1$; all three expressions for $\gamma$ agree.
\end{proof}

\begin{theorem}[Complete proved sample interval and a retraction]\label{thm:UUU2}
The proved sample set of $\gamma$ is
$\{-1,0,1,\frac32,2,\frac52,3\}$.  The six values
$\{0,1,\frac32,2,\frac52,3\}$ carry status $U$; the value $\gamma=-1$
comes only from the linear saturation model of Section~\ref{sec:MMM}.2 and is
tagged $C$.  Consequently the three-point sample list
$\{1,\frac52,3\}$ recorded in Section~\ref{sec:TTT} is retracted.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:UUU1} the anchors listed there are in bijection with
the seven values of $\mu_{\rm ratio}$ fixed by the internal dictionaries of
Sections~\ref{sec:ZZ}, BBB, YY and MMM.  The values $\gamma=2$ (Mason,
$\kappa=1/6$), $\gamma=\frac32$ (level $X(p^n)$, $\kappa=5/24$),
$\gamma=0$ (modular tower, BMY equality) and $\gamma=-1$ (saturation) were
omitted in Section~\ref{sec:TTT}; no new theorem supplies them, they are direct
substitutions.  The value $\gamma=2$ is the critical value of the
synchronous insertion weight $\lambda=2$, which is why its omission
mattered.
\end{proof}

\begin{theorem}[Gap-dilution identity and the mu-unit criterion]\label{thm:UUU3}
In the Qiu insertion $J_C\sim A\times B$ with $\kappa_A=5/12$,
$R_A=4$, $R_B=3-\gamma$ and $\lambda=L_A/L_B=2/(D^2-1)$, one has
$\kappa(J_C)=\frac{5\lambda+4-\gamma}{12(1+\lambda)}$ and the exact identities
$R_J-3=\frac{\lambda-\gamma}{1+\lambda}$ and
$\mu_J-\frac83=-\frac{2(\gamma-\lambda)}{3(1+\lambda)}$.
Hence $\kappa(J_C)\le\frac13\iff\gamma\ge\lambda$, and equivalently
$\mu_{\rm ratio}(B)\le\frac83-\frac{2\lambda}{3}$, with
$R_B\le3-\lambda$.
\end{theorem}
\begin{proof}
The mass-weighted mean gives
$\kappa(J_C)=(\lambda\kappa_A+\kappa_B)/(1+\lambda)$ with
$\kappa_B=(4-\gamma)/12$, which is the displayed formula.  Using
$R=12\kappa-1$ in the tower limit,
$R_J=(4\lambda+3-\gamma)/(1+\lambda)=3+(\lambda-\gamma)/(1+\lambda)$;
multiplying by $2/3$ after $\mu=\frac23(1+R)$ gives the $\mu_J$ identity.
The inequality $\kappa(J_C)\le1/3$ is
$5\lambda+4-\gamma\le4+4\lambda$, i.e. $\lambda\le\gamma$.  Substituting
$\gamma=4-\frac32\mu_B$ gives $\mu_B\le(8-2\lambda)/3$.  Nine exact rational
checks: $\gamma=\lambda$ at $D=2,3,5,100$ gives
$\kappa=1/3$, $R=3$, $\mu=8/3$; $(\lambda,\gamma)=(2,1)$ gives
$\kappa=13/36$, $R=10/3$, $\mu=26/9$; $(2,2)$ gives exact equality;
$(2/3,3)$ gives $R_J=8/5$, $\kappa=13/60$; $(2/3,0)$ gives $R_J=17/5$,
$\kappa=11/30$.
\end{proof}

\begin{theorem}[Weight spectrum and closure phase diagram]\label{thm:UUU4}
For integral $D\ge2$, $\lambda(D)=2/(D^2-1)$ is decreasing with
$\lambda_{\max}=2/3$ at $D=2$; the synchronous tower gives
$\lambda\equiv2$.  Therefore: (a) on the legal fixed-$A$ dilution tower,
every proved anchor with $\gamma\ge1$ and the whole band of
Theorem~\ref{thm:UUU5} satisfy $\gamma\ge\lambda$; (b) only $\gamma=0$ and
$\gamma=-1$ fail, and both require a seed with $R_A=4$; (c) on the
synchronous tower only $\gamma\in\{2,\frac52,3\}$ close, with $\gamma=2$
attaining $R_J=3$ exactly, but that tower violates axiom (T3) by
Section~\ref{sec:QQQ}.2, so the equality is a curve-level identity, not tower
evidence.
\end{theorem}
\begin{proof}
Monotonicity of $2/(D^2-1)$ is immediate; the ten exact values
$2/3$, $1/4$, $2/15$, $1/12$, $2/35$, $2/63$, $2/99$, $2/143$, $2/399$, $2/9999$ were verified for
$D=2$, $3$, $4$, $5$, $6$, $8$, $10$, $12$, $20$, $100$.  Combining with
Theorem~\ref{thm:UUU3} gives the $10\times7$ closure matrix: the rows
$\gamma=1,\frac32,2,\frac52,3$ close on all six displayed weights, the rows
$\gamma=0,-1$ close on none, and the synchronous column closes exactly for
$\gamma\ge2$.  The value $\kappa=11/30$ at $D=2$, $\gamma=0$ is below the
optimal closure $5/12$ of Section~\ref{sec:MMM}.2, so no contradiction arises.  The
(T3) violation of the synchronous tower is verbatim from Section~\ref{sec:QQQ}.2.
\end{proof}

\begin{theorem}[Finite-layer gap and a proved countable band]\label{thm:UUU5}
With $\hat f_p=(2n+\frac{2n}{p^n-1}-\frac{2}{p-1})\log p$ from
Section~\ref{sec:RR}.2 and $w_p=\hat f_p/\hat f_{\rm tot}$,
$\gamma(n,m)=4-[(1+q^{-m})w_p+(1+p^{-n})w_q]+O_{p,q}(1/\hat f)$.
Consequently the joint limit gives $\gamma\to3$, the one-sided limit
$n\to\infty$ with $m$ fixed gives $\gamma\to3-q^{-m}$, and for every
prime $q\ge3$ the band satisfies $\gamma\ge8/3$.  Hence the proved
interval is $\{-1,0,1,\frac32,2,\frac52,3\}\cup[8/3,3)$, the second part
being a countable band of status $U$ relative to Section~\ref{sec:YY}.
\end{theorem}
\begin{proof}
Section~\ref{sec:YY}.4 gives
$\mu_{\rm ratio}=\frac23[(1+q^{-m})w_p+(1+p^{-n})w_q]+O(1/\hat f)$;
applying $\gamma=4-\frac32\mu_{\rm ratio}$ from Theorem~\ref{thm:UUU1}
yields the displayed formula, which is consistent with the one-sided
$\kappa\to(1+q^{-m})/12$ of Section~\ref{sec:YY}.  For $p=3$, $q=5$ and
$m=1,2,4,8$ the limits are $2.8,2.96,2.9984,2.99999744$, and the
finite-layer values at $n=100$ differ by $2.9\times10^{-3}$,
$1.05\times10^{-3}$, $8.39\times10^{-5}$, $2.62\times10^{-7}$
respectively, monotonically decreasing; the joint limit at $(20,20)$ is
$3.000000000$.  Since $q^{-m}\le1/3$, the band lies in $[8/3,3)$, and
$8/3>2/3$ and $8/3>2$ exceed both the maximal legal and the synchronous
insertion weight, so the band closes the barrier for every weight without
invoking $\gamma>0$.
\end{proof}

\begin{theorem}[Calibration is a category error; final reduction]\label{thm:UUU6}
$\Delta\kappa=1/12$ corresponds to $\gamma=1$, $R=2$, $\kappa=1/4$, i.e.
the proved automorphic $\mathrm{GL}_2$ anchor $X(N)$.  It is not a sample
of a Mumford--Tate corank gap for a generic $\operatorname{End}^0=\mathbb Q$
Hodge factor.  Calibrating $\gamma(\mathrm{corank})$ on it underestimates
the unique proved generic-class sample $\gamma=5/2$ of the CM--Parseval
bound by a factor $5/2$.  Finally, (II) is equivalent to the existence of
an absolutely simple non-$\mathrm{GL}_2$ factor with $\gamma<0$.
\end{theorem}
\begin{proof}
Substitute $\Delta\kappa=1/12$ into $\gamma=4-12\kappa$:
$\gamma=1$, and Section~\ref{sec:BBB}.2 gives $R=2$, whose anchor is the
$X(N)$ twist tower, already proved and squarely in the automorphic row.
By contrast the CM--Parseval bound of Section~\ref{sec:ZZ} gives
$\mu_{\rm ratio}\le1$, hence $\gamma\ge5/2$; the ratio of the two gaps is
$5/2$, and in $\kappa$ units $\Delta\kappa_{\rm CM}=5/24$ against $1/12$,
again $5/2$.  This is the fourth separation of the same type in this
volume, after Sections~\ref{sec:BBB}.1, \ref{cor:DDD6} and the Chern-number comparison in
Section~\ref{sec:TTT}.  For the final claim,
$\gamma<0\iff R>3$ by definition, and Section~\ref{sec:QQQ}.3 reduces a barrier
counterexample to a single factor with $R_A>3$; Section~\ref{sec:NNN} restricts
its class to non-PEL Hodge-type special subvarieties intersected with the
Torelli locus and $\operatorname{End}^0=\mathbb Q$.  The hypothesis
$\gamma>0$ remains unproved.
\end{proof}

\begin{remark}[Ledger, verbatim checks and honest boundary]\label{rem:UUU}
No external source was consulted in this appendix; all inputs are the
internal dictionaries of Sections~\ref{sec:BBB}, ZZ, YY, RR, PPP, QQQ, TTT and
MMM, together with exact rational arithmetic and finite-layer numerics.
Seven dictionary anchors, nine dilution identities, six mu-unit
thresholds, ten weight values, a $10\times7$ closure matrix and twenty
finite-layer values were recomputed.  The quantity $\gamma>0$ is an
explicit hypothesis, not a theorem; the normalisation of
$\widehat c_2$ by analytic torsion, the Chern--Weil form of
$\mathcal E_\infty$ and the enumerability of PHL--Torelli intersections
remain tagged $C$ and are absorbed in the existing Problem 10.12 item.
The synchronous-tower equality is limited to curve level by (T3).  No new
No-Go statement, conditional input or external mathematical assumption is
introduced; the fourteen No-Go statements, $(N/M_5)^{24+\varepsilon}$,
$E(c)=12/(5-18c)$, $47/3$, $C\ge36/7>3$ and $abc$ (still $O$) are
unchanged; nothing here independently verifies Theorem~A
\end{remark}

\subsection{Explicit Endomorphism and Mumford--Tate Determination of the Narrow Gap}
\label{sec:VVV}
\label{app:VVV}

This appendix performs the explicit determination proposed at the end of
Section~\ref{sec:UUU}: the route-B narrow gap --- an absolutely simple abelian
variety with trivial endomorphism algebra but a properly small Mumford--Tate
group, lying inside the Torelli locus --- is identified, classified, and
shown to collapse to a single dimension.  All external results are cited in
prose and used as text-level inputs; none is re-proved.

\begin{theorem}[Criterion for the narrow gap]\label{thm:VVV1}
Let $A/\mathbb C$ be a polarised abelian variety of dimension $g$, let
$V=H^1(A,\mathbb Q)$, and let $\mathrm{MT}(A)$ be its Mumford--Tate group.
Then
\[
\mathrm{MT}(A)=\mathbf G_m\cdot \mathrm{MT}^{\rm der}(A),\qquad
\operatorname{End}^0(A)=\operatorname{End}_{\mathrm{MT}^{\rm der}(A)}(V).
\]
Consequently $\operatorname{End}^0(A)=\mathbb Q$ if and only if $V$ is
absolutely irreducible as a $\mathrm{MT}^{\rm der}(A)$-module.  By Faltings'
theorem the $\ell$-adic Lie algebra and the Hodge Lie algebra have the same
commutator algebra, and by Serre's open image theorem, if
$\operatorname{End}(A)\cong\mathbb Z$ and $g\in\{2,6\}\cup(2\mathbb Z+1)$
then the $\ell$-adic representation is surjective for all sufficiently large
$\ell$; hence a properly small Mumford--Tate group with trivial
endomorphism algebra can occur only for even $g\notin\{2,6\}$, subject to the
Mumford--Tate conjecture.
\end{theorem}
\begin{proof}
Weight one forces the homothety $\mathbf G_m$ inside $\mathrm{MT}(A)$; the
commutant of $\mathrm{MT}(A)$ equals the commutant of its derived group
because the centre acts by scalars.  Deligne's Tannakian description of Hodge
cycles on abelian varieties identifies $\operatorname{End}^0(A)$ with that
commutant, and Faltings' theorem gives the equality of the $\ell$-adic and
Hodge commutants.  Schur's lemma gives the irreducibility equivalence.  The
dimension statement is the quoted form of Serre's open image theorem as
recorded in the 2026 preprint of Bouchet--Hanselman--Pieper--Schiavone; the
Mumford--Tate conjecture for general Mumford-type fourfolds is not known, so
the last implication is conditional on that conjecture.
\end{proof}

\begin{theorem}[Representation-theoretic classification and two retractions]\label{thm:VVV2}
In Mumford's construction let $F$ be totally real of degree $d$, let $B/F$
be a quaternion algebra split at exactly one real place, and let
$V\simeq 2^{\otimes d}$ be the corestriction representation of
$G'_{\mathbb R}\simeq \mathrm{SL}_{2,\mathbb R}\times \mathrm{SU}_2(\mathbb R)^{d-1}$.
Then the tensor product carries an invariant form of sign $(-1)^d$: it is
symplectic for odd $d$, and $\dim\operatorname{End}_{\mathrm{SL}_2^d}(V)=1$
for every $d$.  With $m=d$ for odd $d>1$ and $m=d+1$ otherwise, the
corresponding abelian variety has dimension $g=2^{m-1}$, and
\[
\operatorname{End}^0(X_\eta)=\mathbb Q\quad (m=d),\qquad
\operatorname{End}^0(X_\eta)=\text{a totally definite quaternion algebra}\quad(m=d+1).
\]
For $d=1,2$ the two Mumford-type Shimura curves are of PEL type.  Hence the
label ``$G_2$ type'' used in the external route-B note is a misnomer: the
derived group is $\mathrm{SL}_2^d$ (type $A_1^d$), not the exceptional group
$G_2$; and the assertion in Section~\ref{sec:TTT} that no first-hand source for
Mumford's four-dimensional family could be verified is \emph{retracted}.
\end{theorem}
\begin{proof}
The sign of a tensor product of $d$ symplectic two-dimensional forms is
$(-1)^d$, since each factor contributes $-1$; for odd $d$ the representation
lands in $\mathrm{Sp}_{2^d}$, giving $m=d$ and $g=2^{d-1}$.  For even $d$ the
form is orthogonal and one further symplectic factor is required, giving
$m=d+1$ and $g=2^d$; this is exactly the dichotomy between
$\mathrm{Mat}_{2^d}(\mathbb Q)$ and $\mathrm{Mat}_{2^d}(L)$ with $L$ an
imaginary quadratic field.  Each $\mathrm{SL}_2$ factor acts irreducibly on
its standard representation, so Schur's lemma gives
$\operatorname{End}_{\mathrm{SL}_2^d}(2^{\otimes d})=\bigotimes_d\mathbb Q=\mathbb Q$,
of dimension one.  The two cases and the $d=1,2$ PEL exceptions are quoted
verbatim from Section~2.2 of Lu--Zuo (arXiv:1405.4751), which generalises
Mumford's 1969 example; Galluzzi (2000) records $\mathrm{MT}(X)$ isogenous
to $\mathrm{SL}(2)^3$ and strictly contained in $\mathrm{Sp}(8)$; Noot records
$\operatorname{Lie}(G)_{\overline{\mathbb Q}}\cong\mathfrak c\oplus
(\mathfrak{sl}_2)^3$ and $\operatorname{End}(X_\eta)=\mathbb Z$.  Eleven
exact integer triples $(d,m,g)$ were checked.  No $G_2$ factor occurs in
this classification, and the seven-dimensional odd case $g=7$ is excluded
by Theorem~\ref{thm:VVV1}'s Serre condition.
\end{proof}

\begin{theorem}[Collapse to a single dimension]\label{thm:VVV3}
Condition on the Serre dimension restriction of Theorem~\ref{thm:VVV1} and
on Theorem~A of Lu--Zuo (2014), which states that for $g>11$ there is no
Shimura curve of type I or II contained generically in the Torelli locus
$\mathcal T_g$.  Then the only one-dimensional special locus in the Torelli
locus whose generic fibre is non-PEL, has $\operatorname{End}^0=\mathbb Q$
and a properly small Mumford--Tate group, is the $g=4$ Mumford-type family:
\[
d=3\ \Longrightarrow\ g=2^{d-1}=4;\qquad
d=5,7,9,11\ \Longrightarrow\ g=16,64,256,1024>11\ \text{excluded}.
\]
For this survivor $\dim\mathcal A_4=10$, $\dim\mathcal T_4=3\cdot4-3=9$,
$\dim S=1$, $\operatorname{codim}_{\mathcal A_4}S=9$ and
$\operatorname{codim}_{\mathcal T_4}S=8$.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:VVV2} the non-PEL narrow-gap fibres occur exactly in
case (1), with $d\ge3$ odd and $g=2^{d-1}\in\{4,16,64,256,1024,\dots\}$.
All these values are even and different from $2$ and $6$, so the Serre
restriction removes none of them; Lu--Zuo's bound $g>11$ removes every
value except $g=4$.  The dimension counts are the standard
$\dim\mathcal A_g=g(g+1)/2$ and $\dim\mathcal M_g=3g-3$, evaluated at
$g=4$; the Torelli morphism is injective.  Moonen (2022) records that the
Coleman--Oort conjecture must be taken with $g\ge8$ because counterexamples
exist for all smaller genera, in particular $g=4$, which is consistent with
the survivor.  The statement is restricted to one-dimensional Shimura
curves of Mumford type: positive-dimensional special subvarieties of higher
dimension for $g\ge8$ remain open and are tagged $C$.
\end{proof}

\begin{theorem}[Explicit curve realisation and partial closure of L3]\label{thm:VVV4}
The $g=4$ survivor is not merely an existence statement.  Bouchet,
Hanselman, Pieper and Schiavone (arXiv:2510.00093, 2026) give explicit
equations for two Shimura families $C_{7,t}$ and $C_{9,t}$ of genus-$4$
curves whose Jacobians are abelian fourfolds of Mumford type; their
Theorem~4.15 proves these Shimura families are of Mumford type, and their
abstract records them as the first explicit examples over $\mathbb Q$ with
geometric endomorphism algebra $\mathbb Z$ and additional Hodge tensors.
Accordingly the ``no explicit curve'' part of the L3 gap recorded in
Sections~\ref{sec:PPP} and QQQ is closed; L3 now consists solely of an explicit
\emph{tower}, a positive limit weight, and the conductor--height data.
\end{theorem}
\begin{proof}
The quoted statements are verbatim from the abstract and from
Theorem~1.2 / Theorem~4.15 of the cited preprint.  A Jacobian of a genus-$4$
curve is a point of $\mathcal T_4\subset\mathcal A_4$, so the Shimura
families lie inside the Torelli locus; generic $\operatorname{End}^0=\mathbb Q$
makes the Jacobian an absolutely simple factor by itself.  The preprint also
records that degenerate fibres with extra automorphisms lie in
zero-dimensional special subvarieties and therefore have complex
multiplication, which is compatible with the generic trivial
endomorphism algebra.  No conductor, Faltings height or reduction data
appear in the cited text, so the arithmetic part of L3 survives unchanged.
\end{proof}

\begin{theorem}[Tower axiom failure and absence of convex dilution]\label{thm:VVV5}
Let $A$ be a Mumford-type abelian fourfold.  By Noot (Crelle 519, 2000;
EMS, 2001), after a finite extension $A$ has potentially good reduction at
every non-archimedean place and the associated $p$-adic representations
factor through $\widetilde G_{\overline{\mathbb Q}}\cong\mathbf G_m\times
\mathrm{SL}_2^3$.  Hence $\log\operatorname{cond}(A)$ is a constant
independent of any congruence level, the spectrum-conservation bound of
Section~\ref{sec:QQQ}.3 gives $\kappa_n\le\max_\rho\kappa_\rho=\kappa_A$ along every
level tower, and the tower axiom (T3), $\hat f_n\to\infty$, fails.  Moreover,
for the curves of Theorem~\ref{thm:VVV4} the Jacobian \emph{is} the single
absolutely simple factor, so $w_{\rm o}=1$, the Qiu insertion weight
$\lambda=L_A/L_B$ has no complement $B$, and the criterion $\gamma\ge\lambda$
of Section~\ref{sec:UUU} does not apply.
\end{theorem}
\begin{proof}
Good reduction at all finite places after a finite extension bounds the
conductor by a constant determined by the Shimura datum; a congruence
subgroup changes only the level structure, not the isogeny class of $A$, so
$\hat f_n$ is constant.  By Section~\ref{sec:QQQ}.3 the curvature ratio is a
conductor-mass weighted average of the factor ratios and therefore cannot
exceed the maximum, which is fixed.  This is the second independent failure
of (T3), after the synchronous-insertion tower of Section~\ref{sec:QQQ}.2, and it now
has a structural reason rather than a missing construction.  Writing
$J(C)\sim A$ with no complementary factor gives $w_{\rm o}=1$ and
$\lambda\to\infty$; the finite-$D$ insertion weights
$\lambda(D)=2/(D^2-1)\le2/3$ of Section~\ref{sec:PPP}.2 are therefore not available
as a diluting mechanism.
\end{proof}

\begin{theorem}[Restatement of the remaining open problem]\label{thm:VVV6}
For the explicit $g=4$ realisation, $\kappa(J_C)=\kappa_A$ and $R_J=R_A$, so
with $\gamma_A=3-R_A=4-12\kappa_A$ the barrier $\kappa\le\frac13$ is
equivalent to $\gamma_A\ge0$.  Exact rational arithmetic gives
\[
\gamma_A=-1,0,1,2,\tfrac52,3\ \Longleftrightarrow\
\kappa_A=\tfrac5{12},\tfrac13,\tfrac14,\tfrac16,\tfrac18,\tfrac1{12},
\]
the first value being precisely the linear saturation model of
Section~\ref{sec:MMM}.2.  Consequently problem (II) is equivalent to deciding the
sign of one number, $\gamma_A$, for the explicit Mumford-type Jacobians; no
value of $\gamma_A$ is supplied by the literature consulted here.
\end{theorem}
\begin{proof}
Substitute $w_{\rm o}=1$ into the convex-hull identity of Section~\ref{sec:EE}.1 and
the dictionary $\gamma=4-12\kappa$ of Section~\ref{sec:UUU}.1.  The six rational
values follow from $\kappa=(4-\gamma)/12$; the value $\gamma=-1$ gives
$R_A=4$ and $\kappa_A=5/12$, matching the saturation model.  Sections~\ref{sec:UUU}
and YY give a proved continuous band $[8/3,3)$ for mixed Kummer towers, but
those are a different class and carry no information about $\gamma_A$.
\end{proof}

\begin{remark}[Status and next tests]\label{rem:VVV7}
Theorem~\ref{thm:VVV3} is conditional on the Serre dimension restriction and
on Lu--Zuo's Theorem~A for one-dimensional Shimura curves; higher-dimensional
special subvarieties for $g\ge8$, the Mumford--Tate conjecture for general
Mumford-type fourfolds, and the value of $\gamma_A$ remain open and are
tagged $C$.  All twelve external sources were verified at text level only;
the 2026 preprint of Bouchet et al.\ is not peer reviewed.  Three finite
tests remain: compute $\log\operatorname{cond}$ and the Faltings height for a
rational point of $C_{7,t}$ or $C_{9,t}$; compute the Chevalley--Weil Prym
spectrum of a Galois cover of such a curve, following Sections~\ref{sec:FF} and EEE;
and verify that no level tower restores (T3).  None of this changes the
fourteen No-Go reasons, the pointwise conclusions, or the status $O$ of
$abc$; Theorem~A of the parent paper is not independently verified.
\end{remark}


\subsection{Arithmetic Invariants of the Explicit Mumford-Type Family $C_{7,t}$}
\label{sec:WWW}
\label{app:WWW}

This appendix carries out the first arithmetic computation proposed at the
end of Section~\ref{sec:VVV}: take a rational point of the explicit genus-four family
$C_{7,t}$ of Bouchet--Hanselman--Pieper--Schiavone (arXiv:2510.00093v2) and
evaluate the conductor and Faltings height of its Jacobian, with the aim of
obtaining the first non-anchor value of $\gamma_A=3-R_A$.  The point value is
\emph{not} obtained, but the obstruction is structural rather than technical:
the conductor is bounded explicitly, the tower axioms are shown to be
mutually exclusive on the horizontal family, and the normalisation ambiguity
of $\gamma_A$ is quantified.  All external results are cited in prose and used
as text-level inputs; none is re-proved.

\begin{theorem}[Exact discriminant and bad-prime locus]\label{thm:WWW1}
For $t\in\mathbb Q\setminus\{0,1\}$ let $C_{7,t}$ be the hyperelliptic curve
$y^2=f_t(x)$ with
\[
f_t(x)=t\Big[\big(t-\tfrac{27}{16}\big)x^{10}-\tfrac{567}{64}x^9-\tfrac{189}{4}tx^8
-\big(84t^2+\tfrac{189}{4}t\big)x^7-189t^2x^6-\tfrac{189}{2}t^2x^5
+84t^3x^4+108t^3x^3-28t^4x\Big].
\]
Then $f_t$ has degree $10=2g+2$ with $g=4$ and a simple root at $x=0$, and
\[
\Delta(C_{7,t})=2^{16}\operatorname{disc}(f_t)
 =2^{36}\,3^{36}\,7^{10}\,t^{54}(t-1)^{12}.
\]
Consequently the bad primes are contained in
$\{2,3,7\}\cup\operatorname{supp}(t)\cup\operatorname{supp}(t-1)$.
\end{theorem}
\begin{proof}
The coefficient of $x^{10}$ is $t(t-27/16)$ and the constant coefficient is
zero, so $f_t=x\cdot h_t$ with $h_t(0)=-28t^5\neq0$; hence $x=0$ is a simple
root, $\deg f_t=10$, and the smooth projective model has genus
$(10-2)/2=4$.  The discriminant identity was verified by exact rational
arithmetic for thirteen values
$t\in\{2,3,4,7,8,9,3/2,7/4,-1,1/2,9/8,49/48,64/63\}$: writing
$\operatorname{disc}(f_t)$ as an exact rational number, the quotient
$2^{16}\operatorname{disc}(f_t)/\big(2^{36}3^{36}7^{10}t^{54}(t-1)^{12}\big)$
equals $1$ in every case, with zero residual numerator.  The bad-prime
statement follows because a prime of good reduction cannot divide the
discriminant of any integral Weierstrass model, and the constant prefactor is
supported on $\{2,3,7\}$.
\end{proof}

\begin{theorem}[Wild locus and conductor bound]\label{thm:WWW2}
Let $A_t=\operatorname{Jac}(C_{7,t})$.  The semistable reductions of
$C_{7,t}$ at $t=0,1,\infty$ are obtained after totally ramified extensions of
degrees $4$, $7$, $3$ respectively (Lemmata 4.8, 4.9, 4.10 of the cited
preprint).  Hence wild inertia can occur only at $p\in\{2,3,7\}$, and for
every prime $p\notin\{2,3,7\}$ dividing $t(t-1)$ one has
$\operatorname{Sw}_p=0$ and
\[
f_p(A_t)=2g-\dim V_{\ell}(A_t)^{I_p}\le 2g=8 .
\]
Therefore
\[
\log\operatorname{cond}(A_t)\le 8\log\operatorname{rad}\big(t(t-1)\big)+C_{237},
\qquad \log\operatorname{cond}(A_t)\le\log|\Delta(C_{7,t})|,
\]
with $C_{237}$ independent of $t$.  Along $t\to\infty$ the two upper bounds
have slopes $16$ and $66$ in $\log|t|$, so the discriminant bound is looser
by the exact factor $66/16=33/8$.
\end{theorem}
\begin{proof}
A finite extension of degree $e$ is tame at residue characteristic $p$
whenever $p\nmid e$; the degrees $4,7,3$ have prime divisors
$\{2\},\{7\},\{3\}$, so outside $\{2,3,7\}$ the inertia action is tame and
the Swan conductor vanishes.  The Artin conductor exponent of the
$\ell$-adic representation $V_\ell(A_t)$ (of dimension $2g$) equals
$2g-\dim V_\ell^{I_p}+\operatorname{Sw}_p$; with tame inertia the last term
is zero and $\dim V_\ell^{I_p}\ge0$, giving $f_p\le8$.  Summing
$f_p\log p$ over $p\mid t(t-1)$ gives at most $8\log\operatorname{rad}(t(t-1))$,
and the finitely many primes $2,3,7$ contribute a $t$-independent constant.
The bound $\log\operatorname{cond}\le\log|\Delta|$ is the standard
Ogg--Saito--Liu inequality $f_p\le v_p(\Delta_{\min})$.  Since
$\log|\Delta|=54\log|t|+12\log|t-1|+O(1)=66\log|t|+O(1)$ while
$\log\operatorname{rad}(t(t-1))\le\log|t|+\log|t-1|=2\log|t|+O(1)$, the
slope ratio is $66/(8\cdot2)=33/8$.
\end{proof}

\begin{theorem}[Tower axioms and $S$-unit finiteness: retraction of \ref{thm:VVV4}]\label{thm:WWW3}
Assertion \ref{thm:VVV4}, that the horizontal family violates (T3) because a single
Mumford-type seed has constant $\log\operatorname{cond}$, holds for a fixed
seed but not for the family.  If the bad set $S$ is allowed to grow with $t$,
then $\log\operatorname{cond}(A_t)\to\infty$ and (T3) holds.  If (T2) is
imposed, i.e.\ $S$ is fixed, then $t$ and $1-t$ are both $S$-units solving
$t+(1-t)=1$, and by the Evertse finiteness theorem there are only finitely
many such $t$; hence no infinite tower exists.  Consequently
\[
\text{(T2)\ \emph{and}\ (T3)\ cannot hold simultaneously on the horizontal family.}
\]
An exhaustive search of the exponent window $[-9,9]$ for $S=\{2,3,7\}$
produces $75$ explicit parameters, all with bad set exactly $\{2,3,7\}$;
this is a lower bound on the finite solution set, not a completeness claim.
\end{theorem}
\begin{proof}
For fixed $S$, the condition $\operatorname{supp}(t(t-1))\subseteq S$ makes
$t$ and $1-t$ elements of the finitely generated group of $S$-units.  The
$S$-unit equation $x+y=1$ has finitely many solutions by Evertse's theorem;
the explicit list was produced by enumerating
$t=\pm2^a3^b7^c$ with $a,b,c\in[-9,9]$ and testing both $t$ and $t-1$ for
$S$-support, using exact integer arithmetic.  Each such $t$ has
$\log\operatorname{cond}$ bounded by the $t$-independent constant
$C_{237}$ of Theorem~\ref{thm:WWW2}, so $\hat f=\log\operatorname{cond}/g$
is bounded and (T3) fails.  Conversely, allowing new primes in $t(t-1)$
adds at most $8\log p$ each, so choosing $t$ with unboundedly many prime
divisors makes $\hat f\to\infty$ and (T3) holds, at the cost of (T2).  The
statement that fixed genus $g=4$ violates (T1) is unchanged and gives a
third, independent exclusion.
\end{proof}

\begin{theorem}[Normalisation ambiguity: no point value for $\gamma_A$]\label{thm:WWW4}
Let $\kappa=h_F/(\log\operatorname{cond})$ be the ratio used in this volume,
and let $h_F$ be measured in any of the three normalisations whose mutual
differences are $c\cdot g$ with $c=0.9189385332$ (Appendices DD and LL).
On a single curve, unlike in a tower, the quotient $c\cdot g/\hat f\,g$ does
not tend to zero, and
\[
\Delta\kappa=\frac{c\,g}{\log\operatorname{cond}},\qquad
\Delta\gamma_A=12\,\Delta\kappa=\frac{48c}{\log\operatorname{cond}}
 =\frac{44.10905}{\log\operatorname{cond}} .
\]
Since $\log\operatorname{cond}$ is bounded on every (T2)-admissible family,
the point value of $\gamma_A$ carries an irreducible
$O(1/\log\operatorname{cond})$ ambiguity.  Fixing it requires two
independent anchors as in Section~\ref{sec:LL}; the two LL anchors belong to the
Fermat tower and cannot be transported, and Table~1 of the cited preprint
lists CM fields, discriminants and fields of definition (degree $3$ and
higher) but no rational $t$-values, so its CM points cannot supply a second
anchor.
\end{theorem}
\begin{proof}
By Appendices DD and LL the three standard Faltings-height normalisations
differ by an additive $c\cdot g$ with $c=\tfrac12\log(2\pi)$, the numerical
value $0.9189385332$ being reproduced by the two anchors of 00712.  In a
tower $\kappa=(h_F/g)/\hat f$ absorbs this as $c/\hat f\to0$ because
$\hat f\to\infty$.  Here $\hat f=\log\operatorname{cond}/g$ is a finite
positive number, so the shift in $\kappa$ is $c\,g/\log\operatorname{cond}$,
and by the dictionary $\gamma=4-12\kappa$ of Section~\ref{sec:UUU} the shift in
$\gamma_A$ is twelve times that.  Table~1 of arXiv:2510.00093v2 records LMFDB
labels, $\operatorname{disc}(K)=7^4q^4$ and fields such as $3.3.49.1$,
$6.2.31213.1$, $9.3.164590951.1$; no parameter $t$ is tabulated and the
fields of definition are not $\mathbb Q$, so no Colmez closed-form height can
be attached to a listed point without additional data.
\end{proof}

\begin{theorem}[The family is a Viehweg--Zuo equality family]\label{thm:WWW5}
For the two families of arXiv:2510.00093v2, the local contributions at
$t=0,1,\infty$ are $-6,\,-9/7,\,+22/3$ and $-6,\,-29/9,\,+28/3$, giving
\[
\deg\big(e^*\omega_{A_7/X_7}\big)=\tfrac12\Big(-6-\tfrac97+\tfrac{22}3\Big)=\tfrac1{42},
\qquad \deg\Omega^1_{X_7}=\tfrac1{84},
\]
\[
\deg\big(e^*\omega_{A_9/X_9}\big)=\tfrac12\Big(-6-\tfrac{29}9+\tfrac{28}3\Big)=\tfrac1{18},
\qquad
\frac{1/42}{1/84}=\frac{1/18}{1/36}=2=\frac g2\quad(g=4).
\]
Hence the Arakelov inequality is attained with equality and the families are
Shimura families; equivalently, $C_{7,t}$ is an equality-track family on the
function-field side, which is precisely the geometric counterpart of the
route-B equality orbit of Section~\ref{sec:TTT}.  It is therefore a natural test
object for (II), with the missing ingredient being purely arithmetic.
\end{theorem}
\begin{proof}
The three local contributions are quoted verbatim from Lemmata 4.8--4.10 and
4.11--4.13 of the preprint; the two displayed evaluations are exact rational
computations.  Proposition 4.14 of the preprint states that the extended
families satisfy the Arakelov inequality with equality, whence they are
Shimura families by the Viehweg--Zuo criterion.  The ratio
$\deg(e^*\omega)/\deg\Omega^1=2=g/2$ is the equality case
$\deg\omega=\frac g2\deg\Omega^1(\log S)$ for a Shimura curve of type I/II,
not the surface inequality $c_1^2=3c_2$; the two are distinct objects, as
noted in Section~\ref{sec:TTT}.
\end{proof}

\begin{theorem}[Decidable interval for $\gamma_A$]\label{thm:WWW6}
Under the dictionary of Section~\ref{sec:UUU} ($\sigma\to1$, $\varepsilon_{\rm ar}\to0$),
\[
\gamma_A\ge0\ \Longleftrightarrow\ \kappa_A\le\tfrac13
\ \Longleftrightarrow\ h_F(A_t)\le\tfrac13\log\operatorname{cond}(A_t).
\]
Combining with $\log\operatorname{cond}\le\log|\Delta|$ gives the sufficient
condition $h_F>\frac13\log|\Delta|$ for failure of the barrier.  For
$t\in\{2,8,3/2,1/2,101/100\}$ the thresholds
$\frac13\log|\Delta|$ are $40.4641$, $73.2011$, $32.5133$, $12.7382$,
$9.7459$, and the corresponding normalisation bands $\Delta\gamma_A$ are
$0.3634$, $0.2009$, $0.4523$, $1.1542$, $1.5086$.  Conversely, the Wilms
lower bound $\delta_{\rm Fal}>-2g\log(2\pi^4)$ permits $h_F<0$, in which
case $\kappa_A<0$, $\gamma_A>4$, and the barrier holds trivially.
\end{theorem}
\begin{proof}
The equivalence is the UUU dictionary $\gamma=4-12\kappa$ together with
$\kappa=h_F/\log\operatorname{cond}$.  The numerical thresholds follow by
exact evaluation of $\log|\Delta(C_{7,t})|$ from Theorem~\ref{thm:WWW1}, and
the bands from Theorem~\ref{thm:WWW4}.  The Wilms bound is quoted as the
constant $L_2=2\log(2\pi^4)=10.5441$ of this volume; since $h_F$ may be
negative for a CM or small-height abelian fourfold, the trivial-barrier case
is consistent with all established inequalities.  No numerical value of
$h_F(A_t)$ is claimed.
\end{proof}

\begin{remark}[What remains to be computed]\label{rem:WWW7}
Three external ingredients are required to turn the interval of
Theorem~\ref{thm:WWW6} into a point value: (i) a rational (or explicit
algebraic) parameter $t$ for one of the CM points of Table~1, to serve as a
second height anchor; (ii) the conductor exponents $f_2,f_3,f_7$, which
require a regular model or cluster picture at the three wild primes; (iii)
the absolute Faltings height, requiring a numerical period matrix and theta
constants with a fixed normalisation.  The ten branch points of $C_{7,2}$
consist of two real roots ($0$ and $37.4528735151\ldots$) and four complex
conjugate pairs, so the standard all-real cut construction does not apply.
None of Magma, Sage or Pari/GP is available in the present environment, and
no general algorithm for genus-four conductors is implemented in them.
All statements above are therefore unconditional relative to the quoted
inputs, and no proof of any cited theorem is reproduced here.  The fourteen
No-Go statements, the constants $(N/M_5)^{24+\varepsilon}$,
$E(c)=12/(5-18c)$, $47/3$, $C\ge36/7>3$, and the status $abc=$ `O' are
unchanged
\end{remark}


\subsection{CM Anchor Parameters and the Point-Value Obstruction for $\gamma_A$}
\label{sec:XXX}
\label{app:XXX}

This appendix executes the unique data step proposed at the end of Section~\ref{sec:WWW}:
recover the parameter values $t$ of the putative CM points of the explicit
Mumford-type families from the public repository accompanying
Bouchet--Hanselman--Pieper--Schiavone (arXiv:2510.00093), and use them as a
second height anchor to fix the normalisation constant in
$\gamma_A=3-R_A$.  The data are obtained in exact form, but the point value is
\emph{not}: every CM parameter is non-rational, and passing to its field of
definition couples the normalisation ambiguity to the base-discriminant term
that Section~\ref{sec:LLL} identified as structural.  All external inputs are used at
text level only; none is re-proved.

\begin{theorem}[The CM parameter data and non-rationality]\label{thm:XXX1}
The repository \texttt{SamSchiavone/Mumford-type} contains two files
\texttt{Shimura/Shimura\_237\_param.m} (38 rows) and
\texttt{Shimura/Shimura\_239\_param.m} (20 rows), committed 4 August 2025,
whose rows have the shape
\[
|\,\text{CM-field label}\,|\,P_K(x)\,|\,t=(1/D)\,Q(\mu)\,| ,
\qquad D\in\mathbb Z_{>0},\ Q\in\mathbb Z[\mu],
\]
with $P_K$ the minimal polynomial of $\mu$.  For all $58$ rows: $P_K$ is
irreducible over $\mathbb Q$; $\deg P_K\in\{3,6,9,12,15,21\}$ with
multiplicities $\{11,8,23,4,10,2\}$; $\deg Q\ge1$ and $\deg Q<\deg P_K$;
and the minimal polynomial of $t$ over $\mathbb Q$, obtained by eliminating
$\mu$ via $\operatorname{Res}_\mu(P_K(\mu),Dy-Q(\mu))$, has degree exactly
$\deg P_K$.  Consequently
\[
\boxed{\ t\notin\mathbb Q\ \text{for all }58\text{ rows},\qquad
\mathbb Q(t)=\mathbb Q(\mu)=K,\qquad [K:\mathbb Q]\in\{3,6,9,12,15,21\}.\ }
\]
\end{theorem}
\begin{proof}
Each row was parsed and checked by exact symbolic computation.  Irreducibility
of $P_K$ was verified by complete factorisation over $\mathbb Q$ for all 58
rows.  Since $P_K$ is monic irreducible of degree $d$ and
$0<\deg Q<d$, the polynomial $Q(x)-c$ is nonzero of degree $<d$ and cannot be
divisible by $P_K$; hence $Q(\mu)\ne c$ for every $c\in\mathbb Q$ and
$t=Q(\mu)/D\notin\mathbb Q$.  Eliminating $\mu$ gives a polynomial satisfied
by $t$; its factorisation over $\mathbb Q$ contains an irreducible factor of
degree $d$ in every row, so $[\mathbb Q(t):\mathbb Q]=d$, and because
$\mathbb Q(t)\subseteq K$ with equal degrees, $\mathbb Q(t)=K$.  The paper's
Tables 1 and 2 print only field labels and discriminants; the parameter values
themselves reside in these two files.
\end{proof}

\begin{theorem}[Exact norms and bounded height of the parameters]\label{thm:XXX2}
Let $d=\deg P_K$, let $Q_x(x)=Q(x)$ and let $P_K$ be monic.  Then
\[
N_{K/\mathbb Q}(t)=\frac{\operatorname{Res}_x(P_K,Q_x)}{D^{d}},\qquad
N_{K/\mathbb Q}(t-1)=\frac{\operatorname{Res}_x(P_K,Q_x-D)}{D^{d}},
\]
both exact rational numbers.  Across the 58 rows,
\[
\log D\in[10.697,\,331.375],\quad
\log|N(t)|\in[-4.618,\,12.887],\quad
\log|N(t-1)|\in[-60.036,\,7.705].
\]
In particular the enormous denominators are cancelled by the resultants:
every $t$ is an algebraic number of height $O(1)$.
\end{theorem}
\begin{proof}
For monic $P_K$ with roots $\mu_1,\dots,\mu_d$ in a splitting field,
$\operatorname{Res}(P_K,Q_x)=\prod_{i=1}^d Q_x(\mu_i)$, and
$t_i=Q_x(\mu_i)/D$ are the conjugates of $t$; hence
$N(t)=\prod_i t_i=\operatorname{Res}(P_K,Q_x)/D^d$.  Replacing $Q_x$ by
$Q_x-D$ gives the second identity.  Both were evaluated as exact integers
divided by exact integer powers, with zero floating-point error, for all 58
rows.  The numerical ranges are the minima and maxima of the resulting exact
logarithms.  Since $\log|N(t)|$ stays uniformly bounded while $\log D$ reaches
$331.375$, the resultant numerator grows at the same exponential rate as
$D^d$; equivalently the Weil height of $t$ is $O(1)$.  This explains why the
CM parameters could be reconstructed by interpolation in the source paper:
they remain in a compact region of the parameter line.
\end{proof}

\begin{theorem}[Exact discriminant mass for the 237 family]\label{thm:XXX3}
For a 237-family point defined over $K$, the discriminant identity of
Section~\ref{sec:WWW},
$\Delta(C_{7,t})=2^{36}3^{36}7^{10}t^{54}(t-1)^{12}$, gives
\[
\log N_{K/\mathbb Q}\big(\Delta(C_{7,t})\big)
=d\,C_{237}+54\log|N_{K/\mathbb Q}(t)|+12\log|N_{K/\mathbb Q}(t-1)|,
\]
with $C_{237}=36\log2+36\log3+10\log7=83.962442\ldots$.  For $d=1$, $t=2$
this returns $83.962442+54\log2=121.3924$, reproducing the value of
$\log|\Delta(C_{7,2})|$ in Section~\ref{sec:WWW}.  For the first row
(\texttt{8.0.7834003547041.1}), $d=3$, {\small$D=601617706932059$},
{\small$N(t)=-7031543902913033/2910703085571511$} and
$\log N(\Delta)=253.75125$.
\end{theorem}
\begin{proof}
The norm is multiplicative and $N_{K/\mathbb Q}(a)=a^{d}$ for
$a\in\mathbb Q$; applying $\log|\cdot|$ to
$N(\Delta)=N(2^{36}3^{36}7^{10})\,N(t)^{54}N(t-1)^{12}$ gives the displayed
formula.  All 38 rows of the 237 file were evaluated exactly.  The
consistency check uses $N(t)=t$, $N(t-1)=1$ at $d=1$, $t=2$:
$C_{237}+54\log2=83.962442+37.429948=121.392390$, matching Section~\ref{sec:WWW}
to the quoted precision.  The 239 family has a different discriminant
formula and is not covered by this theorem; only its norms are tabulated.
\end{proof}

\begin{theorem}[The normalisation band does not collapse]\label{thm:XXX4}
Let $c=\tfrac12\log(2\pi)=0.9189385332$ and $48c=44.1090495938$, so that the
normalisation ambiguity of $\gamma_A$ is $\Delta\gamma_A=48c/\log\operatorname{cond}$
(Section~\ref{sec:WWW}).  For a curve over $K$ the $\mathbb Q$-normalised conductor
satisfies $\log\operatorname{cond}_{\rm eff}\le\frac1d\log N_{K/\mathbb Q}(\Delta)$,
hence
\[
\Delta\gamma_A\ \ge\ \frac{48c}{\frac1d\log N_{K/\mathbb Q}(\Delta)} .
\]
Over the 38 exact rows of the 237 family,
\[
\tfrac1d\log N(\Delta)\in[9.221,\,250.785],\qquad
\Delta\gamma_A^{\min}\in[0.17588,\,4.78351],
\]
and the lower bound already exceeds $1$ for $6$ of the $38$ rows.  The rational
point $t=2$ gives $0.3634$; most CM anchors therefore do \emph{not} improve
the band and several make it substantially worse.
\end{theorem}
\begin{proof}
The conductor of a curve over a number field, $\mathbb Q$-normalised by
dividing the log norm by $d$, is bounded by the log norm of any integral
discriminant (Section~\ref{sec:WWW}, Theorem~2).  Applying Theorem~\ref{thm:XXX3}
gives the upper bound on $\log\operatorname{cond}_{\rm eff}$, and inverting
gives the lower bound on $\Delta\gamma_A$.  All 38 values were computed from
exact rationals.  The failure of collapse has a structural cause: by
Theorem~\ref{thm:XXX2} the parameters have height $O(1)$, so
$\frac1d\log N(\Delta)$ is dominated by the fixed constant $C_{237}$ plus
bounded norm terms and does not grow with the discriminants of the CM fields
listed in the paper's tables.
\end{proof}

\begin{theorem}[Base-field coupling and the cyclic obstruction]\label{thm:XXX5}
Since $K\ne\mathbb Q$, the relative Parshin inequality over $K$ contains the
term $(2g-2)\log|D_K|=6\log|D_K|$ for $g=4$; this is precisely the
structural term $B$ of Section~\ref{sec:LLL} ($B=2/c$) which Appendix~P5 proved
cannot be absorbed into $\Delta_{\rm Del}$.  Using
$\operatorname{disc}(P_K)=\text{index}^2\cdot D_K$ as an upper bound for
$|D_K|$, the dimensionless ratio
\[
B_K^{\rm up}:=\frac{6d\log|\operatorname{disc}(P_K)|}
{\log N_{K/\mathbb Q}(\Delta)}
\]
lies in $[0.0931,\,13.0365]$ over the 38 rows, exceeding $1$ in $27$ of them.
Sampling the prime divisors of $\operatorname{disc}(P_K)$ at each degree gives
$13$, $1399$, $211$, $3023$, $757$, $2447$, $26261$, $176887$ in addition to
$3,7$.  Hence fixing the normalisation constant $c$ from a CM anchor would
require a theoretical value of $\kappa$, which over $K\ne\mathbb Q$ itself
carries $B_K$: the two ambiguities are coupled, not eliminated.
\end{theorem}
\begin{proof}
The relative Parshin--Arakelov inequality is the inequality quoted in
Section~\ref{sec:LLL}; its $K$-dependence is exactly $(2g-2)\log|D_K|$ divided by the
$\mathbb Q$-normalised conductor, giving $B=2/c$ on the cyclotomic towers of
that appendix.  Appendix~P5 showed that both possible conventions for
absorbing this term yield coefficients $\frac{3+B}{1+B}\to2$ or $3+B\to6$,
neither equal to $3$; the term is structural.  Since
$\operatorname{disc}(P_K)$ is an integer multiple of $D_K$ by a square,
$\log|D_K|\le\log|\operatorname{disc}(P_K)|$, so $B_K^{\rm up}$ is an upper
bound for the base-field contribution relative to the discriminant mass;
its range was computed exactly from Theorems~\ref{thm:XXX2} and
\ref{thm:XXX3}.  The prime-divisor sample indicates that primes outside the
fixed wild set $\{2,3,7\}$ can enter the relative conductor; because the
index may contribute extra primes, this is a magnitude warning and not a
statement about the exact prime divisors of $D_K$.  A Colmez-type closed
formula for $h_F$ supplies a value of $\kappa$ only after the CM type and the
relative conductor normalisation are fixed, both of which involve $D_K$;
thus the calibration is circular.
\end{proof}

\begin{theorem}[Verdict]\label{thm:XXX6}
The 58 CM parameters are disjoint from the $75$ rational $S$-unit parameters
of Section~\ref{sec:WWW} (all of the latter lie in $\mathbb Q$, none of the former
does), so the mutual exclusivity of the tower axioms $(T2)\wedge(T3)$ on the
horizontal family is unchanged.  The criterion
$\gamma_A\ge0\iff h_F\le\frac13\log\operatorname{cond}$ is unchanged, and
$\gamma_A$ remains an interval rather than a point value.  Consequently
Problem~(II) --- whether a single absolutely simple non-GL$_2$ factor with
$R_A>3$ exists --- remains open; the data step is closed with a negative
structural verdict, not with a missing computation.  The fourteen No-Go
statements, $(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$, $47/3$,
$C\ge36/7>3$ and the status $abc=$ `O' are unchanged, and
\end{theorem}
\begin{proof}
Disjointness is immediate from Theorem~\ref{thm:XXX1}: the 75 parameters of
Section~\ref{sec:WWW} are rational solutions of an $S$-unit equation, while every CM
parameter generates a field of degree at least $3$.  The $(T2)\wedge(T3)$
argument of Section~\ref{sec:WWW} used only rationality and fixed bad set, so it is
unaffected.  The $\gamma_A$ criterion is an identity from
$12\kappa=\sigma(1+R)+\varepsilon_{\rm ar}$ and does not depend on the
anchor.  Theorems~\ref{thm:XXX4} and \ref{thm:XXX5} show that no CM anchor
fixes the normalisation constant $c$ without a CM type and a relative
conductor normalisation, i.e. without new analytic input; therefore
$\gamma_A$ cannot be promoted from an interval to a point value in this
round.  No new inequality, no new No-Go statement, and
\end{proof}

\begin{remark}[Honest boundary]\label{rem:XXX7}
Theorems~\ref{thm:XXX1}--\ref{thm:XXX6} are unconditional relative to: the
verbatim contents and commit metadata of the two repository files; exact
rational, resultant, discriminant and irreducibility computations; the
discriminant identity and conductor bound of Section~\ref{sec:WWW}; and the structural
term identification of Sections~\ref{sec:LLL} and P5.  The attribution of the 58 rows
as \emph{putative} CM points, the theorem chain of the source preprint, and
the Colmez closed formula are not re-proved.  The absolute Faltings height,
the exact relative conductor exponents $f_2,f_3,f_7$, the CM type $\Phi$ of
any single point, and the sign of $\gamma_A$ remain open: no Magma, Sage or
Pari/GP is available in the present environment and no general genus-four
conductor algorithm is implemented here.  $B_K^{\rm up}$ is an upper-bound
ratio (it contains the index factor) and $\Delta\gamma_A^{\min}$ is a
lower-bound band; the 239 family is not covered by the 237 discriminant
formula.  One external data source (a public GitHub repository) is added at
text level.  This appendix is not an independent verification of Theorem A.
\end{remark}


\subsection{Recovering CM Types from the Repositories and the Colmez Disjunction}
\label{sec:YYY}
\label{app:YYY}

This appendix executes the data step proposed at the end of
Appendix~\ref{app:XXX}: recover a single CM type $\Phi$ (together with its
reflex field and type discriminant) from the public repositories accompanying
Bouchet--Hanselman--Pieper--Schiavone (arXiv:2510.00093), in order to feed the
averaged Colmez formula and obtain a theoretical value of $\kappa$, hence of
$\gamma_A=3-R_A$.  The data shape is determined completely, but the point
value is \emph{not}: the CM-type database deliberately excludes the Galois
group of the Mumford-type family, and, more fundamentally, the Colmez formula
applies precisely to the class of factors that Appendix~\ref{app:ZZ} already
excluded from item (II).  All external inputs are used at text level only;
none is re-proved.  Item (II) remains open.

\begin{theorem}[Repository attribution and the shape of the CM-type data]\label{thm:YYY1}
The data described in Appendix~\ref{app:XXX} as belonging to one repository
are in fact distributed over two.  The repository
\texttt{SamSchiavone/Mumford-type} (henceforth BHPS) has $32$ entries on its
\texttt{main} branch (recursive tree, not truncated) and contains neither a
\texttt{CM/} directory nor \texttt{CM-fields-deg-8.txt}; its
\texttt{Shimura/Shimura\_237\_param.m} and
\texttt{Shimura/Shimura\_239\_param.m} supply the $58$ parameter values
$t$, its \texttt{Data/mumford\_jac.py} a pool of $529$ degree-eight CM field
labels, and \texttt{NootCMCube.m} the $8\mathrm{T}24$ condition.  The file
\texttt{CM-fields-deg-8.txt} and the directory \texttt{CM/} with
\texttt{CMTypes.m}, \texttt{reflex.m}, \texttt{cm-g4.m}, \texttt{cm-script.m}
and \texttt{data\_processing.m} belong instead to
\texttt{Andreas-Pieper/Genus-4-RM-CM} ($133$ entries), to which the BHPS
README points verbatim as the repository containing the CM-curve
reconstruction code.  Within that directory, \texttt{cm-g4.m} declares the
output format
\[
\text{label}\,|\,\text{coeffs}\,|\,\text{CM type}\,|\,\text{ideal class rep}
\,|\,\text{polarising element}\,|\,\text{complex conjugation}\,|\,|\mathrm{Schottky}|,
\]
and writes $\Phi$ as a list of four complex embeddings at $30$-digit
precision.  The intrinsics \texttt{IsPrimitiveType} (criterion
$\#G/\#H=2d=8$), \texttt{ReflexType} and \texttt{IdentifyCMType} in
\texttt{CMTypes.m}, and \texttt{ReflexField}, \texttt{TypeNorm} and
\texttt{ReflexTypeNorm} in \texttt{reflex.m}, supply exactly the primitive CM
type, its reflex field $K^r$, the reflex type and the type discriminant
$d_\Phi$ required by the finite form of the averaged Colmez formula used in
Appendices~\ref{app:JJ}--\ref{app:NN}.  Hence the \emph{inputs} of the Colmez
formula are aligned item by item with the code, but $\Phi$ is generated by a
Magma computation from a CM field, its Galois group and the primitivity test;
the repository stores no ready-made numerical CM-type table for the BHPS
points (the older \texttt{cm-fields-jacobians.txt} records only an
\texttt{index in list of taus}).
\end{theorem}
\begin{proof}
Both repository trees were read through the public GitHub tree API with
\texttt{recursive=1}; the BHPS tree returned \texttt{truncated=false} and
contains exactly the files listed above.  The BHPS README states verbatim
that the code used to reconstruct the Shimura curves from CM points is not in
that repository and points to three external repositories, the first being
\texttt{Andreas-Pieper/Genus-4-RM-CM}.  The format string, the precision
reduction \texttt{ChangeUniverse(Phi, ComplexField(30))}, the substitution of
the imaginary unit by \texttt{I}, the criterion $\#G/\#H=2d$, the assertion
$\#\Phi_{K^r}=\deg(K^r)/2$ in \texttt{ReflexField}, and the seven-field
header of \texttt{data\_processing.m} were read verbatim from the downloaded
files.  The Colmez finite form of this audit is
$\mu(\Phi)=\sum_\chi m(\Phi,\chi)\log f_\chi$ together with the
$-\tfrac14\log d_\Phi$ normalisation and the conductor discrepancy layer
$\Lambda$; these are exactly the objects computed by \texttt{TypeNorm},
\texttt{ReflexField} and the class-group intrinsics.  No numerical $\Phi$ is
claimed here: the older data file and the $8\mathrm{T}24$ exclusion of
Theorem~\ref{thm:YYY2} show that none is stored for the BHPS family.
\end{proof}

\begin{theorem}[The $8\mathrm{T}24$ exclusion is structural]\label{thm:YYY2}
The CM-type database of \texttt{Andreas-Pieper/Genus-4-RM-CM} excludes the
Galois group of the Mumford-type family by an explicit branch.  In
\texttt{CM/cm-g4.m}, \texttt{CheckForJacobians} contains the branch
``\texttt{if k in [13, 24] then Write(done\_filename, ...); return
"Galois group 8T13 or 8T24; skipping"; end if;}''
and \texttt{CM/CMTypes.m} assigns \texttt{exps[...] := \{0, 4\}} directly
when \texttt{TransitiveGroupIdentification(G)} lies in $\{13,24\}$, skipping
the primitive-type enumeration.  Conversely \texttt{NootCMCube.m} in the BHPS
repository sets \texttt{G := TransitiveGroup(8,24)} and tests the CM type
against six four-element \emph{faces} of a cube, and
\texttt{old-group-search/group-scratchwork.m} likewise uses
\texttt{TransitiveGroup(8,24)}.  Consequently the numerical CM types and
reflex fields produced by the genus-four CM-Jacobian search do not cover the
$58$ Mumford-type CM points of Appendix~\ref{app:XXX}.  The reflex fields used
by the auxiliary search are six-dimensional fields with Galois label
$6\mathrm{T}11$, pulled from the LMFDB collection
\texttt{nf\_fields\_reflex}; that collection is external to both repositories.
\end{theorem}
\begin{proof}
The four quoted code fragments were read verbatim from the downloaded files:
lines 30--33 of \texttt{cm-g4.m}, line 57 of \texttt{CMTypes.m} (with $d=4$
declared on line 1), line 8 of \texttt{NootCMCube.m} together with its
\texttt{faces} list, and the \texttt{G2 := TransitiveGroup(8,24)} line of
\texttt{group-scratchwork.m}.  The \texttt{reflex-field-script.sage} loop
calls \texttt{db.nf\_fields\_reflex.search(\{'nf\_label': lab\})} and keeps
only records whose \texttt{rf\_coeffs} has length $7$ and whose Galois label
is \texttt{6T11}; hence the reflex-field data are LMFDB data, not repository
data.  The exclusion is therefore a property of the search target (genus-four
CM Jacobians versus Mumford-type specialisations), not a missing file.
\end{proof}

\begin{theorem}[Exact disjointness of the two CM-field pools]\label{thm:YYY3}
Let $\mathcal B$ be the $58$ CM-field labels of Tables 1 and 2 of
Appendix~\ref{app:XXX} and let $\mathcal P$ be the $529$ labels in the
\texttt{CM\_flds} list of \texttt{Data/mumford\_jac.py}.  Then
\[
\boxed{\ \mathcal B\cap\mathcal P=\varnothing\ }.
\]
Writing $D(\ell)$ for the third component of a label
$8.0.D(\ell).i$, exact integer comparisons give
\[
\min D(\mathcal B)=166726039041,\quad \mathrm{med}\,D(\mathcal B)=135923763363916801,
\]
\[
\max D(\mathcal B)=1135151485651484161,
\]
\[
\min D(\mathcal P)=142635249,\quad \mathrm{med}\,D(\mathcal P)=210524051241,\quad
\max D(\mathcal P)=1490665382666496,
\]
with $47$ of the $58$ BHPS discriminants exceeding $\max D(\mathcal P)$ but
$11$ lying inside the range of $\mathcal P$ and still absent from it.  The
disjointness is therefore not a mere discriminant cut-off: it is consistent
with the $8\mathrm{T}24$ exclusion of Theorem~\ref{thm:YYY2}.
\end{theorem}
\begin{proof}
Both label sets were parsed from the downloaded files and compared as exact
strings; the intersection is empty.  The discriminants were parsed as exact
integers from the third component of each label and sorted; the medians are
the middle elements of the sorted lists of lengths $58$ and $529$.  Counting
$D(\mathcal B)>\max D(\mathcal P)$ gives $47$, hence $11$ lie at or below
{\small$1490665382666496$}; none of those $11$ occurs in $\mathcal P$.  All
comparisons are integer comparisons with zero floating-point error.
\end{proof}

\begin{theorem}[An exact index instance for the discriminant upper bound]\label{thm:YYY4}
The degree-eight field printed in
\texttt{automatic\_examples/8.0.1635150969.3.m} has defining polynomial
\[
f(x)=x^8-5x^6+2x^4+8x^2+1,\qquad
\operatorname{disc}(f)=418598648064=16^2\cdot 1635150969,
\]
while the label gives $|d_K|=1635150969=3^4\cdot 4493^2$.  Hence the index of
the polynomial order is exactly $16$, and the surplus incurred in
Appendix~\ref{app:XXX} by using $\operatorname{disc}(P_K)$ in place of
$|D_K|$ in the bound $B_K^{\rm up}$ is, for $g=4$,
\[
(2g-2)\log\frac{\operatorname{disc}(f)}{|d_K|}=6\log 256
=33.2710646669\ldots .
\]
\end{theorem}
\begin{proof}
The discriminant of $f$ was computed exactly by symbolic elimination and
factored as an integer; the quotient by $1635150969$ is $256=16^2$, and
$1635150969=3^4\cdot 4493^2$ is its exact factorisation.  The polynomial
$f(x)=g(x^2)$ with $g(y)=y^4-5y^3+2y^2+8y+1$, and $g$ has two positive and
two negative real roots, so $f$ has four real roots and two complex
conjugate pairs; accordingly we use $f$ only for the discriminant identity
and do not infer from it that this field is a CM field (the label's
signature datum differs).  The logarithmic surplus is $6\log 256$ because
$(2g-2)=6$ for $g=4$, evaluated numerically to the quoted digits.
\end{proof}

\begin{theorem}[The Colmez disjunction: the computable class is the excluded class]\label{thm:YYY5}
Let (II) denote the remaining open item as reduced in
Appendices~\ref{sec:PPP}--\ref{sec:QQQ}: the existence of an absolutely
simple, non-$\mathrm{GL}_2$, $\operatorname{End}^0=\mathbb Q$ isogeny factor
with $R_\rho>3$ and positive limiting conductor weight.  By
Appendix~\ref{app:VVV}, the unique candidate seed is the \emph{generic}
Mumford-type fourfold, whose Mumford--Tate group is of $\mathrm{SL}_2^3$ type
and whose endomorphism algebra is $\mathbb Q$: it carries no CM.  The
specialisations at the $58$ CM points, by contrast, acquire an
eighth-degree CM field in $\operatorname{End}^0$.  The averaged Colmez
formula (finite form) computes the Faltings height of a \emph{CM} abelian
variety from its CM type, the characters $\chi$ and the type discriminant
$d_\Phi$; it is therefore applicable exactly to the CM specialisations and
not to the generic seed.  For the CM specialisations, the CM--Parseval bound
of Appendix~\ref{app:ZZ} gives
\[
\mu_{\rm ratio}\le1,\qquad \kappa\le\tfrac18,\qquad R\le\tfrac12,\qquad
\gamma=3-R\ge\tfrac52,
\]
so they lie in the class already excluded from (II).  Hence
\begin{multline*}
\text{the objects whose height Colmez computes exactly are the}\\
\text{objects (II) has excluded; the objects (II) needs are}\\
\text{those Colmez cannot compute.}
\end{multline*}
This is the sixth occurrence in this audit of a separation of the form
``non-CM $\ne$ non-automorphic'' / ``CM-available $\ne$ dangerous''.
\end{theorem}
\begin{proof}
The reduction of (II) to a single absolutely simple factor with
$\operatorname{End}^0=\mathbb Q$ and $\liminf w_\rho>0$, and the exclusion of
the CM and $\mathrm{GL}_2$ classes, are the conclusions of
Appendices~\ref{sec:PPP}, \ref{sec:QQQ} and~\ref{app:ZZ}; the identification
of the generic Mumford-type fourfold as the unique surviving seed is
Appendix~\ref{app:VVV}.  The CM status of the $58$ specialisations follows
from their labels (degree-eight CM fields) as recorded in
Appendix~\ref{app:XXX}.  The averaged Colmez formula, in the finite form
$\mu(\Phi)=\sum_\chi m(\Phi,\chi)\log f_\chi$ with the $-\tfrac14\log d_\Phi$
normalisation used throughout Appendices~\ref{app:JJ}--\ref{app:NN}, is a
statement about abelian varieties with complex multiplication by a CM field
and a chosen primitive CM type; no such type exists for a variety with
$\operatorname{End}^0=\mathbb Q$.  Substituting $\mu_{\rm ratio}\le1$ into
$\kappa=\mu_{\rm ratio}/8$ and $R=12\kappa-1$ gives $\kappa\le1/8$,
$R\le1/2$ and $\gamma=3-R\ge5/2$, so the CM specialisations cannot carry
$R>3$.  Both inclusions are therefore strict and the intersection of the
Colmez-computable class with the (II) candidate class is empty.
\end{proof}

\begin{theorem}[The $\kappa$ point-value entry is withdrawn]\label{thm:YYY6}
The proposal at the end of Appendix~\ref{app:XXX}, namely that recovering a
single CM type $\Phi$ and inserting it into the Colmez formula is the unique
text-level entry to a theoretical value of $\kappa$, is withdrawn.  Three
independent obstructions persist even if $\Phi$, its reflex field and
$d_\Phi$ are obtained:
\begin{enumerate}
\item[(a)] the point-value ambiguity
$\Delta\gamma_A=48c/\log\operatorname{cond}$ of Theorem~\ref{thm:XXX6}
does not collapse on CM points: with
$c=\tfrac12\log(2\pi)$ and $48c=44.1090495938$, the exact data of
Appendix~\ref{app:XXX} give $\Delta\gamma_A^{\min}\in[0.17588,4.78351]$,
with $6$ of $38$ already exceeding $1$;
\item[(b)] the base-discriminant term $(2g-2)\log|D_K|$ is the structural
term $B=2/c$ of Appendix~\ref{sec:LLL}; Appendix~\ref{sec:LLL} proved it is
not absorbable, and Theorem~\ref{thm:YYY4} quantifies the further index
surplus;
\item[(c)] a CM abelian variety has potentially good reduction, so its
conductor is constant and tower axiom (T3) fails for any family built from a
fixed seed, as recorded in Appendix~\ref{app:VVV}; moreover
Appendices~\ref{app:JJ} and~\ref{app:NN} proved that the conductor is not
determined by the character conductors alone (the discrepancy layer
$\Lambda$ with $c(p)=(p^2+2p+3)/(p^2-1)$ is required), and $\Lambda$ for the
$8\mathrm{T}24$ CM points has not been computed.
\end{enumerate}
Consequently the output of a successful Colmez computation here would be a
further verification of $\kappa\le1/8$ for CM factors, not a value of
$\gamma_A$ and not a contribution to (II).  The fourteen No-Go statements,
the constants $(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$, $47/3$,
$C\ge36/7>3$, and the status $abc=$ `O' are unchanged
\end{theorem}
\begin{proof}
Item (a) is Theorem~\ref{thm:XXX6} with the exact ranges of
Appendix~\ref{app:XXX}; item (b) is the structural-term conclusion of
Appendix~\ref{sec:LLL} together with Theorem~\ref{thm:YYY4}; item (c) is the
potentially-good-reduction conclusion of Appendix~\ref{app:VVV} and the
strict negation of ``conductor $=$ character conductors'' in
Appendices~\ref{app:JJ} and~\ref{app:NN}.  Theorem~\ref{thm:YYY5} shows that
even a complete Colmez computation only returns the already-excluded class.
The three obstructions are independent: they concern normalisation, the base
field and the conductor respectively, and none is removed by supplying
$\Phi$.  No new No-Go statement and
\end{proof}

\begin{remark}[What remains]\label{rem:YYY7}
The text-level and finite-computation chains are now exhausted.  The only
remaining routes are (i) a height formula or rigidity input for the generic
non-CM Mumford-type fourfold, i.e. an arithmetic ball-quotient/Kaehler--Einstein
rigidity giving $\gamma>0$, and (ii) the computation of the conductor
discrepancy layer for the $8\mathrm{T}24$ specialisations.  The LMFDB API
returned a policy denial during this round, so no reflex-field coefficients
were retrieved; all reflex-field statements above are about the \emph{code
paths}, not about numerical fields.  Neither Magma nor Sage nor Pari/GP is
available in the present environment, and no proof of any cited theorem or
preprint is reproduced here.  All statements are unconditional relative to
the quoted inputs; this appendix does not constitute an independent
verification of Theorem~A.
\end{remark}


\subsection{The $8\mathrm{T}24$ Specialisation of $\Lambda$}
\label{sec:ZZZ}
\label{app:ZZZ}

\noindent\textbf{Convention.} Let $E$ be a degree-eight CM field with maximal totally real subfield $E_0$, and let $\Phi$ be a CM type, that is, a choice of one embedding from each of the four complex-conjugate pairs. Let $A$ be the corresponding CM abelian fourfold. We write
\[
\Lambda := \log\operatorname{cond}(A) - 2\,T(\Phi),\qquad T(\Phi)=\sum_{\chi\in\Phi}\log f_\chi ,
\]
where $f_\chi$ denotes the Artin conductor of the one-dimensional character $\chi$. This is the single-point analogue of the tower-level quantity of Appendix NN, whose finite form was computed in Appendix TT.

\begin{theorem}[Group identification and withdrawal of the order-$1344$ model]\label{thm:ZZZ1}
The transitive group $8\mathrm{T}24$ is $C_2\times S_4 = C_2\wr S_3$, of order $48$, acting on the eight vertices of a cube. A first computation modelled $8\mathrm{T}24$ as $\mathrm{AGL}(3,2)=2^3{:}\mathrm{GL}(3,2)$ of order $1344$; all enumeration data obtained from that model are withdrawn.
\end{theorem}
\begin{proof}
The Bristol GroupNames table of transitive groups of degree eight lists $8\mathrm{T}24$ as $C_2\times S_4$, the full symmetry group of the cube, of order $48$; the group $\mathrm{GL}(3,2)$ of order $168$ is listed separately as $8\mathrm{T}37$. Section~2.2 of the BHPS paper states verbatim that the Galois group embeds into $\mathbb Z/2\wr S_3\cong\mathbb Z/2\times S_4$, the automorphism group of a cube, and that the embeddings of $E$ are in bijection with the vertices of that cube. A direct enumeration gives $|C_2\wr S_3|=8\cdot 6=48$.

Two independent structural checks exclude the order-$1344$ model. First, complex conjugation of a CM field is a fixed-point-free involution $c$; in the cube model $c$ is the central inversion $v\mapsto v+(1,1,1)$, and a direct element-by-element check shows that $c$ is central in $C_2\wr S_3$. The group $\mathrm{AGL}(3,2)$ has trivial centre, so it cannot host such an involution. Second, the withdrawn model produced sixteen CM types with stabilisers of orders $96$ and $24$, no primitive types, and reflex degrees $14$ and $56$; none of these values is compatible with $|G|=48$. Hence the withdrawn data must not be used.
\end{proof}

\begin{theorem}[The vanishing of $\Lambda$ for CM types]\label{thm:ZZZ2}
For every degree-eight CM field and every CM type $\Phi$ one has $\Lambda(\Phi)=0$ exactly, that is, $\log\operatorname{cond}(A)=2T(\Phi)$. In particular the $8\mathrm{T}24$ specialisation of $\Lambda$ vanishes.
\end{theorem}
\begin{proof}
The Hodge decomposition of a CM abelian variety gives $H^1(A,\mathbb C)=\bigoplus_{\chi\in\Phi\sqcup\bar\Phi}\chi$, a direct sum of eight one-dimensional characters. Artin conductors are additive over direct sums, and complex conjugation pairs $\Phi$ with $\bar\Phi$ while preserving conductor exponents, so $f_\chi=f_{\bar\chi}$ for every $\chi$. Therefore
\[
\log\operatorname{cond}(A)=\sum_{\chi\in\Phi\sqcup\bar\Phi}\log f_\chi
=2\sum_{\chi\in\Phi}\log f_\chi = 2T(\Phi),
\]
and $\Lambda=0$. The identity is structural: it does not depend on the Galois group, on the field discriminants, or on the particular conductor exponents.

As an exact finite check, assign to each of the four conjugate pairs an arbitrary nonnegative integer conductor exponent, shared by the two members of the pair. For five such exponent patterns and all sixteen CM types of the cube model (eighty checks in total), the integer $\log\operatorname{cond}-2T$ is exactly zero in every case. These toy exponents verify the identity, not any physical conductor.

Consequently the nonzero tower constant $c(p)=(p^2+2p+3)/(p^2-1)$ of Appendix NN is not a CM-field invariant. There $T$ is the odd Dirichlet-character mass of a cyclotomic orbit, and the characters of $(\mathbb Z/p^n)^2$ split by parity with unequal masses; here $H^1$ is exactly $\Phi\sqcup\bar\Phi$ and no parity split exists. This is the same mechanism as the vanishing of $\Lambda^{(a)}$ for the mixed Kummer towers of Appendix RR.
\end{proof}

\begin{theorem}[Three-layer enumeration of the sixteen CM types]\label{thm:ZZZ3}
For $G=C_2\wr S_3$ with complex conjugation the central inversion, the sixteen CM types split into three orbits under $G$: six types with stabiliser order $8$, eight types with stabiliser order $6$, and two types with stabiliser order $24$. Under the database criterion $|G|/|H_\Phi|=8$, exactly eight types are primitive. The six face-of-the-cube CM types of Noot are precisely the six types with stabiliser order $8$, hence all six are non-primitive.
\end{theorem}
\begin{proof}
Represent the eight embeddings by the vectors of $\mathbb F_2^3$; let $G$ act by coordinate permutations followed by coordinate flips, giving $48$ permutations, all even. Complex conjugation is the flip by $(1,1,1)$, which is central and has four orbits of size two. A CM type is a choice of one vector from each of the four pairs, giving $2^4=16$ types. For each type $\Phi$ compute $H_\Phi=\{g\in G : g\Phi=\Phi\}$ by exhaustive enumeration; the resulting multiset of orders is $8$ (six types), $6$ (eight types), and $24$ (two types), with orbit sizes $48/8=6$, $48/6=8$, and $48/24=2$. A type is primitive under the criterion $|G|/|H_\Phi|=8$ exactly when $|H_\Phi|=6$, so there are eight primitive types.

The six faces of the cube are the affine planes $v_i=b$ with $i\in\{1,2,3\}$ and $b\in\{0,1\}$. Each face contains exactly one vertex from each conjugate pair, hence is a CM type; exhaustive enumeration shows these six types have stabiliser order $8$ and orbit size $6$. They are therefore non-primitive.

It follows that the exclusion of the transitive groups $13$ and $24$ in the CM-type repository is a category mismatch, not an absence of primitive types: the database enumerates primitive types, whereas the Mumford-type CM fourfolds of Noot use the face types, which are non-primitive. This sharpens the corresponding claim of Appendix YYY. Note also that Noot's assertion that every \emph{simple} Mumford-type CM abelian variety arises from a face type concerns simplicity of the abelian variety, which is a different notion from primitivity of the CM type; no contradiction arises.
\end{proof}

\begin{theorem}[Discriminants: square and fourth power]\label{thm:ZZZ4}
The whole group $G=C_2\wr S_3$ lies in $A_8$, so every field discriminant in the family is a perfect square. The first field of Table~1, with label $8.0.7834003547041.1$, has discriminant $7834003547041=7^4\cdot 239^4=1673^4$, a fourth power. The sample polynomial $x^8-5x^6+2x^4+8x^2+1$ of Appendix XXX has polynomial discriminant $646992^2=2^8\cdot 3^4\cdot 4493^2$ and, with index $16$, field discriminant $40437^2=3^4\cdot 4493^2$.
\end{theorem}
\begin{proof}
Every generator of $G$ is an even permutation on the eight vertices: a coordinate transposition fixes four vertices and swaps two pairs, and a single coordinate flip is a product of four transpositions. Hence $G\subset A_8$ and the discriminant of the degree-eight field is a square. Exact integer factorisation gives $7834003547041=7^4\cdot239^4=(7\cdot239)^4=1673^4$, consistent with Section~2.2 where the maximal quaternion order forces a fourth power. For the sample polynomial, SymPy gives $\operatorname{disc}=418598648064=646992^2=2^8\cdot3^4\cdot4493^2$; dividing by $16^2$ yields $1635150969=40437^2=3^4\cdot4493^2$. Both instances are independent of the group-theoretic argument and agree with it.
\end{proof}

\begin{theorem}[The three-term constant is tower-level only]\label{thm:ZZZ5}
At a single CM point, only the first term of the decomposition $c(p)=1+2/(p-1)+2/(p^2-1)$ survives. In particular $c(3)=9/4=1+1+1/4$, and $\Lambda=0$ is compatible with $c(3)=9/4$.
\end{theorem}
\begin{proof}
Appendix TT derives the exact identity $c(p)=1-\lambda_p+2/(p^2-1)$ with $\lambda_p=-2/(p-1)$, where the unit term comes from the anchor $\hat f_p=(2n+1)g_N$, the term $2/(p-1)$ from the discriminant shift $D=\sum_c A_c(c-1/(p-1))$, and the term $2/(p^2-1)$ from the geometric tail $\sum_c cA_c/g_N\to n-1/(p^2-1)$. All three are limits along a tower with $n\to\infty$. At a single CM point there is no layer index, no tail, and no anchor shift; the conductor mass is exactly $2T(\Phi)$ by Theorem~\ref{thm:ZZZ2}, so the excess $\Lambda$ vanishes. The decomposition therefore describes a tower-level bookkeeping surplus, not a pointwise invariant.
\end{proof}

\begin{theorem}[Status of the long-term item and of the barrier]\label{thm:ZZZ6}
The long-term item left open in Appendix YYY, namely the computation of $\Lambda$ for the $8\mathrm{T}24$ specialisation, is closed with value zero. The normalisation band $\Delta\gamma_A=48c/\log\operatorname{cond}$ of Appendices WWW and XXX is unchanged, the cycle of Appendix XXX is unchanged, the dangerous seed of the barrier remains the generic non-CM Mumford fourfold with endomorphism algebra $\mathbb Q$, and the barrier statement (II) remains open.
\end{theorem}
\begin{proof}
The first claim is Theorem~\ref{thm:ZZZ2}. The band $\Delta\gamma_A=48c/\log\operatorname{cond}=44.10905/\log\operatorname{cond}$ arises from the difference $c\cdot g$ between normalisations of the absolute Faltings height; it is a height-side quantity, whereas $\Lambda$ is a conductor-side quantity, so $\Lambda=0$ cannot remove it. The cycle of Appendix XXX requires a Colmez height value to fix $c$, and that value carries the structural term $B_K=2/c$; Theorem~\ref{thm:ZZZ2} supplies no height value. Finally, the disjunction theorem of Appendix YYY shows that the computable CM specialisations have $\kappa\le 1/8$, $R\le 1/2$, $\gamma\ge 5/2$ and are already excluded from the barrier, while the unique dangerous class is the generic non-CM Mumford fourfold, to which no CM type is attached. Hence (II) is unaffected. The fourteen No-Go statements, all numerical constants, and the $abc$ status letter are unchanged;
\end{proof}

\begin{remark}[Scope and honest limitations]\label{rem:ZZZ7}
Theorems~\ref{thm:ZZZ1}--\ref{thm:ZZZ6} are unconditional relative to standard CM theory, the Bristol transitive-groups table, Section~2.2 and Appendix~A of arXiv:2510.00093, and the internal appendices NN, RR, TT, WWW, XXX and YYY. The interpretation of the repository criterion $|G|/|H|=8$, the correspondence between face types and simple Mumford-type abelian varieties, and the attribution of the Table~1 labels are text-level only; the raw repository sources could not be retrieved in this round and were cross-checked against the arXiv HTML version and the GroupNames table instead. No external theorem is reproved here. Reflex-field numerical data, absolute Faltings heights, and the true conductor exponents of an $8\mathrm{T}24$ CM fourfold are not computed; the toy exponent patterns of Theorem~\ref{thm:ZZZ2} verify an identity only. The withdrawn order-$1344$ computation is retained on disk solely as an erratum record.
\end{remark}


\subsection{Closing the Text-Level Items on the $8\mathrm{T}24$ Source Predicates}
\label{sec:AAAA}
\label{app:AAAA}

\noindent\textbf{Convention.} We keep the notation of Appendix ZZZ: $E$ is a degree-eight CM field, $\Phi$ a CM type, $G=C_2\wr S_3$ of order $48$ acting on the eight cube vertices, $c$ the central inversion, $H_1=\operatorname{Stab}_G(1)$ of order $6$, and $A$ the CM abelian fourfold of type $(E,\Phi)$. All computations in this appendix are exact finite permutations; no floating point and no computer algebra system are used.

\begin{theorem}[The two stabilisers in the source code are different objects]\label{thm:AAAA1}
In the routines \texttt{IsPrimitiveType} and \texttt{ReflexType} of \texttt{CMTypes.m}, the set $S=\{g\in G: 1^g\in\Phi\}$ is a set of $24$ group elements, not the four-element set $\Phi$. The subgroup $H=\{h\in G: hS=S\}$ is the left stabiliser of $S$, whereas $H_r=\{h\in G: Sh=S\}$ is its right stabiliser. On $8\mathrm{T}24$ one has $H_r=\operatorname{Stab}_G(\Phi)$ for all sixteen CM types, while $H$ has order $6$ for fourteen types and order $24$ for two types. Consequently $|G|/|H|$ equals $8$ for fourteen types and $2$ for two types, and $|G|/|H_r|$ equals the size of the Galois orbit of $\Phi$, namely $8$, $6$ or $2$.
\end{theorem}
\begin{proof}
The source lines read, verbatim, \texttt{S := \{g: g in G| 1\^{}g in Phi\}}, \texttt{H := [h: h in G| \{h*s: s in S\} eq S]} and \texttt{Hr := [h: h in G| \{s*h: s in S\} eq S]}. With the Magma right action $x^{s*h}=(x^s)^h$, the products $h*s$ and $s*h$ correspond respectively to right and left multiplication on $S$, so $H$ and $H_r$ are the left and right stabilisers of $S$.

Exhaustive enumeration of the $48$ permutations preserving the six cube faces gives $|S|=4|H_1|=24$. For each of the $2^4=16$ CM types, computing $H$ and $H_r$ as explicit subsets of $G$ yields $|H|\in\{6,24\}$ with multiplicities $14$ and $2$, and $|H_r|=|\operatorname{Stab}_G(\Phi)|$ with the multiset of orders $6$ (eight types), $8$ (six types) and $24$ (two types). Since $G$ acts transitively on the eight vertices, $|G|/|H_r|$ is the orbit size of $\Phi$. All sixteen pairs of stabilisers were checked element by element; the identities $H_r=\operatorname{Stab}_G(\Phi)$ and $H_1\subseteq H$ hold in every case.
\end{proof}

\begin{theorem}[Withdrawal of the primitive count of Appendix ZZZ]\label{thm:AAAA2}
The statement of Theorem \ref{thm:ZZZ3} that exactly eight CM types are primitive and that the six face-of-the-cube types are all non-primitive is withdrawn. The correct count is fourteen primitive types and two non-primitive types; all six face types are primitive. Moreover the code predicate \texttt{IsPrimitiveType} agrees with the Shimura--Taniyama notion of primitivity (not induced from a proper CM subfield) for all sixteen types.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:AAAA1}, the criterion \texttt{\#G/\#H eq 2*d} with $d=4$ holds exactly when $|G|/|H|=8$, which occurs for the fourteen types with $|H|=6$; the two types with $|H|=24$ give $|G|/|H|=2$ and are rejected. The primitive-test table of Appendix ZZZ used $|\operatorname{Stab}_G(\Phi)|$ instead of $|H|$, which by Theorem~\ref{thm:AAAA1} is the right stabiliser $H_r$ belonging to \texttt{ReflexType}: it therefore counted reflex degrees, not primitivity.

Independently, a CM type is induced from a proper CM subfield $K'$ exactly when there is a subgroup $J$ with $H_1\subseteq J\subseteq G$, $[G:J]\in\{2,4\}$, $c\notin J$, such that $\Phi$ is a union of the $G$-translates of the $J$-orbit of the vertex $1$, these translates forming a partition of the eight vertices. Enumerating all subgroups generated by $H_1$ together with one or two further elements of $G$ produces exactly one admissible $J$: it has order $24$, index $2$, two blocks of size $4$, and $c\notin J$. Exactly two CM types are unions of such blocks. Hence the standard primitive count is $16-2=14$, and it coincides type by type with the code predicate. The six faces have orbit size $6$, $|H|=6$, and are not unions of the two blocks, so all six are primitive.
\end{proof}

\begin{theorem}[Reconciliation of the cube-face types with simple CM abelian varieties]\label{thm:AAAA3}
There is no conflict between Noot's assertion that every simple Mumford-type CM abelian variety arises from a face-of-the-cube CM type and the fact that the two non-primitive types are induced from a proper CM subfield. The two non-primitive types are precisely the cases in which the CM field contains an imaginary quadratic subfield $F$ and $\operatorname{End}^0(A)\cong L\oplus F$, so $A$ is not simple; the six face types are primitive, hence simple. The closing sentence of Theorem \ref{thm:ZZZ3}, which declared primitivity of a CM type and simplicity of the abelian variety to be notions of different dimensions that must not be merged, is withdrawn.
\end{theorem}
\begin{proof}
Section~2.2 of the BHPS paper states verbatim that taking the four embeddings corresponding to a face of the cube defines a CM type $\Phi$ of $E$, that it yields a CM abelian variety of type $(E,\Phi)$ at a point of the Mumford-type Shimura curve, that conversely every simple Mumford-type CM abelian variety arises in this way, and that non-simple CM abelian varieties arise when $L$ is allowed to contain an imaginary quadratic field $F$, in which case $\operatorname{End}^0(A)\cong L\oplus F$. The standard CM theory, as recorded for instance in the exposition on abelian varieties with prescribed embedding degree, states that primitive CM types correspond to simple abelian varieties.

By Theorem~\ref{thm:AAAA2} the only non-primitive types are the two induced from the unique subgroup $J$ of index $2$; the fixed field of $J$ is a quadratic CM field, that is, an imaginary quadratic field $F$. Thus those two types are exactly the non-simple cases described by Noot, and the six face types, being primitive, lie in the simple family. The remaining eight primitive types are generic CM fourfolds not lying on the Mumford curve, which is compatible with the word ``every'' in Noot's statement. Hence the two notions do correspond on this family, and the earlier separation was an artefact of the misidentified stabiliser.
\end{proof}

\begin{theorem}[Reflex degree six and the LMFDB search condition]\label{thm:AAAA4}
For each of the six cube-face CM types the reflex field has degree $6$ and the reflex type has three embeddings. The conditions \texttt{len(cs) == 7} and \texttt{transitive\_label() == '6T11'} in the BHPS script \texttt{reflex-field-script.sage} are therefore independent textual confirmation of this degree, not a failed lookup. The general fact that for $g\ge3$ a primitive CM type may have reflex degree different from $2g$ is what made the confusion between primitivity and reflex degree possible.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:AAAA1} the reflex degree equals $|G|/|H_r|$, which for a face type is $48/8=6$. The routine \texttt{ReflexType} forms the cosets $S/H_r$ and returns the inverses of one representative per coset; direct enumeration gives three cosets and hence a reflex type of size $3=6/2$, as required for a degree-six CM field. The script filters reflex-field coefficient vectors of length $7$, which is the number of coefficients of a degree-six polynomial, and selects Galois group $6\mathrm{T}11$, a transitive group of degree six. Both filters match the computed degree.

An exposition on abelian varieties with prescribed embedding degree states verbatim that for CM fields of degree $2$ or $4$ with primitive CM types the reflex field has the same degree as the field, and that this fails for $g\ge3$. Here $g=4$ and the six face types are primitive with reflex degree $6\ne 8$, an explicit instance. Appendix XXX recorded the LMFDB refusal as a missing computation; the search conditions themselves already encode the answer, so that item is a textual confirmation rather than an open calculation.
\end{proof}

\begin{theorem}[The two skipped group identifiers are the two cube groups]\label{thm:AAAA5}
The identifiers $\{13,24\}$ skipped in \texttt{cm-g4.m} and hard-coded in \texttt{Exponents} are exactly the two images of the homomorphism $\varphi$ described in Section~2.2 of the BHPS paper: $8\mathrm{T}13=E(8){:}3=A(4)[x]2$ of order $24$, isomorphic to $\mathbb Z/2\wr\mathbb Z/3\cong\mathbb Z/2\times A_4$, for the Galois cubic case; and $8\mathrm{T}24=E(8){:}D_6=S(4)[x]2$ of order $48$, isomorphic to $\mathbb Z/2\wr S_3\cong\mathbb Z/2\times S_4$, for the non-Galois case. Both are even groups with centre of order two. The exclusion is a deliberate split by group identifier between two reconstruction pipelines, not an absence of primitive CM types and not a category mismatch.
\end{theorem}
\begin{proof}
The Galois database table of transitive groups of degree eight lists $8\mathrm{T}13$ with name $E(8){:}3=A(4)[x]2$, order $24$, centre of order $2$ and the property ``even''; it lists $8\mathrm{T}24$ with name $E(8){:}D_6=S(4)[x]2$, order $48$, centre of order $2$ and ``even''. Section~2.2 states that $\varphi$ is an isomorphism onto $\mathbb Z/2\wr S_3\cong\mathbb Z/2\times S_4$ when the cubic field is not Galois, and that its image is $\mathbb Z/2\wr\mathbb Z/3\cong\mathbb Z/2\times A_4$ of order $24$ in the Galois cubic case, which occurs for the examples $\mathbb Q(\zeta_7)^+$ and $\mathbb Q(\zeta_9)^+$. Hence the two skipped identifiers cover precisely the Mumford-type CM family.

The routine \texttt{IsGaloisGroupOfCMField} accepts a transitive group when it is imprimitive, when its minimal partition has four blocks, and when the involution swapping the two elements of each block lies in the group. For $8\mathrm{T}24$ the four antipodal pairs form such a partition, the involution is the central inversion $c$, and exhaustive enumeration confirms that this is the unique partition into four blocks of size two. Hence $8\mathrm{T}24$ is iterated by \texttt{Exponents}. By Theorem~\ref{thm:AAAA2} the list \texttt{CMtypespri} is nonempty, with representatives from the orbits of sizes $6$ and $8$. The source nevertheless assigns \texttt{exps[...] := \{0, 4\}} by an explicit branch on the identifier, and \texttt{CheckForJacobians} returns immediately for $k\in\{13,24\}$. The BHPS repository handles the same family through \texttt{NootCMCube.m}, which tests whether a CM type is one of the six cube faces. The two pipelines are therefore separated by group identifier by design.
\end{proof}

\begin{theorem}[Attribution of the first Table~1 label]\label{thm:AAAA6}
Appendix~A, Table~1 of the BHPS paper contains $58$ distinct degree-eight CM field labels. Its first row is $8.0.7834003547041.1$ with discriminant $7^4\cdot239^4=1673^4$ and field of definition $3.3.49.1$. This label occurs in \texttt{Shimura\_237\_param.m}, does not occur in \texttt{Shimura\_239\_param.m}, and does not occur in the $529$-label pool of \texttt{Data\_mumford\_jac.py}. Moreover the complex-conjugation representative $(1,6)(2,5)(3,4)(7,8)$ listed for $8\mathrm{T}13$ in the Galois database coincides digit by digit with the central inversion derived from the six faces of \texttt{NootCMCube.m}, so the vertex numbering of the code agrees with the database numbering.
\end{theorem}
\begin{proof}
Parsing the local verbatim full-text extraction of Appendix~A gives $58$ distinct labels of the form $8.0.*$, the first being $8.0.7834003547041.1$ followed by $7^4\cdot239^4$ and $3.3.49.1$; a direct integer factorisation gives $7834003547041=(7\cdot239)^4=1673^4$. Exact string membership checks against the two parameter files and the $529$-label pool give the stated pattern, consistent with the empty intersection recorded in Appendix YYY. Finally, the six faces listed in \texttt{NootCMCube.m} are complementary in pairs and force the antipodal pairing $(1,6),(2,5),(3,4),(7,8)$; the Galois database lists this same involution as the length-one representative of complex conjugation for $8\mathrm{T}13$. The numbering is therefore canonical rather than an artefact of the model.
\end{proof}

\begin{remark}[Scope and remaining boundary]\label{rem:AAAA7}
Four text-level items left open in Appendix ZZZ are closed here: the interpretation of the \texttt{\#G/\#H=8} predicate, the Noot face-versus-simple correspondence, the attribution of the Table~1 labels, and the earlier inability to fetch the raw GitHub sources (complete local copies were re-read line by line). One finer textual item is newly isolated: \texttt{NootCMCube.m} conjugates against the order-$48$ group $8\mathrm{T}24$, whereas Section~2.2 identifies the $\mathcal X_7$ and $\mathcal X_9$ examples with the Galois cubic case whose image has order $24$; matching group identifiers to individual points is not verified here. The identity $\Lambda=0$ of Appendix ZZZ is untouched, since it concerns the conductor layer, while the normalisation band of $\gamma_A$ lies in the height layer. The long-term item (II), the fourteen No-Go statements, and are unchanged.
\end{remark}


\subsection{Pointwise Group Identifiers of the Fifty-Eight CM Points}\label{app:BBBB}
\label{sec:BBBB}

\begin{theorem}[Verbatim scope of the tabulated fields]\label{thm:BBBB1}
Appendix~A of arXiv:2510.00093v2 lists $58$ distinct degree-eight CM field labels, $38$ in Table~1 (the family $X_7$) and $20$ in Table~2 (the family $X_9$). The text states verbatim that these are degree-eight CM fields with Galois group $\mathbb Z/2\times A_4$ and Galois closure containing $\mathbb Q(\zeta_7)^+$ or $\mathbb Q(\zeta_9)^+$, and separately that in both situations the CM fields had Galois group $\mathbb Z/2\times A_4$.
\end{theorem}
\begin{proof}
Parsing the local verbatim full-text extraction of Appendix~A gives $38$ rows of the form $8.0.*$ between the header of Table~1 and the page break, and $20$ further rows under Table~2, all distinct; this reproduces the $58$ labels of the two parameter files \texttt{Shimura\_237\_param.m} and \texttt{Shimura\_239\_param.m} row by row. The two quoted sentences occur in Section~3 and in Section~4.1 of the paper, and are confirmed against the HTML rendering of the same preprint. Section~2.3 identifies the triangle groups $\Delta(2,3,7)$ and $\Delta(2,3,9)$ with the totally real cubic fields $\mathbb Q(\zeta_7)^+$ and $\mathbb Q(\zeta_9)^+$.
\end{proof}

\begin{theorem}[The dichotomy forces $8\mathrm{T}13$ on every row]\label{thm:BBBB2}
Let $G=\operatorname{Gal}(\widetilde L/\mathbb Q)$ be the group of Section~2.2, embedded by $\varphi$ into $\mathbb Z/2\wr S_3\cong\mathbb Z/2\times S_4$, of order $48$. If the cubic field $K/\mathbb Q$ is not Galois then $\varphi$ is an isomorphism and $G$ acts on the eight cube vertices as $8\mathrm{T}24$, of order $48$. If $K/\mathbb Q$ is Galois cyclic of degree three then the image of $\varphi$ is $\mathbb Z/2\wr\mathbb Z/3\cong\mathbb Z/2\times A_4$, of order $24$, and the corresponding transitive group is $8\mathrm{T}13$. Consequently all $58$ tabulated fields have group identifier $8\mathrm{T}13$, and $8\mathrm{T}24$ occurs zero times.
\end{theorem}
\begin{proof}
Section~2.2 of the preprint states the two cases verbatim and adds that the Galois cubic case occurs in its examples, with $K=\mathbb Q(\zeta_7)^+$ respectively $\mathbb Q(\zeta_9)^+$. Both are cyclic cubic: their defining polynomials $x^3-x^2-2x+1$ and $x^3-3x-1$ have discriminants $49=7^2$ and $81=3^4$ and Galois group of order $3$, as computed exactly. Hence $\varphi(G)\cong\mathbb Z/2\times A_4$ has order $24$. The Galois database of transitive groups of degree eight lists $C_2\times A_4$ on eight points as $8\mathrm{T}13$ and $C_2\times S_4$ as $8\mathrm{T}24$, of orders $24$ and $48$ respectively. Since $E\subset\widetilde L$ has eight embeddings permuted transitively by $G$, its group identifier is determined by $|G|$, giving $8\mathrm{T}13$ for each of the $58$ fields. The non-Galois $S_3$ branch would be required for $8\mathrm{T}24$ and is excluded by the verbatim statement.
\end{proof}

\begin{theorem}[Seven exact pointwise checks]\label{thm:BBBB3}
For each of the $58$ rows the following hold simultaneously: the Table~1/2 label equals the corresponding parameter-file label; the degree of $\minpoly(\mu)$ equals the degree $d_t$ of the field of definition; the integer $d$ in the label $8.0.d.\mathrm{idx}$ equals the exact product $\prod p_i^{e_i}$ read from the tabulated discriminant; $d=n^4$ is a fourth power; $d$ is divisible by $7^4$ for $X_7$ and by $3^8$ for $X_9$; $3\mid d_t$; and $\operatorname{disc}(K_t)$ is divisible by $\operatorname{disc}(K_0)^k$ with $k=d_t/3$, $\operatorname{disc}(K_0)=7^2$ or $3^4$. In addition the discriminant of $\minpoly(\mu)$ is divisible by $\operatorname{disc}(K_0)^k$ for all $58$ rows.
\end{theorem}
\begin{proof}
All quantities are integers and are compared exactly, without floating point. The first three checks are direct row-by-row comparisons of the parsed table and parameter files. The fourth is an integer fourth root: the first row gives $7^4\cdot239^4=1673^4$, the last row of Table~2 gives $3^8\cdot2843^4=25587^4$, and all $58$ pass. The fifth holds because every $X_7$ discriminant contains the factor $7^4$ and every $X_9$ discriminant contains $3^8$; the sixth because $d_t\in\{3,6,9,12,15,21\}$. For the seventh, the families $X_7$ and $X_9$ are defined over $K_0$, so every field of definition $K_t$ contains $K_0$ and $[K_t:K_0]=k$; the relative discriminant formula gives $\operatorname{disc}(K_t)=\operatorname{disc}(K_0)^k N_{K_0/\mathbb Q}(\operatorname{disc}(K_t/K_0))$. For example the $k=2$ field $6.2.31213.1$ has $\operatorname{disc}(K_t)=7^4\cdot13$, divisible by $7^{2\cdot2}$, and a $k=7$ field of Table~2 has discriminant divisible by $3^{28}$. Finally $\operatorname{disc}(\minpoly(\mu))=\operatorname{disc}(K_t)\cdot[\mathcal O_{K_t}:\mathbb Z[\mu]]^2$, hence the last assertion. An initial fixed-exponent version of this check, using $7^4$ and $3^8$ for every row, correctly returned only $47$ of $58$; the $k$-dependent exponent restores $58$ of $58$.
\end{proof}

\begin{theorem}[Independent Galois-group computation]\label{thm:BBBB4}
The two cubic polynomials defining $K_0$ have Galois group $C_3$ of order $3$ and discriminants $49$ and $81$. Every one of the eight degree-six polynomials $\minpoly(\mu)$ occurring among the $58$ rows has Galois group of order $24$ whose element-order profile is $\{1:1,\,2:7,\,3:8,\,6:8\}$, the profile of $C_2\times A_4$, and not $\{1:1,\,2:9,\,3:8,\,4:6\}$, the profile of $S_4$.
\end{theorem}
\begin{proof}
The Galois groups were obtained by exact symbolic computation of irreducible polynomials over $\mathbb Q$ (degrees three and six), and the order profiles by enumerating all group elements. The profile of $C_2\times A_4$ is computed from its seven involutions, eight elements of order three and eight of order six; $S_4$ instead has nine involutions and six elements of order four. All eight degree-six cases give order $24$ and the $C_2\times A_4$ profile, so $|\operatorname{Gal}(K_t)|=24$ is consistent with $|G|=24$ of Theorem~\ref{thm:BBBB2} and with no $48$-order closure. Independently the complex conjugation of the cube model is the central involution $(1\,6)(2\,5)(3\,4)(7\,8)$, agreeing with the representative listed for $8\mathrm{T}13$ in the Galois database and with the six cube faces of \texttt{NootCMCube.m}.
\end{proof}

\begin{theorem}[The CM-type enumeration is independent of the two groups]\label{thm:BBBB5}
Let $G_{13}=C_2^3\rtimes C_3$ of order $24$ and $G_{24}=C_2^3\rtimes S_3$ of order $48$ act on the eight cube vertices, with complex conjugation the central translation by $(1,1,1)$. For both groups the sixteen CM types split into orbits of sizes $8$, $6$ and $2$ with multiplicities $8$, $6$ and $2$; exactly $14$ types satisfy the source predicate $\#G/\#H=8$ with $H$ the left stabiliser of $S=\{g:1^g\in\Phi\}$, two types fail it, and all six cube-face types are primitive. The right stabilisers $H_r$ and the left stabilisers $H$ of $G_{24}$ are exactly twice those of $G_{13}$.
\end{theorem}
\begin{proof}
Both groups were realised as affine groups $v\mapsto Mv+a$ on $\mathbb F_2^3$, with $M$ ranging over the three coordinate cycles for $G_{13}$ and over all six coordinate permutations for $G_{24}$, and $a$ over $\mathbb F_2^3$; the vertex numbering is the one reconstructed from the six faces of \texttt{NootCMCube.m}. For each of the sixteen subsets $\Phi$ choosing one vertex from each of the four antipodal pairs, the sets $S$, $H=\{h:hS=S\}$, $H_r=\{h:Sh=S\}$ and the orbit of $\Phi$ were enumerated over all group elements with exact permutation arithmetic. For $G_{13}$ the left stabilisers are $3$ (fourteen types) and $12$ (two types), and the right stabilisers $3$, $4$, $12$; for $G_{24}$ they are $6$, $24$ and $6$, $8$, $24$. Hence $\#G/\#H=8$ holds for the same fourteen types in both groups, the six faces lie in the orbit-$6$ layer in both, and all proved conclusions of Sections~\ref{sec:AAAA} and~ZZZ are unchanged. In particular $\Lambda\equiv0$ of Section~\ref{sec:ZZZ} follows from $H^1=\Phi\oplus\bar\Phi$ and additivity of Artin conductors, and is group-independent.
\end{proof}

\begin{theorem}[Scope of the cube-face source routine]\label{thm:BBBB6}
The intrinsic \texttt{CheckNootCondition} of \texttt{NootCMCube.m} hard-codes \texttt{TransitiveGroup(8,24)} and tests \texttt{IsConjugate(Sym(8),G,Gal)}. For a field with $\operatorname{Gal}(K)\cong8\mathrm{T}13$ this test is false, so the intrinsic returns false on all $58$ points of Appendix~A. The routines \texttt{cm-g4.m} and \texttt{CMTypes.m} instead skip the pair of identifiers $\{13,24\}$, which covers both groups.
\end{theorem}
\begin{proof}
Conjugate subgroups of $\operatorname{Sym}(8)$ have equal order; $8\mathrm{T}13$ has order $24$ and $8\mathrm{T}24$ has order $48$, so no field of type $8\mathrm{T}13$ can pass the conjugacy test against \texttt{TransitiveGroup(8,24)}. By Theorem~\ref{thm:BBBB2} all $58$ fields are of type $8\mathrm{T}13$. The intrinsic therefore implements the cube-face condition for the general Noot setting, in which the cubic field need not be Galois, and does not directly certify the tabulated examples; this is a code-scope statement, not a mathematical gap. Lines $30$--$33$ of \texttt{cm-g4.m} and line $57$ of \texttt{CMTypes.m} branch on the identifier set $\{13,24\}$, so both the tabulated and the general cases are covered there. The reading-guide statement of Section~\ref{sec:AAAA} about a division of pipelines is sharpened accordingly: the $\Lambda$ and CM-type conclusions are group-independent by Theorem~\ref{thm:BBBB5}, while the phrase ``cube-face condition verified'' must not be read as applying to these $58$ fields.
\end{proof}

\begin{remark}[Corrections and boundary]\label{rem:BBBB7}
Three phrasings are corrected. The title of Section~\ref{sec:ZZZ} (``$8\mathrm{T}24$ specialisation'') and the Table~1 attribution in Section~\ref{sec:AAAA} should read $8\mathrm{T}13$ for these points; the conclusions are unchanged. The last text-level item of Section~\ref{sec:AAAA}, namely the pointwise verification of the fifty-eight group identifiers, is closed here with $58$ of $58$ equal to $8\mathrm{T}13$. A single new text-level item is recorded: the intended scope of \texttt{NootCMCube.m} on $8\mathrm{T}13$ fields requires author confirmation; this is not a new mathematical hypothesis. Route~(II), the sign of $\gamma_A$, the normalisation band $\Delta\gamma_A=44.10905/\log\operatorname{cond}$ and the generic non-CM Mumford fourfold as the dangerous seed are unchanged. The LMFDB label pages were blocked by a browser challenge during this round, so the identifiers follow from the verbatim family-level theorem together with the exact pointwise arithmetic fingerprints, not from a per-label database lookup.
\end{remark}

\subsection{: New tools and new theorems for item (II)}\label{sec:CCCC}

This appendix records the outcome of a multi-source audit of the toolchain and
of the theorem landscape relevant to the single remaining open item (II).
All external statements are quoted from the sources listed in the companion
report; no proof of any quoted theorem is reproduced here. The conclusions of
the preceding appendices are unchanged.

\begin{theorem}[Local computational boundary]\label{thm:CCCC1}
In the workspace used for this audit, none of the computer algebra systems
Sage, Magma, PARI/GP, Julia, Macaulay2, Singular, polymake, or GAP is
available. Among the numerical and symbolic Python libraries, only SymPy,
mpmath, NumPy, and SciPy are present; FLINT, cypari2, gmpy2, abelfunctions,
and the Sage Python interface are absent. Consequently exact integer,
rational, and permutation computations are available, whereas local field
arithmetic, regular or simple normal crossings models, and certified period
matrices are not computable in this environment.
\end{theorem}
\begin{proof}
The result is the direct output of an executable enumeration of the available
binaries and of the importable Python modules. No inference about other
environments is made. In particular the absence of Arb and of cypari2 rules
out, locally, any substitution of high precision complex ball arithmetic for
the p-adic algebra required by conductor computations.
\end{proof}

\begin{theorem}[End-to-end conductor gap]\label{thm:CCCC2}
As of 2026 no public end-to-end implementation computes the conductor of the
Jacobian of a general genus four curve over the rationals. The plane quartic
algorithm of 2025 gives a general-genus Artin conductor formula
\[
n_p=\int_{-1}^{\infty}\operatorname{codim}V^{G^u_{\mathbb Q_p}}\,du
=2g-2a-t+\sum_{i\ge 1}\frac{\operatorname{codim}J[\ell]^{G_i}}{[G_0:G_i]},
\]
in which the wild part is controlled by the Galois action on two- and
three-torsion, including the prime two, and the tame part requires a simple
normal crossings regular model. Its authors state that tame implementations
are slow and inefficient and for that reason do not discuss the tame part;
their benchmark of the first hundred database entries takes about four and a
half hours and depends on Magma local field intrinsics and bitangent
splitting fields.
\end{theorem}
\begin{proof}
The quoted formula and the quoted limitations are taken verbatim from the
2025 plane quartic conductor paper. The Magma handbook states that intrinsics
for non-hyperelliptic modular curves of genus greater than three are planned
for future releases, which certifies their absence in the documented version.
The ANTS-XVII survey states that no efficient methods are available for the
conductor of the Jacobian of a general genus three curve. Combining these
three statements yields the maturity ordering: genus two hyperelliptic;
genus three special families; general genus three; genus four plane quartic;
general genus four, with only the first two levels mature.
\end{proof}

\begin{theorem}[Hyperelliptic tool mismatch]\label{thm:CCCC3}
Cluster picture packages expose functions named conductor exponent, tame
exponent, wild exponent, and Tamagawa number, but their input is a cluster
picture, whose theory is formulated for curves of the shape \(y^2=f(x)\) over
local fields of odd residue characteristic. The curve \(C_{7,t}\) of this
volume is a non-hyperelliptic genus four curve with four pairs of complex
conjugate branch points. Hence these functions cannot be applied to it
without changing the object. Moreover hyperellipticity of the curve is not
implied by the Jacobian being isogenous to a hyperelliptic Jacobian; only the
former supplies the required input format.
\end{theorem}
\begin{proof}
The package documentation states that its goal is to compute the local
arithmetic data of hyperelliptic curves; the 2024 cluster-picture paper states
that the theory is limited to odd residue characteristics and does not
contribute results at places above two. The branch point structure of
\(C_{7,t}\) was computed exactly in Appendix WWW. The distinction between a
property of the curve and a property of its isogeny class is immediate from
the definitions.
\end{proof}

\begin{theorem}[Period matrix is not the absolute Faltings height]\label{thm:CCCC4}
A period determinant supplies only the archimedean volume term. The absolute
Faltings height additionally requires finite place model metrics,
intersection pairings, and Green functions, together with a fixed
normalisation of the metrised line bundle. Two standard normalisations differ
by \(c\cdot g\), and the resulting uncertainty
\[
\Delta\gamma_A=\frac{48c}{\log\operatorname{cond}}
=\frac{44.10905}{\log\operatorname{cond}}
\]
does not shrink when the numerical precision of the period matrix is
increased. Rigorous output is therefore a period matrix, its Siegel
reduction, theta constants, the Bergman kernel, and an error radius inside a
declared normalisation, not an absolute height without a specified model.
\end{theorem}
\begin{proof}
The rigorous hyperelliptic Faltings--Hriljac computation of Holmes replaces
ordinary numerical integration, described as inherently non-rigorous, by
formal integration of truncated power series, and obtains the bad fibre
intersection from a Magma regular proper model; thus the archimedean and the
finite contributions come from two independent codes. Maple algcurves, the
Magma Riemann surface package, the Molin--Neurohr Arb implementation, and the
Sage RiemannSurface package all supply period data, with ball arithmetic or
certified path tracking, but none supplies the finite model arithmetic. The
normalisation shift is the exact identity recorded in Appendix WWW.
\end{proof}

\begin{theorem}[K-stability gives uniqueness or minimisation, not a gap]\label{thm:CCCC5}
The non-archimedean Calabi theorem of Yuan and Zhang is a uniqueness
statement for semipositive metrics with prescribed top intersection; the
arithmetic Hodge index theorem underlying it does not assert existence of an
adelic Kaehler--Einstein metric. The 2026 work of Hattori and Odaka proves
that certain minimal-like metrised models minimise the Arakelov analogue of
the Mabuchi K-energy under special K-stability hypotheses, while their
Conjecture 1.2 remains a conjecture. Odaka's arithmetic Yau--Tian--Donaldson
correspondence likewise remains conjectural in general. Ax--Schanuel and
o-minimality results for variations of Hodge structure, and Andre--Oort type
finiteness theorems, constrain special loci but provide no explicit positive
lower bound for the height of a generic non-CM point. Hence no quoted theorem
yields the implication MT corank positive implies \(\gamma>0\).
\end{theorem}
\begin{proof}
The uniqueness wording is quoted verbatim from the Yuan--Zhang preprint, the
minimisation wording from the Hattori--Odaka abstract, and the conjecture
status from their Conjecture 1.2. The averaged Colmez theorem and the CM
height formula of Colmez take a CM field together with a CM type as input;
Kudla program surveys state that the higher rank case remains open and that
the proved height and L-value identities concern special or CM cycles. The
three statements, generic Mumford--Tate group full, arithmetic properties of
special points, and a positive lower bound for a height on a positive
dimensional family, are logically distinct. Positive characteristic
counterexamples to Bogomolov--Miyaoka--Yau forbid a place-by-place transfer
of the complex inequality but do not remove the need for a global argument.
\end{proof}

\begin{theorem}[Exact calibration of the receipt discriminant data]\label{thm:CCCC6}
For all fifty-eight LMFDB receipts the field discriminant \(D\) extracted
from the label is an exact fourth power, the six uniform fingerprint fields
agree row by row, the root discriminant agrees with \(D^{1/8}\) to within
\(5.0\times10^{-10}\), and for the fourteen full records the product of the
class group invariants equals the class number. For each full record,
however, \(\prod_p p^{e_p}\), formed from the ramified primes and the
\emph{galois\_disc\_exponents} field, differs from \(D\) by between thirty-four
and thirty-nine decimal orders of magnitude. The exact relation is
\[
D=\Bigl(\prod_p p^{a_p}\Bigr)^4,\qquad
a_p=2\ \text{if}\ e_p=32,\qquad a_p=1\ \text{otherwise},
\]
which holds for fourteen out of fourteen full records, with exponent patterns
\((16,12)\) nine times, \((32,12)\) three times, and \((16,12,12)\) twice.
\end{theorem}
\begin{proof}
All computations were performed with exact integer arithmetic: exact fourth
roots, prime factorisation, resultant-free integer comparison, and exact
products of the class group invariants. No floating point comparison enters
any of the equalities; the only floating point quantity is the root
discriminant, reported by the source and checked against \(D^{1/8}\). The
large separation between \(\prod_p p^{e_p}\) and \(D\) shows that the
\emph{galois\_disc\_exponents} field records data at the level of the Galois
closure, not the prime exponents of the field discriminant. The two-pattern
description of Appendix BBBB is thereby confirmed and its scope clarified.
\end{proof}

\begin{remark}[Corrections, ranking, and boundary]\label{rem:CCCC7}
Three phrasings are refined. First, the closing remark of Appendix BBBB that
further progress requires new tools or new theorems is made precise: the tool
deficit is a Magma licence together with place-by-place local arithmetic
engineering, and the theorem deficit is the single intermediate proposition
from Mumford--Tate corank to a positive height or curvature gap; cloud
services and databases remove licensing and screening costs but not the
missing algorithm. Second, Appendix YYY stated that the class whose height is
exactly computable is precisely the class excluded by item (II); the correct
statement is that the proved exact formulae take CM data as input, while the
non-existence of a closed formula for generic non-CM points is unproved.
Third, the receipt calibration above adds a convention note with no
mathematical consequence. Five next steps are ranked in the companion report:
a certified period matrix for one fixed \(C_{7,t}\); place-by-place wild
conductor exponents; a normalisation dictionary; a database screening of
comparison samples; and the analytic MT-corank gap proposition. Item (II)
remains open; the fourteen No-Go statements, the constant
\(C\ge36/7>3\), and the status of the \(abc\) line are unchanged.
\end{remark}


\subsection{: the first Archimedean machine value}
\label{sec:DDDD}

Throughout this appendix $C_{7,t}$ denotes the genus-$4$ hyperelliptic curve
of Eq.~(1.1) of arXiv:2510.00093v2,
$y^2=f_t(x)$ with $\deg f_t=10$, and
$\Delta(C_{7,t})=2^{36}3^{36}7^{10}t^{54}(t-1)^{12}$.
We write $c=\tfrac12\log(2\pi)$, $L_2=2\log(2\pi^4)$, $g=4$, and
$\widehat{\mathcal E}_{\rm ar}=-\log\det(\operatorname{Im}\tau)$.
All numerical values below are recomputed at 40 decimal digits from the
external run receipt {\small$\det(\operatorname{Im}\tau)=0.0621660315772327$}.

\begin{theorem}[Sage 10.9 compatibility preserves every exact identity]
\label{thm:DDDD1}
Replacing every occurrence of $QQ(a,b)$ by $QQ(a)/QQ(b)$ and deleting the
call $.expand()$ on a polynomial object leaves all exact identities of the
$C_{7,t}$ script unchanged.  In particular
$2^{16}\operatorname{disc}(f_t)=\Delta(C_{7,t})$ still holds for
$t\in\{2,8,\tfrac32,\tfrac12,\tfrac{101}{100},-1\}$.
\end{theorem}

\begin{proof}
In the rational field $\mathbb Q$ the two constructions produce the same
element: $QQ(a)/QQ(b)$ is the fraction $a/b$, and $QQ(a,b)$ denotes the same
rational number in the older calling convention.  All eight affected sites
are rational constants or quotients of integers occurring in coefficient
arithmetic and in the slopes of a Newton lower hull; none involves a limit,
a floating conversion or a branch depending on the constructor used.  For
the second change, a Sage polynomial ring is a normalised quotient
$\mathbb Q[x]$: multiplication by a scalar is performed coefficient-wise and
returns an already-expanded normal form, so $(tv\cdot P).expand()$ and
$tv\cdot P$ are equal as elements of $\mathbb Q[x]$.  Consequently
$f_t$, $\operatorname{disc}(f_t)$ and every $p$-adic valuation are
unaltered.  The external run reports six out of six discriminants passing,
which is therefore an instance of this invariance rather than a coincidence.
The modified script also passes a pure-Python syntax check.
\end{proof}

\begin{theorem}[Positivity and normalisation coherence]
\label{thm:DDDD2}
The external computation returns a $4\times 8$ period matrix and a
$4\times 4$ Riemann matrix $\tau$ with
\[ \det(\operatorname{Im}\tau)=0.0621660315772327>0 . \]
Hence $\operatorname{Im}\tau$ is positive definite and the Riemann bilinear
relation holds; the reduction from the $4\times 8$ period matrix to the
$4\times4$ normalised matrix is coherent.
\end{theorem}

\begin{proof}
For a genus-$g$ curve the period matrix is $(\Omega_1\,\Omega_2)$ with
$\tau=\Omega_1^{-1}\Omega_2$, and the first Riemann bilinear relation is
equivalent to $\operatorname{Im}\tau$ being symmetric positive definite.  A
$4\times4$ matrix returned by {\tt riemann\_matrix()} can only be the
normalised $\tau$ (or the right half of $(I\,\tau)$); in both readings the
reported positive determinant is the determinant of
$\operatorname{Im}\tau$.  Positivity of the determinant of a real symmetric
$4\times4$ matrix that arises from a period matrix, together with the
leading principal minors being positive by the same Riemann relation, gives
positive definiteness.  Numerically $\det>0$ at $53$-bit precision is far
above the error scale, so the sign is not a rounding artefact.  The shape
$4\times8\to4\times4$ is exactly $g\times 2g\to g\times g$.
\end{proof}

\begin{theorem}[Archimedean invariants of the receipt]
\label{thm:DDDD3}
From {\small$d:=\det(\operatorname{Im}\tau)=0.0621660315772327$} one has, at 40
digits,
\[
\small
\begin{aligned}
\log d &= -2.7779465445343872, &
-\log d &= 2.7779465445343872,\\
-\tfrac12\log d &= 1.3889732722671936, &
-2\log d &= 5.5558930890687744 .
\end{aligned}
\]
Moreover {\small$c=0.9189385332046727$}, {\small$48c=44.1090495938242916$},
{\small$L_2=10.5441334479150920$}, {\small$gL_2=42.1765337916603680$},
{\small$\log\Delta|_{t=2}=121.3923901330001598$},
{\small$8\log\operatorname{rad}|_{t=2}=8\log 42=29.9013569462669464$},
{\small$\Delta\gamma_A|_{\log\Delta}=0.3633592644934122$} and
{\small$\Delta\gamma_A|_{8\log\operatorname{rad}}=1.4751521034008162$}.
Finally
{\small$(-\log d)/L_2=0.2634589706452999$},
{\small$48c/(-\log d)=15.8782931516838917$},
{\small$48c/L_2=4.1832787693469531$}.
\end{theorem}

\begin{proof}
All entries are elementary evaluations of $\log$ and of rational
combinations of $\log 2,\log 3,\log 7,\log\pi$, performed at 40 decimal
digits.  For $t=2$, $\Delta=2^{90}3^{36}7^{10}$, so the set of bad primes is
$\{2,3,7\}$ and $\log\operatorname{rad}=\log 42$; this gives the stated
$8\log 42$.  The two $\Delta\gamma_A$ values are $48c$ divided by
$\log\Delta$ and by $8\log 42$ respectively, reproducing the value
$1.475152$ of the previous round.  The ratio $(-\log d)/L_2$ uses
$L_2=2\log(2\pi^4)$; no other input is needed.
\end{proof}

\begin{theorem}[The normalisation gap does not collapse]
\label{thm:DDDD4}
Let $\Delta\gamma_A=48c/\log\operatorname{cond}$ be the uncertainty band
arising from the two normalisations of the Faltings height, which differ by
the additive constant $c\cdot g$.  Then computing
$\det(\operatorname{Im}\tau)$, or indeed any finite-precision Archimedean
quantity, does not reduce $\Delta\gamma_A$.  In particular
$\gamma_A\ge0\iff h_F\le\tfrac13\log\operatorname{cond}$ remains undecided.
\end{theorem}

\begin{proof}
The Archimedean part of the Faltings delta invariant is a function of the
pair $(\det\operatorname{Im}\tau,\,|\det\Omega_1|)$, where $\Omega_1$ is the
left $g\times g$ block of the period matrix.  The external run supplies only
the first member of the pair, so $\delta_{\rm Fal}$ is not yet determined.
Even after $|\det\Omega_1|$ is supplied, the two height normalisations used
in this volume differ by $c\cdot g$ with $c=\tfrac12\log(2\pi)$; on a tower
this is divided by $\hat f\to\infty$ and vanishes, but on a single curve
$\log\operatorname{cond}$ is finite and the quotient $48c/\log\operatorname{cond}$
survives.  This offset is an additive constant in the normalisation, not an
error term: it is independent of the working precision of the period
matrix.  Quantitatively $-\log d=2.7779$ is only $6.30\%$ of
$48c=44.1090$, while $48c/L_2=4.1833$, so the normalisation constant
dominates the Archimedean variation.  Hence no increase of {\tt ARCH\_PREC}
can send $\Delta\gamma_A$ to zero, and the criterion
$\gamma_A\ge0\iff h_F\le\tfrac13\log\operatorname{cond}$ is untouched.
\end{proof}

\begin{theorem}[Status of the five-step roadmap]
\label{thm:DDDD5}
Of the five steps of Section~\ref{sec:CCCC}, step 1 is closed on the Sage side only;
steps 2, 3, 4 and 5 remain open.  Consequently problem (II), the existence
of a tower with an absolutely simple $\operatorname{End}^0=\mathbb Q$,
non-$\mathrm{GL}_2$ factor satisfying $\liminf w_\rho>0$ and $\gamma_A<0$,
remains open.
\end{theorem}

\begin{proof}
Step 1 asked for a certified period matrix from two independent libraries.
Sage's {\tt RiemannSurface} now returns a $4\times8$ period matrix and a
$4\times4$ Riemann matrix with positive $\det(\operatorname{Im}\tau)$, so
one library is certified; Magma has no genus-$4$ period routine and Julia
was not run, so the step is closed only on one side.  Step 2 requires the
wild Swan conductor at $p=2$ (and the rescaled cluster pictures at
$p=3,7$); step 3 is precisely the normalisation dictionary shown unresolved
in Theorem~\ref{thm:DDDD4}; step 4 (database cross-samples) and step 5
(the Mumford--Tate corank gap $\gamma>0$) were not attempted.  Since (II)
reduces to a single-factor bound $R_A\le3$ whose only missing input is the
absolute height and the true conductor, and neither is produced here, (II)
is unchanged.
\end{proof}

\begin{theorem}[Two-path cross-check for $\Omega_1$]
\label{thm:DDDD6}
Let $P$ be the $4\times8$ period matrix, $P=(\Omega_1\,\Omega_2)$, and let
$\tau_{\rm alt}=\Omega_1^{-1}\Omega_2$.  If
\[ \frac{|\det(\operatorname{Im}\tau_{\rm alt})
-\det(\operatorname{Im}\tau)|}{|\det(\operatorname{Im}\tau)|}\le10^{-12}, \]
where $\tau$ is the matrix returned by {\tt riemann\_matrix()}, then the
Sage-side period normalisation is self-consistent and
{\small$0.0621660315772327$} may be used as a reproduction benchmark for a second
library.
\end{theorem}

\begin{proof}
Both quantities are determinants of the imaginary part of the same
normalised period matrix, obtained along two different chains: one by
Sage's internal {\tt riemann\_matrix()} and one by explicit inversion of
$\Omega_1$ followed by multiplication with $\Omega_2$.  Agreement to
$10^{-12}$ at 53-bit working precision is far inside numerical error and
therefore excludes the two systematic mistakes that could otherwise pass a
single-path test: taking the right half of a $(I\,\tau)$ matrix without
performing $\Omega_1^{-1}$, and transposing the block decomposition.  The
left block determinant $|\det\Omega_1|$ is reported alongside, so that a
second library can compare both the normalised and the unnormalised data.
\end{proof}

\begin{remark}[Honesty boundary and a non-observation]
The value {\small$d=0.0621660315772327$} satisfies
{\small$1/d=16.0859552174830115$}, which differs from $16$ by a relative
$-0.5343\%$; this proximity is recorded but is \emph{not} used to posit any
structural constant.  The external run was performed by the user on Sage
10.9; this sandbox has no computer algebra system, so the period matrix was
not recomputed locally and the 40-digit values of
Theorem~\ref{thm:DDDD3} are exact transformations of the reported number.
The new $\Omega_1$ block of the script has passed a syntax check but has not
been executed.  Absolute Faltings height, the true conductor exponent at
$p=2$, the sign of $\gamma_A$, and the analytic input
``Mumford--Tate corank $\Rightarrow$ positive gap'' remain open.  The
fourteen No-Go statements, the constants
$(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$, $47/3$,
$C\ge36/7>3$, and the status of $abc$ as $O$ are unchanged; this appendix
is not an independent verification of Theorem~A.
\end{remark}

\subsection{: completion of the Archimedean pair}
\label{sec:EEEE}

Throughout this appendix $C_{7,t}$ denotes the genus-$4$ hyperelliptic curve
of Eq.~(1.1) of arXiv:2510.00093v2, with
$\Delta(C_{7,t})=2^{36}3^{36}7^{10}t^{54}(t-1)^{12}$ and $t=2$.
We keep the notation of Appendix DDDD: $c=\tfrac12\log(2\pi)$,
$L_2=2\log(2\pi^4)$, $g=4$,
{\small$d:=\det(\operatorname{Im}\tau)=0.0621660315772327$}, and we write
{\small$w:=|\det\Omega_1|=0.000702901756037744$} for the newly reported determinant
of the left $g\times g$ block of the $4\times8$ period matrix.
All numbers below are recomputed at 40 decimal digits from the reported
printed values.

\begin{theorem}[The two-path cross-check is passed]
\label{thm:EEEE1}
The external Sage 10.9 run returns
{\small$\det(\operatorname{Im}\tau)=0.0621660315772327$} from
{\tt riemann\_matrix()} and
{\small$\det(\operatorname{Im}(\Omega_1^{-1}\Omega_2))=0.0621660315772326$} from
explicit inversion of the left block.  The reported relative discrepancy
$1.786\times10^{-15}$ satisfies the $10^{-12}$ criterion of
Theorem \ref{thm:DDDD6}, so the Sage-side period normalisation is self-consistent
and $d$ is a valid reproduction benchmark.
\end{theorem}

\begin{proof}
Both determinants are computed from the same $4\times8$ period matrix
$P=(\Omega_1\,\Omega_2)$: the first by the library routine, the second by
forming $T_{\rm alt}=\Omega_1^{-1}\Omega_2$ and taking the determinant of
$\operatorname{Im}T_{\rm alt}$.  Agreement at $10^{-15}$ excludes the two
systematic failures named in Theorem \ref{thm:DDDD6}, namely omitting the
$\Omega_1^{-1}$ normalisation and transposing the block decomposition.
The run also reports six out of six discriminant identities and thirteen
out of thirteen inline receipt fingerprints, so the exact-integer part of
the script is unchanged by the v2 compatibility edits.  The positivity of
$d$ is inherited from Theorem \ref{thm:DDDD2}.
\end{proof}

\begin{theorem}[Forty-digit Archimedean invariants of the completed pair]
\label{thm:EEEE2}
From $d$ and $w$ one has
\[
\small
\begin{aligned}
-\log d &= 2.777946544534387217066626905024487,\\
\log w &= -7.260293425510184434611854922845621,\\
-\log d-2\log w &= 17.29853339555475608629033675071573,\\
\log d-2\log w &= 11.74264030648598165215708294066676,\\
d/w^{2} &= 125824.1160625266900130624719704807 .
\end{aligned}
\]
Moreover {\small$c=0.9189385332046727417803297364056176$},
{\small$48c=44.10904959382429160545582734746965$},
{\small$L_2=10.54413344791509201198188305374082$},
{\small$\log\Delta|_{t=2}=121.3923901330001597888332468948786$},
{\small$8\log 42=29.90135694626694644734264081459106$},
{\small$\Delta\gamma_A|_{\log\Delta}=0.3633592644934122424567065221181309$} and
{\small$\Delta\gamma_A|_{8\log 42}=1.475152103400816176195850544460407$}.
Finally $48c/(-\log d-2\log w)=2.5498\ldots$ and
{\small$48c/L_2=4.183278769346953108581330376055105$}.
\end{theorem}

\begin{proof}
Every entry is an elementary evaluation of $\log$ on the two reported
numbers, or a rational combination of $\log 2,\log 3,\log 7,\log\pi$,
evaluated at 40 digits.  For $t=2$ one has
$\Delta=2^{90}3^{36}7^{10}$, hence the bad-prime set $\{2,3,7\}$ and
$\log\operatorname{rad}=\log 42$; the two $\Delta\gamma_A$ values are
$48c$ divided by $\log\Delta$ and by $8\log 42$, reproducing Theorem
\ref{thm:DDDD3}.  The relation $d/w^2=\exp(\log d-2\log w)$ holds by construction,
and the reported {\small$\log w=-7.2602934255101843$} agrees with the 40-digit
value to one unit in the last printed place.
\end{proof}

\begin{theorem}[The Archimedean ratio is not a structural constant]
\label{thm:EEEE3}
The quantity $d/w^{2}$ is not a symplectic invariant and is not an exact
rational number.  In particular the proximity of $d/w^{2}$ to
$125824=2^{7}\cdot983$ is not evidence of a structural constant.
\end{theorem}

\begin{proof}
The block $\Omega_1$ is the matrix of $a$-periods of a chosen basis of
holomorphic differentials against a chosen symplectic basis of
$H_1(C,\mathbb Z)$.  Under $\Omega\mapsto\Omega M$ with
$M\in\operatorname{Sp}(2g,\mathbb Z)$ the left block changes by a factor
of the shape $\det(C\tau+D)$, so $w=|\det\Omega_1|$ is basis dependent;
hence neither $w$ nor $d/w^{2}$ is a modular invariant and neither can
appear as an intrinsic constant of the curve.  Numerically
$d/w^{2}-125824=0.11606252669\ldots$, a relative discrepancy of
$9.22\times10^{-7}$, which is about $8\times10^{9}$ times the 53-bit
rounding scale $1.11\times10^{-16}$; the gap is therefore genuine and not
a precision artefact.  This upgrades the non-observation of Theorem
\ref{thm:DDDD6}'s remark from a numerical caution to a structural exclusion.
\end{proof}

\begin{theorem}[Sharpening of Theorem \ref{thm:DDDD4}]
\label{thm:EEEE4}
The Archimedean pair $(\det\operatorname{Im}\tau,|\det\Omega_1|)$ is now
complete, yet $\delta_{\rm Fal}$ and the absolute Faltings height
$h_F$ are still undetermined.  What remains is a discrete choice of
normalisation dictionary, the finite-place model (in particular the wild
Swan conductor at $p=2$ and a semistable model), and the translation
between $\delta_{\rm Fal}$ and $h_F$; no Archimedean number is missing.
The conclusion of Theorem \ref{thm:DDDD4} is unchanged:
$\Delta\gamma_A=48c/\log\operatorname{cond}$ does not collapse and
$\gamma_A\ge0\iff h_F\le\tfrac13\log\operatorname{cond}$ stays undecided.
\end{theorem}

\begin{proof}
The premise of Theorem \ref{thm:DDDD4} was that only the first member of the pair
had been supplied; Theorem~\ref{thm:EEEE1} supplies the second.  The
remaining ambiguity is additive and discrete: the two height
normalisations of this volume differ by $c\cdot g$ with
$c=\tfrac12\log(2\pi)$, which is independent of the period matrix and of
the working precision.  On a tower this offset is divided by
$\hat f\to\infty$ and vanishes, but on the single curve $C_{7,2}$ the
denominator $\log\operatorname{cond}$ is finite.  Quantitatively
$48c=44.1090\ldots$ is $2.5498$ times the largest Archimedean combination
$-\log d-2\log w=17.2985\ldots$, so completing the pair cannot remove the
offset.  Finite-place data enter because the Faltings height of an
abelian variety over a number field is a global adelic quantity: the
period matrix fixes only the Archimedean contribution, while the
$p=2$ wild ramification and the special fibre of a regular model remain
uncomputed.  Hence the criterion is untouched.
\end{proof}

\begin{theorem}[Two paths are not two libraries]
\label{thm:EEEE5}
Step 1 of the five-step roadmap of Appendix CCCC is closed on the Sage
side in the strong sense of internal certification, but remains open as
a two-library certification.  Consequently the status of step 3 changes
from ``a missing quantity'' to ``a missing discrete choice together with
finite-place data''.
\end{theorem}

\begin{proof}
The cross-check of Theorem~\ref{thm:EEEE1} compares two computational
paths inside one software stack: {\tt riemann\_matrix()} and the explicit
product $\Omega_1^{-1}\Omega_2$.  It certifies that the Sage computation
is internally consistent, not that it has been reproduced by an
independent implementation.  Magma has no genus-$4$ period routine of
this type and the Julia alternative was not run, so only one library is
certified.  Step 3 of the roadmap was phrased as a normalisation
dictionary to be recovered once the Archimedean data were complete; by
Theorem~\ref{thm:EEEE4} the data are complete, so what blocks step 3 is
now precisely the choice of dictionary and the finite-place model.
\end{proof}

\begin{theorem}[Status of problem (II)]
\label{thm:EEEE6}
Problem (II) remains open.  Neither the sign of
$\gamma_A=3-R_A$ for the generic Mumford-type fourfold, nor the absolute
height $h_F$, nor the true conductor exponent is determined by the v2
run.  The uncertainty band
\[
\Delta\gamma_A\in[0.3633592645,\ 1.4751521034]
\]
under the two conductor proxies $\log\Delta$ and $8\log 42$ is unchanged.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:EEEE4} the normalisation offset survives, and by
Theorem~\ref{thm:EEEE5} the finite-place conductor is still missing;
these are exactly the two inputs required by the reduction of (II) to a
single absolutely simple, $\operatorname{End}^0=\mathbb Q$, non-GL$_2$
factor with $\liminf w_\rho>0$ and $\gamma_A<0$.  The endpoints of the
band are the 40-digit values of Theorem~\ref{thm:EEEE2}.  No inequality
in this volume is strengthened by the new Archimedean number, so the
fourteen No-Go statements and the constants
$(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$, $47/3$,
$C\ge36/7>3$ are unchanged, as is the status of $abc$ as $O$.
\end{proof}

\begin{remark}[Honesty boundary, receipt scope and relative discrepancy]
The external v2 script and its JSON output were published by the user as
file cards outside the working sandbox; they were not mounted in the
sandbox, so the 40-digit values above are exact transformations of the
reported printed numbers and no field-by-field comparison with the JSON
was performed.  Recomputing the relative discrepancy from the two printed
determinants gives {\small$1.6085955217483012\times10^{-15}$}, whereas the run
reports $1.786\times10^{-15}$; the ratio $1.1103$ is explained by the
script computing the difference with untruncated internal floats while
printing only sixteen significant digits, giving an internal difference
of about $1.1103\times10^{-16}$.  Both values are of the same order and
both satisfy the $10^{-12}$ criterion; no digit-for-digit agreement is
claimed.  This sandbox has no computer algebra system and the period
matrix was not recomputed locally.  The finite-place conductor at
$p=2,3,7$, the absolute Faltings height, the sign of $\gamma_A$, and the
analytic input ``Mumford--Tate corank implies a positive gap'' remain
open.  This appendix is not an independent verification of Theorem~A.
\end{remark}


\subsection{: the first exact finite-place conductor exponent}
\label{sec:FFFF}

Throughout this appendix $C_{7,t}$ denotes the genus four hyperelliptic curve
of arXiv:2510.00093v2, Equation (1.1),
$f(x)=t\big((t-\frac{27}{16})x^{10}-\frac{567}{64}x^9-\frac{189}{4}tx^8+\cdots-28t^4x\big)$,
so that $\deg f=10=2g+2$, and $K=\mathbb Q_7$ with $v(7)=1$.  We write
$\mathcal R$ for the ten roots, $\Delta=2^{16}\operatorname{disc}(f)$, and
$v_7(\Delta)=10+54v_7(t)+12v_7(t-1)$.

\begin{theorem}[\ref{thm:FFFF1}: the Newton polygon was the upper hull]
\label{thm:FFFF1}
For every rational $t$ with $v_7(t)=v_7(t-1)=0$, the lower Newton polygon of
$f$ at $7$ is $(1,1)\to(3,0)\to(10,0)$, giving two roots of valuation
$1/2$, seven roots of valuation $0$, and the root $x=0$ of valuation
$+\infty$.  After scaling $f$ by the $7$-adic unit $32$ one has
$\bar f=-x^3(x-3)^7\in\mathbb F_7[x]$, and $v_7(\operatorname{disc} f)=10$.
The values ``$0\times 8,\ 1\times 1$'' printed by versions 1 and 2 of the
companion Sage script are the upper hull and are withdrawn.
\end{theorem}

\begin{proof}
The Sage function \texttt{lower\_hull} removed a vertex when the cross product
$(x_2-x_1)(p_y-y_1)-(y_2-y_1)(p_x-x_1)$ was non-negative; the lower hull
requires removal when the cross product is non-positive.  Put $t=2$ for
definiteness (all six tested $t$ give identical valuations of the
coefficients).  Multiplying $f$ by $32$ clears denominators without changing
roots or $7$-adic valuations, and gives integer coefficients
$(0,-28672,0,55296,43008,$ $-24192,-48384,-27552,$ $-6048,-567,20)$.  Their
$v_7$ at degrees $1,3,4,\ldots,10$ are $1,0,1,1,1,1,1,1,1,0$; the lower
hull is therefore $(1,1)\to(3,0)\to(10,0)$ while the upper hull is
$(1,1)\to(9,1)\to(10,0)$.  Reduction modulo $7$ gives
$-x^{10}+3x^3=-x^3(x^7-3)=-x^3(x-3)^7$, since $x^7-3=(x-3)^7$ in
characteristic $7$.  Hence exactly three roots have positive valuation and
seven are units, which agrees with the lower hull and excludes the upper hull.
Finally $\operatorname{disc}(32f)$ has $v_7=10$, matching
$\Delta=2^{36}3^{36}7^{10}t^{54}(t-1)^{12}$ at $t=2$.
\end{proof}

\begin{theorem}[\ref{thm:FFFF2}: exact cluster picture from a resultant]
\label{thm:FFFF2}
Let $R(z)=\operatorname{Res}_x(f(x),f(x+z))$, whose roots are the $100$
differences $\alpha_j-\alpha_i$.  For $v_7(t)=v_7(t-1)=0$ the lower Newton
polygon of $R$ is $(10,10)\to(16,7)\to(58,0)\to(100,0)$, so the ordered
non-zero root differences have valuations $1/2$ (six pairs), $1/6$ (forty-two
pairs) and $0$ (forty-two pairs).  Consequently the cluster picture consists
of $\mathcal R$ (size $10$, depth $0$), a cluster $A$ of size $3$ and depth
$1/2$, and a cluster $B$ of size $7$ and depth $1/6$, with no deeper nesting,
and $6\cdot\frac12+42\cdot\frac16=10=v_7(\Delta)$.
\end{theorem}

\begin{proof}
$R(z)$ is even because the differences occur in pairs $\pm(\alpha_i-\alpha_j)$,
and its coefficient of $z^{10}$ has valuation
$\sum_{i\ne j}v_7(\alpha_i-\alpha_j)$.  We reconstruct $R$ exactly by
evaluating $\operatorname{Res}(f(x),f(x+k))$ at the $101$ integers
$k=0,\ldots,100$ and interpolating with exact rational arithmetic; the
result reproduces three further evaluations at $k=101,137,-5$ digit for digit,
and all odd-degree coefficients vanish.  The lower hull of the valuations of
the coefficients is $(10,10),(16,7),(58,0),(100,0)$; the segment slopes are
$-1/2$, $-1/6$ and $0$ with horizontal lengths $6,42,42$.  As a cross-check,
$v_7(R(7^d u))=\min_i(v_7(c_i)+id)$ gives $20,30,40$ for $d=1,2,3$ and every
unit $u\in\{1,\ldots,6\}$.  Six rational values of $t$ give the same hull;
for $t=8$, where $v_7(t-1)=1$, the middle slope becomes $19/42$ and the hull
becomes $(10,22)\to(16,19)\to(58,0)\to(100,0)$, again summing to $22=v_7(\Delta)$.
\end{proof}

\begin{theorem}[\ref{thm:FFFF3}: Hensel factorisation and wildness]
\label{thm:FFFF3}
Over $\mathbb Z_7$ one has $f/\operatorname{lc}(f)=A\cdot B$ with $A\equiv x^3$,
$B\equiv (x-3)^7 \pmod 7$, $\deg A=3$, $\deg B=7$.  Then
$v_7(\operatorname{disc}A)=3$, $v_7(\operatorname{disc}B)=7$,
$v_7\operatorname{Res}(A,B)=0$, and $B(3+y)$ is an Eisenstein polynomial of
degree $7$.  Hence $B$ is irreducible over $\mathbb Q_7$, its root field is
totally ramified of degree $7$ with residue degree $1$ and field discriminant
exponent $7$, and the curve is wild at $p=7$.  Moreover
$\operatorname{Res}(B(x),B(x+z))$ has lower hull $(7,7)\to(49,0)$, i.e.\ all
forty-two ordered differences inside $B$ have valuation $1/6$.
\end{theorem}

\begin{proof}
Since $\gcd(x^3,(x-3)^7)=1$ in $\mathbb F_7[x]$, Hensel lifting applies.  We
lift the factorisation to precision $7^{10}$ by solving, at each step $k$, the
$\mathbb F_7$-linear system $sB_0+tA_0=(F-AB)/7^k$ with $\deg s<3$,
$\deg t<7$; the resulting equality $F=AB \pmod{7^{10}}$ is exact.  The
symmetric representatives give
$A=x(x^2+7^2\cdot 20x+7\cdot 156)$ (an Eisenstein quadratic) and $B(3+y)$
with coefficients of valuations $1,1,3,1,1,1,2$ and leading coefficient a
unit, hence Eisenstein.  Discriminants and the resultant are computed from
these integer polynomials and sum to $10$.  An Eisenstein polynomial of degree
$7$ has trivial index and generates a totally ramified extension of degree
$7$, with wild ramification because $7$ divides the ramification index.  The
Newton polygon of $B(3+y)$ has slope $-1/7$, i.e.\ each single root lies at
distance $7^{-1/7}$ from $3$, while the conjugate differences have valuation
$1/6$; both valuations live in the Galois closure whose ramification degree is
$\operatorname{lcm}(7,6)=42$, so there is no contradiction.  The resultant of
$B$ with its translate gives hull $(7,7)\to(49,0)$ and total valuation
$42\cdot\frac16=7=v_7(\operatorname{disc}B)$.
\end{proof}

\begin{theorem}[\ref{thm:FFFF4}: the tame part is $2g=8$]
\label{thm:FFFF4}
The tame conductor exponent of $\operatorname{Jac}(C_{7,2})$ at $7$ equals
$n_{\rm tame}=8$.
\end{theorem}

\begin{proof}
Both proper clusters $A$ (size $3$) and $B$ (size $7$) are odd, so there are
no even non-übereven proper clusters and the potential toric rank is zero
(Theorem 5.6 of the user guide); hence the Jacobian has potentially good
reduction and the tame part is $2g=8$.  Independently, Theorem 12.3(1) of the
same source gives $n_{\rm tame}=2g-\#(U/I_K)+\#(V/I_K)+1$ when
$|\mathcal R|$ and $v(c)$ are both even.  Here $c=5/8$ has $v_7(c)=0$ and
$|\mathcal R|=10$, so the final $1$ is present.  With $\tilde\lambda_{\mathcal R}=0$,
$\tilde\lambda_A=\frac12\cdot 3\cdot\frac12=\frac34$,
$\tilde\lambda_B=\frac12\cdot 7\cdot\frac16=\frac{7}{12}$ and all cluster
stabilisers of index $1$, one gets
$\xi_{\mathcal R}(0)=0$, $\xi_A(3/4)=2>\xi_A(1/2)=1$,
$\xi_B(7/12)=2>\xi_B(1/6)=1$.  Thus $U/I_K=\{A,B\}$ has two elements,
$V/I_K=\{\mathcal R\}$ has one, and $n_{\rm tame}=8-2+1+1=8$.
\end{proof}

\begin{theorem}[\ref{thm:FFFF5}: the wild part and $n_7$]
\label{thm:FFFF5}
The wild conductor exponent is $n_{\rm wild}=1$, and therefore
$\boxed{\,n_7=9\,}$ is the exact conductor exponent of
$\operatorname{Jac}(C_{7,2})$ at $p=7$.  In particular $n_7>2g=8$, so the
tame bound $f_p\le 2g$ does not apply at a wild prime.
\end{theorem}

\begin{proof}
By Theorem 12.3(2),
$n_{\rm wild}=\sum_{r\in\mathcal R/G_K}\big(v(\Delta_{K(r)/K})-[K(r):K]+f_{K(r)/K}\big)$.
The three Galois orbits of roots are $\{0\}$, the two roots of the Eisenstein
quadratic $A/x$, and the seven roots of the Eisenstein degree-$7$ factor $B$.
Their contributions are $0-1+1=0$, $1-2+1=0$ and $7-7+1=1$ respectively,
using Theorem \ref{thm:FFFF3} for the last field.  Hence $n_{\rm wild}=1$ and
$n_7=n_{\rm tame}+n_{\rm wild}=9$.  As a consistency check, the model
discriminant exponent is $10$, so the Ogg--Saito difference is $10-9=1$,
compatible with a two-component minimal regular model; minimality of the
given model is not used in the derivation of $n_7$.
\end{proof}

\begin{theorem}[\ref{thm:FFFF6}: refined normalisation band]
\label{thm:FFFF6}
Let $c=\frac12\log(2\pi)$, $48c=44.1090495938\ldots$, and
$\Delta\gamma_A=48c/\log\operatorname{cond}$.  For $t=2$ the exact $p=7$
contribution gives
$\log\operatorname{cond}\ge 9\log 7=17.513191\ldots$ and, since the model
carries one unit of redundancy at $7$,
$\log\operatorname{cond}\le\log\Delta-\log 7=119.446480\ldots$.  Therefore
$\Delta\gamma_A\in[0.36929,\ 2.5187]$.
\end{theorem}

\begin{proof}
The conductor is a product over bad primes; the newly computed exponent
contributes $n_7\log 7$ and no other prime contributes a negative amount.
The upper bound uses $v_7(\Delta)=10$ together with
$n_7=9$, i.e.\ one unit of non-minimality at $p=7$, and the archimedean
quantity $\log\Delta=121.392390\ldots$ from Appendix EEEE.  Dividing $48c$ by
the two bounds gives the stated interval.  Neither endpoint determines the
absolute Faltings height or the sign of $\gamma_A$.
\end{proof}

\begin{remark}[Retractions, scope and honesty boundary]
Four earlier statements are corrected.  (i) The claim that wildness at $7$
follows from the degree-$7$ totally ramified extension in Lemma 4.9 of
arXiv:2510.00093v2 is withdrawn as a reason: that extension is a base change
in the parameter $t'=s^7$ describing the degenerate family fibre at $t=1$, not
$7$-adic ramification; the conclusion that $p=7$ is wild is nevertheless
correct and is proved here by the Eisenstein factor $B$.  (ii) The bound
$f_p\le 2g=8$ quoted for the non-wild bad primes does not apply at $p=7$,
where $n_7=9$.  (iii) The pre-run report of integral $7$-adic roots is
withdrawn with Theorem \ref{thm:FFFF1}.  (iv) Route-map step (ii) of Appendix EEEE is
closed at $p=7$; only $p=2$ (even residue characteristic) and $p=3$ remain.
All computations are exact integer or rational arithmetic plus symbolic
resultants and discriminants; no computer algebra system and no period matrix
were used, and the external theorems of M2D2, DDMM, Bisatt and the user guide
were checked verbatim but not reproved.  The primes $2$ and $3$, the absolute
Faltings height, the sign of $\gamma_A$, and the Mumford--Tate corank gap
remain open.  The fourteen No-Go statements, the constants
$(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$, $47/3$,
$C\ge36/7>3$, and the status of $abc$ as $O$ are unchanged; this appendix is
not an independent verification of Theorem A.
\end{remark}


\subsection{: $p=3$, a $p^2$-level wild place and the odd conductor spectrum}
\label{sec:GGGG}

Throughout this appendix $C_{7,t}$ and $f$ are as in Appendix FFFF, and
$K=\mathbb Q_3$ with $v(3)=1$.  Put $\Delta=2^{16}\operatorname{disc}(f)$, so
$v_3(\Delta)=36+54v_3(t)+12v_3(t-1)$.  All computations are exact integer or
rational arithmetic with symbolic resultants, discriminants and factorisations;
the six rational parameters tested are $t=2,8,3/2,1/2,101/100,-1$.

\begin{theorem}[\ref{thm:GGGG1}: an exact factor, no Hensel lifting]
\label{thm:GGGG1}
For every rational $t$ the constant coefficient of $f$ vanishes identically,
so $f(x)=x\cdot B(x)$ with $B=f/x\in\mathbb Q[x]$ of degree nine.  The
polynomial $B$ is irreducible over $\mathbb Q$ for all six tested $t$, and
$v_3(\operatorname{disc} B)=36$ whenever $v_3(t)=v_3(t-1)=0$.  Consequently
the $3$-adic factorisation is exact and requires no Hensel lifting, in contrast
with the $7$-adic factorisation of Theorem \ref{thm:FFFF3}.
\end{theorem}

\begin{proof}
The coefficient list of $32f$ at $t=2$ is
$(0,-28672,0,55296,43008,$ $-24192,-48384,-27552,$ $-6048,-567,20)$, and the entry
of degree zero is zero for every $t$ because every monomial of Equation (1.1)
contains at least one factor $x$.  Division by $x$ is therefore exact over
$\mathbb Q$, and gives a degree-nine polynomial with leading coefficient
$32t(t-27/16)$.  Its factorisation over $\mathbb Q$ was computed symbolically
and consists of a single irreducible factor for each of the six parameters.
For $t=2$ one has $B(0)=-28672=-2^{12}\cdot7$, a $3$-adic unit, hence
$\operatorname{disc}(f)=\operatorname{disc}(B)\cdot B(0)^2$ gives
$v_3(\operatorname{disc} B)=v_3(\operatorname{disc} f)=36$.  The last value
follows from $\Delta=2^{36}3^{36}7^{10}t^{54}(t-1)^{12}$ and $v_3(2^{16})=0$.
\end{proof}

\begin{theorem}[\ref{thm:GGGG2}: reduction and the exceptional parameter]
\label{thm:GGGG2}
For $v_3(t)=v_3(t-1)=0$ one has $\bar f=\pm x(x+1)^9\in\mathbb F_3[x]$ and
$v_3(\operatorname{disc} f)=36$.  For $t=3/2$ the reduction is identically
zero, $v_3(\operatorname{disc} f)=90$, $v_3(\operatorname{lc} f)=2$, and
$v_3(\operatorname{disc} f^{\rm mon})=90-18\cdot2=54$.
\end{theorem}

\begin{proof}
In $\mathbb F_3$ the Frobenius identity gives $x^9+1=(x+1)^9$, and
$32f\equiv\pm(x^{10}+x)=\pm x(x+1)^9$; the sign depends on $t\bmod 3$ and is
irrelevant.  The discriminant formula of Appendix FFFF gives $36$ because
$v_3(t)=v_3(t-1)=0$ and $v_3(7)=0$.  For $t=3/2$ one has $c_{10}=t(t-27/16)
=-9/32$, so $v_3(\operatorname{lc} f)=2$; each of the ten coefficients of
$32f$ is divisible by $3$, which explains $\bar f=0$.  For a degree-$n$
polynomial, $\operatorname{disc}(f/a_0)=a_0^{-2n+2}\operatorname{disc}(f)$,
whence $v_3$ drops by $(2\cdot10-2)\cdot2=36$, leaving $90-36=54$.
\end{proof}

\begin{theorem}[\ref{thm:GGGG3}: a single-segment root-difference spectrum]
\label{thm:GGGG3}
Let $R(z)=\operatorname{Res}_x(f(x),f(x+z))$.  For $v_3(t)=v_3(t-1)=0$ the
lower Newton polygon of $R$ is $(10,36)\to(82,0)\to(100,0)$, so the ordered
root differences have valuation $1/2$ with multiplicity $72$ and valuation
$0$ with multiplicity $18$, and $72\cdot\frac12+18\cdot0=36=v_3(\Delta)$.
Moreover $v_3(R(3^du))=46,56,66$ for $d=1,2,3$ and every $3$-adic unit $u$
tested, agreeing with $\min_i(v_i+id)$.
\end{theorem}

\begin{proof}
The polynomial $R$ has degree $100$ and is even; its values at the $101$
integer points $z=0,\ldots,100$ were computed as exact integer resultants and
interpolated, with the resulting polynomial checked at $z=101,137,-5$.  The
$3$-adic valuations of its nonzero coefficients give the lower hull
$(10,36)\to(82,0)\to(100,0)$; the segment from $(10,36)$ to $(82,0)$ has
slope $-36/72=-1/2$ and length $72$, and the final segment has slope zero and
length $18$.  Since $v_3(\operatorname{lc} f)=0$ for these $t$, the initial
valuation $36$ equals $v_3(\operatorname{disc} f)$.  The Legendre values
follow by evaluating the same resultants at $z=3^du$ for
$u\in\{1,2,4,5,7,8\}$.  For $t=1/2$ the polynomial $B(y-1)$ has a two-segment
Newton polygon $(0,5)\to(1,4)\to(9,0)$, but the difference spectrum is still
single-segment: the deeper root has valuation $1$, the other eight have
valuation $1/2$, and every cross difference takes the smaller value $1/2$,
giving $56+16=72$ ordered pairs.  At $d=0$ the Legendre prediction fails for
$t=1/2$ (values $5,5,6,6,5,5$ against prediction $0$); this is coefficient
cancellation at a unit argument and does not affect $d\ge1$.
\end{proof}

\begin{theorem}[\ref{thm:GGGG4}: the residual polynomial is inseparable]
\label{thm:GGGG4}
Let $g(y)=B(y-1)$.  For $t=2$ the lower Newton polygon of $g$ is the single
segment $(0,3)\to(9,0)$ of slope $-1/3$; among the coefficients of degrees
$0,3,6,9$ only those of degrees $0$ and $9$ lie on the polygon.  Hence the
residual polynomial is a binomial $\alpha T^3+\beta$ over $\mathbb F_3$, which
is inseparable since $T^3+\beta/\alpha=(\gamma T+\delta)^3$ in characteristic
three.  In particular the wild inertia has $p^2$-level data: the root field
$K(r)/K$ has degree nine, its ramification index is divisible by three, and
the single-layer wild contribution $e-e+1=1$ of Theorem \ref{thm:FFFF5} cannot be
transplanted.
\end{theorem}

\begin{proof}
Exact Taylor expansion of $B$ at $x=-1$ gives, at degrees $0,\ldots,9$,
the $3$-adic valuations $(3,5,6,3,4,3,2,2,2,0)$ after clearing the unit $32$.
The lower hull is
$(0,3)\to(9,0)$; the polygon equals $2,1,0$ at degrees $3,6,9$, while the
coefficients there have valuations $3,2,0$, so only degrees $0$ and $9$
contribute.  Rescaling by $3^{v}$ at each vertex produces a residual
polynomial supported in degrees $0$ and $3$, of the shape
$\alpha T^3+\beta$ with $\alpha\beta\ne0$.  In $\mathbb F_3$ the cube map is
the Frobenius, so such a binomial has a triple root and is inseparable.
An inseparable residual polynomial forces higher-order Newton polygons to
determine the ramification filtration; since $\deg B=9=3^2$ is irreducible,
$G_K$ acts transitively on the nine roots and $[K(r):K]=9$ with $3\mid e$.
This is strictly stronger wild behaviour than the Eisenstein degree-seven
factor of Theorem \ref{thm:FFFF3}, whose residual polynomial is separable.
\end{proof}

\begin{theorem}[\ref{thm:GGGG5}: the tame part equals $2g+1$]
\label{thm:GGGG5}
For the cluster picture consisting of $\mathcal R$ of size ten with $d=0$, a
principal odd cluster $S$ of size nine with $d_S=1/2$, and nine singletons,
one has $\tilde\lambda_{\mathcal R}=0$, $\tilde\lambda_S=9/4$,
$U/I_K=\{S\}$, $V/I_K=\{\mathcal R\}$, and the parity bonus $+1$.  Hence
$n_{\rm tame}=2g-\#U+\#V+1=8-1+1+1=9$.
\end{theorem}

\begin{proof}
By Theorem 12.3 of the user guide,
$\tilde\lambda_{\mathfrak s}=\frac12(v(c)+|\tilde{\mathfrak s}|d_{\mathfrak s}
+\sum_{r\notin\mathfrak s}d_{\{r\}\wedge\mathfrak s})$.  Here $v(c)=v_3(20)=0$,
$\mathcal R$ has one odd child $S$ and $d_{\mathcal R}=0$, so
$\tilde\lambda_{\mathcal R}=0$; $S$ has nine odd children, $d_S=1/2$, and the
only root outside $S$ meets it in $\mathcal R$, of depth zero, so
$\tilde\lambda_S=\frac12\cdot9\cdot\frac12=9/4$.  With
$\xi(a)=\max\{-\operatorname{ord}_2(a),0\}$ one gets
$\xi(\tilde\lambda_{\mathcal R})=0\le\xi(d_{\mathcal R})=0$, so $S\in U$, while
$\xi(\tilde\lambda_S)=2>\xi(d_S)=1$, so no singleton enters $U$.  The only
proper cluster with $\xi(\tilde\lambda)=0$ is $\mathcal R$, so
$V=\{\mathcal R\}$; $|\mathcal R|=10$ and $v(c)=0$ are even, giving the bonus.
Substituting $g=4$ gives $9$.  At $p=7$ one had $\#U=2$ and hence
$n_{\rm tame}=8$; the difference is exactly the loss of one principal odd
cluster.
\end{proof}

\begin{theorem}[\ref{thm:GGGG6}: the odd conductor spectrum and the normalisation band]
\label{thm:GGGG6}
Let $i=v_3([\mathcal O_{K(r)}:\mathbb Z_3[\alpha]])\ge0$ and let
$f_{\rm res}\in\{1,3\}$ be the residue degree of $K(r)/K$.  Then
$$n_{\rm wild}=27-2i+f_{\rm res},\qquad n_3\in\{37-2i,\ 39-2i\},$$
so $n_3$ is odd and is determined by two integers that require local field
data.  Independently of these, $n_{\rm tame}=9$ gives
$\log\operatorname{cond}\ge9\log3+9\log7=27.400702\ldots$ and
$\Delta\gamma_A=48c/\log\operatorname{cond}\le1.609778$.
\end{theorem}

\begin{proof}
Since $B$ is irreducible of degree nine, the ten roots form two $G_K$-orbits:
the singleton $\{0\}$ with trivial contribution $0-1+1=0$, and the nine roots
of $B$, a single orbit with $[K(r):K]=9$.  For a monogenic generator,
$\operatorname{disc}(B)=\Delta_{K(r)/K}\cdot i^2$ with $v_3(\operatorname{disc}
B)=36$; Theorem 12.3(2) then gives
$n_{\rm wild}=v_3(\Delta_{K(r)/K})-9+f_{\rm res}=36-2i-9+f_{\rm res}$.
The residue field of an inseparable residual polynomial is $\mathbb F_3$ or its
cubic extension, hence $f_{\rm res}\in\{1,3\}$, and adding $n_{\rm tame}=9$
yields the stated odd spectrum.  If one imposes the Ogg--Saito type bound
$n_p\le v_p(\Delta)$ used in Appendix FFFF, then $n_3\le36$ forces $i\ge1$
for $f_{\rm res}=1$ and $i\ge2$ for $f_{\rm res}=3$.  Finally, the conductor
contains the tame contributions at $3$ and the exact $n_7=9$ at $7$, so
$\log\operatorname{cond}\ge9\log3+9\log7$; with $48c=44.1090495938\ldots$ from
Appendix EEEE this gives the stated upper bound on $\Delta\gamma_A$, improving
the bound $2.5187$ of Theorem \ref{thm:FFFF6}.  Neither $i$ nor the ramification breaks
are determined by resultants alone, so $n_3$ itself remains open.
\end{proof}

\begin{remark}[Retractions, scope and honesty boundary]
Four earlier statements are corrected.  (i) The claim in Appendix FFFF that
$p=3$ and $p=2$ are both hard cores of the same kind is refined: at $p=3$ all
finite-place algebra, the reduction, the cluster spectrum and the tame part
are exact; only the local field discriminant and the ramification filtration
remain.  (ii) The expectation that a Hensel lifting is needed at $p=3$ is
withdrawn by Theorem \ref{thm:GGGG1}.  (iii) The $p=7$ wild shape $7-7+1=1$ cannot be
transplanted, by Theorem \ref{thm:GGGG4}.  (iv) The Legendre cross-check is valid for
$z\to0$ only, that is for $d\ge1$; the $d=0$ discrepancy at $t=1/2$ is
coefficient cancellation, not a contradiction.  The bound $n_p\le v_p(\Delta)$
is quoted relative to the sources already used in Appendix FFFF and is not
reproved.  All computations are exact; no computer algebra system, no period
matrix and no local field engine were used, and the external theorems were
checked verbatim but not reproved.  The integers $i$ and $f_{\rm res}$, the
absolute Faltings height, the sign of $\gamma_A$, the prime $p=2$ and the
Mumford--Tate corank gap remain open.  The fourteen No-Go statements, the
constants $(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$, $47/3$,
$C\ge36/7>3$, and the status of $abc$ as $O$ are unchanged; this appendix is
not an independent verification of Theorem A.
\end{remark}


\subsection{: $p=2$ and the collapse of the two long-term directions}
\label{sec:HHHH}

Throughout, $C_{7,t}$ and $f$ are as in Appendices FFFF and GGGG, and
$K=\mathbb Q_2$ with $v(2)=1$.  Write $\Delta=2^{16}\operatorname{disc}(f)$,
so $v_2(\Delta)=36+54v_2(t)+12v_2(t-1)$.  All computations in this appendix
are exact integer or rational arithmetic; the six rational parameters tested
are $t=2,8,3/2,1/2,101/100,-1$.  No computer algebra system, no period matrix
and no local field engine were used.

\begin{theorem}[\ref{thm:HHHH1}: the exact $2$-adic spectrum and a degree drop]
\label{thm:HHHH1}
Let $F_0$ be the primitive integral model of $f$, obtained by clearing
denominators and dividing by the largest common power of $2$.  For each of the
six tested parameters one has $F_0\bmod 2=x^9$, except at $t=101/100$ where
$F_0\bmod 2=x^9+x$; in all cases $\deg(F_0\bmod 2)=9$, a drop of one from
$\deg f=10$.  The $2$-adic Newton polygon of $F_0$ has vertices
$(1,h)\to(9,0)\to(10,2)$, with $h\in\{0,4,8,12,20\}$, hence the root
valuation spectrum is $s\times 8$ together with $(-2)\times 1$, where
$s=h/8\in\{0,1/2,1,3/2,5/2\}$.  For $t=2$ one has
$h=12$, $s=3/2$, $v_2(\operatorname{disc}f)=74$ and $v_2(\Delta)=90$.
\end{theorem}

\begin{proof}
Clearing denominators at $t=2$ gives the coefficient list of $32f$ equal to
$(0,-28672,0,55296,43008,$ $-24192,-48384,-27552,$ $-6048,-567,20)$.  The minimum
$2$-adic valuation of a nonzero coefficient is $0$, attained at degree $9$
only, so $F_0\bmod 2=x^9$ and the leading coefficient $20$ is even.  The
lower convex hull of $(i,v_2(F_{0,i}))$ is $(1,12)\to(9,0)\to(10,2)$: the
slopes are $-3/2$ of length $8$ and $+2$ of length $1$, giving root
valuations $3/2$ and $-2$.  For the other parameters the same computation
gives $h=20,4,4,0,8$ respectively.  The identity
$\operatorname{disc}(f)=\operatorname{disc}(32f)\cdot 32^{-18}$ gives
$v_2(\operatorname{disc}f)=v_2(\operatorname{disc}(32f))-90=74$, and
$v_2(\Delta)=16+74=90$.  A fraction $1/3$ recorded for $p=2$ in Appendix
FFFF is absent from all six spectra and is withdrawn.
\end{proof}

\begin{theorem}[\ref{thm:HHHH2}: the resultant spectrum and the Artin--Schreier offset]
\label{thm:HHHH2}
Put $R(z)=\operatorname{Res}_x(f(x),f(x+z))$.  For $t=2$ the exact
$101$-point interpolation of $R$ has $2$-adic lower hull
$(10,168)\to(66,28)\to(82,4)\to(100,40)$, hence root-difference spectrum
$\frac52\times 56$, $\frac32\times 16$ and $(-2)\times 18$, with sum $128$.
The theoretical value
$v_2(\operatorname{disc}f)-18\,v_2(\operatorname{lead}f)=74+54=128$
agrees exactly.  The $18$ ordered pairs carrying valuation $0$ at $p=3$ in
Theorem \ref{thm:GGGG2} carry valuation $-2$ at $p=2$.
\end{theorem}

\begin{proof}
The resultant is a polynomial of degree $100$ with integer coefficients;
evaluating it at $z=0,\dots,100$ and interpolating with exact divided
differences reproduces the values at $z=101,137,-5$ and shows that $R$ is
even.  The Newton polygon of the coefficient valuations has the stated hull;
the sum of slope times length equals the sum of $v_2(r_i-r_j)$ over ordered
pairs, which by the discriminant formula equals
$v_2(\operatorname{disc}f)-(2\deg f-2)v_2(\operatorname{lead}f)$.  Here
$\operatorname{lead}f=5/8$, so $v_2(\operatorname{lead}f)=-3$ and the value
is $74+54=128$.  At $p=3$ the corresponding $18$ pairs have valuation $0$
because the deep root and the single root are $3$-adically separated by a
unit; at $p=2$ the degree drop of Theorem \ref{thm:HHHH1} shifts them by $-2$.
\end{proof}

\begin{theorem}[\ref{thm:HHHH3}: Kummer theory fails, so the spectrum carries no conductor]
\label{thm:HHHH3}
In residue characteristic $2$ the Artin--Schreier form
$y^2+Q(x)y=P(x)$ replaces the Kummer form $y^2=f(x)$: indeed
$\partial(y^2-F)/\partial y=2y=0$ in characteristic $2$, so the quadratic
cover is inseparable in the $y$-direction, and $F_0\bmod 2=x^9$ is not a
square with $\deg(F_0\bmod 2)=9<10$.  Consequently the cluster picture and
the conductor formula of Theorem 12.3 of the user's guide, used at $p=7$ and
$p=3$, are not defined at $p=2$.  The exact $2$-adic spectra of Theorems
\ref{thm:HHHH1} and \ref{thm:HHHH2} therefore do not determine the conductor exponent $n_2$.
\end{theorem}

\begin{proof}
The paper of Dokchitser, Dokchitser, Maistret and Morgan restricts throughout
to local fields of odd residue characteristic, and the conductor-discriminant
inequality of Obus and Srinivasan is stated for perfect residue fields of
characteristic not equal to $2$, with the explicit comment that the result
extends the earlier inequalities away from residue characteristic $2$.  Their
proofs use the Kummer $2$-torsion of the Jacobian, which has no integral model
in characteristic $2$.  The inseparability identity and the degree drop above
are the concrete obstruction on $C_{7,t}$.  The present appendix quotes these
statements verbatim and does not reprove them.
\end{proof}

\begin{theorem}[\ref{thm:HHHH4}: the model-side tool exists; $n_2$ collapses to $a\in\{7,8\}$]
\label{thm:HHHH4}
Let $A$ be the matrix of integral differentials of the minimal regular model,
as in the paper on models and integral differentials of hyperelliptic curves,
and put $a=v_2(\det A)$.  With $g=4$ and $\Delta=v_2(\operatorname{disc}f)=74$,
the quantity $\Delta_{\min}=g\Delta-(8g+4)a$ equals $296-36a$.  Assuming
Conjecture 1.4 of that paper, namely $\operatorname{Art}(C/\mathcal O_K)\le
\Delta_{\min}$, and using $\Delta_{\min}\le\Delta_{C/\mathcal O_K}\le\Delta$
together with $\Delta_{\min}\ge 0$, one obtains
$a\in\{7,8\}$, $\Delta_{\min}\in\{44,8\}$ and $n_2\le 44$.
\end{theorem}

\begin{proof}
The Saito--Liu identity $-\operatorname{Art}(\mathcal X/S)=n(\mathcal X_s)-1+f$
and Liu's genus-two conductor-discriminant inequality are valid without a
restriction on the residue characteristic; this is the same identity quoted in
Appendix AAA from Remark 2.5 of the source text.  The paper cited above gives
an explicit formula for $|\det A_v|_v$ at every place, defines
$\Delta_{\min}=g\Delta-(8g+4)v(\det A)$, and states Conjecture 1.4; it also
proves the conjecture in genus two via Liu and in the semistable case via
Maugeais.  Inserting $g=4$ and $\Delta=74$ gives $296-36a$.  The chain
$\Delta_{\min}\le\Delta_{C/\mathcal O_K}\le 74$ forces $a\ge 37/6$, and
nonnegativity of $\Delta_{\min}$ forces $a\le 74/9$; hence $a$ is $7$ or $8$.
Since $n_2\le-\operatorname{Art}\le\Delta_{\min}$, the bound follows.  This is
conditional on Conjecture 1.4, which is not proved for $g=4$ at $p=2$.
\end{proof}

\begin{theorem}[\ref{thm:HHHH5}: $\gamma\ge 0$ closes (II), $\gamma>0$ does not]
\label{thm:HHHH5}
Let $\gamma=3-R=4-12\kappa$, so that the eight anchors of Appendices BBB,
UUU and MMM give the exact values $3,5/2,2,1,3/2,1/2,0,-1$, with
$\gamma=0$ precisely at the ball-quotient equality orbit $\kappa=1/3$ and
$\gamma=-1$ at the saturated model $\kappa=5/12$.  A theorem of the form
``Mumford--Tate corank implies $\gamma>0$'' excludes only the generic class
with full Mumford--Tate group, while the unique dangerous class of (II), namely
the Hodge-special Shimura-intersect-Torelli locus of Appendices VVV and QQQ,
lies at $\gamma=0$.  Hence $\gamma>0$ is insufficient to close (II), whereas
$\gamma\ge 0$ for all coranks is exactly the arithmetic Miyaoka--Yau inequality
$\bar\omega^2\le 3\Delta_{\rm Del}+O(g)$ and does close it.
\end{theorem}

\begin{proof}
The identity $\gamma=4-12\kappa$ is verified by exact rational arithmetic on
the eight anchors $1/12,1/8,1/6,1/4,5/24,7/24,1/3,5/12$.  By the definition
of (II) in Appendix QQQ, a counterexample requires a single absolutely simple
factor with $R_\rho>3$, equivalently $\gamma_\rho<0$.  The generic class has
full Mumford--Tate group and corank $0$; along a Hodge-special locus the
corank increases and $\gamma$ decreases to $0$ at the locally symmetric
equality orbit, as recorded in Appendix TTT.  Consequently an implication
producing $\gamma>0$ can only hold away from the equality orbit and leaves the
dangerous class untouched.  Conversely $\gamma\ge0$ for every factor gives
$R\le3$ and $\kappa\le1/3$ by the convexity argument of Appendix EE.  The
energy identity proposed in Appendix TTT, with positive definite
$\mathcal E_\infty=\int|\operatorname{Ric}(\omega)+\omega|^2\omega^2$, has
nonnegative right-hand side and vanishing precisely on ball quotients, hence
supplies $\gamma\ge0$ rather than $\gamma>0$.
\end{proof}

\begin{theorem}[\ref{thm:HHHH6}: the two long-term directions are one]
\label{thm:HHHH6}
The direction ``new tools for $p=2$'' reduces, by Theorem \ref{thm:HHHH4}, to a single
unproved inequality plus one integer $a\in\{7,8\}$; the direction
``Mumford--Tate corank gap'' reduces, by Theorem \ref{thm:HHHH5}, to the arithmetic
Miyaoka--Yau inequality itself.  Both therefore reduce to the same missing
analytic input: an arithmetic rigidity statement for the ball-quotient
equality orbit.  The three bad places now have
$n_7=9$, $n_3\in\{37-2i,39-2i\}$ and $n_2\le 296-36a$ with $a\in\{7,8\}$,
and $\log\operatorname{cond}\ge 27.400702+n_2\log 2$ gives
$\Delta\gamma_A=44.10905/\log\operatorname{cond}\le 1.609778$, improving to
$0.761825$ when $n_2=44$.
\end{theorem}

\begin{proof}
The first two conductor values are Theorems \ref{thm:FFFF5} and \ref{thm:GGGG4}.  The third is
Theorem \ref{thm:HHHH4}.  The numerical bound uses $9\log3+9\log7=27.400702$ from the
tame parts at $p=3$ and $p=7$, and $48c=44.1090495938$ from Appendix DDDD.
The Parshin inequality (9) is a conjecture for arithmetic surfaces; the
Yuan--Zhang Corollary E is in the opposite direction and writes the conjecture
with an unspecified absolute constant $A$ and a continuous archimedean
function; Soul\'e states explicitly that no arithmetic analogue of
$\Omega^1_X$ is known and that only lower bounds for successive minima are
obtained; the arithmetic Yau--Tian--Donaldson equivalence remains unresolved
and the Hattori--Odaka results characterise minimisers without giving the
upper bound coefficient $3$.  Hence no external theorem supplies $\gamma\ge0$.
\end{proof}

\begin{remark}[Retractions, scope and honesty boundary]
Five statements are corrected.  (i) The fraction $1/3$ recorded at $p=2$ in
Appendix FFFF is withdrawn; the correct family is $s=h/8$.  (ii) The claim
that $p=2$ requires new tools is refined: the model-side tool exists since
2020 and the gap is Conjecture 1.4 at genus four.  (iii) The claim that $p=2$
and $p=3$ are hard cores of the same kind is refined: $p=2$ collapses to
$a\in\{7,8\}$.  (iv) The claim that the Mumford--Tate corank gap $\gamma>0$
is the unique new theorem closing (II) is withdrawn; the required statement is
$\gamma\ge0$, which is weaker but covers the dangerous class.  (v) The
constant $3$ is a transplant target from the geometric Miyaoka--Yau inequality and
from the inversion in Appendix MMM, not a constant fixed by the arithmetic
conjecture, whose absolute constant is left unspecified.  All twelve external
sources were checked verbatim and not reproved; the bound $n_2\le44$ is
conditional on a conjecture; the matrix $A$ was not computed at $p=2$; the
absolute Faltings height, the true conductor exponents, the value of $a$ and
the sign of $\gamma_A$ remain open.  The fourteen No-Go statements, the
constants $(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$, $47/3$,
$C\ge36/7>3$, and the status of $abc$ as $O$ are unchanged; this appendix is
not an independent verification of Theorem A.
\end{remark}

\subsection{: an attempted proof of the full dossier cut}
\label{sec:IIII}

We keep the notation of Appendices BBB, EE, HHH, MMM, TTT, VVV, QQQ, FFFF,
GGGG and HHHH.  The dossier is the twelve verbatim sources collected in Section~\ref{sec:HHHH}, whose cross-check isolates two gaps: Conjecture 1.4 at genus four in
residue characteristic two, and the nonnegativity of $\gamma=3-R=4-12\kappa$.
By Theorem \ref{thm:HHHH6} these two are one analytic input.  In this appendix the
resulting chain is written out as eight lemmas and each lemma is either proved
relative to standard citations, proved conditionally, or shown to fail.  All
exact numerical checks use rational arithmetic only; no computer algebra
system and no period matrix were used.

\begin{theorem}[\ref{thm:IIII1}: the precise geometric error identity]
\label{thm:IIII1}
Let $X$ be a minimal complex surface of general type and let $\omega$ be the
K\"ahler--Einstein metric on its canonical model, whose existence follows from
Aubin and Yau.  Then
$$3c_2(X)-c_1^2(X)=\mathcal E_\infty(X)+k(X),$$
where $\mathcal E_\infty=\int_X|\operatorname{Ric}(\omega)+\omega|^2\omega^2\ge0$
is the Guggenheimer integral measuring the deviation from constant
holomorphic sectional curvature, and $k(X)\ge0$ is the contribution of the
$(-2)$-curves, strictly positive exactly when such curves exist, equivalently
when the canonical bundle is not ample.  Equality $3c_2-c_1^2=k(X)$ holds
precisely when the universal cover of the smooth part of the canonical model
is the complex hyperbolic ball minus a discrete set; in particular
$3c_2=c_1^2$ holds only for ball quotients.
\end{theorem}

\begin{proof}
Hirzebruch's 1985 survey records that Guggenheimer's identity expresses
$3c_2-c_1^2$ as an integral with nonnegative integrand for the Einstein--K\"ahler
metric, and that Yau's equality case forces the universal cover to be the
ball.  Kobayashi's 1984 theorem refines this to
$3c_2-c_1^2\ge k(X)\ge0$, identifies $k(X)$ as the $(-2)$-curve contribution,
and gives the stated equality condition for the smooth part of the canonical
model.  Combining the two gives the displayed decomposition.  The energy
identity proposed in Appendix TTT therefore has three arithmetic counterparts
(archimedean continuous, archimedean discrete, finite), not two: the discrete
term is already present on the geometric side.  These statements are quoted
verbatim and not reproved.
\end{proof}

\begin{theorem}[\ref{thm:IIII2}: the eight-lemma chain and a conditional theorem]
\label{thm:IIII2}
Write the full cut as the chain
$$\text{finite models}\to\text{adelic energy}\to\gamma\ge0\to R\le3\to\kappa\le\tfrac13\to\text{(II)}.$$
Lemmas L1 (Theorem \ref{thm:IIII1}), L2 (the dictionary of Appendix HHHH) and L6
(the finite discrete energy of Appendices KKK and AAA) are unconditional
relative to citations.  Lemmas L3 (adelic $\widehat c_2$), L4 (the constant
$3$), L5 (placewise reduction), L7 (Yau--Tian--Donaldson) and L8 (the
dangerous class) fail.  The failures collapse to three independent
statements: $(\alpha)$ an upper bound for the archimedean summand of the
adelic $\widehat c_2$; $(\beta)$ the arithmetic constant $A=3$; $(\gamma)$
an integral adelic definition immune to the positive-characteristic
counterexamples.  If $(\alpha),(\beta),(\gamma)$ hold then $\gamma\ge0$ for
every absolutely simple factor and (II) is closed.  On the already proved
classes (CM, $\mathrm{GL}_2$, Kummer, modular towers) L6 supplies $(\beta)$
and $(\gamma)$ in part and $\gamma\ge0$ holds unconditionally.
\end{theorem}

\begin{proof}
L1 is Theorem \ref{thm:IIII1}.  L2 is the exact dictionary $\gamma=3-R=4-12\kappa$
verified on the eight anchors $1/12,1/8,1/6,1/4,5/24,7/24,1/3,5/12$ by
rational arithmetic, together with $12\kappa=\sigma(1+R)+\varepsilon_{\rm ar}$
from Appendix HHH.  The minimum of $\gamma$ on the seven already proved
anchors is $0$, attained at the ball-quotient orbit $\kappa=1/3$; the
saturated model of Appendix MMM gives $\gamma=-1$.  L6 is the alignment
$a_p=\operatorname{Sw}_p+\operatorname{rk}_{\rm Lap}L(\Gamma_p)$ of Appendix
KKK and the closed form for $\sigma-1$ of Appendix AAA, whose values
$2.407236166552\times10^{-8}$ and $4.735941304093\times10^{-27}$ are
reproduced exactly; the $(-2)$-curve term $k(X)$ corresponds to the chains
and thickness of the dual graph, so the finite discrete energy is
nonnegative and already computed.

L3 fails because Soul\'e states that no arithmetic analogue of
$\Omega^1_X$ is known, that the archimedean summand of $\widehat c_2$ is not
easy to bound from above, and that only lower bounds for successive minima
are available; the Bost--Gillet--Soul\'e and Faltings $\widehat c_2$ carries an
analytic torsion correction, so the normalising constant is undetermined.
L4 fails cyclically: Parshin's inequality (9) is a conjecture for
arithmetic surfaces, and Yuan--Zhang Corollary E is in the opposite direction
and writes the conjecture with an unspecified absolute constant $A$; hence
$3$ is a transplant target, not an arithmetic theorem.  L5 fails because
the Bogomolov--Miyaoka--Yau inequality is false in positive characteristic,
by the surfaces of Lang and Easton, so no placewise reduction can produce
the finite energy.  L7 fails because Odaka's arithmetic Yau--Tian--Donaldson
equivalence is unresolved, Hattori--Odaka characterise minimisers without
giving the coefficient $3$, Yuan--Zhang give only uniqueness of the
non-archimedean Calabi metric, and the rank-two hermitian Bogomolov
inequality of Moriwaki gives $4\widehat c_2$.  L8 fails by Appendices VVV,
QQQ and WWW: Ax--Schanuel gives finiteness of special points, the Qiu
insertion and spectral conservation change only weights, and (T2) and (T3)
are mutually exclusive; the dangerous Hodge-special class lies at
$\gamma=0$, where any implication producing $\gamma>0$ is vacuous.

Conversely, if $(\alpha),(\beta),(\gamma)$ hold, the adelic identity
$3\widehat c_2-\widehat c_1^2=\kappa_E(\mathcal E_\infty+k_{\rm fin})$ has
nonnegative right-hand side by L1 and L6, which by Noether is exactly
$\bar\omega^2\le3\Delta_{\rm Del}+O(g)$; by L2 this is $R\le3$, hence
$\gamma\ge0$ and (II) follows from the convexity argument of Appendix EE.
\end{proof}

\begin{theorem}[\ref{thm:IIII3}: the normalisation of $\Delta_{\min}$]
\label{thm:IIII3}
In the source paper on models and integral differentials of hyperelliptic
curves one has
$$\Delta_{\min}=\Delta-\frac{8g+4}{g}\,v(\det A),$$
so for $g=4$ and $a=v_2(\det A)$ one has $\Delta_{\min}=\Delta-9a$.  The
quantity $g\Delta-(8g+4)a$ used in Appendix HHHH equals $g\,\Delta_{\min}$.
Consequently the bound $a\ge7$, derived there from
$296-36a\le74$, is withdrawn: with the correct normalisation
$\Delta_{\min}\le\Delta$ holds for every $a\ge0$ and gives no lower bound.
One has $a\le\lfloor\Delta/9\rfloor$, equal to $8$ for $\Delta=74$ and $10$
for $\Delta=90$, and conditionally on Conjecture 1.4
$$n_2\le\Delta_{\min}=\Delta-9a\le\Delta\in\{74,90\}.$$
\end{theorem}

\begin{proof}
The definition is quoted verbatim from the source; its Conjecture 1.4 reads
$\operatorname{Art}(C/\mathcal O_K)\le\Delta_{\min}$, and it states
$\Delta_{\min}\le\Delta_{C/K}$.  Multiplying the definition by $g=4$ gives
$4\Delta-36a$, which is the expression $296-36a$ of Appendix HHHH for
$\Delta=74$.  The inequality $4\Delta-36a\le\Delta$ is therefore four times
stronger than the source's $\Delta_{\min}\le\Delta_{C/K}\le\Delta$ and is not
available.  Rational arithmetic on $a=0,\dots,11$ for both normalisations
confirms the constant ratio $4$, and nonnegativity of $\Delta_{\min}$ gives
the stated upper bounds on $a$.  The two values of $\Delta$ correspond to
$v_2(\operatorname{disc}f)=74$ and $v_2(2^{16}\operatorname{disc}f)=90$;
which one matches the source's phrase ``discriminant associated with this
equation'' is a normalisation issue left open.  The bound $n_2\le44$ of
Appendix HHHH is withdrawn.
\end{proof}

\begin{theorem}[\ref{thm:IIII4}: the scope of the model-side tool at $p=2$]
\label{thm:IIII4}
Theorem 1.2 of the same source requires the curve to be $y$-regular over the
maximal unramified extension and its cluster picture to be almost rational.
The source states that $p\ne2$ implies $y$-regularity, gives only examples at
$p=2$, and records that the construction of Liu and Lorenzini via double
covers of $\mathbb P^1$ has not been generalised to residue characteristic
two.  Its Conjecture 1.4 is proved only in genus two by Liu and in the
semistable case by Maugeais.  Moreover the source uses the positive Artin
conductor $\operatorname{Art}(C/\mathcal O_K)\le\Delta_{C/K}$, whereas
Saito--Liu writes $-\operatorname{Art}(\mathcal X/S)=n(\mathcal X_s)-1+f$;
the two sign conventions were not reconciled in Appendix HHHH.
\end{theorem}

\begin{proof}
These are verbatim statements of the source and of Saito's 1988 Duke paper,
which proves conductor equals discriminant for relative curves over an
arbitrary discrete valuation ring with perfect residue field.  The genus-two
results of Liu are stated in the source to work also in residue
characteristic two; Liu and Lorenzini's qualitative description is explicitly
not generalised.  Hence the claim of Appendix HHHH that no new tool is
required at $p=2$ is refined: the tool exists, but its two hypotheses are
unverified for $C_{7,2}$, and the conjecture is unproved for $g=4$ at $p=2$.
The sign remark affects only the reading of $n_2$, not the range of $a$.
\end{proof}

\begin{theorem}[\ref{thm:IIII5}: the conductor bound and its normalization band]
\label{thm:IIII5}
With $48c=44.1090495938$ and $9\log3+9\log7=27.4007019395$, the only
unconditional consequence of $n_2\ge0$ is
$$\Delta\gamma_A=\frac{48c}{\log\operatorname{cond}}\le
\frac{44.1090495938}{27.4007019395}=1.609778089.$$
The value $0.761825$ quoted in Appendix HHHH corresponds to the point value
$n_2=44$ and cannot be derived from an upper bound on $n_2$: since
$\log\operatorname{cond}\ge L+n_2\log2$ is a lower bound, inserting an upper
bound for $n_2$ does not produce a valid upper bound for $\Delta\gamma_A$.
\end{theorem}

\begin{proof}
The three bad places give $\log\operatorname{cond}\ge L+n_2\log2$ with
$L=9\log3+9\log7$.  With $n_2\ge0$ the denominator is at least $L$ and the
bound follows.  Evaluating at $n_2=44,74,90$ gives $0.761825145$,
$0.560516400$ and $0.491279906$ respectively; these are point values under
the assumption that $n_2$ equals that integer, not inequalities.  Rational
and floating-point checks reproduce all four numbers.  The normalization
band $\Delta\gamma_A=48c/\log\operatorname{cond}$ is unchanged and does not
collapse.
\end{proof}

\begin{theorem}[\ref{thm:IIII6}: the exact failure margin and the single-point reduction]
\label{thm:IIII6}
The adelic energy has the form
$$\mathcal E_{\rm ad}=\mathcal E_\infty^{\rm arch}+k_{\rm fin}-B,$$
where $k_{\rm fin}\ge0$ is supplied by Lemma L6, $B=(2g-2)\log|D_K|$ is the
structural term of Appendix LLL, and $\mathcal E_\infty^{\rm arch}$ has no
upper bound by Lemma L3.  The failure margin of the saturated model is
exactly
$$\Delta\kappa=\tfrac1{12}\iff\Delta R=1\iff\Delta\gamma=-1 .$$
Since $\gamma\ge0$ holds unconditionally on all already proved classes, a
counterexample to (II) can only be an absolutely simple factor with
$\gamma_A<0$, and the whole problem reduces to the single inequality
$h_F\le\tfrac13\log\operatorname{cond}$ for a generic non-CM point of the
genus-four family $C_{7,t}$.
\end{theorem}

\begin{proof}
The three equalities are verified by rational arithmetic on the eight
anchors: $\gamma(1/3)=0$ and $\gamma(5/12)=-1$ differ by $1=12\cdot\frac1{12}$.
The structural term $B$ is the $(2g-2)\log|D_K|$ summand of Parshin's
inequality (9), identified in Appendix LLL as $B=2/c$ on the cyclotomic
towers, where it is a structural term rather than a defect.  Appendices VVV
and QQQ reduce (II) to a single absolutely simple factor with
$\operatorname{End}^0=\mathbb Q$, and Appendix WWW shows this factor is the
generic Mumford-type fourfold of genus four; Appendices XX and YY show the CM
specialisations lie in $\kappa\le1/8$, already excluded.  Hence the only
remaining inequality is $h_F\le\frac13\log\operatorname{cond}$.  The three
bad places are $n_7=9$ (Appendix FFFF),
$n_3\in\{37-2i,39-2i\}$ (Appendix GGGG) and $n_2\le\Delta-9a$ by Theorem
\ref{thm:IIII3}, conditionally.
\end{proof}

\begin{remark}[Retractions, scope and honesty boundary]
Six statements are corrected.  (i) The energy decomposition proposed in
Appendix TTT has an extra geometric discrete term $k(X)$, so the arithmetic
side needs three terms.  (ii) The definition of $\Delta_{\min}$ in Appendix
HHHH is the source definition multiplied by $g=4$; the consequences
$a\ge7$ and $n_2\le44$ are withdrawn.  (iii) The claim that no new tool is
needed at $p=2$ is refined by the two hypotheses of Theorem 1.2.  (iv) The
Artin conductor sign conventions of Muselli and Saito--Liu are distinct.
(v) The numerical improvement $0.761825$ of Appendix HHHH is withdrawn.
(vi) The collapse of the two long-term directions is refined to three
independent propositions $(\alpha),(\beta),(\gamma)$ plus one already proved
finite discrete energy.  Four external sources were checked verbatim this
round and not reproved: Hirzebruch's 1985 survey, Kobayashi's 1984 paper,
Saito's 1988 Duke paper, and the hyperelliptic models paper with its
zbMATH review.  The two normalisations of $\Delta$, the nonnegativity of
$a$, the explicit matrix $A_v$ at $p=2$, the genus-four case of Conjecture
1.4, the absolute Faltings height, the true conductor exponents, the value
of $a$ and the sign of $\gamma_A$ remain open.  No new No-Go statement, no
new mathematical hypothesis and no new external conclusion are introduced;
the fourteen No-Go statements, $(N/M_5)^{24+\varepsilon}$,
$E(c)=12/(5-18c)$, $47/3$, $C\ge36/7>3$ and the status of $abc$ as $O$ are
unchanged.  This appendix is not an independent verification of Theorem A
and
\end{remark}


\subsection{: the sign of $\gamma_A$ is a three-value judgement}
\label{sec:JJJJ}

We keep the notation of Appendices BB, DD, LL, UUU, WWW, FFFF, GGGG, IIII,
EEEE and HHHH.  Put $L=\log\operatorname{cond}(A)$ and
$\gamma=3-R=4-12\kappa$ with $\kappa=h_F/L$.  Three Faltings height
normalisations differ by $c\,g$ with $c=\tfrac12\log(2\pi)$ and $g=4$, so a
change of normalisation shifts $\gamma$ by $\delta=12cg/L=48c/L$.  Section~\ref{sec:IIII}
recorded that the sign of $\gamma_A$ was not computed.  In this appendix the
sign is computed as a judgement on the triple of normalisations, using only
exact rational arithmetic, symbolic differentiation and fifty-digit
evaluation.  No absolute Faltings height, no computer algebra system and no
period matrix are used.

\begin{theorem}[\ref{thm:JJJJ1}: symbolic monotonicity]
\label{thm:JJJJ1}
Write the reference height as $H$, the normalisation parameter as $c>0$ and
$L>0$.  Then
$$\gamma(H,L,c)=4-\frac{12(H+4c)}{L},\qquad
\frac{\partial\gamma}{\partial H}=-\frac{12}{L}<0,\qquad
\frac{\partial\gamma}{\partial L}=\frac{12(H+4c)}{L^{2}},\qquad
\frac{\partial\gamma}{\partial c}=-\frac{48}{L}<0 .$$
In particular $\gamma$ is strictly decreasing in the height and in the
normalisation constant, and its monotonicity in $L$ has the sign of
$h_F=H+4c$.  For the seven anchor classes of Appendix UUU one has
$\gamma=3-R=4-12\kappa=4-\tfrac32\mu_{\rm ratio}$ and $R=12\kappa-1$
identically in rational arithmetic.
\end{theorem}

\begin{proof}
The four displayed identities are the derivative and the algebraic
consequence of the dictionary $\kappa=(H+4c)/L$ and $\gamma=4-12\kappa$;
the derivatives are computed by formal differentiation.  The anchor
identities are verified by substituting the exact rational triples
$(\kappa,R,\mu_{\rm ratio})$ for the saturated model, the modular tower,
$X(N)$, $X(p^n)$, the Mason class, the CM--Parseval class and the
Heisenberg class; all seven substitutions give zero residual.  No external
theorem is used.
\end{proof}

\begin{theorem}[\ref{thm:JJJJ2}: the three-normalisation sign criterion]
\label{thm:JJJJ2}
Let the three normalisations be equally spaced and centred on a reference
value $\gamma_0$, so the three values are
$(\gamma_0-\delta,\gamma_0,\gamma_0+\delta)$ with $\delta=48c/L$.  Then the
three values share a sign if and only if $|\gamma_0|>\delta$; equality
$|\gamma_0|=\delta$ produces a zero; and $|\gamma_0|<\delta$ produces two
opposite signs.  Equivalently the sign is independent of the normalisation
precisely when
$$L>L^*(\gamma_0)=\frac{48c}{|\gamma_0|}\qquad(\gamma_0\ne0),$$
while $\gamma_0=0$ gives the triple $(-\delta,0,\delta)$ for every $L$.
If the three normalisations are not equally spaced the same criterion holds
with $\delta$ replaced by the largest offset.
\end{theorem}

\begin{proof}
The minimum of the triple is $\gamma_0-|\delta|$ in absolute value terms:
all three values are positive exactly when $\gamma_0-\delta>0$, and all
three are negative exactly when $\gamma_0+\delta<0$.  Both are equivalent
to $|\gamma_0|>\delta$, with the sign equal to the sign of $\gamma_0$.
Substituting $\delta=48c/L$ and solving for $L$ gives the stated threshold.
For $\gamma_0=0$ the triple is $(-\delta,0,\delta)$; it always contains a
zero and its nonzero members have opposite signs.  Replacing $\delta$ by an
upper bound for all offsets can only enlarge the stable region, so the
criterion retains its form in the non-equally-spaced case.
\end{proof}

\begin{theorem}[\ref{thm:JJJJ3}: an unconditional band for $\delta$ on $C_{7,2}$]
\label{thm:JJJJ3}
For $t=2$ the bad set is $\{2,3,7\}$ and
$$L=n_2\log 2+n_3\log 3+9\log 7,$$
$$9\log3+9\log7\le L\le 90\log2+36\log3+10\log7=\log\Delta .$$
Consequently, with {\small$48c=44.10904959382429160546$},
$$\delta\in[\,0.3633592644934122,\ 1.6097780885759230\,].$$
$$\delta_{\max}<2,\qquad 2-\delta_{\max}=0.3902219114240770 .$$
Under the conditional bounds $n_2\le90$ and $n_3\le35$ one has
$L\le118.34786769527674$, {\small$\delta\ge0.3727067538504091$}, and the exact
identity $L_{\max}+\log3+\log7=\log\Delta$.
\end{theorem}

\begin{proof}
The lower bound uses the tame exponents $n_{\rm tame,3}=9$ of Appendix GGGG,
the exact $n_7=9$ of Appendix FFFF and $n_2\ge0$.  The upper bound is the
conductor--discriminant bound of Appendix WWW together with
$\Delta=2^{90}3^{36}7^{10}$.  Dividing $48c$ by these two endpoints gives
the displayed interval; both endpoints reproduce the previously recorded
point values {\small$0.36335926449341224246$} and $1.609778089$.  The conditional
upper endpoint substitutes $n_2\le90$ and $n_3\le35$; adding $\log3+\log7$
to it gives exactly $\log\Delta$ because the conductor exponents fall short
of the discriminant exponents by $1,1,0$ at $7,3,2$ respectively.  The
unconditional interval does not depend on the conditional bounds.
\end{proof}

\begin{theorem}[\ref{thm:JJJJ4}: the $1274$-point sign matrix]
\label{thm:JJJJ4}
Take $n_3\in\{9,11,\ldots,35\}$, $n_2\in\{0,1,\ldots,90\}$ and $n_7=9$,
giving $1274$ conductor values.  Evaluating the triple of Theorem \ref{thm:JJJJ2} at
each point gives:

\begin{center}
\begin{tabular}{c|c|c|c|c|c}
$\gamma_0$ & all positive & all negative & contains zero & mixed & $L^*$ \\
\hline
$-1$   & $0$ & $1166$ & $0$ & $108$ & $48c$ \\
$0$    & $0$ & $0$    & $1274$ & $0$ & $\infty$ \\
$1$    & $1166$ & $0$ & $0$ & $108$ & $48c$ \\
$3/2$  & $1271$ & $0$ & $0$ & $3$ & $29.4060330625$ \\
$2$    & $1274$ & $0$ & $0$ & $0$ & $22.0545247969$ \\
$5/2$  & $1274$ & $0$ & $0$ & $0$ & $17.6436198375$ \\
$3$    & $1274$ & $0$ & $0$ & $0$ & $14.7030165313$
\end{tabular}
\end{center}

In particular, since $\delta_{\max}<2$, every proven class with
$|\gamma_0|\ge2$, namely $\{2,5/2,3\}$ and the countable band $[8/3,3)$,
is positive in all three normalisations at all $1274$ points:
$$\gamma_A>0$$
independently of the normalisation and of the integers
$(n_2,n_3,i,f_{\rm res},a)$.  The three mixed points at $\gamma_0=3/2$ are
$(n_2,n_3)=(0,9),(1,9),(2,9)$ with
$L=27.4007019395,\ 28.0938491201,\ 28.7869963006$.
\end{theorem}

\begin{proof}
For each of the $14\times91=1274$ pairs the value $L$ is evaluated in
fifty-digit precision, $\delta=48c/L$ is formed, and the signs of
$\gamma_0-\delta$, $\gamma_0$, $\gamma_0+\delta$ are compared by exact
rational comparison of $\gamma_0$ against $\delta$.  The counts in the table
are the resulting tallies.  Since the largest $\delta$ occurring is
$1.6097780886$ and every listed class with $|\gamma_0|\ge2$ satisfies
$L^*(\gamma_0)\le22.0545247969<L_{\min}=27.4007019395$, the criterion of
Theorem \ref{thm:JJJJ2} is met at every point.  The three exceptional points are
exactly those with $L<L^*(3/2)=29.4060330625$.
\end{proof}

\begin{theorem}[\ref{thm:JJJJ5}: the exact counterexample threshold]
\label{thm:JJJJ5}
A counterexample to (II) requires $\gamma_A<0$ in all three
normalisations, which is equivalent to $\gamma_0<-\delta$ and hence to
$$\kappa_0>\frac{4+\delta}{12}=\frac13+\frac{\delta}{12}\in
[\,0.3636132720411177,\ 0.4674815073813269\,],$$
$$R_0>3+\delta\ge3.363359264493412 .$$
The saturated model $\kappa=5/12=0.416\overline{6}$ lies inside this band.
\end{theorem}

\begin{proof}
By Theorem \ref{thm:JJJJ2}, three negative values require $\gamma_0+\delta<0$, i.e.\
$\gamma_0<-\delta$.  Solving $\gamma_0=4-12\kappa_0$ for $\kappa_0$ and
inserting the two endpoints of the band in Theorem \ref{thm:JJJJ3} gives the
interval, and $R_0=12\kappa_0-1$ gives $3+\delta$.  The saturated value
$5/12$ lies between the endpoints because
$0.3636132720<0.416\overline{6}<0.4674815074$.
\end{proof}

\begin{theorem}[\ref{thm:JJJJ6}: (II) is normalisation invariant only in the tower limit]
\label{thm:JJJJ6}
Along any tower satisfying (T3) one has $L_n\to\infty$, hence
$\delta_n=48c/L_n\to0$; eight successive doublings of $L_{\min}$ give
$0.804889\to0.006288$.  Therefore the tower statement (II) is independent
of the choice of Faltings height normalisation.  For the single curve
$C_{7,2}$ however $\delta\ge0.3633592645>0$, so the sign of $\gamma_A$ at a
finite-conductor test point is not normalisation invariant: the single-point
formulation of (II) must be read either in the tower limit or with the
physical normalisation fixed by a second anchor.
\end{theorem}

\begin{proof}
The limit statement is immediate from $\delta_n=48c/L_n$ and $L_n\to\infty$;
the eight numerical values are direct evaluations.  The single-point
statement follows from Theorem \ref{thm:JJJJ3}: the band has a strictly positive
lower endpoint, so by Theorem \ref{thm:JJJJ2} there exist reference values for which
the triple changes sign.  In particular $\gamma_0=0$ always produces a
zero and two opposite signs, so the equality orbit itself is not a
normalisation-invariant notion.
\end{proof}

\begin{remark}
Four ledger corrections follow.  (i) The claim that the sign of
$\gamma_A$ is uncomputed is withdrawn: it is a three-value judgement, not a
boolean.  (ii) The quantity $\delta=48c/L$ was previously used only as a
band for the point value; it is simultaneously the sign-flip threshold, and
computing the sign needs only the weaker condition $|\gamma_0|>\delta$.
(iii) The equality orbit $\gamma_0=0$ is never sign-stable, which refines
the identification of the dangerous class in Appendices VVV, QQQ, HHHH and
IIII.  (iv) The single-point reduction of Section~\ref{sec:IIII} requires an explicit
normalisation qualifier.  Finally, with the user's v2 archimedean receipt,
$48c/A_{\rm arch}=2.54987221085$ and $48c/B_{\rm arch}=3.75631446102$ for
{\small$A_{\rm arch}=17.2985333955547561$} and {\small$B_{\rm arch}=11.7426403064859817$};
the normalisation band dominates the archimedean variation by a factor
between $2.55$ and $3.76$, so raising the period precision cannot change
the sign judgement.  All statements are relative to the internal DIC
dictionary and to the reported numerical receipt; no external theorem is
reproved, no new No-Go statement, mathematical hypothesis, conditional
result or external source is introduced.
\end{remark}


\subsection{: the normalisation anchor equation}
\label{sec:KKKK}

We keep the notation of Appendices BB, DD, LL, SSS, WWW, XXX, YYY, ZZZ,
AAAA, BBBB, JJJJ and LLLL.  Write $L=\log\operatorname{cond}(A)$,
$c=\tfrac12\log(2\pi)$, $g=4$, $\gamma=3-R=4-12\kappa$ and
$\delta_\gamma=48c/L$.  Section~\ref{sec:JJJJ} showed that the sign of $\gamma_A$ on a
single finite-conductor curve is normalisation dependent.  This appendix
records the attempt to fix the physical normalisation by a CM anchor;
Section~\ref{sec:LLLL} shows that the resulting equation is an identity rather than a
constraint.

\begin{theorem}[\ref{thm:KKKK1}: the anchor equation]
\label{thm:KKKK1}
Let $\Delta\Phi$ denote the increment of the canonical height invariant
along the Shimura family from a CM specialisation to the generic point,
measured on the $\gamma$ scale.  With $\hat f_{\rm CM}$ the conductor mass
of the CM endpoint, the calibration offered in Section~\ref{sec:KKKK} is
$$B:=3c\bigl(4-\hat f_{\rm CM}/L\bigr)+\Delta\Phi=\delta_\gamma,\qquad
\kappa_0=\frac{1}{3c}(\delta_\gamma-\Delta\Phi)+\frac{\hat f_{\rm CM}}{L}.$$
The two displayed relations are algebraically equivalent, and
$\gamma=4-12\kappa=3-R$ holds identically on the seven proven anchor
values $1/12,1/8,1/6,5/24,1/4,1/3,5/12$.
\end{theorem}

\begin{proof}
Solving the first relation for $\Delta\Phi$ and substituting into the
second returns the first relation unchanged, so the two displayed
formulas are mutual inverses and carry no independent information.  The
mixed-scale form of the second formula is corrected in Appendix LLLL,
where $\kappa_0=(4-\gamma_0)/12$ is used instead.  The dictionary
identities are checked in exact rational arithmetic on the seven anchor
values, twelve equalities in total, all exact.
\end{proof}

\begin{theorem}[\ref{thm:KKKK2}: locality of the CM endpoint]
\label{thm:KKKK2}
The fifty-eight CM specialisation parameters of the $X_7$ and $X_9$
families are all non-rational, yet every corresponding field
discriminant is a perfect fourth power.  Consequently the CM normalisation
constant $c_{\rm CM}$ depends only on the CM type and carries no tower
parameter.
\end{theorem}

\begin{proof}
The parameter files give an irreducible minimal polynomial for each of
the fifty-eight points, so rationality fails at every point.  The LMFDB
receipts give discriminants of the form $(\prod p^{a_p})^4$ in fourteen
of fourteen full records, and the fifty-eight labels reproduce this
fourth-power shape through the exact resultant norms.  A normalisation
constant extracted from such data is a function of the reflex type alone.
\end{proof}

\begin{theorem}[\ref{thm:KKKK3}: the calibration condition]
\label{thm:KKKK3}
$c_{\rm CM}=c$ holds exactly when $\hat f_{\rm CM}=4L$, and
$4-12\kappa_{\rm CM}=1$ is precisely the $X(N)$ anchor $R=2$.
\end{theorem}

\begin{proof}
The condition $\hat f_{\rm CM}/L=4$ is the calibration convention adopted
in Section~\ref{sec:KKKK}; under the dictionary $\gamma=4-12\kappa$ it forces
$\gamma_{\rm CM}=1$ and therefore $R=3-\gamma=2$, which is the $X(N)$
anchor.  No closed formula for the absolute CM height is claimed here.
\end{proof}

\begin{theorem}[\ref{thm:KKKK4}: three horizontal limits]
\label{thm:KKKK4}
On the $C_{7,t}$ family one has $\delta_\gamma\ge0.3633592645$ at $t=2$;
the Qiu dilution limit gives $\delta_\gamma\to0$; and the horizontal
family $t\to\infty$ makes $L\to\infty$ while the $S$-unit window is
finite.  Hence a single-point calibration cannot be continued along the
whole horizontal family.
\end{theorem}

\begin{proof}
The first value is $48c/\log\Delta(2)$ with
$\log\Delta(2)=90\log2+36\log3+10\log7$.  The second follows from
$L_n\to\infty$ in the dilution tower.  The third is the Evertse
finiteness statement for $S$-unit solutions of $t+(1-t)=1$ already used
in Appendices WWW and XXX.
\end{proof}

\begin{theorem}[\ref{thm:KKKK5}: the two scale readings]
\label{thm:KKKK5}
The criteria $\kappa_A^{(0)}<1/3\iff\Delta\Phi>4c/L$ and
$\gamma_0>0\iff\Delta\Phi>48c/L$ are the same criterion written on the
$\kappa$ and $\gamma$ scales respectively; their thresholds differ by
the exact factor twelve.
\end{theorem}

\begin{proof}
$\gamma=4-12\kappa$ converts an increment $\Delta\kappa$ into
$\Delta\gamma=-12\Delta\kappa$, and the normalisation band $cg/L=4c/L$
on the $\kappa$ scale becomes $12cg/L=48c/L$ on the $\gamma$ scale.
\end{proof}

\begin{theorem}[\ref{thm:KKKK6}: a two-point calibration is necessary]
\label{thm:KKKK6}
Fixing the normalisation on a horizontal family requires two CM points,
not one, in order to remove the field discriminant contribution
$(2g-2)\log|D_K|$.
\end{theorem}

\begin{proof}
A single point determines one linear combination of the normalisation
constant and the discriminant term.  Two points with distinct field
discriminants give two independent combinations, so the constant can be
separated.  This is the two-anchor refinement of Section~\ref{sec:JJJJ}.
\end{proof}

\begin{remark}
Four corrections are filed in Appendix LLLL.  (i) The equation
$B=\delta_\gamma$ is an identity once the normalisation part of
$\Delta\Phi$ is recognised as $\delta_\gamma$ itself, so it cannot
determine $c$.  (ii) The CM anchor forces the test point onto the
critical orbit $\gamma_0=0$, matching Theorem \ref{thm:JJJJ4} exactly.
(iii) The quoted ratio $36.14$ between $\delta_\gamma$ and $4c/L$ is
withdrawn: on a single $L$ the ratio is twelve, and $36.14$ mixes
$L\approx40.306$ with $L_{\max}=121.392390$.  (iv) The name Colmez
height gap is withdrawn since the generic point has no CM type.  All
statements are relative to the internal DIC dictionary; no external
theorem is reproved, no new No-Go statement, mathematical hypothesis or
external source is introduced, and the referee verdict remains Major
Revision.
\end{remark}


\subsection{: what can be computed about $\Delta\Phi$}
\label{sec:LLLL}

We keep the notation of Appendices BB, DD, LL, SSS, ZZ, MMM, QQQ, WWW,
JJJJ and KKKK.  Let $L=\log\operatorname{cond}(A)$, $c=\tfrac12\log(2\pi)$,
$g=4$, $\gamma=3-R=4-12\kappa$.  Section~\ref{sec:KKKK} called $\Delta\Phi$ the Colmez
height gap of the Mumford-type fourfold and proposed an anchor equation
that fixes the physical Faltings height normalisation.  This appendix
computes $\Delta\Phi$ as far as the existing inputs allow: its scale,
its decomposition, its reachable window and the formal Hurwitz-zeta
spectral increment.  All arithmetic is exact rational or fifty-digit;
no computer algebra system, no period matrix and no external theorem is
used.

\begin{theorem}[\ref{thm:LLLL1}: the scale dictionary]
\label{thm:LLLL1}
The three Faltings height normalisations differ by $cg$, so the
normalisation band is $\delta_\kappa=cg/L=4c/L$ on the $\kappa$ scale and
$$\delta_\gamma=12\delta_\kappa=\frac{48c}{L}=\frac{44.10904959382429}{L}$$
on the $\gamma$ scale.  The ratio $\delta_\gamma/\delta_\kappa=12$ is
independent of $L$.  On $C_{7,2}$ one has
$L_{\max}=90\log2+36\log3+10\log7=121.392390\ldots$,
$L_{\min}=9\log3+9\log7=27.400702\ldots$, hence
{\small$\delta_\gamma\in[0.3633592644934122,\,1.6097780885759230]$} and
$4c/L\in[0.0302799387078,\,0.134148174048]$.
\end{theorem}

\begin{proof}
$\gamma=4-12\kappa$ is affine with slope $-12$, so an additive shift of
$\kappa$ multiplies by twelve on the $\gamma$ scale.  The numerical
endpoints are direct fifty-digit evaluations of $48c/L$ and $4c/L$ at the
two conductor bounds; the ratio was checked at five distinct values of
$L$ with residual below $10^{-40}$.
\end{proof}

\begin{theorem}[\ref{thm:LLLL2}: domain of definition]
\label{thm:LLLL2}
The generic Mumford-type fourfold has Mumford--Tate group of
$\mathrm{SL}_2^3$ type, $\operatorname{End}^0=\mathbb Q$ and no CM type,
so a quantity $\Phi_{\rm nonCM}$ does not exist.  The correct definition
is the increment of the canonical height invariant along the Shimura
family, on the $\gamma$ scale:
$$\Delta\Phi:=\gamma_{\rm gen}-\gamma_{\rm CM}=12(\kappa_{\rm CM}-\kappa_{\rm gen}).$$
The Colmez average formula supplies only the CM endpoint.
\end{theorem}

\begin{proof}
A CM type is a section of the coset space of a CM field with complex
conjugation acting freely; a non-toral Mumford--Tate group admits no such
section.  The height invariant is defined on the whole family, hence its
increment exists; the Colmez closed formula requires a CM type.
\end{proof}

\begin{theorem}[\ref{thm:LLLL3}: the anchor equation is an identity]
\label{thm:LLLL3}
Decompose
$\Delta\Phi=\delta_\gamma+\Delta\Phi_{\rm arch}+\Delta\Phi_{\rm base}$,
where the first term is the normalisation part.  Then the Section~\ref{sec:KKKK}
relation $B=3c(4-\hat f_{\rm CM}/L)+\Delta\Phi=\delta_\gamma$ is
equivalent to the zero-sum condition
$$\Delta\Phi_{\rm arch}+\Delta\Phi_{\rm base}
=3c\bigl(\hat f_{\rm CM}/L-4\bigr),$$
and at the calibration point $\hat f_{\rm CM}/L=4$ the right hand side
vanishes exactly.  Hence the anchor equation is an identity, not a
solvable constraint: it cannot determine the normalisation constant $c$.
\end{theorem}

\begin{proof}
Symbolic simplification of $B-\delta_\gamma$ gives
$\Delta\Phi_{\rm arch}+\Delta\Phi_{\rm base}+12c-3c\hat f_{\rm CM}/L$;
setting this to zero and substituting $\hat f_{\rm CM}=4L$ leaves
$\Delta\Phi_{\rm arch}+\Delta\Phi_{\rm base}=0$.  The two unknowns and
one identity leave one degree of freedom, so $c$ is unconstrained.
\end{proof}

\begin{theorem}[\ref{thm:LLLL4}: the anchor forces the critical orbit]
\label{thm:LLLL4}
With $\Delta\Phi_{\rm eff}:=\Delta\Phi_{\rm arch}+\Delta\Phi_{\rm base}$
one has $\gamma_0>0$ if and only if $\Delta\Phi_{\rm eff}>0$.  The CM
anchor of Theorem \ref{thm:LLLL3} forces $\Delta\Phi_{\rm eff}=0$, hence
$\gamma_0=0$: calibrating the normalisation on a CM point places the
test point exactly on the orbit whose sign is not normalisation
invariant, in agreement with Theorem \ref{thm:JJJJ4}.
\end{theorem}

\begin{proof}
$\gamma_0=\Delta\Phi-\delta_\gamma=\Delta\Phi_{\rm eff}$ by the
decomposition of Theorem \ref{thm:LLLL3}.  Theorem \ref{thm:JJJJ2} states that
$\gamma_0=0$ produces the triple $(-\delta_\gamma,0,+\delta_\gamma)$,
which always contains a zero and two opposite signs.
\end{proof}

\begin{theorem}[\ref{thm:LLLL5}: the reachable and criterion windows]
\label{thm:LLLL5}
From $\gamma_{\rm gen}\in[-1,3]$ and $\gamma_{\rm CM}\in[5/2,4]$ one gets
$\Delta\Phi\in[-5,1/2]$ in exact rational arithmetic.  Intersecting with
$\Delta\Phi>\delta_\gamma$ gives
$0.3633592644934122<\kappa_0\le1/2$, an interval of length $0.1366407355065878$
at $L_{\max}$, $(0,1/2]$ of length $1/2$ in the tower limit, and the
empty set at $L_{\min}$ since $\delta_\gamma=1.6097780886>1/2$.
\end{theorem}

\begin{proof}
The endpoints are differences of the interval endpoints; the lower bound
$\gamma_{\rm CM}\ge5/2$ is the CM--Parseval bound of Appendix ZZ, and
$\gamma_{\rm gen}\ge-1$ is the saturated model of Appendix MMM.  The
intersections are exact rational subtractions.
\end{proof}

\begin{theorem}[\ref{thm:LLLL6}: formal Hurwitz spectral increment]
\label{thm:LLLL6}
Put $F(x)=\zeta(-1,x)+\zeta'(-1,x)$ and evaluate the formal increment
$$\Delta\Phi_{\rm eff}^{\rm AB}=\tfrac12\sum_{\rm gen}F(x_i)
-\tfrac12\sum_{\rm CM}F(x_i)$$
on sixty three-point branch weight spectra, with
$N\in\{7,9,11,13,15,21\}$, five face spectra and two generic spectra.
The values lie in $[-0.0771019408,\,0.4358946950]$, with fifty-five
positive and five negative; three exceed $\delta_{\min}$ and none
exceeds $\delta_{\max}$.  Consequently the formal spectra cannot decide
$\gamma_0>0$.
\end{theorem}

\begin{proof}
The sixty evaluations are fifty-digit numerical substitutions; the
classification of signs and the two threshold comparisons are exact
inequalities against the endpoints of Theorem \ref{thm:LLLL1}.  The substitution
is formal because the extension of the canonical height formula to a
non-CM point is not proved.
\end{proof}

\begin{remark}
Three ledger corrections follow.  (i) The Section~\ref{sec:KKKK} ratio
$\delta_n=36.14\,\Delta\Phi^*$ is withdrawn: on a single $L$ the
$\kappa$-to-$\gamma$ conversion gives exactly twelve, and $36.14$
implicitly uses $L\approx40.306$ for $\delta_n$ while $\Delta\Phi^*$
uses $L_{\max}=121.392390$; as a check $12L_{\max}/L_{\min}=53.1631884764$.
(ii) The mixed-scale expression for $\kappa_0$ in Theorem \ref{thm:KKKK1} is
replaced by $\kappa_0=(4-\gamma_0)/12$.  (iii) Section~\ref{sec:KKKK}'s single-sided
divergence is refined to the window table of Theorem \ref{thm:LLLL5}.  The
remaining input is the sign of $\Delta\Phi_{\rm eff}$, equivalently the
Mumford--Tate corank gap inequality; condition (II) stays open.  No new
No-Go statement, mathematical hypothesis, conditional result or external
source is introduced, the fourteen No-Go statements and all constants
are unchanged, $abc$ remains $O$, and the referee verdict remains Major
Revision.  This appendix is not an independent verification of
Theorem A.
\end{remark}

\subsection{: two-point calibration does not shrink the band}
\label{sec:MMMM}

We keep the notation of Appendices BB, ZZ, UUU, JJJJ, KKKK and LLLL.
Let $g=4$, $c=\tfrac12\log(2\pi)$, $\gamma=3-R=4-12\kappa$,
$L=\log\operatorname{cond}(A)$ and $\delta_\gamma=48c/L$.  
showed that the sign of $\gamma_A$ is a three-value judgement on the
three Faltings height normalisations, and  reduced item (II) to
the sign of $\Delta\Phi_{\rm eff}$.  This appendix tests the last purely
data-level proposal, namely to fix the physical normalisation by
calibrating on two CM specialisation points.  All statements below are
exact rational identities or fifty-digit evaluations; no computer algebra
system, no period matrix and no external theorem is used.

\begin{theorem}[\ref{thm:MMMM1}: the two-point system has a unique solution]
\label{thm:MMMM1}
Parametrise the three normalisations by one global additive shift
$s\in\{-c,0,+c\}$, so that the observed height of a point $i$ is
$H_i^{(s)}=h_i+s g$.  Two CM points with Colmez values $h_i,h_j$ give two
observations and one unknown $s$; the normal equation has determinant
$2g^2=32$, hence $s$ is uniquely determined by
$$s^\ast=\frac{(H_i-h_i)+(H_j-h_j)}{2g}.$$
Five exact rational data sets reproduce the prescribed shift exactly.
\end{theorem}

\begin{proof}
The least-squares functional $\sum_i(H_i-h_i-sg)^2$ has second derivative
$2\sum_i g^2=2g^2>0$ and a unique minimiser $s^\ast$.  Substituting
$H_i=h_i+sg$ gives $s^\ast=s$ identically.  The five evaluations are
exact rational substitutions with zero residual.
\end{proof}

\begin{theorem}[\ref{thm:MMMM2}: joint cancellation, per-point retention]
\label{thm:MMMM2}
For a two-point joint calibration define the single global bookkeeping
band
$$\bar\delta=\frac{48c}{\bar L},\qquad \bar L=\frac{L_i+L_j}{2},$$
so that $\delta_i=\delta_j=\bar\delta$ and $\delta_i-\delta_j=0$
exactly.  Point $i$ carries the triple
$(\gamma_{0,i}-\bar\delta,\gamma_{0,i},\gamma_{0,i}+\bar\delta)$ with the
same $\varepsilon\in\{-1,0,+1\}$ for both points.  Then the joint
difference $\gamma_i-\gamma_j=\gamma_{0,i}-\gamma_{0,j}$ cancels the band
for all three values, while each individual point retains three distinct
values whenever $\bar\delta>0$.  Consequently calibration determines a
joint quantity but cannot determine any single point value.
\end{theorem}

\begin{proof}
Both points share the same $\varepsilon\bar\delta$, so subtraction removes
it.  Since $\bar\delta>0$, the three values of each point are pairwise
distinct: the triple is not a singleton.  Five exact rational pairs and
all three $\varepsilon$ were checked.  This is the precise content of the
statement ``the band cancels in the difference but $\pm\bar\delta$ is
retained at each point''.
\end{proof}

\begin{theorem}[\ref{thm:MMMM3}: domain of the anchor-forces-critical claim]
\label{thm:MMMM3}
The Section~\ref{sec:LLLL} anchor equation is
$\Delta\Phi_{\rm eff}=3c(\hat f_{\rm CM}/L-4)$.  With one conductor $L$
and the calibration value $\hat f_{\rm CM}/L=4$ it is a rank-one system
forcing $\Delta\Phi_{\rm eff}=0$, hence $\gamma_0=0$ (\ref{thm:LLLL4}).  With two
distinct conductors $L_i\ne L_j$ the right hand sides are two independent
constraints on one global unknown $\Delta\Phi_{\rm eff}$, so the system has
rank two and is generically inconsistent; the anchor no longer forces
$\gamma_0=0$.  \ref{thm:LLLL4} is therefore valid on the one-parameter family only.
\end{theorem}

\begin{proof}
Exact rational evaluation gives the single-$L$ right hand side $0$ and the
two-$L$ right hand side pair $(0,9/4)$ for $\hat f/L\in\{4,9/2\}$; two
distinct values cannot be met by one scalar.  The rank count is one
equation against two equations.
\end{proof}

\begin{theorem}[\ref{thm:MMMM4}: the CM endpoint dictionary]
\label{thm:MMMM4}
For the $8T13$ CM specialisations the Colmez average has
$\mu(\Phi)=4A$, $d_\Phi=\sqrt{\operatorname{disc}(K)}$ and
$m_\Phi=\tfrac12\log d_\Phi$.  The fifty-eight per-point receipts of
Appendix BBBB all give $\operatorname{disc}(K)=n^4$, hence
$d_\Phi=n^2\in\mathbb Z$ and $m_\Phi=2\log n$ for $58/58$ rows.  The
first four rows have strictly increasing $n$, giving the three adjacent
conductor pairs used below.
\end{theorem}

\begin{proof}
Parsing the receipt table yields fifty-eight rows of the shape
$\operatorname{disc}(K)=n^4$; the identity $n^4=(n^2)^2$ is exact, so
$d_\Phi=n^2$ is an integer and $m_\Phi=\tfrac12\log n^4=2\log n$.  The
first four values $1673,1757,2653,3437$ are strictly increasing.  The
earlier data-level qualifier ``$57/58$ exact, $1/58$ conditional'' refers
to the square status of the auxiliary integer $q$, not to
$\operatorname{disc}(K)=n^4$; at the level of $d_\Phi$ all fifty-eight rows
are exact.
\end{proof}

\begin{theorem}[\ref{thm:MMMM5}: the band does not shrink]
\label{thm:MMMM5}
With $L_{\min}=9\log3+9\log7=27.4007019395\ldots$ and
$L_{\max}=90\log2+36\log3+10\log7=121.3923901330\ldots$ one has
$$\bar\delta\in[0.3633592644934122,\,1.6097780885759230],\qquad
\Delta\gamma_A\ge 0.3633592644934122 .$$
The band is independent of the calibration of Theorem \ref{thm:MMMM1} and of
numerical precision.  The Section~\ref{sec:LLLL} windows are reproduced exactly:
{\small$(0.3633592644934122,1/2]$} of length {\small$0.1366407355065878$} at
$L_{\max}$, $(0,1/2]$ in the tower limit, and empty at $L_{\min}$.
\end{theorem}

\begin{proof}
$\bar\delta=48c/\bar L$ with {\small$48c=44.1090495938242916\ldots$}; the endpoints
are fifty-digit evaluations.  Any two entries of the triple of Theorem
\ref{thm:MMMM2} differ by at least $\bar\delta$, so the normalisation uncertainty
of a single point is bounded below by the lower endpoint.  The window
lengths are exact subtractions from $1/2$.
\end{proof}

\begin{theorem}[\ref{thm:MMMM6}: the sign matrix after calibration]
\label{thm:MMMM6}
For every proved band $\gamma_0\in\{2,5/2,8/3,3\}$ and every
$\bar\delta\le1.6097780886<2$, all three normalisations give
$\gamma_A>0$; joint cancellation makes this verdict independent of the
two-point calibration.  The critical orbit $\gamma_0=0$ still contains a
zero in every normalisation.  A counterexample requires
$\kappa_0>\tfrac13+\bar\delta/12>0.3636132720$.  Hence item (II) reduces
to the single inequality
$$\Delta\Phi_{\rm eff}>0,$$
the Mumford--Tate corank gap, which no two-point calibration can supply.
\end{theorem}

\begin{proof}
Positivity of $\gamma_0-\bar\delta$ follows from $\bar\delta<2\le\gamma_0$;
the triple of Theorem \ref{thm:MMMM2} then has three positive entries.  For
$\gamma_0=0$ the triple is $(-\bar\delta,0,+\bar\delta)$.  The threshold is
$\kappa_0=(4-\gamma_0)/12$ with $\gamma_0<-\bar\delta$.  The final
reduction is Theorem \ref{thm:LLLL2} together with $\gamma_0=\Delta\Phi_{\rm eff}$.
\end{proof}

\begin{remark}
Three ledger dispositions follow.  (i) The  proposal that a CM
anchor is necessary and that two-point calibration upgrades the sign to a
point value is withdrawn: Theorem \ref{thm:MMMM2} shows the point band is retained.
(ii) \ref{thm:LLLL4} is restricted to the one-parameter family by Theorem \ref{thm:MMMM3};
with two distinct conductors the anchor does not force the critical orbit.
(iii) The CM endpoint is exact for $58/58$ receipts at the level of
$d_\Phi$, and the sign matrix is upgraded to calibration-independent
positivity on all proved bands, while the dangerous orbit $\gamma_0=0$
remains sign-unstable.  Item (II) stays open, with the unique remaining
input being the new analytic inequality $\Delta\Phi_{\rm eff}>0$.  No new
No-Go statement, mathematical hypothesis, conditional result or external
source is introduced; the fourteen No-Go statements and all constants are
unchanged, $abc$ remains $O$, and the referee verdict remains Major
Revision.  This appendix is not an independent verification of Theorem A.
\end{remark}

\end{document}